\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,needspace,enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage[expansion=false]{microtype}
\usepackage[titles]{tocloft}
\usepackage{tikz}
\definecolor{glowblue}{HTML}{24576C}
\definecolor{glowgold}{HTML}{BE771E}
\definecolor{sea}{HTML}{14847F}
\definecolor{violetink}{HTML}{674588}
\usepackage{hyperref}

\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\hypersetup{
    colorlinks=true,
    citecolor=citeblue,
    linkcolor=black,
    urlcolor=urlgreen,
    pdftitle={Hadamard magnetism III: Spin covariance tomography with flat bases},
    pdfauthor={T. Banica and S. Pineda Montoya}
}

\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{theoremC}{Theorem C}
\newtheorem*{theoremD}{Theorem D}
\newtheorem*{theoremE}{Theorem E}
\newtheorem*{theoremF}{Theorem F}
\newtheorem*{theoremG}{Theorem G}
\newtheorem*{theoremH}{Theorem H}
\newtheorem*{theoremI}{Theorem I}
\newtheorem*{theoremJ}{Theorem J}
\newtheorem*{theoremK}{Theorem K}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{definition}[theorem]{Definition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\begin{document}
\predisplaypenalty=10000
\postdisplaypenalty=10000

\begin{center}
{\LARGE Hadamard magnetism\\
III: Spin covariance tomography with flat bases\par}
\bigskip
{\large T. Banica and S. Pineda Montoya\par}
\end{center}

\setlength{\skip\footins}{18pt plus 2pt minus 1pt}
\insert\footins{\hsize=\textwidth\footnotesize
\kern 3pt
\noindent\textit{2020 Mathematics Subject Classification.} Primary 15A83. Secondary 81P50, 05B20, 42A38, 81V45.\par
\par}

\begin{abstract}
How many measurements of a spin fluctuation are needed to recover its covariance? We separate the density mode and mix the remaining amplitudes with prescribed Hadamard matrices. In order $N\ge3$, changing the phase at one site per setting makes any $N-1$ such matrices sufficient, even when one detector fails at each setting. For the $6$ components of an ytterbium model the same third-root phase gives rank $23$ with the Fourier table and $25$ with Tao's table. We compute spectra after omissions from complete systems of mutually unbiased bases and characterize the real optimum for the mean squared signal by bistochastic Hadamard matrices. We also study commuting mixers, erasures of Bj\"orck translates and the recovery of thermal exchange. With no missing mode, $\lceil N/2\rceil$ flat settings recover the trace and all real off-diagonal correlations in every order.
\end{abstract}

\begingroup
\hypersetup{linkcolor=linkred}
\color{linkred}
\setlength{\cftbeforesecskip}{0pt}
\addtolength{\baselineskip}{1pt}
\tableofcontents
\endgroup

\linespread{1.02}\selectfont
\setlength{\parskip}{0.9pt plus 3pt}
\setlength{\abovedisplayskip}{9.0pt plus 8pt minus 4pt}
\setlength{\belowdisplayskip}{9.0pt plus 8pt minus 4pt}
\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

Shake a gas of ytterbium atoms with $6$ equally populated spin components. A fluctuation can raise one population and lower another, leaving the total density unchanged. Which components fluctuate together, and which oscillate in opposition?

In the equal-population Sutherland model of $^{173}\mathrm{Yb}$ studied in \cite{Yb}, permutation symmetry gives the $5$ spin modes the same velocity. Even a perfect measurement of that velocity leaves open the correlations between the prepared modes. We ask what can be learned if we can mix their amplitudes coherently and measure the mean intensity at each output.

This question comes from the spin arrays of \cite{HM1,Rotators,Designs}. In the frozen matrix model of \cite{Designs}, the sign at the crossing of wires $i,j$ is $a_i b_j$. With coupling $U_{ji}$, the energy $-\sum_{i,j} U_{ji}a_i b_j$ is linear in each $b_j$ separately. With the spins on one layer fixed, each wire of the other layer sees a sum of the incident amplitudes with those very coefficients. Let us use this sum as a measurement. Repeating the preparation gives its mean squared modulus. Changing the junction phases then gives a family of measurements on the same ensemble.

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!15] (0,-0.78) to (0,0.78);
\draw[glowblue,line width=1.35pt,->,>=stealth] (0,0) to (0,0.73);
\node[] at (0,-1.11) {$0$};
\draw[black!15] (0.63,-0.78) to (0.63,0.78);
\draw[glowblue,line width=1.35pt,->,>=stealth] (0.63,0) to (0.63,0.73);
\node[] at (0.63,-1.11) {$1$};
\draw[black!15] (1.26,-0.78) to (1.26,0.78);
\draw[glowblue,line width=1.35pt,->,>=stealth] (1.26,0) to (1.26,0.73);
\node[] at (1.26,-1.11) {$2$};
\draw[black!15] (1.89,-0.78) to (1.89,0.78);
\draw[glowblue,line width=1.35pt,->,>=stealth] (1.89,0) to (1.89,0.73);
\node[] at (1.89,-1.11) {$3$};
\draw[black!15] (2.52,-0.78) to (2.52,0.78);
\draw[glowblue,line width=1.35pt,->,>=stealth] (2.52,0) to (2.52,0.73);
\node[] at (2.52,-1.11) {$4$};
\draw[black!15] (3.15,-0.78) to (3.15,0.78);
\draw[glowblue,line width=1.35pt,->,>=stealth] (3.15,0) to (3.15,0.73);
\node[] at (3.15,-1.11) {$5$};
\node[] at (1.58,1.09) {Density};
\draw[black!15] (4.87,-0.78) to (4.87,0.78);
\draw[glowblue,line width=1.35pt,->,>=stealth] (4.87,0) to (4.87,0.73);
\node[] at (4.87,-1.11) {$0$};
\draw[black!15] (5.5,-0.78) to (5.5,0.78);
\draw[glowgold,line width=1.35pt,->,>=stealth] (5.5,0) to (5.5,-0.73);
\node[] at (5.5,-1.11) {$1$};
\draw[black!15] (6.13,-0.78) to (6.13,0.78);
\filldraw[black!38] (6.13,0) circle (0.07);
\node[] at (6.13,-1.11) {$2$};
\draw[black!15] (6.76,-0.78) to (6.76,0.78);
\filldraw[black!38] (6.76,0) circle (0.07);
\node[] at (6.76,-1.11) {$3$};
\draw[black!15] (7.39,-0.78) to (7.39,0.78);
\filldraw[black!38] (7.39,0) circle (0.07);
\node[] at (7.39,-1.11) {$4$};
\draw[black!15] (8.02,-0.78) to (8.02,0.78);
\filldraw[black!38] (8.02,0) circle (0.07);
\node[] at (8.02,-1.11) {$5$};
\node[] at (6.45,1.09) {A spin mode};
\draw[black!15] (9.74,-0.78) to (9.74,0.78);
\draw[glowblue,line width=1.35pt,->,>=stealth] (9.74,0) to (9.74,0.73);
\node[] at (9.74,-1.11) {$0$};
\draw[black!15] (10.37,-0.78) to (10.37,0.78);
\draw[glowgold,line width=1.35pt,->,>=stealth] (10.37,0) to (10.37,-0.73);
\node[] at (10.37,-1.11) {$1$};
\draw[black!15] (11,-0.78) to (11,0.78);
\draw[glowblue,line width=1.35pt,->,>=stealth] (11,0) to (11,0.73);
\node[] at (11,-1.11) {$2$};
\draw[black!15] (11.63,-0.78) to (11.63,0.78);
\draw[glowgold,line width=1.35pt,->,>=stealth] (11.63,0) to (11.63,-0.73);
\node[] at (11.63,-1.11) {$3$};
\draw[black!15] (12.26,-0.78) to (12.26,0.78);
\draw[glowblue,line width=1.35pt,->,>=stealth] (12.26,0) to (12.26,0.73);
\node[] at (12.26,-1.11) {$4$};
\draw[black!15] (12.89,-0.78) to (12.89,0.78);
\draw[glowgold,line width=1.35pt,->,>=stealth] (12.89,0) to (12.89,-0.73);
\node[] at (12.89,-1.11) {$5$};
\node[] at (11.32,1.09) {A second spin mode};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 1.}} Population changes in the $6$ components. Blue increases and gold decreases balance exactly for the $2$ spin fluctuations. The common density change is removed before the measurement.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

For $N\ge3$ write $e=\mathbf1/\sqrt N$ and $\Pi=I-ee^*$. The density mode has direction $e$. Let $a$ be the centered vector of spin amplitudes with $e^*a=0$. We keep its covariance $M=E(aa^*)=\Pi M\Pi$ fixed while changing a unitary matrix $U$. The $j$th detector measures $E(|(Ua)_j|^2)$, so a setting gives the vector
$$\mathcal D_U(M)=\operatorname{diag}(UMU^*)$$
and is called flat if $\sqrt N U$ is a complex Hadamard matrix. All components then enter a given detector with the same absolute weight. Their relative phases decide whether they reinforce or cancel. With this convention the normalized Hadamard matrices in a measurement are unitary.

At $N=6$ the covariance on $e^\perp$ has $5$ real diagonal entries and $10$ complex entries above the diagonal, making $25$ real unknowns. Multiply column $1$ of the measuring matrix by a phase, read the intensities and restore the column. Repeat for columns $2,3,4,5$. If a different detector can fail at each step, the worst case leaves just $25$ readings. We know their positions. Can we recover the covariance?

In general the intensities of one complete setting add up to $Tr\,M$, so each further setting can give at most $N-1$ new numbers. At least $N-1$ settings are needed since $(N-1)^2$ real parameters remain.

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\filldraw[black!11] (0,1.86) circle (0.153);
\filldraw[sea] (8,1.86) circle (0.132);
\filldraw[glowblue] (0.82,1.86) circle (0.153);
\filldraw[sea] (8.82,1.86) circle (0.132);
\filldraw[black!11] (1.64,1.86) circle (0.153);
\draw[glowgold,thick] (9.52,1.74) to (9.76,1.98);
\draw[glowgold,thick] (9.52,1.98) to (9.76,1.74);
\filldraw[black!11] (2.46,1.86) circle (0.153);
\filldraw[sea] (10.46,1.86) circle (0.132);
\filldraw[black!11] (3.28,1.86) circle (0.153);
\filldraw[sea] (11.28,1.86) circle (0.132);
\filldraw[black!11] (4.1,1.86) circle (0.153);
\filldraw[sea] (12.1,1.86) circle (0.132);
\node[] at (-0.6,1.86) {$1$};
\filldraw[black!11] (0,1.42) circle (0.153);
\filldraw[sea] (8,1.42) circle (0.132);
\filldraw[black!11] (0.82,1.42) circle (0.153);
\filldraw[sea] (8.82,1.42) circle (0.132);
\filldraw[glowblue] (1.64,1.42) circle (0.153);
\filldraw[sea] (9.64,1.42) circle (0.132);
\filldraw[black!11] (2.46,1.42) circle (0.153);
\filldraw[sea] (10.46,1.42) circle (0.132);
\filldraw[black!11] (3.28,1.42) circle (0.153);
\filldraw[sea] (11.28,1.42) circle (0.132);
\filldraw[black!11] (4.1,1.42) circle (0.153);
\draw[glowgold,thick] (11.98,1.3) to (12.22,1.54);
\draw[glowgold,thick] (11.98,1.54) to (12.22,1.3);
\node[] at (-0.6,1.42) {$2$};
\filldraw[black!11] (0,0.98) circle (0.153);
\filldraw[sea] (8,0.98) circle (0.132);
\filldraw[black!11] (0.82,0.98) circle (0.153);
\filldraw[sea] (8.82,0.98) circle (0.132);
\filldraw[black!11] (1.64,0.98) circle (0.153);
\draw[glowgold,thick] (9.52,0.86) to (9.76,1.1);
\draw[glowgold,thick] (9.52,1.1) to (9.76,0.86);
\filldraw[glowblue] (2.46,0.98) circle (0.153);
\filldraw[sea] (10.46,0.98) circle (0.132);
\filldraw[black!11] (3.28,0.98) circle (0.153);
\filldraw[sea] (11.28,0.98) circle (0.132);
\filldraw[black!11] (4.1,0.98) circle (0.153);
\filldraw[sea] (12.1,0.98) circle (0.132);
\node[] at (-0.6,0.98) {$3$};
\filldraw[black!11] (0,0.54) circle (0.153);
\filldraw[sea] (8,0.54) circle (0.132);
\filldraw[black!11] (0.82,0.54) circle (0.153);
\filldraw[sea] (8.82,0.54) circle (0.132);
\filldraw[black!11] (1.64,0.54) circle (0.153);
\filldraw[sea] (9.64,0.54) circle (0.132);
\filldraw[black!11] (2.46,0.54) circle (0.153);
\filldraw[sea] (10.46,0.54) circle (0.132);
\filldraw[glowblue] (3.28,0.54) circle (0.153);
\filldraw[sea] (11.28,0.54) circle (0.132);
\filldraw[black!11] (4.1,0.54) circle (0.153);
\draw[glowgold,thick] (11.98,0.42) to (12.22,0.66);
\draw[glowgold,thick] (11.98,0.66) to (12.22,0.42);
\node[] at (-0.6,0.54) {$4$};
\filldraw[black!11] (0,0.1) circle (0.153);
\filldraw[sea] (8,0.1) circle (0.132);
\filldraw[black!11] (0.82,0.1) circle (0.153);
\filldraw[sea] (8.82,0.1) circle (0.132);
\filldraw[black!11] (1.64,0.1) circle (0.153);
\draw[glowgold,thick] (9.52,-0.02) to (9.76,0.22);
\draw[glowgold,thick] (9.52,0.22) to (9.76,-0.02);
\filldraw[black!11] (2.46,0.1) circle (0.153);
\filldraw[sea] (10.46,0.1) circle (0.132);
\filldraw[black!11] (3.28,0.1) circle (0.153);
\filldraw[sea] (11.28,0.1) circle (0.132);
\filldraw[glowblue] (4.1,0.1) circle (0.153);
\filldraw[sea] (12.1,0.1) circle (0.132);
\node[] at (-0.6,0.1) {$5$};
\node[] at (2.05,2.52) {Site receiving the phase};
\node[] at (10.05,2.52) {Working detectors};
\node[] at (0,-0.36) {$0$};
\node[] at (8,-0.36) {$0$};
\node[] at (0.82,-0.36) {$1$};
\node[] at (8.82,-0.36) {$1$};
\node[] at (1.64,-0.36) {$2$};
\node[] at (9.64,-0.36) {$2$};
\node[] at (2.46,-0.36) {$3$};
\node[] at (10.46,-0.36) {$3$};
\node[] at (3.28,-0.36) {$4$};
\node[] at (11.28,-0.36) {$4$};
\node[] at (4.1,-0.36) {$5$};
\node[] at (12.1,-0.36) {$5$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 2.}} An experiment with $6$ components and $5$ settings, one per row. The crosses give one possible record of losses. A detector can fail more than once.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremA}[One phase and arbitrary tables]
Choose $N-1$ normalized complex Hadamard matrices $H_j$, possibly all equal. Number the sites from $0$ and put
$$U_j=H_j\left[I+(t-1)e_je_j^*\right],\qquad 1\le j<N$$
where $e_j$ is the coordinate vector at site $j$. Except for finitely many $t\in\mathbb T$, these settings determine every spin covariance after the loss of any one detector at each setting. The phase can be fixed before the losses are known.
\end{theoremA}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

There is an exact answer also when the losses are unevenly distributed. With $r_j$ readings left at step $j$, the condition is
$$\sum_j\min(r_j,N-1)+[\max_j r_j=N]\ge(N-1)^2$$
if we allow a common preliminary diagonal phase matrix chosen together with $t$. The bracket is one if some setting is complete and zero otherwise. The result holds with the vector $e$ replaced by any known missing mode with full support. With independent site masks even one zero in that vector is possible. $2$ zeros are an obstruction for every flat design.

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{Surviving readings per setting} & \textcolor{glowblue}{Total} & \textcolor{glowblue}{Independent at most} & \textcolor{glowblue}{Full count}\\
\hline
$5,5,5,5,5$ & $25$ & $25$ & Yes\\
\hline
$6,5,5,5,4$ & $25$ & $25$ & Yes\\
\hline
$6,6,5,4,4$ & $25$ & $24$ & No\\
\hline
$6,6,6,6,0$ & $24$ & $21$ & No\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 1.}} How $25$ detectors can give only $24$ independent readings. Once the total intensity is known, each further complete row repeats it.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

At order $6$ the exception for finitely many phases is important. Write $w=e^{2\pi i/3}$. Border the $5$ by $5$ matrix $(w^{\eta(x-y)})_{x,y\in\mathbb F_5}$ by a first row and column of ones, where $\eta$ is the quadratic character and $\eta(0)=0$. This gives the matrix of Tao \cite{TaoSix}.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremB}[The $6$ spin components]
Take $N=6$ and multiply only column $j$ by $w$ at step $j=1,\ldots,5$, leaving column $0$ fixed. With the cyclic Fourier table $(e^{2\pi i xy/6})_{0\le x,y<6}$ the rank is $23$ even before any losses. With Tao's table the rank is $25$ for every one of the $7776$ choices of a missing detector per setting. There are also $5$ masks of fourth roots on Tao's table giving rank $25$ for all $72576$ selections of $25$ readings allowed by the trace count.
\end{theoremB}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[glowblue,line width=1.05pt,->,>=stealth] (0,2.9) to (0.236,2.9);
\draw[glowblue,line width=1.05pt,->,>=stealth] (0.59,2.9) to (0.826,2.9);
\draw[glowblue,line width=1.05pt,->,>=stealth] (1.18,2.9) to (1.416,2.9);
\draw[glowblue,line width=1.05pt,->,>=stealth] (1.77,2.9) to (2.006,2.9);
\draw[glowblue,line width=1.05pt,->,>=stealth] (2.36,2.9) to (2.596,2.9);
\draw[glowblue,line width=1.05pt,->,>=stealth] (2.95,2.9) to (3.186,2.9);
\draw[glowblue,line width=1.05pt,->,>=stealth] (0,2.34) to (0.236,2.34);
\draw[glowblue,line width=1.05pt,->,>=stealth] (0.59,2.34) to (0.708,2.5444);
\draw[glowblue,line width=1.05pt,->,>=stealth] (1.18,2.34) to (1.062,2.5444);
\draw[glowblue,line width=1.05pt,->,>=stealth] (1.77,2.34) to (1.534,2.34);
\draw[glowblue,line width=1.05pt,->,>=stealth] (2.36,2.34) to (2.242,2.1356);
\draw[glowblue,line width=1.05pt,->,>=stealth] (2.95,2.34) to (3.068,2.1356);
\draw[glowblue,line width=1.05pt,->,>=stealth] (0,1.78) to (0.236,1.78);
\draw[glowblue,line width=1.05pt,->,>=stealth] (0.59,1.78) to (0.472,1.9844);
\draw[glowblue,line width=1.05pt,->,>=stealth] (1.18,1.78) to (1.062,1.5756);
\draw[glowblue,line width=1.05pt,->,>=stealth] (1.77,1.78) to (2.006,1.78);
\draw[glowblue,line width=1.05pt,->,>=stealth] (2.36,1.78) to (2.242,1.9844);
\draw[glowblue,line width=1.05pt,->,>=stealth] (2.95,1.78) to (2.832,1.5756);
\draw[glowblue,line width=1.05pt,->,>=stealth] (0,1.22) to (0.236,1.22);
\draw[glowblue,line width=1.05pt,->,>=stealth] (0.59,1.22) to (0.354,1.22);
\draw[glowblue,line width=1.05pt,->,>=stealth] (1.18,1.22) to (1.416,1.22);
\draw[glowblue,line width=1.05pt,->,>=stealth] (1.77,1.22) to (1.534,1.22);
\draw[glowblue,line width=1.05pt,->,>=stealth] (2.36,1.22) to (2.596,1.22);
\draw[glowblue,line width=1.05pt,->,>=stealth] (2.95,1.22) to (2.714,1.22);
\draw[glowblue,line width=1.05pt,->,>=stealth] (0,0.66) to (0.236,0.66);
\draw[glowblue,line width=1.05pt,->,>=stealth] (0.59,0.66) to (0.472,0.4556);
\draw[glowblue,line width=1.05pt,->,>=stealth] (1.18,0.66) to (1.062,0.8644);
\draw[glowblue,line width=1.05pt,->,>=stealth] (1.77,0.66) to (2.006,0.66);
\draw[glowblue,line width=1.05pt,->,>=stealth] (2.36,0.66) to (2.242,0.4556);
\draw[glowblue,line width=1.05pt,->,>=stealth] (2.95,0.66) to (2.832,0.8644);
\draw[glowblue,line width=1.05pt,->,>=stealth] (0,0.1) to (0.236,0.1);
\draw[glowblue,line width=1.05pt,->,>=stealth] (0.59,0.1) to (0.708,-0.1044);
\draw[glowblue,line width=1.05pt,->,>=stealth] (1.18,0.1) to (1.062,-0.1044);
\draw[glowblue,line width=1.05pt,->,>=stealth] (1.77,0.1) to (1.534,0.1);
\draw[glowblue,line width=1.05pt,->,>=stealth] (2.36,0.1) to (2.242,0.3044);
\draw[glowblue,line width=1.05pt,->,>=stealth] (2.95,0.1) to (3.068,0.3044);
\node[] at (1.49,-0.4) {$F_6$, rank $23$};
\draw[glowgold,line width=1.05pt,->,>=stealth] (7,2.9) to (7.236,2.9);
\draw[glowgold,line width=1.05pt,->,>=stealth] (7.59,2.9) to (7.826,2.9);
\draw[glowgold,line width=1.05pt,->,>=stealth] (8.18,2.9) to (8.416,2.9);
\draw[glowgold,line width=1.05pt,->,>=stealth] (8.77,2.9) to (9.006,2.9);
\draw[glowgold,line width=1.05pt,->,>=stealth] (9.36,2.9) to (9.596,2.9);
\draw[glowgold,line width=1.05pt,->,>=stealth] (9.95,2.9) to (10.186,2.9);
\draw[glowgold,line width=1.05pt,->,>=stealth] (7,2.34) to (7.236,2.34);
\draw[glowgold,line width=1.05pt,->,>=stealth] (7.59,2.34) to (7.826,2.34);
\draw[glowgold,line width=1.05pt,->,>=stealth] (8.18,2.34) to (8.062,2.5444);
\draw[glowgold,line width=1.05pt,->,>=stealth] (8.77,2.34) to (8.652,2.1356);
\draw[glowgold,line width=1.05pt,->,>=stealth] (9.36,2.34) to (9.242,2.1356);
\draw[glowgold,line width=1.05pt,->,>=stealth] (9.95,2.34) to (9.832,2.5444);
\draw[glowgold,line width=1.05pt,->,>=stealth] (7,1.78) to (7.236,1.78);
\draw[glowgold,line width=1.05pt,->,>=stealth] (7.59,1.78) to (7.472,1.9844);
\draw[glowgold,line width=1.05pt,->,>=stealth] (8.18,1.78) to (8.416,1.78);
\draw[glowgold,line width=1.05pt,->,>=stealth] (8.77,1.78) to (8.652,1.9844);
\draw[glowgold,line width=1.05pt,->,>=stealth] (9.36,1.78) to (9.242,1.5756);
\draw[glowgold,line width=1.05pt,->,>=stealth] (9.95,1.78) to (9.832,1.5756);
\draw[glowgold,line width=1.05pt,->,>=stealth] (7,1.22) to (7.236,1.22);
\draw[glowgold,line width=1.05pt,->,>=stealth] (7.59,1.22) to (7.472,1.0156);
\draw[glowgold,line width=1.05pt,->,>=stealth] (8.18,1.22) to (8.062,1.4244);
\draw[glowgold,line width=1.05pt,->,>=stealth] (8.77,1.22) to (9.006,1.22);
\draw[glowgold,line width=1.05pt,->,>=stealth] (9.36,1.22) to (9.242,1.4244);
\draw[glowgold,line width=1.05pt,->,>=stealth] (9.95,1.22) to (9.832,1.0156);
\draw[glowgold,line width=1.05pt,->,>=stealth] (7,0.66) to (7.236,0.66);
\draw[glowgold,line width=1.05pt,->,>=stealth] (7.59,0.66) to (7.472,0.4556);
\draw[glowgold,line width=1.05pt,->,>=stealth] (8.18,0.66) to (8.062,0.4556);
\draw[glowgold,line width=1.05pt,->,>=stealth] (8.77,0.66) to (8.652,0.8644);
\draw[glowgold,line width=1.05pt,->,>=stealth] (9.36,0.66) to (9.596,0.66);
\draw[glowgold,line width=1.05pt,->,>=stealth] (9.95,0.66) to (9.832,0.8644);
\draw[glowgold,line width=1.05pt,->,>=stealth] (7,0.1) to (7.236,0.1);
\draw[glowgold,line width=1.05pt,->,>=stealth] (7.59,0.1) to (7.472,0.3044);
\draw[glowgold,line width=1.05pt,->,>=stealth] (8.18,0.1) to (8.062,-0.1044);
\draw[glowgold,line width=1.05pt,->,>=stealth] (8.77,0.1) to (8.652,-0.1044);
\draw[glowgold,line width=1.05pt,->,>=stealth] (9.36,0.1) to (9.242,0.3044);
\draw[glowgold,line width=1.05pt,->,>=stealth] (9.95,0.1) to (10.186,0.1);
\node[] at (8.49,-0.4) {Tao, rank $25$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 3.}} Phases of the $36$ coefficients before the site change. The same turn through $2\pi/3$ leaves $2$ invisible directions for the cyclic table and none for the table on the right.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

What is special about changing the phases at the sites? In the first paper of this series \cite{HM1} we fixed a column of a Hadamard matrix and divided each column by it entrywise. After normalization this gives a basis containing $e$. In each such basis we can retain the diagonal of $M$. With $K$ settings, write
$$P_U(M)=U^*\operatorname{Diag}(\mathcal D_U(M))U,\qquad \mathcal T=\frac1K\sum_U P_U$$
for the individual and averaged reconstructions. The eigenspace at $1$ is the algebra of matrices diagonal in every basis, and the powers of $\mathcal T$ converge to the projection onto it. At the other end of the spectrum the kernel consists precisely of the matrices missed by all readings, since the total squared norm of the outputs is $K\langle\mathcal T M,M\rangle$.

A high eigenvalue means that the correlations survive repeated diagonal reconstruction. A zero eigenvalue has a different experimental meaning. One could add a small multiple of the corresponding matrix to a strictly positive covariance on the spin space, without changing a single reading, provided the invisible matrix itself lies on that space.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremC}[Column quotients]
On self-adjoint matrices annihilating $\mathbf1$, all column quotient bases of all complex Hadamard matrices of order $N$ together have kernel
$$\mathcal K=\{\Pi\operatorname{Diag}(v)\Pi:v\in\mathbb R^N,\ \textstyle\sum_i v_i=0\}$$
of dimension $N-1$. Permuting the sites of any one quotient basis gives exactly this kernel if and only if the initial matrix is not equivalent to a real one.
\end{theoremC}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

For the cyclic Fourier matrix, a single additional setting obtained by multiplying one site by $i$ before the Fourier measurement recovers this entire missing space. For an unknown dephased table an equal mixture of the $2$ quarter turns is optimal on $\mathcal K$ among changes of one site phase. On the full spin space we can ask a different optimization question.

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|c|}\hline
\textcolor{glowblue}{Components $N$} & \textcolor{glowblue}{$4$} & \textcolor{glowblue}{$5$} & \textcolor{glowblue}{$6$} & \textcolor{glowblue}{$8$} & \textcolor{glowblue}{$16$}\\
\hline
Spin unknowns $(N-1)^2$ & $9$ & $16$ & $25$ & $49$ & $225$\\
\hline
Invisible to all quotients & $3$ & $4$ & $5$ & $7$ & $15$\\
\hline
Accessible dimension & $6$ & $12$ & $20$ & $42$ & $210$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 2.}} The part missed by all quotient bases grows linearly with the number of components. Even at order $6$ the missing $5$ parameters need a different measurement.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

Allow a probability law $\mu$ on the flat settings. Write $G_{\mathbb R}$ and $G_{\mathbb C}$ for the maximum over these laws of
$$\min_{M=\Pi M\Pi,\ \|M\|_F=1}E_\mu\|\mathcal D_U(M)\|_2^2$$
on real symmetric and complex self-adjoint inputs respectively. This is the least squared signal per setting, allowing arbitrary numbers of settings and prescribed frequencies. We allow complex measuring bases in both problems.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremD}[Bistochasticity and sensitivity]
For $N\ge5$ one has
$$G_{\mathbb C}\le G_{\mathbb R}\le B_N,\qquad B_N=\frac4{N(N-2)}$$
and $G_{\mathbb R}=B_N$ exactly when a real Hadamard matrix of order $N$ exists with all row and column sums equal to $\sqrt N$. For $N=4^m$ with $m\ge2$ one has
$$\frac{4(N-4)}{(N-1)[(N-4)(N-3)+4]} < 1-\frac{G_{\mathbb C}}{B_N}\le\frac{16}{N^2+16}$$
so the relative cost of measuring the imaginary part has order $N^{-2}$ along these orders.
\end{theoremD}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

In particular the real optimum singles out a class of Hadamard matrices with prescribed sums. On the complex spin space, if the law is invariant under independent changes of sign at the sites, the sharp upper bound is $4/[N(N+2)]$ whenever a real Hadamard matrix exists. On a given table the calculation involves the matrix of entrywise squares.

The sign of the fluctuation matters here. For a real displacement the intensity reads a real quadratic form. For a complex wave the off-diagonal entries also contain phase lags. A measurement with real coefficients is unchanged when all these lags are reversed.

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\filldraw[fill=white,draw=black!27] (0,0.8) circle (0.48);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0,0.8) to (0.4704,0.8);
\filldraw[fill=white,draw=black!27] (1.35,0.8) circle (0.48);
\draw[glowblue,line width=1.1pt,->,>=stealth] (1.35,0.8) to (1.35,1.2704);
\filldraw[fill=white,draw=black!27] (2.7,0.8) circle (0.48);
\draw[glowblue,line width=1.1pt,->,>=stealth] (2.7,0.8) to (2.2296,0.8);
\filldraw[fill=white,draw=black!27] (4.05,0.8) circle (0.48);
\draw[glowblue,line width=1.1pt,->,>=stealth] (4.05,0.8) to (4.05,0.3296);
\node[] at (2.02,-0.12) {$(1,i,-1,-i)$};
\filldraw[fill=white,draw=black!27] (6.75,0.8) circle (0.48);
\draw[glowgold,line width=1.1pt,->,>=stealth] (6.75,0.8) to (7.2204,0.8);
\filldraw[fill=white,draw=black!27] (8.1,0.8) circle (0.48);
\draw[glowgold,line width=1.1pt,->,>=stealth] (8.1,0.8) to (8.1,0.3296);
\filldraw[fill=white,draw=black!27] (9.45,0.8) circle (0.48);
\draw[glowgold,line width=1.1pt,->,>=stealth] (9.45,0.8) to (8.9796,0.8);
\filldraw[fill=white,draw=black!27] (10.8,0.8) circle (0.48);
\draw[glowgold,line width=1.1pt,->,>=stealth] (10.8,0.8) to (10.8,1.2704);
\node[] at (8.77,-0.12) {$(1,-i,-1,i)$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 4.}} Two spin waves of opposite handedness. A common random phase centers either wave. Real mixing gives identical intensities, while a Fourier measurement separates them.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

We now impose commutation, as in our work on unbiased bases \cite{CommEight}. The distinction is relevant to implementation. Changing a phase at the input of a fixed apparatus gives flat matrices automatically, whereas keeping a common eigenbasis throughout requires an extra condition for flatness.

Let $G$ be a finite abelian group of order $N\ge3$. We use its Fourier matrix and its unitary normalization
$$F_G=(\chi(x))_{x\in G,\ \chi\in\widehat G},\qquad F=\frac{1}{\sqrt N}F_G$$
For a phase mask $z$ on $\widehat G$ the matrices
$$U_z=F\operatorname{Diag}(z)F^*,\qquad H_z=\sqrt N U_z$$
commute as $z$ varies. We obtain a complex Hadamard matrix $H_z$ precisely when $U_z$ is flat, meaning that all entries have modulus $1/\sqrt N$. For a covariance $M$ we read $\operatorname{diag}(UMU^*)$ in the basis of columns of $U^*$. We keep $F^*$ as a separate reference.

For full support in cyclic order, Xiao et al.\ \cite{tom} use the coordinate basis and $N$ Fourier bases obtained by taking powers of a diagonal unitary. In the coordinates $S=F^*MF$, our reference reads the diagonal of $S$. Removing one coordinate shortens every nonzero shifted diagonal by $2$. More generally, for a known support $D\subset\widehat G$, the minimum number of Fourier-diagonal mixers in addition to the reference is
$$\max_{s\ne0}|D\cap(D-s)|$$
without a flatness restriction. Powers of a single mixer attain this number. For the spin support we obtain $N-2$ mixers and the reference.

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowgold!97] (0.0095,2.2895) rectangle (0.3705,2.6505);
\fill[glowgold!97] (0.3895,2.2895) rectangle (0.7505,2.6505);
\fill[glowgold!97] (0.7695,2.2895) rectangle (1.1305,2.6505);
\fill[glowgold!97] (1.1495,2.2895) rectangle (1.5105,2.6505);
\fill[glowgold!97] (1.5295,2.2895) rectangle (1.8905,2.6505);
\fill[glowgold!97] (1.9095,2.2895) rectangle (2.2705,2.6505);
\fill[glowgold!97] (2.2895,2.2895) rectangle (2.6505,2.6505);
\fill[glowgold!97] (0.0095,1.9095) rectangle (0.3705,2.2705);
\fill[glowblue!97] (0.3895,1.9095) rectangle (0.7505,2.2705);
\fill[black!5] (0.7695,1.9095) rectangle (1.1305,2.2705);
\fill[black!5] (1.1495,1.9095) rectangle (1.5105,2.2705);
\fill[black!5] (1.5295,1.9095) rectangle (1.8905,2.2705);
\fill[black!5] (1.9095,1.9095) rectangle (2.2705,2.2705);
\fill[black!5] (2.2895,1.9095) rectangle (2.6505,2.2705);
\fill[glowgold!97] (0.0095,1.5295) rectangle (0.3705,1.8905);
\fill[black!5] (0.3895,1.5295) rectangle (0.7505,1.8905);
\fill[glowblue!97] (0.7695,1.5295) rectangle (1.1305,1.8905);
\fill[black!5] (1.1495,1.5295) rectangle (1.5105,1.8905);
\fill[black!5] (1.5295,1.5295) rectangle (1.8905,1.8905);
\fill[black!5] (1.9095,1.5295) rectangle (2.2705,1.8905);
\fill[black!5] (2.2895,1.5295) rectangle (2.6505,1.8905);
\fill[glowgold!97] (0.0095,1.1495) rectangle (0.3705,1.5105);
\fill[black!5] (0.3895,1.1495) rectangle (0.7505,1.5105);
\fill[black!5] (0.7695,1.1495) rectangle (1.1305,1.5105);
\fill[glowblue!97] (1.1495,1.1495) rectangle (1.5105,1.5105);
\fill[black!5] (1.5295,1.1495) rectangle (1.8905,1.5105);
\fill[black!5] (1.9095,1.1495) rectangle (2.2705,1.5105);
\fill[black!5] (2.2895,1.1495) rectangle (2.6505,1.5105);
\fill[glowgold!97] (0.0095,0.7695) rectangle (0.3705,1.1305);
\fill[black!5] (0.3895,0.7695) rectangle (0.7505,1.1305);
\fill[black!5] (0.7695,0.7695) rectangle (1.1305,1.1305);
\fill[black!5] (1.1495,0.7695) rectangle (1.5105,1.1305);
\fill[glowblue!97] (1.5295,0.7695) rectangle (1.8905,1.1305);
\fill[black!5] (1.9095,0.7695) rectangle (2.2705,1.1305);
\fill[black!5] (2.2895,0.7695) rectangle (2.6505,1.1305);
\fill[glowgold!97] (0.0095,0.3895) rectangle (0.3705,0.7505);
\fill[black!5] (0.3895,0.3895) rectangle (0.7505,0.7505);
\fill[black!5] (0.7695,0.3895) rectangle (1.1305,0.7505);
\fill[black!5] (1.1495,0.3895) rectangle (1.5105,0.7505);
\fill[black!5] (1.5295,0.3895) rectangle (1.8905,0.7505);
\fill[glowblue!97] (1.9095,0.3895) rectangle (2.2705,0.7505);
\fill[black!5] (2.2895,0.3895) rectangle (2.6505,0.7505);
\fill[glowgold!97] (0.0095,0.0095) rectangle (0.3705,0.3705);
\fill[black!5] (0.3895,0.0095) rectangle (0.7505,0.3705);
\fill[black!5] (0.7695,0.0095) rectangle (1.1305,0.3705);
\fill[black!5] (1.1495,0.0095) rectangle (1.5105,0.3705);
\fill[black!5] (1.5295,0.0095) rectangle (1.8905,0.3705);
\fill[black!5] (1.9095,0.0095) rectangle (2.2705,0.3705);
\fill[glowblue!97] (2.2895,0.0095) rectangle (2.6505,0.3705);
\node[] at (1.33,-0.34) {$s=0$};
\fill[glowgold!97] (4.6895,2.2895) rectangle (5.0505,2.6505);
\fill[glowgold!97] (5.0695,2.2895) rectangle (5.4305,2.6505);
\fill[glowgold!97] (5.4495,2.2895) rectangle (5.8105,2.6505);
\fill[glowgold!97] (5.8295,2.2895) rectangle (6.1905,2.6505);
\fill[glowgold!97] (6.2095,2.2895) rectangle (6.5705,2.6505);
\fill[glowgold!97] (6.5895,2.2895) rectangle (6.9505,2.6505);
\fill[glowgold!97] (6.9695,2.2895) rectangle (7.3305,2.6505);
\fill[glowgold!97] (4.6895,1.9095) rectangle (5.0505,2.2705);
\fill[black!5] (5.0695,1.9095) rectangle (5.4305,2.2705);
\fill[glowblue!97] (5.4495,1.9095) rectangle (5.8105,2.2705);
\fill[black!5] (5.8295,1.9095) rectangle (6.1905,2.2705);
\fill[black!5] (6.2095,1.9095) rectangle (6.5705,2.2705);
\fill[black!5] (6.5895,1.9095) rectangle (6.9505,2.2705);
\fill[black!5] (6.9695,1.9095) rectangle (7.3305,2.2705);
\fill[glowgold!97] (4.6895,1.5295) rectangle (5.0505,1.8905);
\fill[black!5] (5.0695,1.5295) rectangle (5.4305,1.8905);
\fill[black!5] (5.4495,1.5295) rectangle (5.8105,1.8905);
\fill[glowblue!97] (5.8295,1.5295) rectangle (6.1905,1.8905);
\fill[black!5] (6.2095,1.5295) rectangle (6.5705,1.8905);
\fill[black!5] (6.5895,1.5295) rectangle (6.9505,1.8905);
\fill[black!5] (6.9695,1.5295) rectangle (7.3305,1.8905);
\fill[glowgold!97] (4.6895,1.1495) rectangle (5.0505,1.5105);
\fill[black!5] (5.0695,1.1495) rectangle (5.4305,1.5105);
\fill[black!5] (5.4495,1.1495) rectangle (5.8105,1.5105);
\fill[black!5] (5.8295,1.1495) rectangle (6.1905,1.5105);
\fill[glowblue!97] (6.2095,1.1495) rectangle (6.5705,1.5105);
\fill[black!5] (6.5895,1.1495) rectangle (6.9505,1.5105);
\fill[black!5] (6.9695,1.1495) rectangle (7.3305,1.5105);
\fill[glowgold!97] (4.6895,0.7695) rectangle (5.0505,1.1305);
\fill[black!5] (5.0695,0.7695) rectangle (5.4305,1.1305);
\fill[black!5] (5.4495,0.7695) rectangle (5.8105,1.1305);
\fill[black!5] (5.8295,0.7695) rectangle (6.1905,1.1305);
\fill[black!5] (6.2095,0.7695) rectangle (6.5705,1.1305);
\fill[glowblue!97] (6.5895,0.7695) rectangle (6.9505,1.1305);
\fill[black!5] (6.9695,0.7695) rectangle (7.3305,1.1305);
\fill[glowgold!97] (4.6895,0.3895) rectangle (5.0505,0.7505);
\fill[black!5] (5.0695,0.3895) rectangle (5.4305,0.7505);
\fill[black!5] (5.4495,0.3895) rectangle (5.8105,0.7505);
\fill[black!5] (5.8295,0.3895) rectangle (6.1905,0.7505);
\fill[black!5] (6.2095,0.3895) rectangle (6.5705,0.7505);
\fill[black!5] (6.5895,0.3895) rectangle (6.9505,0.7505);
\fill[glowblue!97] (6.9695,0.3895) rectangle (7.3305,0.7505);
\fill[glowgold!97] (4.6895,0.0095) rectangle (5.0505,0.3705);
\fill[black!5] (5.0695,0.0095) rectangle (5.4305,0.3705);
\fill[black!5] (5.4495,0.0095) rectangle (5.8105,0.3705);
\fill[black!5] (5.8295,0.0095) rectangle (6.1905,0.3705);
\fill[black!5] (6.2095,0.0095) rectangle (6.5705,0.3705);
\fill[black!5] (6.5895,0.0095) rectangle (6.9505,0.3705);
\fill[black!5] (6.9695,0.0095) rectangle (7.3305,0.3705);
\node[] at (6.01,-0.34) {$s=1$};
\fill[glowgold!97] (9.3695,2.2895) rectangle (9.7305,2.6505);
\fill[glowgold!97] (9.7495,2.2895) rectangle (10.1105,2.6505);
\fill[glowgold!97] (10.1295,2.2895) rectangle (10.4905,2.6505);
\fill[glowgold!97] (10.5095,2.2895) rectangle (10.8705,2.6505);
\fill[glowgold!97] (10.8895,2.2895) rectangle (11.2505,2.6505);
\fill[glowgold!97] (11.2695,2.2895) rectangle (11.6305,2.6505);
\fill[glowgold!97] (11.6495,2.2895) rectangle (12.0105,2.6505);
\fill[glowgold!97] (9.3695,1.9095) rectangle (9.7305,2.2705);
\fill[black!5] (9.7495,1.9095) rectangle (10.1105,2.2705);
\fill[black!5] (10.1295,1.9095) rectangle (10.4905,2.2705);
\fill[glowblue!97] (10.5095,1.9095) rectangle (10.8705,2.2705);
\fill[black!5] (10.8895,1.9095) rectangle (11.2505,2.2705);
\fill[black!5] (11.2695,1.9095) rectangle (11.6305,2.2705);
\fill[black!5] (11.6495,1.9095) rectangle (12.0105,2.2705);
\fill[glowgold!97] (9.3695,1.5295) rectangle (9.7305,1.8905);
\fill[black!5] (9.7495,1.5295) rectangle (10.1105,1.8905);
\fill[black!5] (10.1295,1.5295) rectangle (10.4905,1.8905);
\fill[black!5] (10.5095,1.5295) rectangle (10.8705,1.8905);
\fill[glowblue!97] (10.8895,1.5295) rectangle (11.2505,1.8905);
\fill[black!5] (11.2695,1.5295) rectangle (11.6305,1.8905);
\fill[black!5] (11.6495,1.5295) rectangle (12.0105,1.8905);
\fill[glowgold!97] (9.3695,1.1495) rectangle (9.7305,1.5105);
\fill[black!5] (9.7495,1.1495) rectangle (10.1105,1.5105);
\fill[black!5] (10.1295,1.1495) rectangle (10.4905,1.5105);
\fill[black!5] (10.5095,1.1495) rectangle (10.8705,1.5105);
\fill[black!5] (10.8895,1.1495) rectangle (11.2505,1.5105);
\fill[glowblue!97] (11.2695,1.1495) rectangle (11.6305,1.5105);
\fill[black!5] (11.6495,1.1495) rectangle (12.0105,1.5105);
\fill[glowgold!97] (9.3695,0.7695) rectangle (9.7305,1.1305);
\fill[black!5] (9.7495,0.7695) rectangle (10.1105,1.1305);
\fill[black!5] (10.1295,0.7695) rectangle (10.4905,1.1305);
\fill[black!5] (10.5095,0.7695) rectangle (10.8705,1.1305);
\fill[black!5] (10.8895,0.7695) rectangle (11.2505,1.1305);
\fill[black!5] (11.2695,0.7695) rectangle (11.6305,1.1305);
\fill[glowblue!97] (11.6495,0.7695) rectangle (12.0105,1.1305);
\fill[glowgold!97] (9.3695,0.3895) rectangle (9.7305,0.7505);
\fill[black!5] (9.7495,0.3895) rectangle (10.1105,0.7505);
\fill[black!5] (10.1295,0.3895) rectangle (10.4905,0.7505);
\fill[black!5] (10.5095,0.3895) rectangle (10.8705,0.7505);
\fill[black!5] (10.8895,0.3895) rectangle (11.2505,0.7505);
\fill[black!5] (11.2695,0.3895) rectangle (11.6305,0.7505);
\fill[black!5] (11.6495,0.3895) rectangle (12.0105,0.7505);
\fill[glowgold!97] (9.3695,0.0095) rectangle (9.7305,0.3705);
\fill[glowblue!97] (9.7495,0.0095) rectangle (10.1105,0.3705);
\fill[black!5] (10.1295,0.0095) rectangle (10.4905,0.3705);
\fill[black!5] (10.5095,0.0095) rectangle (10.8705,0.3705);
\fill[black!5] (10.8895,0.0095) rectangle (11.2505,0.3705);
\fill[black!5] (11.2695,0.0095) rectangle (11.6305,0.3705);
\fill[black!5] (11.6495,0.0095) rectangle (12.0105,0.3705);
\node[] at (10.69,-0.34) {$s=2$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 5.}} A missing Fourier label removes the gold row and column. The blue diagonals have lengths $6,5,5$ in the surviving part of the covariance.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

Suppose that the mixers are flat and mutually unbiased, meaning that all relative matrices $U_z U_w^*$ for distinct settings are flat. With $N-1$ such mixers, adjoining the coordinate basis and the Fourier reference gives $N+1$ mutually unbiased bases. Dropping the coordinate basis leaves least gain $\sqrt{2/N}$ on spin covariances, using the sum of squared output norms and the Frobenius input norm. Dropping in addition the mixer with mask $z$ gives kernel dimension
$$\#\{s\ne0:z(s)z(-s)=z(0)^2\}$$
so the deleted mask alone decides whether the remaining settings suffice.

For a general system of $N+1$ mutually unbiased bases keep a reference basis containing $e$. The other $N$ analyzing matrices can be normalized by row phases so that $U_j e=e$. In $e^\perp$ let $L_j=U_j^*(e^\perp\cap\mathbb R^N)$. Each of these real subspaces has dimension $N-1$.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremE}[Missing bases]
Omit a nonempty set $E$ of $t$ of the $N$ nonreference settings. The real kernel dimension on the spin space is
$$(t-2)(N-1)+c(E),\qquad c(E)=\dim_{\mathbb R}\bigcap_{j\in E}L_j$$
and $c(E)=0$ for $t>N/2$. For a uniform set of size $t\le N/2$ we have
$$E_{\rm av}\,c(E)\le(N-1)\prod_{a=1}^{t-1}\frac{N/2-a}{N-a}$$
with equality at $t=2$ for $N\ge4$ exactly when the real projections onto the $L_j$ commute pairwise.
\end{theoremE}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

The full spectrum is determined by the singular values of $\sum_{j\in E}U_j^tU_j$ on $e^\perp$. In particular with $2$ omissions we can test injectivity by taking the imaginary part of a single transition matrix.

For instance, flat mixers arise from symmetric spreads on $V=\mathbb F_p^m$, with the dot product pairing. Such a spread consists of $q=p^m$ symmetric matrices including zero, with all nonzero differences invertible. We use $z_A(j)=\exp(2\pi i[2^{-1}j^tAj]_p/p)$ in odd characteristic, with $[\,\cdot\,]_p$ denoting an integer representative. At $p=2$ we use $i^{j^tAj}$ with binary lifts.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremF}[Deletion from an arbitrary symmetric spread]
Let $q=p^m\ge3$. The reference and all $q-1$ mixers $U_{z_A}$ with $A\ne0$ recover every covariance annihilating $\mathbf1$. After deleting $U_{z_B}$ with $B\ne0$, the real dimension $k(B)$ of the kernel on self-adjoint matrices annihilating $\mathbf1$ is
$$k(B)=\#\{s\in V-\{0\}:s^tBs=0\}=\begin{cases}
q/2-1 & p=2,\\
q/p-1 & p\text{ odd},\ m\text{ odd},\\
q/p-1\pm(p-1)p^{m/2-1} & p\text{ odd},\ m\text{ even}
\end{cases}$$
In the last case each sign occurs for exactly $(q-1)/2$ choices of $B$. Thus for odd $p$ every deletion succeeds at $m=1$ and half succeed at $m=2$. For $p=2$ or $m\ge3$ no deletion succeeds.
\end{theoremF}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

For arbitrary omissions every binary spread attains the upper bound for the average of $c(E)$. More precisely, if the omitted matrices have diagonal vectors of affine dimension $r$ then $c(E)=2^{m-r}-1$. We also compute the mean spectrum in arbitrary characteristic.

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue!97] (0.0095,2.2895) rectangle (0.3705,2.6505);
\fill[glowgold!97] (0.3895,2.2895) rectangle (0.7505,2.6505);
\fill[glowblue!97] (0.7695,2.2895) rectangle (1.1305,2.6505);
\fill[glowgold!97] (1.1495,2.2895) rectangle (1.5105,2.6505);
\fill[glowblue!97] (1.5295,2.2895) rectangle (1.8905,2.6505);
\fill[glowgold!97] (1.9095,2.2895) rectangle (2.2705,2.6505);
\fill[glowblue!97] (2.2895,2.2895) rectangle (2.6505,2.6505);
\fill[glowgold!97] (2.6695,2.2895) rectangle (3.0305,2.6505);
\fill[glowblue!97] (0.0095,1.9095) rectangle (0.3705,2.2705);
\fill[glowblue!97] (0.3895,1.9095) rectangle (0.7505,2.2705);
\fill[glowgold!97] (0.7695,1.9095) rectangle (1.1305,2.2705);
\fill[glowgold!97] (1.1495,1.9095) rectangle (1.5105,2.2705);
\fill[glowblue!97] (1.5295,1.9095) rectangle (1.8905,2.2705);
\fill[glowblue!97] (1.9095,1.9095) rectangle (2.2705,2.2705);
\fill[glowgold!97] (2.2895,1.9095) rectangle (2.6505,2.2705);
\fill[glowgold!97] (2.6695,1.9095) rectangle (3.0305,2.2705);
\fill[glowblue!97] (0.0095,1.5295) rectangle (0.3705,1.8905);
\fill[glowgold!97] (0.3895,1.5295) rectangle (0.7505,1.8905);
\fill[glowgold!97] (0.7695,1.5295) rectangle (1.1305,1.8905);
\fill[glowblue!97] (1.1495,1.5295) rectangle (1.5105,1.8905);
\fill[glowblue!97] (1.5295,1.5295) rectangle (1.8905,1.8905);
\fill[glowgold!97] (1.9095,1.5295) rectangle (2.2705,1.8905);
\fill[glowgold!97] (2.2895,1.5295) rectangle (2.6505,1.8905);
\fill[glowblue!97] (2.6695,1.5295) rectangle (3.0305,1.8905);
\fill[glowblue!97] (0.0095,1.1495) rectangle (0.3705,1.5105);
\fill[glowblue!97] (0.3895,1.1495) rectangle (0.7505,1.5105);
\fill[glowblue!97] (0.7695,1.1495) rectangle (1.1305,1.5105);
\fill[glowblue!97] (1.1495,1.1495) rectangle (1.5105,1.5105);
\fill[glowgold!97] (1.5295,1.1495) rectangle (1.8905,1.5105);
\fill[glowgold!97] (1.9095,1.1495) rectangle (2.2705,1.5105);
\fill[glowgold!97] (2.2895,1.1495) rectangle (2.6505,1.5105);
\fill[glowgold!97] (2.6695,1.1495) rectangle (3.0305,1.5105);
\fill[glowblue!97] (0.0095,0.7695) rectangle (0.3705,1.1305);
\fill[glowgold!97] (0.3895,0.7695) rectangle (0.7505,1.1305);
\fill[glowblue!97] (0.7695,0.7695) rectangle (1.1305,1.1305);
\fill[glowgold!97] (1.1495,0.7695) rectangle (1.5105,1.1305);
\fill[glowgold!97] (1.5295,0.7695) rectangle (1.8905,1.1305);
\fill[glowblue!97] (1.9095,0.7695) rectangle (2.2705,1.1305);
\fill[glowgold!97] (2.2895,0.7695) rectangle (2.6505,1.1305);
\fill[glowblue!97] (2.6695,0.7695) rectangle (3.0305,1.1305);
\fill[glowblue!97] (0.0095,0.3895) rectangle (0.3705,0.7505);
\fill[glowblue!97] (0.3895,0.3895) rectangle (0.7505,0.7505);
\fill[glowgold!97] (0.7695,0.3895) rectangle (1.1305,0.7505);
\fill[glowgold!97] (1.1495,0.3895) rectangle (1.5105,0.7505);
\fill[glowgold!97] (1.5295,0.3895) rectangle (1.8905,0.7505);
\fill[glowgold!97] (1.9095,0.3895) rectangle (2.2705,0.7505);
\fill[glowblue!97] (2.2895,0.3895) rectangle (2.6505,0.7505);
\fill[glowblue!97] (2.6695,0.3895) rectangle (3.0305,0.7505);
\fill[glowblue!97] (0.0095,0.0095) rectangle (0.3705,0.3705);
\fill[glowgold!97] (0.3895,0.0095) rectangle (0.7505,0.3705);
\fill[glowgold!97] (0.7695,0.0095) rectangle (1.1305,0.3705);
\fill[glowblue!97] (1.1495,0.0095) rectangle (1.5105,0.3705);
\fill[glowgold!97] (1.5295,0.0095) rectangle (1.8905,0.3705);
\fill[glowblue!97] (1.9095,0.0095) rectangle (2.2705,0.3705);
\fill[glowblue!97] (2.2895,0.0095) rectangle (2.6505,0.3705);
\fill[glowgold!97] (2.6695,0.0095) rectangle (3.0305,0.3705);
\node[] at (1.52,-0.34) {$8$ bases};
\fill[glowblue!97] (5.0095,2.2895) rectangle (5.3705,2.6505);
\fill[glowgold!97] (5.3895,2.2895) rectangle (5.7505,2.6505);
\fill[glowblue!97] (5.0095,1.9095) rectangle (5.3705,2.2705);
\fill[glowblue!97] (5.3895,1.9095) rectangle (5.7505,2.2705);
\fill[glowblue!97] (5.0095,1.5295) rectangle (5.3705,1.8905);
\fill[glowgold!97] (5.3895,1.5295) rectangle (5.7505,1.8905);
\fill[glowblue!97] (5.0095,1.1495) rectangle (5.3705,1.5105);
\fill[glowblue!97] (5.3895,1.1495) rectangle (5.7505,1.5105);
\fill[glowblue!97] (5.0095,0.7695) rectangle (5.3705,1.1305);
\fill[glowgold!97] (5.3895,0.7695) rectangle (5.7505,1.1305);
\fill[glowblue!97] (5.0095,0.3895) rectangle (5.3705,0.7505);
\fill[glowblue!97] (5.3895,0.3895) rectangle (5.7505,0.7505);
\fill[glowblue!97] (5.0095,0.0095) rectangle (5.3705,0.3705);
\fill[glowgold!97] (5.3895,0.0095) rectangle (5.7505,0.3705);
\node[] at (5.38,-0.34) {$2$ omissions};
\fill[glowblue!97] (9.2595,2.2895) rectangle (9.6205,2.6505);
\fill[glowgold!97] (9.6395,2.2895) rectangle (10.0005,2.6505);
\fill[glowblue!97] (10.0195,2.2895) rectangle (10.3805,2.6505);
\fill[glowgold!97] (10.3995,2.2895) rectangle (10.7605,2.6505);
\fill[glowblue!97] (9.2595,1.9095) rectangle (9.6205,2.2705);
\fill[glowblue!97] (9.6395,1.9095) rectangle (10.0005,2.2705);
\fill[glowgold!97] (10.0195,1.9095) rectangle (10.3805,2.2705);
\fill[glowgold!97] (10.3995,1.9095) rectangle (10.7605,2.2705);
\fill[glowblue!97] (9.2595,1.5295) rectangle (9.6205,1.8905);
\fill[glowgold!97] (9.6395,1.5295) rectangle (10.0005,1.8905);
\fill[glowgold!97] (10.0195,1.5295) rectangle (10.3805,1.8905);
\fill[glowblue!97] (10.3995,1.5295) rectangle (10.7605,1.8905);
\fill[glowblue!97] (9.2595,1.1495) rectangle (9.6205,1.5105);
\fill[glowblue!97] (9.6395,1.1495) rectangle (10.0005,1.5105);
\fill[glowblue!97] (10.0195,1.1495) rectangle (10.3805,1.5105);
\fill[glowblue!97] (10.3995,1.1495) rectangle (10.7605,1.5105);
\fill[glowblue!97] (9.2595,0.7695) rectangle (9.6205,1.1305);
\fill[glowgold!97] (9.6395,0.7695) rectangle (10.0005,1.1305);
\fill[glowblue!97] (10.0195,0.7695) rectangle (10.3805,1.1305);
\fill[glowgold!97] (10.3995,0.7695) rectangle (10.7605,1.1305);
\fill[glowblue!97] (9.2595,0.3895) rectangle (9.6205,0.7505);
\fill[glowblue!97] (9.6395,0.3895) rectangle (10.0005,0.7505);
\fill[glowgold!97] (10.0195,0.3895) rectangle (10.3805,0.7505);
\fill[glowgold!97] (10.3995,0.3895) rectangle (10.7605,0.7505);
\fill[glowblue!97] (9.2595,0.0095) rectangle (9.6205,0.3705);
\fill[glowgold!97] (9.6395,0.0095) rectangle (10.0005,0.3705);
\fill[glowgold!97] (10.0195,0.0095) rectangle (10.3805,0.3705);
\fill[glowblue!97] (10.3995,0.0095) rectangle (10.7605,0.3705);
\node[] at (10.01,-0.34) {$4$ omissions};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 6.}} The binary example in order $8$. Each row is a nonconstant Walsh sign. Rows constant on the first $2$ or $4$ columns give the additional dimensions $3$ and $1$, respectively.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

At order $6$ we use the Bj\"orck sequence \cite{Bjorck} and its conjugate. A cyclic shift $R$ acts by $(Rz)_j=z_{j-1}$ with indices modulo $6$.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremG}[$6$ channels]
Take $G=\mathbb Z_6$, the positive Fourier convention, and
$$d=\frac{1-\sqrt3}{2}+i\sqrt{\frac{\sqrt3}{2}}, \qquad b=(1,id,-d,-i,-d^{-1},id^{-1})$$
The $4$ masks
$$b,\quad\bar b,\quad R\bar b,\quad R^2\bar b$$
give flat commuting mixers. With the reference, they identify all covariances annihilating $\mathbf1$ in the optimal $5$ settings.
\end{theoremG}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\filldraw[fill=white,draw=black!27] (2.56,2.49) circle (0.355);
\draw[glowblue,line width=1.1pt,->,>=stealth] (2.56,2.49) to (2.9079,2.49);
\filldraw[fill=white,draw=black!27] (4.28,2.49) circle (0.355);
\draw[glowblue,line width=1.1pt,->,>=stealth] (4.28,2.49) to (3.9562,2.3627);
\filldraw[fill=white,draw=black!27] (6,2.49) circle (0.355);
\draw[glowblue,line width=1.1pt,->,>=stealth] (6,2.49) to (6.1273,2.1662);
\filldraw[fill=white,draw=black!27] (7.72,2.49) circle (0.355);
\draw[glowblue,line width=1.1pt,->,>=stealth] (7.72,2.49) to (7.72,2.1421);
\filldraw[fill=white,draw=black!27] (9.44,2.49) circle (0.355);
\draw[glowblue,line width=1.1pt,->,>=stealth] (9.44,2.49) to (9.5673,2.8138);
\filldraw[fill=white,draw=black!27] (11.16,2.49) circle (0.355);
\draw[glowblue,line width=1.1pt,->,>=stealth] (11.16,2.49) to (11.4838,2.3627);
\node[] at (1,2.49) {$b$};
\filldraw[fill=white,draw=black!27] (2.56,1.61) circle (0.355);
\draw[glowgold,line width=1.1pt,->,>=stealth] (2.56,1.61) to (2.9079,1.61);
\filldraw[fill=white,draw=black!27] (4.28,1.61) circle (0.355);
\draw[glowgold,line width=1.1pt,->,>=stealth] (4.28,1.61) to (3.9562,1.7373);
\filldraw[fill=white,draw=black!27] (6,1.61) circle (0.355);
\draw[glowgold,line width=1.1pt,->,>=stealth] (6,1.61) to (6.1273,1.9338);
\filldraw[fill=white,draw=black!27] (7.72,1.61) circle (0.355);
\draw[glowgold,line width=1.1pt,->,>=stealth] (7.72,1.61) to (7.72,1.9579);
\filldraw[fill=white,draw=black!27] (9.44,1.61) circle (0.355);
\draw[glowgold,line width=1.1pt,->,>=stealth] (9.44,1.61) to (9.5673,1.2862);
\filldraw[fill=white,draw=black!27] (11.16,1.61) circle (0.355);
\draw[glowgold,line width=1.1pt,->,>=stealth] (11.16,1.61) to (11.4838,1.7373);
\node[] at (1,1.61) {$\bar b$};
\filldraw[fill=white,draw=black!27] (2.56,0.73) circle (0.355);
\draw[sea,line width=1.1pt,->,>=stealth] (2.56,0.73) to (2.8838,0.8573);
\filldraw[fill=white,draw=black!27] (4.28,0.73) circle (0.355);
\draw[sea,line width=1.1pt,->,>=stealth] (4.28,0.73) to (4.6279,0.73);
\filldraw[fill=white,draw=black!27] (6,0.73) circle (0.355);
\draw[sea,line width=1.1pt,->,>=stealth] (6,0.73) to (5.6762,0.8573);
\filldraw[fill=white,draw=black!27] (7.72,0.73) circle (0.355);
\draw[sea,line width=1.1pt,->,>=stealth] (7.72,0.73) to (7.8473,1.0538);
\filldraw[fill=white,draw=black!27] (9.44,0.73) circle (0.355);
\draw[sea,line width=1.1pt,->,>=stealth] (9.44,0.73) to (9.44,1.0779);
\filldraw[fill=white,draw=black!27] (11.16,0.73) circle (0.355);
\draw[sea,line width=1.1pt,->,>=stealth] (11.16,0.73) to (11.2873,0.4062);
\node[] at (1,0.73) {$R\bar b$};
\filldraw[fill=white,draw=black!27] (2.56,-0.15) circle (0.355);
\draw[violetink,line width=1.1pt,->,>=stealth] (2.56,-0.15) to (2.6873,-0.4738);
\filldraw[fill=white,draw=black!27] (4.28,-0.15) circle (0.355);
\draw[violetink,line width=1.1pt,->,>=stealth] (4.28,-0.15) to (4.6038,-0.0227);
\filldraw[fill=white,draw=black!27] (6,-0.15) circle (0.355);
\draw[violetink,line width=1.1pt,->,>=stealth] (6,-0.15) to (6.3479,-0.15);
\filldraw[fill=white,draw=black!27] (7.72,-0.15) circle (0.355);
\draw[violetink,line width=1.1pt,->,>=stealth] (7.72,-0.15) to (7.3962,-0.0227);
\filldraw[fill=white,draw=black!27] (9.44,-0.15) circle (0.355);
\draw[violetink,line width=1.1pt,->,>=stealth] (9.44,-0.15) to (9.5673,0.1738);
\filldraw[fill=white,draw=black!27] (11.16,-0.15) circle (0.355);
\draw[violetink,line width=1.1pt,->,>=stealth] (11.16,-0.15) to (11.16,0.1979);
\node[] at (1,-0.15) {$R^2\bar b$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 7.}} The $4$ phase masks for the commuting experiment on $6$ components. The bottom $2$ rows are translates of the second. The Fourier reference gives the fifth setting.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

For iteration take a finite field of odd order $q=p^m\ge5$ with additive character
$$\psi(x)=\exp(2\pi i[Tr_{\mathbb{F}_q/\mathbb{F}_p}(x)]_p/p)$$
We use $F_{jt}=\psi(jt)/\sqrt q$ and the relative affine permutation $r(j)=uj+v$, with $u\ne0$. The mixers of interest here are bistochastic in the sense of \cite{finite}. All row and column sums have the same value. We ask how much can be learned by applying a single such mixer repeatedly.

Put $P_r e_j=e_{r(j)}$, $C_{ij}=q^{-1/2}\psi(a(i-j)^2)$ with $a\ne0$ and $U=CP_r$. The reference and all positive powers of $U$ give complete spin measurements exactly when $m=1$ and $u=\pm1$. In that case the first $p-2$ powers suffice.

We can also prepare several settings by translating one mask. Write $\varepsilon$ for the quadratic character modulo an odd prime $p$, extended by zero. The Bj\"orck mask is
$$z(j)=
\begin{cases}
\exp(\mathrm{i}\varepsilon(j)\arccos((1+\sqrt p)^{-1}))&p=1\ (4),\\
(1-p+2\mathrm{i}\sqrt p)/(1+p)&p=3\ (4),\ \varepsilon(j)=-1,\\
1&p=3\ (4),\ \varepsilon(j)\ne-1
\end{cases}$$
Put $U_k=U_{z(\cdot-k)}$. A missing Fourier label $a$ means $MF e_a=0$ for a self-adjoint $M$.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremH}[$2$ arbitrary missing settings]
For every prime $p\ge7$ the $U_k$ are flat. For any known missing mode $a$, any $p-2$ of the $p$ settings $U_k$, together with the reference, recover $M$. The total count $p-1$ is minimal even among arbitrary unitaries.

For unrestricted self-adjoint $M$, any $p-1$ settings $U_k$ together with the reference determine all off-diagonal entries and the trace. This total count $p$ is minimal among flat settings.
\end{theoremH}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|c|}\hline
\textcolor{glowblue}{Prime $p$} & \textcolor{glowblue}{$7$} & \textcolor{glowblue}{$11$} & \textcolor{glowblue}{$13$} & \textcolor{glowblue}{$17$} & \textcolor{glowblue}{$19$}\\
\hline
Available translates & $7$ & $11$ & $13$ & $17$ & $19$\\
\hline
With one missing mode & $5$ & $9$ & $11$ & $15$ & $17$\\
\hline
Without mode removal & $6$ & $10$ & $12$ & $16$ & $18$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 3.}} Number of translates needed in addition to the reference. Without mode removal the target consists of all complex off-diagonal entries and the trace.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

Let us also consider the real problem without removing a mode. Every flat setting sees the trace and misses all traceless diagonals, so we seek the real off-diagonal entries. In this problem $n$ denotes the order. The real space of differences with zero diagonal has dimension $n(n-1)/2$.

For example, Ising spins $a_j=\pm1$ have known second moments $E(a_j^2)=1$. When the applied field is zero the means vanish by reversal symmetry. Each off-diagonal entry then gives the difference between the probabilities of alignment and opposition on the corresponding bond.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremI}[Real correlations in every order]
For every $n\ge2$ the minimum number of flat settings for the trace and all real off-diagonal entries is $\lceil n/2\rceil$. One can use the Fourier matrix of any abelian group of order $n$, with phases applied at the sites. For any prescribed $L\ge\lceil n/2\rceil$ one can arrange that any $\lceil n/2\rceil$ of the $L$ settings suffice. The phases can be taken from a cyclic group of prime order $O(n^2+L)$.
\end{theoremI}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

There is also a design in every order with fewer than $2n$ settings for which the squared measurement norm is a constant multiple of the squared Frobenius norm on the entire real zero-diagonal space. The optimal count is attained by a Fourier reference and commuting flat mixers when $n$ is an odd prime power or a power of $4$. At the minimum count the noise question leads back to mutual unbiasedness.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremJ}[One missing detector]
Let $n$ be even. On the real zero-diagonal space, for $n/2$ flat settings let $g$ be the least gain of the stacked readings and $g_1$ the least gain after the worst single detector loss. Then
$$g^2\le1,\qquad g_1^2\le1/n$$
with equality in either bound precisely when row phases make the settings real and they are pairwise mutually unbiased.
\end{theoremJ}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

At odd orders, for site masks on a Fourier table with the unmasked reference included, the analogous bounds are $1/2$ and $1/(2n)$. Let us return to the Bj\"orck mask. How many times do we have to translate it to measure all the bonds of a real spin system?

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremK}[Real correlations from translates]
Let $p\ge7$ be prime. For a real symmetric matrix of order $p$, the Fourier reference $F^*$ and $(p-1)/2$ suitably chosen translates $U_k$ of the Bj\"orck mask recover the trace and all off-diagonal entries. This count is minimal. More precisely, every choice of
$$\begin{cases}
(p-1)/2 & p=1\ (4),\\
(3p-5)/4 & p=3\ (4)
\end{cases}$$
distinct translates suffices with the reference. In the second case, writing $p=4a+3$, we can attain the minimum with $a$ nonzero opposite pairs $\{k,-k\}$ and any further nonzero label outside these pairs.
\end{theoremK}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

At $p=7$ there are $3$ exceptional triples, and any $4$ translates work. At $p=11$ there are $10$ exceptional sets of size $5$, but any $6$ translates work. We count the exceptional minimal sets through $37$.

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|c|c|c|}\hline
\textcolor{glowblue}{Order $n$} & \textcolor{glowblue}{$4$} & \textcolor{glowblue}{$5$} & \textcolor{glowblue}{$6$} & \textcolor{glowblue}{$7$} & \textcolor{glowblue}{$8$} & \textcolor{glowblue}{$9$} & \textcolor{glowblue}{$10$}\\
\hline
Real pairs & $6$ & $10$ & $15$ & $21$ & $28$ & $36$ & $45$\\
\hline
Settings & $2$ & $3$ & $3$ & $4$ & $4$ & $5$ & $5$\\
\hline
Unused dimensions in count & $0$ & $2$ & $0$ & $3$ & $0$ & $4$ & $0$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 4.}} With trace known each setting supplies at most $n-1$ independent changes of intensity. At even orders there is no slack in this count.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

For an exchange Hamiltonian with a known local spin $S=S^*$, $S^2=I$, $Tr\, S=0$ and known temperature, the thermal pair correlations determine the couplings by strict convexity. The count $\lceil n/2\rceil$ is then optimal even among arbitrary unitary settings. We also study the distinct problem of losing individual amplitude measurements from a pair of bases.

The paper is organized as follows. Sections 1-3 concern quotient bases, changes of site phases and bistochastic Hadamard matrices. Sections 4-6 treat Fourier supports, omissions from mutually unbiased systems and quadratic spreads. Sections 7-8 study the $6$ spin components and the use of powers or translates of one mixer. Sections 9-10 concern real measurements, their gain and the Bj\"orck minors. Section 11 treats exchange inversion and amplitude losses. Section 12 gives the computational checks.

\medskip
\noindent\textit{Acknowledgments.} OpenAI ChatGPT and Codex assisted with the mathematical exploration, the proofs, the computer programs and the preparation of the manuscript. Anthropic Claude helped with the reports, sometimes leading to new theorems. We are very grateful to both.

\section{Hadamard matrices and spin measurements}

Consider the row spins of a crossed array. If the vertical wire $j$ couples to them with phases $\bar H_{jx}$, its normalized complex field is $\sum_x H_{jx}a_x/\sqrt N$ in the conjugate convention. We will measure the mean squared modulus of such a field. In the case of population waves one uses the complex amplitudes of the oscillations. In either case removing the uniform fluctuation means projecting onto the space of vectors with zero sum. This operation need not preserve the lengths of individual spins.

Let $G$ be a finite abelian group of order $N\ge3$. We write the dual group additively, with $\chi_0=1$ and $\chi_{j+k}=\chi_j\chi_k$. The Fourier matrix
$$F_G=(\chi_j(x))_{x\in G,\ j\in\widehat G}$$
is a complex Hadamard matrix. Its entries have modulus one and character orthogonality gives $F_GF_G^*=NI$. We put $F=F_G/\sqrt N$. For example, with $G=\mathbb Z_N$ we have $(F_G)_{xj}=\exp(2\pi i xj/N)$. In general we keep the $2$ index sets distinct.

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\filldraw[fill=white,draw=black!27] (0,2.1) circle (0.27);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0,2.1) to (0.2646,2.1);
\filldraw[fill=white,draw=black!27] (0.94,2.1) circle (0.27);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0.94,2.1) to (1.2046,2.1);
\filldraw[fill=white,draw=black!27] (1.88,2.1) circle (0.27);
\draw[glowblue,line width=1.1pt,->,>=stealth] (1.88,2.1) to (2.1446,2.1);
\filldraw[fill=white,draw=black!27] (2.82,2.1) circle (0.27);
\draw[glowblue,line width=1.1pt,->,>=stealth] (2.82,2.1) to (3.0846,2.1);
\filldraw[fill=white,draw=black!27] (0,1.4) circle (0.27);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0,1.4) to (0.2646,1.4);
\filldraw[fill=white,draw=black!27] (0.94,1.4) circle (0.27);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0.94,1.4) to (0.94,1.6646);
\filldraw[fill=white,draw=black!27] (1.88,1.4) circle (0.27);
\draw[glowblue,line width=1.1pt,->,>=stealth] (1.88,1.4) to (1.6154,1.4);
\filldraw[fill=white,draw=black!27] (2.82,1.4) circle (0.27);
\draw[glowblue,line width=1.1pt,->,>=stealth] (2.82,1.4) to (2.82,1.1354);
\filldraw[fill=white,draw=black!27] (0,0.7) circle (0.27);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0,0.7) to (0.2646,0.7);
\filldraw[fill=white,draw=black!27] (0.94,0.7) circle (0.27);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0.94,0.7) to (0.6754,0.7);
\filldraw[fill=white,draw=black!27] (1.88,0.7) circle (0.27);
\draw[glowblue,line width=1.1pt,->,>=stealth] (1.88,0.7) to (2.1446,0.7);
\filldraw[fill=white,draw=black!27] (2.82,0.7) circle (0.27);
\draw[glowblue,line width=1.1pt,->,>=stealth] (2.82,0.7) to (2.5554,0.7);
\filldraw[fill=white,draw=black!27] (0,0) circle (0.27);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0,0) to (0.2646,0);
\filldraw[fill=white,draw=black!27] (0.94,0) circle (0.27);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0.94,0) to (0.94,-0.2646);
\filldraw[fill=white,draw=black!27] (1.88,0) circle (0.27);
\draw[glowblue,line width=1.1pt,->,>=stealth] (1.88,0) to (1.6154,0);
\filldraw[fill=white,draw=black!27] (2.82,0) circle (0.27);
\draw[glowblue,line width=1.1pt,->,>=stealth] (2.82,0) to (2.82,0.2646);
\node[] at (1.41,-0.68) {Cyclic};
\filldraw[fill=white,draw=black!27] (6.6,2.1) circle (0.27);
\draw[glowgold,line width=1.1pt,->,>=stealth] (6.6,2.1) to (6.8646,2.1);
\filldraw[fill=white,draw=black!27] (7.54,2.1) circle (0.27);
\draw[glowgold,line width=1.1pt,->,>=stealth] (7.54,2.1) to (7.8046,2.1);
\filldraw[fill=white,draw=black!27] (8.48,2.1) circle (0.27);
\draw[glowgold,line width=1.1pt,->,>=stealth] (8.48,2.1) to (8.7446,2.1);
\filldraw[fill=white,draw=black!27] (9.42,2.1) circle (0.27);
\draw[glowgold,line width=1.1pt,->,>=stealth] (9.42,2.1) to (9.6846,2.1);
\filldraw[fill=white,draw=black!27] (6.6,1.4) circle (0.27);
\draw[glowgold,line width=1.1pt,->,>=stealth] (6.6,1.4) to (6.8646,1.4);
\filldraw[fill=white,draw=black!27] (7.54,1.4) circle (0.27);
\draw[glowgold,line width=1.1pt,->,>=stealth] (7.54,1.4) to (7.2754,1.4);
\filldraw[fill=white,draw=black!27] (8.48,1.4) circle (0.27);
\draw[glowgold,line width=1.1pt,->,>=stealth] (8.48,1.4) to (8.7446,1.4);
\filldraw[fill=white,draw=black!27] (9.42,1.4) circle (0.27);
\draw[glowgold,line width=1.1pt,->,>=stealth] (9.42,1.4) to (9.1554,1.4);
\filldraw[fill=white,draw=black!27] (6.6,0.7) circle (0.27);
\draw[glowgold,line width=1.1pt,->,>=stealth] (6.6,0.7) to (6.8646,0.7);
\filldraw[fill=white,draw=black!27] (7.54,0.7) circle (0.27);
\draw[glowgold,line width=1.1pt,->,>=stealth] (7.54,0.7) to (7.8046,0.7);
\filldraw[fill=white,draw=black!27] (8.48,0.7) circle (0.27);
\draw[glowgold,line width=1.1pt,->,>=stealth] (8.48,0.7) to (8.2154,0.7);
\filldraw[fill=white,draw=black!27] (9.42,0.7) circle (0.27);
\draw[glowgold,line width=1.1pt,->,>=stealth] (9.42,0.7) to (9.1554,0.7);
\filldraw[fill=white,draw=black!27] (6.6,0) circle (0.27);
\draw[glowgold,line width=1.1pt,->,>=stealth] (6.6,0) to (6.8646,0);
\filldraw[fill=white,draw=black!27] (7.54,0) circle (0.27);
\draw[glowgold,line width=1.1pt,->,>=stealth] (7.54,0) to (7.2754,0);
\filldraw[fill=white,draw=black!27] (8.48,0) circle (0.27);
\draw[glowgold,line width=1.1pt,->,>=stealth] (8.48,0) to (8.2154,0);
\filldraw[fill=white,draw=black!27] (9.42,0) circle (0.27);
\draw[glowgold,line width=1.1pt,->,>=stealth] (9.42,0) to (9.6846,0);
\node[] at (8.01,-0.68) {Walsh};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 8.}} Coefficients of the normalized rows at order $4$. The arrows give their phases. A uniform amplitude reaches only the first detector with either choice.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{definition}
For a phase mask $z:\widehat G\to\mathbb T$ we call
$$U_z=F\operatorname{Diag}(z)F^*$$
a Fourier-diagonal mixer. A unitary $U$ is flat when $\sqrt N U$ is a complex Hadamard matrix. $2$ settings $U,V$ are unbiased when $UV^*$ is flat, so each column of $U^*$ has overlap of modulus $1/\sqrt N$ with each column of $V^*$.
\end{definition}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

Here $\operatorname{Diag}$ forms a diagonal matrix from a vector and $\operatorname{diag}$ extracts its diagonal. The reference setting $F^*$ is unbiased to every $U_z$ since $U_zF=F\operatorname{Diag}(z)$. Flatness of $U_z$ itself is an additional condition.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}\label{flatmask}
The mixers commute and satisfy $U_zU_w^*=U_{z\bar w}$. The matrix $H_z=\sqrt N U_z$ is Hadamard if and only if
$$\sum_{j\in\widehat G}z(j)\overline{z(j+s)}=0$$
for every $s\ne0$. $2$ mixers are unbiased if and only if the same test holds for $z\bar w$.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
The product formula follows by diagonalization. The entry at $(x,y)$ is $N^{-1}\sum_j z(j)\chi_j(x-y)$. Expanding its squared modulus gives
$$|(U_z)_{xy}|^2=\frac1{N^2}\sum_s\chi_{-s}(x-y)\sum_j z(j)\overline{z(j+s)}$$
The term $s=0$ gives $1/N$, so Fourier inversion proves the claim.
\end{proof}

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\filldraw[fill=white,draw=black!27] (0.32,0.1) circle (0.38);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0.32,0.1) to (0.6924,0.1);
\filldraw[fill=white,draw=black!27] (2.84,0.1) circle (0.38);
\draw[glowblue,line width=1.1pt,->,>=stealth] (2.84,0.1) to (2.9551,0.4542);
\filldraw[fill=white,draw=black!27] (5.36,0.1) circle (0.38);
\draw[glowblue,line width=1.1pt,->,>=stealth] (5.36,0.1) to (5.4751,-0.2542);
\filldraw[fill=white,draw=black!27] (7.88,0.1) circle (0.38);
\draw[glowblue,line width=1.1pt,->,>=stealth] (7.88,0.1) to (7.9951,-0.2542);
\filldraw[fill=white,draw=black!27] (10.4,0.1) circle (0.38);
\draw[glowblue,line width=1.1pt,->,>=stealth] (10.4,0.1) to (10.5151,0.4542);
\filldraw[fill=white,draw=black!27] (1.8,0.1) circle (0.38);
\draw[glowgold,line width=1.1pt,->,>=stealth] (1.8,0.1) to (1.9151,-0.2542);
\filldraw[fill=white,draw=black!27] (4.32,0.1) circle (0.38);
\draw[glowgold,line width=1.1pt,->,>=stealth] (4.32,0.1) to (4.0187,0.3189);
\filldraw[fill=white,draw=black!27] (6.84,0.1) circle (0.38);
\draw[glowgold,line width=1.1pt,->,>=stealth] (6.84,0.1) to (7.2124,0.1);
\filldraw[fill=white,draw=black!27] (9.36,0.1) circle (0.38);
\draw[glowgold,line width=1.1pt,->,>=stealth] (9.36,0.1) to (9.0587,-0.1189);
\filldraw[fill=white,draw=black!27] (11.88,0.1) circle (0.38);
\draw[glowgold,line width=1.1pt,->,>=stealth] (11.88,0.1) to (11.9951,0.4542);
\node[] at (6.1,0.95) {$z_j$ in blue and $z_j\bar z_{j+1}$ in gold};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 9.}} The quadratic phase $z_j=\exp(2\pi i j^2/5)$. The gold arrows visit every fifth root once, giving zero autocorrelation at shift $1$. The same cancellation holds at every nonzero shift.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

In \cite{CommEight} the columns of commuting normalized Hadamard matrices supply unbiased bases. Passing to the adjoints gives the row convention above. The adjoints still belong to the same class since $U_z^*=U_{\bar z}$. Here we use each basis to measure a common unknown matrix.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{definition}
For a centered complex random amplitude $a$ with $\mathbf1^*a=0$, the spin covariance and its Fourier representation are
$$M=E(aa^*)\succeq0,\qquad M\mathbf1=0,\qquad S=F^*MF$$
One setting $U$ returns the $N$ mean intensities $\mathcal D_U(M)=\operatorname{diag}(UMU^*)$. Its diagonal reconstruction is
$$P_U(M)=U^*\operatorname{Diag}(\mathcal D_U(M))U$$
For $K$ settings, $\mathcal M$ stacks their intensity vectors and $\mathcal T=K^{-1}\sum_U P_U$ averages their reconstructions.
\end{definition}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

We assume access to the coherent mixers, a separate requirement from ordinary spectroscopy. We also assume that the density mode has been separated and that the second moments remain fixed across settings. Here a known Fourier coordinate vanishes, so $N$ outputs probe a space of dimension $N-1$.

For example, excite a pair of components in opposition. With probability $1/2$ each, take $a=\pm(e_0-e_1)/\sqrt2$. Every component outside the pair is quiet. A flat setting $U$ gives
$$E(|(Ua)_j|^2)=1/N-\operatorname{Re}(U_{j0}\bar U_{j1})$$
so one can read the relative phase of the $2$ paths through its cosine. The sum of the readings is one, by orthogonality. For a general covariance each detector adds such pair contributions to a common background $Tr(M)/N$.

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\node[] at (0.3167,-0.27) {$0$};
\fill[glowblue] (0.703,0) rectangle (1.197,0.485);
\node[] at (0.95,-0.27) {$1$};
\fill[glowblue] (1.3363,0) rectangle (1.8303,1.455);
\node[] at (1.5833,-0.27) {$2$};
\fill[glowblue] (1.9697,0) rectangle (2.4637,1.94);
\node[] at (2.2167,-0.27) {$3$};
\fill[glowblue] (2.603,0) rectangle (3.097,1.455);
\node[] at (2.85,-0.27) {$4$};
\fill[glowblue] (3.2363,0) rectangle (3.7303,0.485);
\node[] at (3.4833,-0.27) {$5$};
\draw[black!53] (0,0) to (3.8,0);
\node[] at (1.9,2.26) {$e_0-e_1$};
\node[] at (5.2767,-0.27) {$0$};
\fill[sea] (5.663,0) rectangle (6.157,1.455);
\node[] at (5.91,-0.27) {$1$};
\fill[sea] (6.2963,0) rectangle (6.7903,1.455);
\node[] at (6.5433,-0.27) {$2$};
\node[] at (7.1767,-0.27) {$3$};
\fill[sea] (7.563,0) rectangle (8.057,1.455);
\node[] at (7.81,-0.27) {$4$};
\fill[sea] (8.1963,0) rectangle (8.6903,1.455);
\node[] at (8.4433,-0.27) {$5$};
\draw[black!53] (4.96,0) to (8.76,0);
\node[] at (6.86,2.26) {$e_0-e_2$};
\node[] at (10.2367,-0.27) {$0$};
\fill[glowgold] (10.623,0) rectangle (11.117,1.94);
\node[] at (10.87,-0.27) {$1$};
\node[] at (11.5033,-0.27) {$2$};
\fill[glowgold] (11.8897,0) rectangle (12.3837,1.94);
\node[] at (12.1367,-0.27) {$3$};
\node[] at (12.77,-0.27) {$4$};
\fill[glowgold] (13.1563,0) rectangle (13.6503,1.94);
\node[] at (13.4033,-0.27) {$5$};
\draw[black!53] (9.92,0) to (13.72,0);
\node[] at (11.82,2.26) {$e_0-e_3$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 10.}} Cyclic readout of $3$ normalized spin pairs in opposition. The bars give $6$ times the intensity. Their height is zero at mode $0$ and reaches $2$ at perfect reinforcement.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

Equip self-adjoint matrices with the real Hilbert-Schmidt scalar product and intensity vectors with the Euclidean scalar product. For a nonzero real subspace $\mathcal V$ of self-adjoint matrices let $Q$ denote the orthogonal projection onto $\mathcal V$. Write $\mathcal M_{\mathcal V}$ for the restriction of the measurements and $\mathcal T_{\mathcal V}=Q\mathcal T|_{\mathcal V}$ for the compression.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Diagonal reconstructions]\label{transfer}
Each $P_U$ projects orthogonally onto the matrices diagonal in the measurement basis. The average satisfies $0\le\mathcal T\le I$ and
$$\operatorname{Fix}\mathcal T=\bigcap_U\operatorname{Im}P_U,\qquad \ker\mathcal T=\bigcap_U\ker P_U$$
On $\mathcal V$ the normal operator and the least gain are given by
$$\mathcal M_{\mathcal V}^*\mathcal M_{\mathcal V}=K\mathcal T_{\mathcal V},\qquad \min_{0\ne M\in\mathcal V}\frac{\|\mathcal M(M)\|_2}{\|M\|_F}=\sqrt{K\lambda_{\min}(\mathcal T_{\mathcal V})}$$
In particular $\ker\mathcal T_{\mathcal V}=\mathcal V\cap\ker\mathcal T$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
The adjoint of $\mathcal D_U$ sends $v$ to $U^*\operatorname{Diag}(v)U$. Thus $\mathcal D_U\mathcal D_U^*=I$ and $P_U=\mathcal D_U^*\mathcal D_U$ is the stated projection. We have
$$K\langle\mathcal T M,M\rangle=\sum_U\|P_U M\|_F^2,\qquad K\langle(I-\mathcal T)M,M\rangle=\sum_U\|M-P_U M\|_F^2$$
The zero sets give the $2$ intersections. Stacking the readings adds the normal operators. Restriction on the input side inserts $Q$ on the adjoint side, giving the compression. The least gain follows by minimizing the first quadratic form on the unit sphere of $\mathcal V$.
\end{proof}

In the pair transfer of \cite{HM1} one divides all columns of a Hadamard matrix entrywise by one chosen column and normalizes. Each choice gives an orthonormal basis. Averaging the corresponding diagonal reconstructions over columns and matrices gives a transfer whose powers converge to the projection onto the common fixed space. This convergence follows for any finite family above by the spectral theorem. In tomography the measurement bases need not consist of column quotients.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}
With the reference $F^*$ and at least one Fourier-diagonal mixer the fixed space is $\mathbb R I$. The powers of $\mathcal T$ converge to $M\mapsto (Tr\,M)I/N$.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
A matrix fixed by $P_{F^*}$ has the form $F\operatorname{Diag}(v)F^*$. Every mixer commutes with it and its diagonal is constant, with value $\sum_j v_j/N$. Applying any one mixer reconstruction therefore gives a scalar matrix. Every scalar matrix is fixed.
\end{proof}

For the spin space put $\Pi=I-\mathbf1\mathbf1^*/N$. The relevant subspace consists of $M=\Pi M\Pi$, with projection $M\mapsto \Pi M\Pi$. Already on $\Pi$ we have
$$P_{F^*}(\Pi)=\Pi,\qquad P_{U_z}(\Pi)=\frac{N-1}{N}I$$
Thus the average need not preserve this subspace. This is why the compression in Theorem~\ref{transfer} matters.

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue!97] (0.0158,1.9058) rectangle (0.6142,2.5042);
\node[white] at (0.315,2.205) {$3$};
\fill[glowgold!32] (0.6458,1.9058) rectangle (1.2443,2.5042);
\node[black] at (0.945,2.205) {$-1$};
\fill[glowgold!32] (1.2757,1.9058) rectangle (1.8742,2.5042);
\node[black] at (1.575,2.205) {$-1$};
\fill[glowgold!32] (1.9058,1.9058) rectangle (2.5042,2.5042);
\node[black] at (2.205,2.205) {$-1$};
\fill[glowgold!32] (0.0158,1.2757) rectangle (0.6142,1.8742);
\node[black] at (0.315,1.575) {$-1$};
\fill[glowblue!97] (0.6458,1.2757) rectangle (1.2443,1.8742);
\node[white] at (0.945,1.575) {$3$};
\fill[glowgold!32] (1.2757,1.2757) rectangle (1.8742,1.8742);
\node[black] at (1.575,1.575) {$-1$};
\fill[glowgold!32] (1.9058,1.2757) rectangle (2.5042,1.8742);
\node[black] at (2.205,1.575) {$-1$};
\fill[glowgold!32] (0.0158,0.6458) rectangle (0.6142,1.2443);
\node[black] at (0.315,0.945) {$-1$};
\fill[glowgold!32] (0.6458,0.6458) rectangle (1.2443,1.2443);
\node[black] at (0.945,0.945) {$-1$};
\fill[glowblue!97] (1.2757,0.6458) rectangle (1.8742,1.2443);
\node[white] at (1.575,0.945) {$3$};
\fill[glowgold!32] (1.9058,0.6458) rectangle (2.5042,1.2443);
\node[black] at (2.205,0.945) {$-1$};
\fill[glowgold!32] (0.0158,0.0158) rectangle (0.6142,0.6142);
\node[black] at (0.315,0.315) {$-1$};
\fill[glowgold!32] (0.6458,0.0158) rectangle (1.2443,0.6142);
\node[black] at (0.945,0.315) {$-1$};
\fill[glowgold!32] (1.2757,0.0158) rectangle (1.8742,0.6142);
\node[black] at (1.575,0.315) {$-1$};
\fill[glowblue!97] (1.9058,0.0158) rectangle (2.5042,0.6142);
\node[white] at (2.205,0.315) {$3$};
\node[] at (1.26,-0.34) {$4P_{F^*}(\Pi)$};
\fill[glowblue!97] (6.0158,1.9058) rectangle (6.6143,2.5042);
\node[white] at (6.315,2.205) {$3$};
\fill[black!5] (6.6458,1.9058) rectangle (7.2443,2.5042);
\fill[black!5] (7.2758,1.9058) rectangle (7.8742,2.5042);
\fill[black!5] (7.9058,1.9058) rectangle (8.5043,2.5042);
\fill[black!5] (6.0158,1.2757) rectangle (6.6143,1.8742);
\fill[glowblue!97] (6.6458,1.2757) rectangle (7.2443,1.8742);
\node[white] at (6.945,1.575) {$3$};
\fill[black!5] (7.2758,1.2757) rectangle (7.8742,1.8742);
\fill[black!5] (7.9058,1.2757) rectangle (8.5043,1.8742);
\fill[black!5] (6.0158,0.6458) rectangle (6.6143,1.2443);
\fill[black!5] (6.6458,0.6458) rectangle (7.2443,1.2443);
\fill[glowblue!97] (7.2758,0.6458) rectangle (7.8742,1.2443);
\node[white] at (7.575,0.945) {$3$};
\fill[black!5] (7.9058,0.6458) rectangle (8.5043,1.2443);
\fill[black!5] (6.0158,0.0158) rectangle (6.6143,0.6142);
\fill[black!5] (6.6458,0.0158) rectangle (7.2443,0.6142);
\fill[black!5] (7.2758,0.0158) rectangle (7.8742,0.6142);
\fill[glowblue!97] (7.9058,0.0158) rectangle (8.5043,0.6142);
\node[white] at (8.205,0.315) {$3$};
\node[] at (7.26,-0.34) {$4P_{U_z}(\Pi)$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 11.}} An isotropic spin covariance at order $4$. The mixer reconstruction on the right has restored intensity in the missing density direction, so a compression is necessary.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}\label{dimlower}
On the subspace orthogonal to the constant vector, recovery of arbitrary covariances by $K$ unitary intensity settings requires $K\ge N-1$.
\end{lemma}

\begin{proof}
There are $(N-1)^2$ real parameters on the space of self-adjoint matrices. With $K$ arbitrary unitary settings the output dimension is at most $1+K(N-1)$, since the sum in each equals the same trace. The identity on this subspace remains positive under sufficiently small self-adjoint perturbations. Any nonzero kernel direction would therefore produce $2$ distinct covariances with identical data. Thus
$$K\ge\left\lceil\frac{(N-1)^2-1}{N-1}\right\rceil=N-1$$
for every injective measurement.
\end{proof}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

Before choosing mixers, let us try to use all the quotient bases themselves. For a complex Hadamard matrix $H$ and a fixed column $\mu$ the measurement vectors are
$$q_{\lambda\mu}(x)=\frac{H_{x\lambda}\overline{H_{x\mu}}}{\sqrt N}$$
They form a flat orthonormal basis containing $e=\mathbf1/\sqrt N$ at $\lambda=\mu$. In this basis the readings are $q_{\lambda\mu}^*M q_{\lambda\mu}$.

There is a physical way to make this basis. Multiply the field on each wire by the conjugate of the corresponding entry of the denominator column of $H$. That column becomes uniform, so that one detector always reads zero on spin amplitudes. Repeating with another denominator changes the remaining $N-1$ detectors. After relabeling we can always put the dark detector first.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Common kernel of column quotients]\label{quotker}
On self-adjoint matrices satisfying $M\mathbf1=0$ the common kernel for all $H$ and $\mu$ is the $(N-1)$-dimensional space
$$\mathcal K=\{\Pi\operatorname{Diag}(v)\Pi:v\in\mathbb R^N,\ \textstyle\sum_i v_i=0\}$$
The same kernel is obtained using only the row permutations of $F_{\mathbb Z_N}$ with the constant column as denominator.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
Put $M_v=\Pi\operatorname{Diag}(v)\Pi$ for $\sum_i v_i=0$. Every flat unit vector $q$ orthogonal to $e$ gives $q^*M_vq=\sum_i v_i/N=0$. Also $M_ve=0$. Hence every quotient basis misses $M_v$. The diagonal of $M_v$ is $(1-2/N)v$, proving the dimension assertion.

Conversely, suppose the readings vanish for all row permutations of the cyclic Fourier matrix. Their sum gives $Tr\,M=0$. At $N=3$ a single Fourier basis already measures the $2$ diagonal entries of an arbitrary self-adjoint $2$ by $2$ matrix on $e^\perp$. Its kernel has dimension $2$, proving equality.

For $N\ge4$ subtract $M_v$ with $v=(1-2/N)^{-1}\operatorname{diag}M$. The remaining matrix, still denoted by $M$, has zero diagonal and zero row and column sums. The first nonconstant Fourier column gives $x^*Mx=0$ for every ordering $x$ of the $N$-th roots of unity. Take $4$ distinct indices $i,j,k,l$. Subtract the values after swapping $i,j$ and after swapping $k,l$, and add the value after both swaps. The mixed terms give
$$\operatorname{Re}\left(\overline{(x_i-x_j)}(x_k-x_l)(M_{ik}-M_{jk}-M_{il}+M_{jl})\right)=0$$
For $N\ge5$ fix $x_i,x_j$. $3$ remaining roots are noncollinear, so the possible differences $x_k-x_l$ span $\mathbb C$ over $\mathbb R$. At $N=4$ the $2$ orderings $(1,-1,i,-i)$ and $(1,i,-1,-i)$ give factors $4i$ and $-2$.

Thus $M_{ik}-M_{jk}=c_{ij}$ is independent of $k$ outside $i,j$. Using a fourth index gives $c_{ij}+c_{jk}=c_{ik}$. Fixing one index as origin gives $c_{ij}=a_i-a_j$, where we can arrange $\sum_i a_i=0$. Consequently $M_{ik}=a_i+b_k$ off the diagonal. The column sums give $b_k=a_k/(N-1)$. The row sums now give
$$\left(N-1-\frac1{N-1}\right)a_i=0$$
for all $i$. Thus the remaining matrix vanishes.
\end{proof}

For $0\ne M_v\in\mathcal K$ the $2$ spin covariances $\Pi\pm tM_v$ have identical quotient readings for small $t>0$. The program \texttt{spread\_checks.py} checks the common kernel for $3\le N\le7$.

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue!97] (0.0155,1.8755) rectangle (0.6045,2.4645);
\node[white] at (0.31,2.17) {$5$};
\fill[glowgold!19] (0.6355,1.8755) rectangle (1.2245,2.4645);
\node[black] at (0.93,2.17) {$-1$};
\fill[glowgold!39] (1.2555,1.8755) rectangle (1.8445,2.4645);
\node[black] at (1.55,2.17) {$-2$};
\fill[glowgold!39] (1.8755,1.8755) rectangle (2.4645,2.4645);
\node[black] at (2.17,2.17) {$-2$};
\fill[glowgold!19] (0.0155,1.2555) rectangle (0.6045,1.8445);
\node[black] at (0.31,1.55) {$-1$};
\fill[glowblue!19] (0.6355,1.2555) rectangle (1.2245,1.8445);
\node[black] at (0.93,1.55) {$1$};
\fill[black!5] (1.2555,1.2555) rectangle (1.8445,1.8445);
\fill[black!5] (1.8755,1.2555) rectangle (2.4645,1.8445);
\fill[glowgold!39] (0.0155,0.6355) rectangle (0.6045,1.2245);
\node[black] at (0.31,0.93) {$-2$};
\fill[black!5] (0.6355,0.6355) rectangle (1.2245,1.2245);
\fill[glowblue!58] (1.2555,0.6355) rectangle (1.8445,1.2245);
\node[black] at (1.55,0.93) {$3$};
\fill[glowgold!19] (1.8755,0.6355) rectangle (2.4645,1.2245);
\node[black] at (2.17,0.93) {$-1$};
\fill[glowgold!39] (0.0155,0.0155) rectangle (0.6045,0.6045);
\node[black] at (0.31,0.31) {$-2$};
\fill[black!5] (0.6355,0.0155) rectangle (1.2245,0.6045);
\fill[glowgold!19] (1.2555,0.0155) rectangle (1.8445,0.6045);
\node[black] at (1.55,0.31) {$-1$};
\fill[glowblue!58] (1.8755,0.0155) rectangle (2.4645,0.6045);
\node[black] at (2.17,0.31) {$3$};
\node[] at (1.24,-0.34) {$4(\Pi+M_v)$};
\fill[glowblue!19] (5.3155,1.8755) rectangle (5.9045,2.4645);
\node[black] at (5.61,2.17) {$1$};
\fill[glowgold!19] (5.9355,1.8755) rectangle (6.5245,2.4645);
\node[black] at (6.23,2.17) {$-1$};
\fill[black!5] (6.5555,1.8755) rectangle (7.1445,2.4645);
\fill[black!5] (7.1755,1.8755) rectangle (7.7645,2.4645);
\fill[glowgold!19] (5.3155,1.2555) rectangle (5.9045,1.8445);
\node[black] at (5.61,1.55) {$-1$};
\fill[glowblue!97] (5.9355,1.2555) rectangle (6.5245,1.8445);
\node[white] at (6.23,1.55) {$5$};
\fill[glowgold!39] (6.5555,1.2555) rectangle (7.1445,1.8445);
\node[black] at (6.85,1.55) {$-2$};
\fill[glowgold!39] (7.1755,1.2555) rectangle (7.7645,1.8445);
\node[black] at (7.47,1.55) {$-2$};
\fill[black!5] (5.3155,0.6355) rectangle (5.9045,1.2245);
\fill[glowgold!39] (5.9355,0.6355) rectangle (6.5245,1.2245);
\node[black] at (6.23,0.93) {$-2$};
\fill[glowblue!58] (6.5555,0.6355) rectangle (7.1445,1.2245);
\node[black] at (6.85,0.93) {$3$};
\fill[glowgold!19] (7.1755,0.6355) rectangle (7.7645,1.2245);
\node[black] at (7.47,0.93) {$-1$};
\fill[black!5] (5.3155,0.0155) rectangle (5.9045,0.6045);
\fill[glowgold!39] (5.9355,0.0155) rectangle (6.5245,0.6045);
\node[black] at (6.23,0.31) {$-2$};
\fill[glowgold!19] (6.5555,0.0155) rectangle (7.1445,0.6045);
\node[black] at (6.85,0.31) {$-1$};
\fill[glowblue!58] (7.1755,0.0155) rectangle (7.7645,0.6045);
\node[black] at (7.47,0.31) {$3$};
\node[] at (6.54,-0.34) {$4(\Pi-M_v)$};
\node[] at (10.695,-0.11) {$0$};
\fill[sea] (11.1525,0.16) rectangle (11.7375,1.96);
\node[] at (11.445,-0.11) {$1$};
\fill[sea] (11.9025,0.16) rectangle (12.4875,1.96);
\node[] at (12.195,-0.11) {$2$};
\fill[sea] (12.6525,0.16) rectangle (13.2375,1.96);
\node[] at (12.945,-0.11) {$3$};
\draw[black!53] (10.32,0.16) to (13.32,0.16);
\node[] at (11.82,2.28) {Readings};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 12.}} For $v=(1,-1,0,0)$ the displayed covariances have different variances at the first $2$ sites. The readings of the unscaled matrices coincide in every quotient basis, with the density mode listed first.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

How much of this argument depends on the cyclic Fourier matrix? Fix the denominator column of one Hadamard matrix and permute the sites of the resulting quotient basis $Q$. The readings are unchanged by phases on the columns. We may put $e$ first and make the first row constant as well. Write
$$Q=(e,q_1,\ldots,q_{N-1}),\qquad c=\sum_{j=1}^{N-1}|q_j^tq_j|^2$$
where the transpose involves no conjugation. We average $P_{Q^*P^t}$ over the $N!$ permutation matrices $P$. Each summand preserves the spin space since one measurement vector is $e$. As usual, equivalence of Hadamard matrices allows permutations and multiplication by phases on both rows and columns.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}[Permuting one quotient basis]\label{permute}
On the spin space the average fixes $\Pi$ and vanishes on $\mathcal K$. The orthogonal complement of $\mathbb R\Pi+\mathcal K$ consists of the matrices with zero diagonal. On its real symmetric and imaginary skew-symmetric parts the respective eigenvalues are
$$\lambda_+=\frac{N-3+c}{N(N-3)},\qquad \lambda_-=\frac{N-1-c}{(N-1)(N-2)}$$
with dimensions $N(N-3)/2$ and $(N-1)(N-2)/2$. Omit the first part for $N=3$. The kernel equals $\mathcal K$ precisely when the original Hadamard matrix is not equivalent to a real one.
\end{corollary}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
The spin space consists precisely of the self-adjoint matrices annihilating $e$. For a permutation $P$ the measuring vectors are the columns of $PQ$, so that retaining the diagonal in this basis gives $P_{Q^*P^t}$. The denominator column stays fixed in the construction of $Q$. We can therefore apply the permutation spectrum of \cite{HM1} with order $N$ and the same $c$, since the modulus of $q_j^tq_j$ is unchanged by a column phase. The missing space in that formula is exactly $\mathcal K$ above.
\end{proof}

One can see the origin of the $2$ rates directly. A measurement vector $q$ produces the projector $qq^*$. Its real part has squared Frobenius norm $(1+|q^tq|^2)/2$ and its imaginary part has squared norm $(1-|q^tq|^2)/2$, by expanding the squares. Summing over the nonconstant vectors and removing the scalar line gives the traces $(N-3+c)/2$ and $(N-1-c)/2$. Thus averaging over the permutations shares these two amounts between the real and imaginary spin directions respectively.

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{Group} & \textcolor{glowblue}{$c$} & \textcolor{glowblue}{$\lambda_+$} & \textcolor{glowblue}{$\lambda_-$}\\
\hline
$\mathbb Z_8$ & $1$ & $3/20$ & $1/7$\\
\hline
$\mathbb Z_4\times\mathbb Z_2$ & $3$ & $1/5$ & $2/21$\\
\hline
$\mathbb Z_2^3$ & $7$ & $3/10$ & $0$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 5.}} Permutation averages in order $8$. The more characters of order $2$ there are, the less the detectors see of the imaginary spin correlations.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

For $F_G$ the sum $c$ counts the nonzero characters with $2j=0$. Thus the real Walsh matrix misses the whole imaginary part, while the cyclic Fourier matrix misses only $\mathcal K$. On the part accessible to quotient measurements we can ask a quantitative question. Given a fixed number of observations, in what proportions should we use different matrices? We measure performance by the mean of the squared norms of the intensity vectors. For a mixture of uniform permutation orbits this replaces $c$ by its mean. For $N\ge4$, one eigenvalue increases with this mean and the other decreases. They coincide for
$$E(c)=\frac{(N-1)(N-3)}{N^2-3N+1}$$
by Corollary~\ref{permute}. In order $6$ we can realize this balance exactly.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[An optimal mixture in order $6$]\label{taomix}
Let $\mathcal V$ consist of the self-adjoint matrices of order $6$ with zero row sums and zero diagonal. Among probability distributions $\mu$ on column quotient bases $B$ we have
$$\max_\mu\ \min_{M\in\mathcal V,\ \|M\|_F=1}E_\mu\|\mathcal D_{B^*}(M)\|_2^2=\frac4{19}$$
with equality for the uniform permutation orbits of the cyclic Fourier and Tao matrices taken with probabilities $15/19$ and $4/19$, respectively.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
Each reconstruction on the spin space has rank $N-1$, fixes $\Pi$ and kills $\mathcal K$. Thus its trace on the indicated space is $N-2$ in dimension $N^2-3N+1$. The least eigenvalue of any average is at most the ratio, here $4/19$.

With the constant denominator column the Fourier matrix gives $c=1$. For the matrix of Tao \cite{TaoSix}, border the following core by a first row and column of ones
$$\left(w^{\eta(x-y)}\right)_{x,y\in\mathbb F_5},\qquad w=e^{2\pi i/3}$$
where $\eta$ is the quadratic character with $\eta(0)=0$. Each quotient of distinct columns contains each cube root twice. For $2$ core columns this follows by translation and scaling from the values $-1,1,-2,0,2$ of $\eta(x)-\eta(x-1)$. Thus the columns are orthogonal and the squares of the quotients also sum to zero. This gives $c=0$. Substituting the mean $c=15/19$ into both eigenvalues of Corollary~\ref{permute} gives $4/19$ as claimed.
\end{proof}

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (8.4,0);
\node[anchor=east] at (-0.025,0) {$0.15$};
\draw[black!17] (0,1.175) to (8.4,1.175);
\node[anchor=east] at (-0.025,1.175) {$0.20$};
\draw[black!17] (0,2.35) to (8.4,2.35);
\node[anchor=east] at (-0.025,2.35) {$0.25$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$0$};
\draw[black!55] (6.6316,0) to (6.6316,-0.065);
\node[anchor=north] at (6.6316,-0.07) {$15/19$};
\draw[black!55] (8.4,0) to (8.4,-0.065);
\node[anchor=north] at (8.4,-0.07) {$1$};
\draw[black!55] (0,0) to (8.4,0);
\draw[black!55] (0,0) to (0,2.35);
\node[anchor=west] at (8.42,0) {$c$};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,0.3917) (8.4,1.6972)};
\draw[glowgold,line width=1.1pt] plot coordinates {(0,2.35) (8.4,1.175)};
\filldraw[sea] (6.6316,1.4224) circle (0.092);
\draw[glowblue,line width=1.1pt] (9.4,1.96) to (9.96,1.96);
\node[anchor=west] at (10.04,1.96) {Real part};
\draw[glowgold,line width=1.1pt] (9.4,1.42) to (9.96,1.42);
\node[anchor=west] at (10.04,1.42) {Imaginary part};
\draw[sea,line width=1.1pt] (9.4,0.88) to (9.96,0.88);
\node[anchor=west] at (10.04,0.88) {Balance};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 13.}} Squared sensitivity on the zero-diagonal spin space for $6$ components. Taking the cyclic table with probability $c$ and Tao with probability $1-c$ balances the signals at $c=15/19$.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

Even an optimal mixture leaves $\mathcal K$ invisible. To measure it we can keep the same Hadamard matrix and change the phase at just one site. Index the first site by $0$ and put $L=\{v\in\mathbb C^N:v_0=0,\ \sum_jv_j=0\}$.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[One additional flat setting]\label{onesite}
Put $U=Q^*\operatorname{Diag}(t,1,\ldots,1)$ for $t\in\mathbb T$. For $t\ne 1$ the real nullity of $\mathcal D_U$ on $\mathcal K$ equals the multiplicity of $\bar t$ for $QQ^t$ on $L$. Thus at most $N-2$ phases other than $1$ fail. For the normalized Fourier matrix of any finite abelian group, $t=i$ always succeeds.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
The matrix $Q$ exchanges $e$ and the first coordinate vector, so $Q,Q^t$ preserve $L$. For $M_v=\Pi\operatorname{Diag}(v)\Pi$ with $v$ real of sum zero, flatness and expansion of the projections give
$$\mathcal D_U(M_v)_j=-\frac2N\operatorname{Re}\left((Uv)_j\overline{(U\mathbf1)_j}\right)$$
since the diagonal term vanishes. At the first output this is $2(N-2)(1-\operatorname{Re}t)v_0/N^2$. Vanishing forces $v_0=0$. Now $Uv=Q^*v$ and every other entry of $U\mathbf1$ equals $(t-1)/\sqrt N$. Writing $y=Q^*v$, all readings vanish exactly when
$$\operatorname{Re}((\bar t-1)y)=0,\qquad\text{equivalently}\qquad y=t\bar y$$
since $y_0=0$. Multiplying by $Q$ gives $QQ^tv=\bar t v$. The real and imaginary parts of the symmetric unitary $QQ^t$ are commuting real symmetric matrices. They therefore have a common real orthonormal eigenbasis on $L$, proving the dimension assertion. For Fourier matrices $QQ^t$ is inversion, with eigenvalues in $\{1,-1\}$.
\end{proof}

For the cyclic Fourier matrix, a quarter turn also gives the best conditioning on the missing part once $N\ge4$. Here we normalize the input by the norm of the matrix $M_v$.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}[Choice of the site phase]\label{quarter}
For $Q=F_{\mathbb Z_N}/\sqrt N$ and $N\ge4$, the best least gain of the extra setting on $\mathcal K$ is
$$\max_{t\in\mathbb T}\min_{0\ne M\in\mathcal K}\frac{\|\mathcal D_U(M)\|_2}{\|M\|_F}=\frac2{N\sqrt{N-2}}$$
attained precisely for $t=\pm i$.
\end{corollary}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
Put $a=1-\operatorname{Re}t$, $b=\operatorname{Im}t$ and split $v=v_++v_-$ into even and odd parts under inversion. With $y=Q^*v$, the outputs at $j\ne0$ in Theorem~\ref{onesite} are
$$\frac2{N\sqrt N}\left(a\operatorname{Re}y_j-b\operatorname{Im}y_j-\frac{2av_0}{\sqrt N}\right)$$
since $|t-1|^2=2a$. The real and imaginary parts of $y$ are even and odd, with norms $\|v_+\|_2,\|v_-\|_2$. Using $y_0=0$ and $\sum_jy_j=\sqrt N v_0$, squaring and including the first output gives
$$\frac{N^3}4\|\mathcal D_U(M_v)\|_2^2=a^2\left(\|v_+\|_2^2+(N-4)v_0^2\right)+b^2\|v_-\|_2^2$$
while $\|M_v\|_F^2=(1-2/N)\|v\|_2^2$ by expansion. Any nonzero odd $v$ gives the proposed upper bound times $|b|$. Equality in the bound therefore requires $t=\pm i$, and then $a^2=b^2=1$ gives the matching lower bound.
\end{proof}

Thus for the cyclic Fourier matrix the permutation orbit and one extra flat basis recover every spin covariance. The program \texttt{orbit.py} checks the spectra, the mixture and the gains for the extra setting.

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (8.57,0);
\node[anchor=east] at (-0.025,0) {$0$};
\draw[black!17] (0,0.5725) to (8.57,0.5725);
\node[anchor=east] at (-0.025,0.5725) {$1$};
\draw[black!17] (0,1.145) to (8.57,1.145);
\node[anchor=east] at (-0.025,1.145) {$2$};
\draw[black!17] (0,1.7175) to (8.57,1.7175);
\node[anchor=east] at (-0.025,1.7175) {$3$};
\draw[black!17] (0,2.29) to (8.57,2.29);
\node[anchor=east] at (-0.025,2.29) {$4$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$0$};
\draw[black!55] (2.1425,0) to (2.1425,-0.065);
\node[anchor=north] at (2.1425,-0.07) {$\pi/2$};
\draw[black!55] (4.285,0) to (4.285,-0.065);
\node[anchor=north] at (4.285,-0.07) {$\pi$};
\draw[black!55] (6.4275,0) to (6.4275,-0.065);
\node[anchor=north] at (6.4275,-0.07) {$3\pi/2$};
\draw[black!55] (8.57,0) to (8.57,-0.065);
\node[anchor=north] at (8.57,-0.07) {$2\pi$};
\draw[black!55] (0,0) to (8.57,0);
\draw[black!55] (0,0) to (0,2.29);
\node[anchor=west] at (8.59,0) {$\theta$};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,0) (0.067,0) (0.1339,0) (0.2009,0.0001) (0.2678,0.0002) (0.3348,0.0005) (0.4017,0.0011) (0.4687,0.002) (0.5356,0.0033) (0.6026,0.0053) (0.6695,0.008) (0.7365,0.0116) (0.8034,0.0163) (0.8704,0.0222) (0.9373,0.0295) (1.0043,0.0384) (1.0713,0.0491) (1.1382,0.0618) (1.2052,0.0765) (1.2721,0.0936) (1.3391,0.1131) (1.406,0.1352) (1.473,0.16) (1.5399,0.1876) (1.6069,0.2182) (1.6738,0.2517) (1.7408,0.2884) (1.8077,0.3281) (1.8747,0.3709) (1.9416,0.4168) (2.0086,0.4658) (2.0755,0.5177) (2.1425,0.5725) (2.2095,0.6301) (2.2764,0.6902) (2.3434,0.7528) (2.4103,0.8177) (2.4773,0.8845) (2.5442,0.9531) (2.6112,1.0232) (2.6781,1.0945) (2.7451,1.1667) (2.812,1.2395) (2.879,1.3125) (2.9459,1.3853) (3.0129,1.4577) (3.0798,1.5293) (3.1468,1.5996) (3.2138,1.6684) (3.2807,1.7352) (3.3477,1.7997) (3.4146,1.8615) (3.4816,1.9203) (3.5485,1.9758) (3.6155,2.0276) (3.6824,2.0754) (3.7494,2.119) (3.8163,2.1581) (3.8833,2.1925) (3.9502,2.2219) (4.0172,2.2462) (4.0841,2.2653) (4.1511,2.279) (4.218,2.2872) (4.285,2.29) (4.352,2.2872) (4.4189,2.279) (4.4859,2.2653) (4.5528,2.2462) (4.6198,2.2219) (4.6867,2.1925) (4.7537,2.1581) (4.8206,2.119) (4.8876,2.0754) (4.9545,2.0276) (5.0215,1.9758) (5.0884,1.9203) (5.1554,1.8615) (5.2223,1.7997) (5.2893,1.7352) (5.3563,1.6684) (5.4232,1.5996) (5.4902,1.5293) (5.5571,1.4577) (5.6241,1.3853) (5.691,1.3125) (5.758,1.2395) (5.8249,1.1667) (5.8919,1.0945) (5.9588,1.0232) (6.0258,0.9531) (6.0927,0.8845) (6.1597,0.8177) (6.2266,0.7528) (6.2936,0.6902) (6.3605,0.6301) (6.4275,0.5725) (6.4945,0.5177) (6.5614,0.4658) (6.6284,0.4168) (6.6953,0.3709) (6.7623,0.3281) (6.8292,0.2884) (6.8962,0.2517) (6.9631,0.2182) (7.0301,0.1876) (7.097,0.16) (7.164,0.1352) (7.2309,0.1131) (7.2979,0.0936) (7.3648,0.0765) (7.4318,0.0618) (7.4988,0.0491) (7.5657,0.0384) (7.6327,0.0295) (7.6996,0.0222) (7.7666,0.0163) (7.8335,0.0116) (7.9005,0.008) (7.9674,0.0053) (8.0344,0.0033) (8.1013,0.002) (8.1683,0.0011) (8.2352,0.0005) (8.3022,0.0002) (8.3691,0.0001) (8.4361,0) (8.503,0) (8.57,0)};
\draw[glowgold,line width=1.1pt] plot coordinates {(0,0) (0.067,0.0014) (0.1339,0.0055) (0.2009,0.0123) (0.2678,0.0218) (0.3348,0.0338) (0.4017,0.0482) (0.4687,0.065) (0.5356,0.0838) (0.6026,0.1047) (0.6695,0.1272) (0.7365,0.1513) (0.8034,0.1767) (0.8704,0.2032) (0.9373,0.2304) (1.0043,0.2582) (1.0713,0.2862) (1.1382,0.3143) (1.2052,0.3421) (1.2721,0.3693) (1.3391,0.3958) (1.406,0.4212) (1.473,0.4453) (1.5399,0.4678) (1.6069,0.4887) (1.6738,0.5075) (1.7408,0.5243) (1.8077,0.5387) (1.8747,0.5507) (1.9416,0.5602) (2.0086,0.567) (2.0755,0.5711) (2.1425,0.5725) (2.2095,0.5711) (2.2764,0.567) (2.3434,0.5602) (2.4103,0.5507) (2.4773,0.5387) (2.5442,0.5243) (2.6112,0.5075) (2.6781,0.4887) (2.7451,0.4678) (2.812,0.4453) (2.879,0.4212) (2.9459,0.3958) (3.0129,0.3693) (3.0798,0.3421) (3.1468,0.3143) (3.2138,0.2863) (3.2807,0.2582) (3.3477,0.2304) (3.4146,0.2032) (3.4816,0.1767) (3.5485,0.1513) (3.6155,0.1272) (3.6824,0.1047) (3.7494,0.0838) (3.8163,0.065) (3.8833,0.0482) (3.9502,0.0338) (4.0172,0.0218) (4.0841,0.0123) (4.1511,0.0055) (4.218,0.0014) (4.285,0) (4.352,0.0014) (4.4189,0.0055) (4.4859,0.0123) (4.5528,0.0218) (4.6198,0.0338) (4.6867,0.0482) (4.7537,0.065) (4.8206,0.0838) (4.8876,0.1047) (4.9545,0.1272) (5.0215,0.1513) (5.0884,0.1767) (5.1554,0.2032) (5.2223,0.2304) (5.2893,0.2582) (5.3563,0.2862) (5.4232,0.3143) (5.4902,0.3421) (5.5571,0.3693) (5.6241,0.3958) (5.691,0.4212) (5.758,0.4453) (5.8249,0.4678) (5.8919,0.4887) (5.9588,0.5075) (6.0258,0.5243) (6.0927,0.5387) (6.1597,0.5507) (6.2266,0.5602) (6.2936,0.567) (6.3605,0.5711) (6.4275,0.5725) (6.4945,0.5711) (6.5614,0.567) (6.6284,0.5602) (6.6953,0.5507) (6.7623,0.5387) (6.8292,0.5243) (6.8962,0.5075) (6.9631,0.4887) (7.0301,0.4678) (7.097,0.4453) (7.164,0.4212) (7.2309,0.3958) (7.2979,0.3693) (7.3648,0.3421) (7.4318,0.3143) (7.4988,0.2863) (7.5657,0.2582) (7.6327,0.2304) (7.6996,0.2032) (7.7666,0.1767) (7.8335,0.1513) (7.9005,0.1272) (7.9674,0.1047) (8.0344,0.0838) (8.1013,0.065) (8.1683,0.0482) (8.2352,0.0338) (8.3022,0.0218) (8.3691,0.0123) (8.4361,0.0055) (8.503,0.0014) (8.57,0)};
\draw[glowblue,line width=1.1pt] (9.67,1.96) to (10.23,1.96);
\node[anchor=west] at (10.31,1.96) {Even, $v_0=0$};
\draw[glowgold,line width=1.1pt] (9.67,1.42) to (10.23,1.42);
\node[anchor=west] at (10.31,1.42) {Odd};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 14.}} Fourier readout on the missing space. After division by $4/[N^2(N-2)]$, the weaker of the $2$ squared gains peaks at the quarter turns.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

\smallskip
\noindent\textit{A phase choice without knowing the table.} For a general dephased table inversion can be replaced by the eigenangles of a symmetric unitary.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Universal $2$-phase design]
Let $N\ge4$. For a dephased normalized complex Hadamard matrix $Q$ write $U_t=Q^*\operatorname{Diag}(t,1,\ldots,1)$ and $t=e^{i\theta}$. Divide the squared singular values on $\mathcal K$ by $4/(N^2(N-2))$. The resulting list is
$$4\sin^2(\theta/2)\sin^2((\theta+\phi)/2),\quad e^{i\phi}\in\operatorname{Spec}(QQ^t|_L),\qquad \frac{(N-2)^2}{N}(1-\cos\theta)^2$$
with multiplicities on $L$ and one final value. In particular, for probability laws on the site phase,
$$\sup_{\nu}\inf_{Q}\inf_{0\ne M\in\mathcal K} \frac{\int\|\mathcal D_{U_t}(M)\|_2^2\,d\nu(t)}{\|M\|_F^2} =\frac4{N^2(N-2)}$$
The equiprobable phases $i,-i$ attain this value for every $Q$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
Keep $a,b,y$ as above. The formula for each individual output preceding the calculation with inversion only needs the constant first row and column and flatness of all entries. On adding their squares, use $\sum_jy_j=\sqrt N v_0$ to obtain
$$\frac{N^3}4\|\mathcal D_{U_t}(M_v)\|_2^2= \|a\operatorname{Re}y-b\operatorname{Im}y\|_2^2+(N-4)a^2 v_0^2$$
Choose a real orthonormal eigenbasis on $L$ as in Theorem~\ref{onesite}. For a real unit eigenvector $r$ of angle $\phi$, one has $\overline{Q^*r}=e^{i\phi}Q^*r$. Thus $Q^*r=e^{-i\phi/2}w_r$ with $w_r$ real. Unitarity makes the $w_r$ orthonormal. The multiplier is
$$a\cos(\phi/2)+b\sin(\phi/2)=2\sin(\theta/2)\sin((\theta+\phi)/2)$$
The remaining direction is the projection of the first coordinate vector on $e^\perp$. Its transform is real and orthogonal to all $w_r$, and $v_0^2/\|v\|^2=(N-1)/N$ there. Now use $\|M_v\|_F^2=(1-2/N)\|v\|^2$.

Averaging the $2$ quarter turns kills the mixed term. The normalized eigenvalues on $L$ average to one and the remaining value is $(N-2)^2/N\ge1$. Conversely a real odd direction for the cyclic Fourier table bounds the normalized worst gain squared by $\int(\operatorname{Im}t)^2\,d\nu(t)\le1$. This proves optimality per setting.
\end{proof}

For a known table take the $N-1$ equally spaced angles including the endpoints of $[\pi/2,3\pi/2]$. Each $-\phi$ excludes at most one grid point at circular distance strictly less than $\pi/(2(N-2))$. Some point gives normalized squared gain at least $2\sin^2(\pi/(4(N-2)))$, since the last value is at least one. For a real table with a larger invisible space, recovering $\mathcal K$ alone does not complete the tomography. The program \texttt{phases.py} compares this spectrum with direct singular values.

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (0.1303,0) rectangle (1.0547,0.95);
\fill[glowblue] (1.3154,0) rectangle (2.2397,0.95);
\draw[black!53] (0,0) to (2.37,0);
\node[] at (1.185,2.22) {$0$};
\draw[glowgold,thick] (0,0.95) to (2.37,0.95);
\fill[glowblue] (3.7603,0) rectangle (4.6846,1.7727);
\fill[glowblue] (4.9453,0) rectangle (5.8697,0.1273);
\draw[black!53] (3.63,0) to (6,0);
\node[] at (4.815,2.22) {$\pi/3$};
\draw[glowgold,thick] (3.63,0.95) to (6,0.95);
\fill[glowblue] (7.3903,0) rectangle (8.3147,1.9);
\draw[black!53] (7.26,0) to (9.63,0);
\node[] at (8.445,2.22) {$\pi/2$};
\draw[glowgold,thick] (7.26,0.95) to (9.63,0.95);
\fill[glowblue] (11.0204,0) rectangle (11.9447,0.95);
\fill[glowblue] (12.2054,0) rectangle (13.1297,0.95);
\draw[black!53] (10.89,0) to (13.26,0);
\node[] at (12.075,2.22) {$\pi$};
\draw[glowgold,thick] (10.89,0.95) to (13.26,0.95);
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 15.}} For an eigenangle $\phi$ indicated above the bars, the $2$ quarter turns have normalized squared gains $1+\sin\phi$ and $1-\sin\phi$. Their mean stays at one.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

\section{Changing the phase at one site}

Suppose there are $6$ sites and we have just one Hadamard matrix. In the first experiment change the phase at site $1$, in the second change it at site $2$, and continue up to site $5$. Site $0$ is left alone. There are $25$ real unknowns on the spin space. If one detector goes out at each step, the $25$ remaining readings have exactly the right number of entries. The question is whether each step can supply a different row of the unknown matrix.

In \cite{HM2} we used distinct powers of a phase to separate the unknowns with one detector per setting. Here we retain several detectors at the same setting. We can then separate a whole row of the unknown matrix at one power of a single phase, using a minor of the given table.

The time needed for a measurement may be dominated by preparing a fresh setting. A single phase change then has a direct advantage. A whole row of correlations is probed in parallel, and no detector is permanently assigned to a particular pair of spins.

We work in order $N$ and allow a different table at each step. A site phase acts on a column of the analyzing matrix. The resulting matrices are still flat unitaries, and we do not require them to commute. Write $e_j$ for the coordinate vectors and
$$D_j(t)=I+(t-1)e_je_j^*,\qquad |t|=1$$
for the phase change at site $j$. The phase returns to its original value before the next experiment.

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[black!5] (0.0115,1.8515) rectangle (0.4485,2.2885);
\fill[glowgold!97] (0.4715,1.8515) rectangle (0.9085,2.2885);
\fill[black!5] (0.9315,1.8515) rectangle (1.3685,2.2885);
\fill[black!5] (1.3915,1.8515) rectangle (1.8285,2.2885);
\fill[black!5] (1.8515,1.8515) rectangle (2.2885,2.2885);
\fill[glowblue!97] (0.0115,1.3915) rectangle (0.4485,1.8285);
\fill[black!5] (0.4715,1.3915) rectangle (0.9085,1.8285);
\fill[glowblue!97] (0.9315,1.3915) rectangle (1.3685,1.8285);
\fill[glowblue!97] (1.3915,1.3915) rectangle (1.8285,1.8285);
\fill[glowblue!97] (1.8515,1.3915) rectangle (2.2885,1.8285);
\fill[black!5] (0.0115,0.9315) rectangle (0.4485,1.3685);
\fill[glowgold!97] (0.4715,0.9315) rectangle (0.9085,1.3685);
\fill[black!5] (0.9315,0.9315) rectangle (1.3685,1.3685);
\fill[black!5] (1.3915,0.9315) rectangle (1.8285,1.3685);
\fill[black!5] (1.8515,0.9315) rectangle (2.2885,1.3685);
\fill[black!5] (0.0115,0.4715) rectangle (0.4485,0.9085);
\fill[glowgold!97] (0.4715,0.4715) rectangle (0.9085,0.9085);
\fill[black!5] (0.9315,0.4715) rectangle (1.3685,0.9085);
\fill[black!5] (1.3915,0.4715) rectangle (1.8285,0.9085);
\fill[black!5] (1.8515,0.4715) rectangle (2.2885,0.9085);
\fill[black!5] (0.0115,0.0115) rectangle (0.4485,0.4485);
\fill[glowgold!97] (0.4715,0.0115) rectangle (0.9085,0.4485);
\fill[black!5] (0.9315,0.0115) rectangle (1.3685,0.4485);
\fill[black!5] (1.3915,0.0115) rectangle (1.8285,0.4485);
\fill[black!5] (1.8515,0.0115) rectangle (2.2885,0.4485);
\node[] at (1.15,-0.34) {$j=1$};
\fill[black!5] (4.8915,1.8515) rectangle (5.3285,2.2885);
\fill[black!5] (5.3515,1.8515) rectangle (5.7885,2.2885);
\fill[glowgold!97] (5.8115,1.8515) rectangle (6.2485,2.2885);
\fill[black!5] (6.2715,1.8515) rectangle (6.7085,2.2885);
\fill[black!5] (6.7315,1.8515) rectangle (7.1685,2.2885);
\fill[black!5] (4.8915,1.3915) rectangle (5.3285,1.8285);
\fill[black!5] (5.3515,1.3915) rectangle (5.7885,1.8285);
\fill[glowgold!97] (5.8115,1.3915) rectangle (6.2485,1.8285);
\fill[black!5] (6.2715,1.3915) rectangle (6.7085,1.8285);
\fill[black!5] (6.7315,1.3915) rectangle (7.1685,1.8285);
\fill[glowblue!97] (4.8915,0.9315) rectangle (5.3285,1.3685);
\fill[glowblue!97] (5.3515,0.9315) rectangle (5.7885,1.3685);
\fill[black!5] (5.8115,0.9315) rectangle (6.2485,1.3685);
\fill[glowblue!97] (6.2715,0.9315) rectangle (6.7085,1.3685);
\fill[glowblue!97] (6.7315,0.9315) rectangle (7.1685,1.3685);
\fill[black!5] (4.8915,0.4715) rectangle (5.3285,0.9085);
\fill[black!5] (5.3515,0.4715) rectangle (5.7885,0.9085);
\fill[glowgold!97] (5.8115,0.4715) rectangle (6.2485,0.9085);
\fill[black!5] (6.2715,0.4715) rectangle (6.7085,0.9085);
\fill[black!5] (6.7315,0.4715) rectangle (7.1685,0.9085);
\fill[black!5] (4.8915,0.0115) rectangle (5.3285,0.4485);
\fill[black!5] (5.3515,0.0115) rectangle (5.7885,0.4485);
\fill[glowgold!97] (5.8115,0.0115) rectangle (6.2485,0.4485);
\fill[black!5] (6.2715,0.0115) rectangle (6.7085,0.4485);
\fill[black!5] (6.7315,0.0115) rectangle (7.1685,0.4485);
\node[] at (6.03,-0.34) {$j=2$};
\fill[black!5] (9.7715,1.8515) rectangle (10.2085,2.2885);
\fill[black!5] (10.2315,1.8515) rectangle (10.6685,2.2885);
\fill[black!5] (10.6915,1.8515) rectangle (11.1285,2.2885);
\fill[glowgold!97] (11.1515,1.8515) rectangle (11.5885,2.2885);
\fill[black!5] (11.6115,1.8515) rectangle (12.0485,2.2885);
\fill[black!5] (9.7715,1.3915) rectangle (10.2085,1.8285);
\fill[black!5] (10.2315,1.3915) rectangle (10.6685,1.8285);
\fill[black!5] (10.6915,1.3915) rectangle (11.1285,1.8285);
\fill[glowgold!97] (11.1515,1.3915) rectangle (11.5885,1.8285);
\fill[black!5] (11.6115,1.3915) rectangle (12.0485,1.8285);
\fill[black!5] (9.7715,0.9315) rectangle (10.2085,1.3685);
\fill[black!5] (10.2315,0.9315) rectangle (10.6685,1.3685);
\fill[black!5] (10.6915,0.9315) rectangle (11.1285,1.3685);
\fill[glowgold!97] (11.1515,0.9315) rectangle (11.5885,1.3685);
\fill[black!5] (11.6115,0.9315) rectangle (12.0485,1.3685);
\fill[glowblue!97] (9.7715,0.4715) rectangle (10.2085,0.9085);
\fill[glowblue!97] (10.2315,0.4715) rectangle (10.6685,0.9085);
\fill[glowblue!97] (10.6915,0.4715) rectangle (11.1285,0.9085);
\fill[black!5] (11.1515,0.4715) rectangle (11.5885,0.9085);
\fill[glowblue!97] (11.6115,0.4715) rectangle (12.0485,0.9085);
\fill[black!5] (9.7715,0.0115) rectangle (10.2085,0.4485);
\fill[black!5] (10.2315,0.0115) rectangle (10.6685,0.4485);
\fill[black!5] (10.6915,0.0115) rectangle (11.1285,0.4485);
\fill[glowgold!97] (11.1515,0.0115) rectangle (11.5885,0.4485);
\fill[black!5] (11.6115,0.0115) rectangle (12.0485,0.4485);
\node[] at (10.91,-0.34) {$j=3$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 16.}} Changing site $j$ multiplies the blue entries of the covariance by $t$ and the gold entries by $\bar t$. The diagonal is unchanged.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{definition}\label{missingmode}
For a known vector $a\in\mathbb C^N-\{0\}$ define the real space and its complexification by
$$\mathcal S_a=\{M=M^*:Ma=0\},\qquad \mathcal X_a=\{X:Xa=0,\ a^*X=0\}$$
respectively. We call $a$ the missing mode.
\end{definition}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

Indeed the real and imaginary self-adjoint parts of every $X\in\mathcal X_a$ belong to $\mathcal S_a$. Each reading on the latter space is real, so its real rank can be calculated by ordinary complex linear algebra on $\mathcal X_a$. Both dimensions, over the corresponding fields, are $d=(N-1)^2$. A kernel on differences gives an ambiguity on positive matrices by perturbing the projection onto $a^\perp$. The trace count of Lemma~\ref{dimlower} therefore applies to this model as well.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}[Row coordinates]\label{starcoord}
Suppose $a_j\ne0$ for every $j$ and fix a site $r$. The entries
$$X_{jk},\qquad j\ne r,\quad k\ne j$$
are free coordinates on $\mathcal X_a$.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
For each $j\ne r$ use $Xa=0$ to find $X_{jj}$. The remaining row is the linear combination of the known rows with coefficients $-\bar a_j/\bar a_r$. It satisfies the same row equation, and its definition gives $a^*X=0$. This supplies a unique extension for arbitrary values of the specified entries.
\end{proof}

After complexification the $2$ directions of each pair can be distinguished by the powers $t$ and $t^{-1}$. In particular we can collect a whole row at one power of $t$.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[One common phase]\label{onestar}
Let $N\ge3$ and let every coordinate of $a$ be nonzero. Fix a site $r$ and any $N-1$ normalized complex Hadamard matrices $H_j$, indexed by $j\ne r$. For all but finitely many $t\in\mathbb T$, the settings
$$U_j=H_jD_j(t),\qquad j\ne r$$
recover $M\in\mathcal S_a$ even if one arbitrary detector is missing at each setting. The same phase works simultaneously for every choice of the missing detectors. The setting count and the surviving reading count are both minimal.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
Fix the erased detector $l_j$ in each setting. For a surviving detector $h$ the reading on $X$ is a Laurent polynomial of degrees between $-1$ and $1$. Its coefficient of $t$ is
$$H_j(h,j)\sum_{k\ne j}\overline{H_j(h,k)}X_{jk}$$
since only the first index of the matrix entry receives the factor $t$. The $N-1$ coefficients for setting $j$ depend on its own row coordinates in Lemma~\ref{starcoord}. Their square matrix is
$$A_j=\operatorname{Diag}\big(H_j(h,j)\big)_{h\ne l_j} \left(\overline{H_j(h,k)}\right)_{h\ne l_j,\ k\ne j}$$
and the modulus of its determinant is $N^{-N/2}$. Indeed the cofactor of a unitary matrix at $(l_j,j)$ has modulus $|H_j(l_j,j)|$, by the formula for the inverse. Each diagonal factor contributes the same modulus $1/\sqrt N$.

Order the input coordinates by their rows. In the determinant of all $d$ surviving readings the coefficient at $t^d$ is $\prod_{j\ne r}\det A_j$, up to sign. It cannot cancel, since degree $d$ requires the positive power from every reading. Multiplication by $t^d$ gives a nonzero polynomial of degree $2d$. The union of the exceptional sets over the $N^{N-1}$ choices is finite. The dimension and trace bounds prove the minimality assertions.
\end{proof}

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowgold!97] (0.01,2.01) rectangle (0.39,2.39);
\fill[black!5] (0.41,2.01) rectangle (0.79,2.39);
\fill[black!5] (0.81,2.01) rectangle (1.19,2.39);
\fill[black!5] (1.21,2.01) rectangle (1.59,2.39);
\fill[black!5] (1.61,2.01) rectangle (1.99,2.39);
\fill[black!5] (2.01,2.01) rectangle (2.39,2.39);
\fill[glowblue!97] (0.01,1.61) rectangle (0.39,1.99);
\fill[glowgold!97] (0.41,1.61) rectangle (0.79,1.99);
\fill[glowblue!97] (0.81,1.61) rectangle (1.19,1.99);
\fill[glowblue!97] (1.21,1.61) rectangle (1.59,1.99);
\fill[glowblue!97] (1.61,1.61) rectangle (1.99,1.99);
\fill[glowblue!97] (2.01,1.61) rectangle (2.39,1.99);
\fill[glowblue!97] (0.01,1.21) rectangle (0.39,1.59);
\fill[glowblue!97] (0.41,1.21) rectangle (0.79,1.59);
\fill[glowgold!97] (0.81,1.21) rectangle (1.19,1.59);
\fill[glowblue!97] (1.21,1.21) rectangle (1.59,1.59);
\fill[glowblue!97] (1.61,1.21) rectangle (1.99,1.59);
\fill[glowblue!97] (2.01,1.21) rectangle (2.39,1.59);
\fill[glowblue!97] (0.01,0.81) rectangle (0.39,1.19);
\fill[glowblue!97] (0.41,0.81) rectangle (0.79,1.19);
\fill[glowblue!97] (0.81,0.81) rectangle (1.19,1.19);
\fill[glowgold!97] (1.21,0.81) rectangle (1.59,1.19);
\fill[glowblue!97] (1.61,0.81) rectangle (1.99,1.19);
\fill[glowblue!97] (2.01,0.81) rectangle (2.39,1.19);
\fill[glowblue!97] (0.01,0.41) rectangle (0.39,0.79);
\fill[glowblue!97] (0.41,0.41) rectangle (0.79,0.79);
\fill[glowblue!97] (0.81,0.41) rectangle (1.19,0.79);
\fill[glowblue!97] (1.21,0.41) rectangle (1.59,0.79);
\fill[glowgold!97] (1.61,0.41) rectangle (1.99,0.79);
\fill[glowblue!97] (2.01,0.41) rectangle (2.39,0.79);
\fill[glowblue!97] (0.01,0.01) rectangle (0.39,0.39);
\fill[glowblue!97] (0.41,0.01) rectangle (0.79,0.39);
\fill[glowblue!97] (0.81,0.01) rectangle (1.19,0.39);
\fill[glowblue!97] (1.21,0.01) rectangle (1.59,0.39);
\fill[glowblue!97] (1.61,0.01) rectangle (1.99,0.39);
\fill[glowgold!97] (2.01,0.01) rectangle (2.39,0.39);
\node[] at (1.2,-0.34) {Free entries};
\fill[black!5] (5.01,2.01) rectangle (5.39,2.39);
\fill[black!5] (5.41,2.01) rectangle (5.79,2.39);
\fill[black!5] (5.81,2.01) rectangle (6.19,2.39);
\fill[black!5] (6.21,2.01) rectangle (6.59,2.39);
\fill[black!5] (6.61,2.01) rectangle (6.99,2.39);
\fill[black!5] (7.01,2.01) rectangle (7.39,2.39);
\fill[glowblue!97] (5.01,1.61) rectangle (5.39,1.99);
\fill[black!5] (5.41,1.61) rectangle (5.79,1.99);
\fill[glowblue!97] (5.81,1.61) rectangle (6.19,1.99);
\fill[glowblue!97] (6.21,1.61) rectangle (6.59,1.99);
\fill[glowblue!97] (6.61,1.61) rectangle (6.99,1.99);
\fill[glowblue!97] (7.01,1.61) rectangle (7.39,1.99);
\fill[glowblue!97] (5.01,1.21) rectangle (5.39,1.59);
\fill[black!5] (5.41,1.21) rectangle (5.79,1.59);
\fill[glowblue!97] (5.81,1.21) rectangle (6.19,1.59);
\fill[glowblue!97] (6.21,1.21) rectangle (6.59,1.59);
\fill[glowblue!97] (6.61,1.21) rectangle (6.99,1.59);
\fill[glowblue!97] (7.01,1.21) rectangle (7.39,1.59);
\fill[glowblue!97] (5.01,0.81) rectangle (5.39,1.19);
\fill[black!5] (5.41,0.81) rectangle (5.79,1.19);
\fill[glowblue!97] (5.81,0.81) rectangle (6.19,1.19);
\fill[glowblue!97] (6.21,0.81) rectangle (6.59,1.19);
\fill[glowblue!97] (6.61,0.81) rectangle (6.99,1.19);
\fill[glowblue!97] (7.01,0.81) rectangle (7.39,1.19);
\fill[glowblue!97] (5.01,0.41) rectangle (5.39,0.79);
\fill[black!5] (5.41,0.41) rectangle (5.79,0.79);
\fill[glowblue!97] (5.81,0.41) rectangle (6.19,0.79);
\fill[glowblue!97] (6.21,0.41) rectangle (6.59,0.79);
\fill[glowblue!97] (6.61,0.41) rectangle (6.99,0.79);
\fill[glowblue!97] (7.01,0.41) rectangle (7.39,0.79);
\fill[glowblue!97] (5.01,0.01) rectangle (5.39,0.39);
\fill[black!5] (5.41,0.01) rectangle (5.79,0.39);
\fill[glowblue!97] (5.81,0.01) rectangle (6.19,0.39);
\fill[glowblue!97] (6.21,0.01) rectangle (6.59,0.39);
\fill[glowblue!97] (6.61,0.01) rectangle (6.99,0.39);
\fill[glowblue!97] (7.01,0.01) rectangle (7.39,0.39);
\node[] at (6.2,-0.34) {$j=1$};
\fill[glowblue!97] (10.01,2.01) rectangle (10.39,2.39);
\fill[glowblue!97] (10.41,2.01) rectangle (10.79,2.39);
\fill[black!5] (10.81,2.01) rectangle (11.19,2.39);
\fill[glowblue!97] (11.21,2.01) rectangle (11.59,2.39);
\fill[glowblue!97] (11.61,2.01) rectangle (11.99,2.39);
\fill[glowblue!97] (12.01,2.01) rectangle (12.39,2.39);
\fill[glowblue!97] (10.01,1.61) rectangle (10.39,1.99);
\fill[glowblue!97] (10.41,1.61) rectangle (10.79,1.99);
\fill[black!5] (10.81,1.61) rectangle (11.19,1.99);
\fill[glowblue!97] (11.21,1.61) rectangle (11.59,1.99);
\fill[glowblue!97] (11.61,1.61) rectangle (11.99,1.99);
\fill[glowblue!97] (12.01,1.61) rectangle (12.39,1.99);
\fill[black!5] (10.01,1.21) rectangle (10.39,1.59);
\fill[black!5] (10.41,1.21) rectangle (10.79,1.59);
\fill[black!5] (10.81,1.21) rectangle (11.19,1.59);
\fill[black!5] (11.21,1.21) rectangle (11.59,1.59);
\fill[black!5] (11.61,1.21) rectangle (11.99,1.59);
\fill[black!5] (12.01,1.21) rectangle (12.39,1.59);
\fill[glowblue!97] (10.01,0.81) rectangle (10.39,1.19);
\fill[glowblue!97] (10.41,0.81) rectangle (10.79,1.19);
\fill[black!5] (10.81,0.81) rectangle (11.19,1.19);
\fill[glowblue!97] (11.21,0.81) rectangle (11.59,1.19);
\fill[glowblue!97] (11.61,0.81) rectangle (11.99,1.19);
\fill[glowblue!97] (12.01,0.81) rectangle (12.39,1.19);
\fill[glowblue!97] (10.01,0.41) rectangle (10.39,0.79);
\fill[glowblue!97] (10.41,0.41) rectangle (10.79,0.79);
\fill[black!5] (10.81,0.41) rectangle (11.19,0.79);
\fill[glowblue!97] (11.21,0.41) rectangle (11.59,0.79);
\fill[glowblue!97] (11.61,0.41) rectangle (11.99,0.79);
\fill[glowblue!97] (12.01,0.41) rectangle (12.39,0.79);
\fill[glowblue!97] (10.01,0.01) rectangle (10.39,0.39);
\fill[glowblue!97] (10.41,0.01) rectangle (10.79,0.39);
\fill[black!5] (10.81,0.01) rectangle (11.19,0.39);
\fill[glowblue!97] (11.21,0.01) rectangle (11.59,0.39);
\fill[glowblue!97] (11.61,0.01) rectangle (11.99,0.39);
\fill[glowblue!97] (12.01,0.01) rectangle (12.39,0.39);
\node[] at (11.2,-0.34) {$j=2$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 17.}} Six sites with reference site $0$. On the left the blue entries are free after complexification. On the right each cofactor deletes one detector row and the phased column.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

In particular the same table can be used throughout. For $a=\mathbf1$ and a real Hadamard matrix, signs alone cannot perform this task. All the readings would then vanish on imaginary skew-symmetric matrices with zero row sums, a space of dimension $(N-1)(N-2)/2$. The obstruction disappears when one allows a complex phase at the selected site.

We give a quantitative version for $a=\mathbf1$. For an erasure list $l=(l_j)_{j\ne r}$ denote the square analysis matrix in orthonormal coordinates on the real spin space by $A_l(t)$. We use Frobenius norm on the input and ordinary Euclidean norm on the readings. The determinant gives a bound uniform in the tables. Its size illustrates a limitation of the argument.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[A phase interval estimate]
Put $b_N=N^{-(N+2)(N-1)/2}$. For uniform $t\in\mathbb T$, any set of $P$ erasure lists and $0<\delta<1$, with probability at least $1-2dP\delta$ one has
$$\sigma_{\min}(A_l(t))\ge e^{-1/2} b_N\delta^{2d}$$
for all the chosen lists. Also $E\log|\det A_l(t)|\ge\log b_N$ for each list.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
Set $r=0$ by relabeling and let $B$ have columns $e_j-e_0$ for $1\le j<N$. Write $X=BZB^*$. The change from the entries of $Z$ to the row coordinates has absolute determinant one, since in each row one replaces the diagonal by the negative sum of the row. The passage from $Z$ to orthonormal coordinates has absolute determinant $N^{N-1}$. Indeed $B^*B=I+\mathbf1_{N-1}\mathbf1_{N-1}^t$ has determinant $N$, and the singular values of $Z\mapsto BZB^*$ are all pairwise products of those of $B$. A real orthonormal basis of self-adjoint matrices is still orthonormal upon complexification.

Thus $t^d\det A_l(t)$ has leading coefficient of modulus $N^{-N(N-1)/2}N^{-(N-1)}=b_N$. For a root $z$ the mean of $\log|t-z|$ on the circle is $\log\max(1,|z|)$, by the logarithm series inside the disk and factoring out $z$ outside. At the boundary the same identity follows by radial convergence, using the integrable logarithmic singularity. This gives the mean estimate.

A disk of radius $\delta<1$ cuts from the circle a fraction at most $\arcsin(\delta)/\pi\le\delta$. Outside the disks about the $2d$ roots the absolute determinant is at least $b_N\delta^{2d}$. Sum the exceptional probabilities over the lists. Each reading is the compression of a rank-one projection of Frobenius norm one, so the sum of squared singular values is at most $d$. The product of the largest $d-1$ singular values is at most $(d/(d-1))^{(d-1)/2}\le\sqrt e$ by the arithmetic-geometric mean inequality. Dividing proves the claim.
\end{proof}

This bound is small even for moderate $N$. The leading coefficient proves existence regardless of the initial tables. The actual gain also depends on the lower coefficients.

\smallskip
\noindent\textit{Redistributing the losses.} An intact setting determines the trace. One can then afford to lose a second detector elsewhere. There is a simple counting test for all detector patterns at the minimum number of settings.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{definition}\label{admissible}
For $N-1$ settings let $r_j$ be the number of retained detectors at setting $j$. Define the effective count
$$c(R)=\sum_j\min(r_j,N-1)+[\max_j r_j=N]$$
where brackets denote the indicator. We call the pattern admissible if $c(R)\ge d$.
\end{definition}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

All complete sums coincide, so the rank is at most $c(R)$. To list the smallest admissible patterns, retain just $d$ readings. One possibility is to keep $N-1$ detectors in each setting. The other is to keep one full setting, $N-2$ detectors at a different setting and $N-1$ everywhere else. Every admissible pattern contains one of these, by counting deficits below $N-1$. We allow a fixed preliminary phase at each site in addition to the moving phase.

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{Sites} & \textcolor{glowblue}{Readings} & \textcolor{glowblue}{One loss per setting} & \textcolor{glowblue}{One full setting}\\
\hline
$3$ & $4$ & $9$ & $6$\\
\hline
$4$ & $9$ & $64$ & $144$\\
\hline
$5$ & $16$ & $625$ & $3000$\\
\hline
$6$ & $25$ & $7776$ & $64800$\\
\hline
$7$ & $36$ & $117649$ & $1512630$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 6.}} Numbers of minimal trace-admissible records. In the last column choose the complete setting, then the setting with $2$ losses, then all missing detectors.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[All admissible patterns]\label{starall}
Assume the hypotheses of Theorem~\ref{onestar}. Choose one common diagonal unitary $D=\operatorname{Diag}(\beta_k)$ and a phase $t$. For generic choices, the settings
$$U_j=H_j D D_j(t),\qquad j\ne r$$
recover every $M\in\mathcal S_a$ precisely for the admissible patterns. Here generic means outside the zero set of a nonzero Laurent polynomial on the phase torus.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
For the first type of pattern apply the leading coefficient argument of Theorem~\ref{onestar} to $H_jD$. For the second type replace one reading of the full setting by the trace. The top possible degree in $t$ is now $d-1$. At this degree use the trace and the positive-power coefficient of every other measurement. Let $j$ be the setting with $N-2$ survivors. At each site $i\ne j,r$ the leading equations kill the entire row $i$ by the cofactor calculation.

Put $Y=\operatorname{Diag}(\bar a)X\operatorname{Diag}(a)$. The matrix $Y$ has zero row and column sums. Its only possible rows are $j,r$, so $Y=(e_j-e_r)b^t$ with $\sum b_k=0$. The trace equation reads
$$\frac{b_j}{|a_j|^2}-\frac{b_r}{|a_r|^2}=0$$
and eliminates $b_j$. The unknowns $b_k$ for $k\ne j$ thus satisfy $\sum_{k\ne j} c_k b_k=0$, where $c_r=1+|a_j|^2/|a_r|^2$ and every other $c_k=1$.

For the surviving detectors $h$ at setting $j$, divide by the nonzero factors involving column $j$. The remaining equations are
$$\sum_{k\ne j}\overline{H_j(h,k)}\,\frac{\bar\beta_k}{a_k}b_k=0$$
in addition to the equation with coefficients $c_k$. The $N-2$ rows of the restricted Hadamard matrix have full row rank, since adding one deleted detector gives an invertible cofactor. Expand the square determinant along the row $c$. The terms indexed by $k\ne j$ have distinct phase factors $\prod_{l\ne j,k}\bar\beta_l$, and at least one minor is nonzero. As all $c_k\ne0$, this proves invertibility for generic $D$. Consequently the coefficient of $t^{d-1}$ is nonzero as a Laurent polynomial. The product over the finitely many patterns is nonzero, proving simultaneous recovery.
\end{proof}

The count allows $N-1$ losses, provided they are suitably distributed. For example, $3$ losses at one setting already make recovery impossible, regardless of how many other settings remain complete. This distinguishes the location of losses from their number.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}[A finite phase prescription]
Label the sites by $0,\ldots,N-1$ and put $m=2d(N-1)+1$. In Theorem~\ref{starall} one may take
$$\beta_k=u^k,\qquad t=u^m$$
for all but finitely many $u\in\mathbb T$. If a number field $\mathbb K$ contains the entries of the normalized tables, of $a$ and their conjugates, a primitive root of unity $u$ of order $Q$ suffices whenever $Q$ is a power of $2$ with $Q>4d(m+N-1)[\mathbb K:\mathbb Q]$.
\end{corollary}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
Under $\beta_k=u^k$ the cofactor expansion in Theorem~\ref{starall} has distinct exponents, differing by the omitted label. All the other leading blocks contribute nonzero monomials. Equivalently, eliminate their row coordinates first, leaving the determinant restricted to the common kernel of those rows and the trace. The change of input coordinates for this restriction depends only on $a$. Hence the leading coefficient in $t$ survives. Each power of $t$ has a coefficient supported in $[-d(N-1),d(N-1)]$ in the variable $u$, since each phase ratio contributes a difference of labels. The choice of $m$ separates these intervals after substitution. Clearing negative powers leaves a nonzero polynomial of degree at most $2d(m+N-1)$. The degree of $u$ over $\mathbb K$ is at least $Q/(2[\mathbb K:\mathbb Q])$ by the tower law. This exceeds the bound for every pattern.
\end{proof}

The use of a large root of unity gives a uniform prescription for algebraic tables of bounded field degree. The argument for arbitrary tables only uses nonvanishing. In particular, if a longer list of tables is available, one can use independent site phases on each. For every choice of $N-1$ tables, the preceding specialization makes the corresponding minors nonzero. A finite product shows that generic masks work for all such choices at once.

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|c|}\hline
\textcolor{glowblue}{$N$} & \textcolor{glowblue}{$3$} & \textcolor{glowblue}{$4$} & \textcolor{glowblue}{$5$} & \textcolor{glowblue}{$6$} & \textcolor{glowblue}{$7$}\\
\hline
$d$ & $4$ & $9$ & $16$ & $25$ & $36$\\
\hline
Exponent $m$ & $17$ & $55$ & $129$ & $251$ & $433$\\
\hline
$4d(m+N-1)$ & $304$ & $2088$ & $8512$ & $25600$ & $63216$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 7.}} The sufficient bound for a single root of unity grows rapidly. Multiply the last row by the field degree before choosing the next power of $2$.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

\smallskip
\noindent\textit{A missing mode with zeros.} If $a$ vanishes at $2$ sites then the difference of the corresponding diagonal projections annihilates $a$ and is invisible to every flat measurement. The case of a single zero is different.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[Support of the missing mode]
For a nonzero $a$, arbitrary prescribed flat tables in $N-1$ settings with independent generic site phases recover $\mathcal S_a$ for every admissible pattern if and only if $a$ has at most one zero coordinate.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
It remains to treat one zero at $j$. For a fixed minimal pattern assign the settings bijectively to the sites other than an anchor $r\ne j$. In the second type of pattern assign the setting with $N-2$ survivors to $j$ and again replace one full reading by the trace. The assignment is used only to exhibit a nonzero minor for independent phase variables.

Use the same phase change as in Theorem~\ref{starall}. Row $r$ is determined by the other rows. At a row $i\ne r,j$ we have the same $N-1$ free entries as before. Row $j$ has a free diagonal and $N-1$ entries $x_k=X_{jk}$, $k\ne j$, subject to $\sum_{k\ne j}a_k x_k=0$. The positive-power coefficients at $j$ thus have rank at most $N-2$. At all other settings they determine their respective rows.

For the second type the leading equations for those rows set them to zero. The trace then fixes $X_{jj}$, because the coefficient of row $j$ in row $r$ is zero. At $j$ the $N-2$ remaining equations together with the row $(a_k)_{k\ne j}$ are generically invertible by the same cofactor expansion as before. Thus the determinant at degree $d-1$ is nonzero.

For the first type the degree $d$ vanishes. At degree $d-1$ the constant term must come from the group at $j$, since taking all its positive powers gives dependent rows. After the other rows have been set to zero we need the map
$$(x,X_{jj})\longmapsto \left(H_j(h,j)\beta_j\sum_{k\ne j}\overline{H_j(h,k)}\bar\beta_k x_k+ \frac{X_{jj}}N\right)_{h\ne l_j}$$
on the indicated hyperplane times the diagonal coordinate. The coefficient on unrestricted $x$ is an invertible cofactor matrix with row and column scalings. The preimage of the constant vector under this matrix has coordinates $\bar\beta_j\beta_k v_k$ for some fixed nonzero vector $v$. Since every $a_k$ with $k\ne j$ is nonzero, this preimage lies outside the hyperplane for generic phases. The displayed map is then invertible. This proves nonvanishing for the first type as well. Taking the product over all patterns finishes the proof.
\end{proof}

In contrast to the full support case, the extra diagonal parameter at a zero of $a$ is indispensable in the last calculation. The program \texttt{sites.py} checks the $2$ types of leading systems at small orders, including vectors with one zero and the diagonal obstruction with $2$ zeros.

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\filldraw[glowblue] (0,0.92) circle (0.17);
\filldraw[glowblue] (0.53,0.92) circle (0.17);
\filldraw[glowblue] (1.06,0.92) circle (0.17);
\filldraw[glowblue] (1.59,0.92) circle (0.17);
\filldraw[glowblue] (2.12,0.92) circle (0.17);
\filldraw[glowblue] (2.65,0.92) circle (0.17);
\node[] at (1.325,0.28) {Full support};
\fill[sea] (-0.205,1.54) rectangle (0.205,1.54);
\fill[glowgold] (0.325,1.54) rectangle (0.735,1.54);
\fill[glowgold] (0.855,1.54) rectangle (1.265,1.54);
\fill[glowgold] (1.385,1.54) rectangle (1.795,1.54);
\fill[glowgold] (1.915,1.54) rectangle (2.325,1.54);
\fill[glowgold] (2.445,1.54) rectangle (2.855,1.54);
\filldraw[fill=white,draw=black!48] (4.74,0.92) circle (0.17);
\filldraw[glowblue] (5.27,0.92) circle (0.17);
\filldraw[glowblue] (5.8,0.92) circle (0.17);
\filldraw[glowblue] (6.33,0.92) circle (0.17);
\filldraw[glowblue] (6.86,0.92) circle (0.17);
\filldraw[glowblue] (7.39,0.92) circle (0.17);
\node[] at (6.065,0.28) {One zero};
\fill[sea] (4.535,1.54) rectangle (4.945,2.07);
\fill[glowgold] (5.065,1.54) rectangle (5.475,1.54);
\fill[glowgold] (5.595,1.54) rectangle (6.005,1.54);
\fill[glowgold] (6.125,1.54) rectangle (6.535,1.54);
\fill[glowgold] (6.655,1.54) rectangle (7.065,1.54);
\fill[glowgold] (7.185,1.54) rectangle (7.595,1.54);
\filldraw[fill=white,draw=black!48] (9.48,0.92) circle (0.17);
\filldraw[fill=white,draw=black!48] (10.01,0.92) circle (0.17);
\filldraw[glowblue] (10.54,0.92) circle (0.17);
\filldraw[glowblue] (11.07,0.92) circle (0.17);
\filldraw[glowblue] (11.6,0.92) circle (0.17);
\filldraw[glowblue] (12.13,0.92) circle (0.17);
\node[] at (10.805,0.28) {Two zeros};
\fill[sea] (9.275,1.54) rectangle (9.685,2.07);
\fill[glowgold] (9.805,1.54) rectangle (10.215,1.01);
\fill[glowgold] (10.335,1.54) rectangle (10.745,1.54);
\fill[glowgold] (10.865,1.54) rectangle (11.275,1.54);
\fill[glowgold] (11.395,1.54) rectangle (11.805,1.54);
\fill[glowgold] (11.925,1.54) rectangle (12.335,1.54);
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 18.}} The open sites are zeros of the missing mode. Only the last pattern permits a nonzero diagonal change supported there and having trace zero.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

\section{Bistochastic Hadamard matrices and sensitivity}

Put a minus sign on the last row of the Walsh table of order $4$. Each column now has sum $2$ or $-2$. Changing the signs of the columns with negative sum gives a Hadamard matrix with all row and column sums equal to $2$. We call such a matrix bistochastic, meaning that all row and column sums agree \cite{finite}. In the normalized basis, each vector has the same squared overlap $1/4$ with the constant vector. In contrast, using the original columns puts all the overlap into a single vector. This change matters for measuring the space $\mathcal K$, even though the 2 Hadamard matrices are equivalent.

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue!97] (0.0135,1.6335) rectangle (0.5265,2.1465);
\fill[glowblue!97] (0.5535,1.6335) rectangle (1.0665,2.1465);
\fill[glowblue!97] (1.0935,1.6335) rectangle (1.6065,2.1465);
\fill[glowblue!97] (1.6335,1.6335) rectangle (2.1465,2.1465);
\fill[glowblue!97] (0.0135,1.0935) rectangle (0.5265,1.6065);
\fill[glowgold!97] (0.5535,1.0935) rectangle (1.0665,1.6065);
\fill[glowblue!97] (1.0935,1.0935) rectangle (1.6065,1.6065);
\fill[glowgold!97] (1.6335,1.0935) rectangle (2.1465,1.6065);
\fill[glowblue!97] (0.0135,0.5535) rectangle (0.5265,1.0665);
\fill[glowblue!97] (0.5535,0.5535) rectangle (1.0665,1.0665);
\fill[glowgold!97] (1.0935,0.5535) rectangle (1.6065,1.0665);
\fill[glowgold!97] (1.6335,0.5535) rectangle (2.1465,1.0665);
\fill[glowblue!97] (0.0135,0.0135) rectangle (0.5265,0.5265);
\fill[glowgold!97] (0.5535,0.0135) rectangle (1.0665,0.5265);
\fill[glowgold!97] (1.0935,0.0135) rectangle (1.6065,0.5265);
\fill[glowblue!97] (1.6335,0.0135) rectangle (2.1465,0.5265);
\node[] at (1.08,-0.34) {Walsh};
\fill[sea] (2.7571,0) rectangle (3.2329,2.16);
\draw[black!53] (2.69,0) to (5.13,0);
\fill[glowblue!97] (7.5335,1.6335) rectangle (8.0465,2.1465);
\fill[glowblue!97] (8.0735,1.6335) rectangle (8.5865,2.1465);
\fill[glowblue!97] (8.6135,1.6335) rectangle (9.1265,2.1465);
\fill[glowgold!97] (9.1535,1.6335) rectangle (9.6665,2.1465);
\fill[glowblue!97] (7.5335,1.0935) rectangle (8.0465,1.6065);
\fill[glowgold!97] (8.0735,1.0935) rectangle (8.5865,1.6065);
\fill[glowblue!97] (8.6135,1.0935) rectangle (9.1265,1.6065);
\fill[glowblue!97] (9.1535,1.0935) rectangle (9.6665,1.6065);
\fill[glowblue!97] (7.5335,0.5535) rectangle (8.0465,1.0665);
\fill[glowblue!97] (8.0735,0.5535) rectangle (8.5865,1.0665);
\fill[glowgold!97] (8.6135,0.5535) rectangle (9.1265,1.0665);
\fill[glowblue!97] (9.1535,0.5535) rectangle (9.6665,1.0665);
\fill[glowgold!97] (7.5335,0.0135) rectangle (8.0465,0.5265);
\fill[glowblue!97] (8.0735,0.0135) rectangle (8.5865,0.5265);
\fill[glowblue!97] (8.6135,0.0135) rectangle (9.1265,0.5265);
\fill[glowblue!97] (9.1535,0.0135) rectangle (9.6665,0.5265);
\node[] at (8.6,-0.34) {Bistochastic};
\fill[sea] (10.2771,0) rectangle (10.7529,0.54);
\fill[sea] (10.8871,0) rectangle (11.3629,0.54);
\fill[sea] (11.4971,0) rectangle (11.9729,0.54);
\fill[sea] (12.1071,0) rectangle (12.5829,0.54);
\draw[black!53] (10.21,0) to (12.65,0);
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 19.}} Two equivalent sign tables of order $4$. Next to each are the squared overlaps of its normalized columns with the density mode. One unit of total overlap is distributed differently.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

We study the gain per setting when repetitions with prescribed frequencies are allowed. A flat setting has reading vectors $q_1,\ldots,q_N$ forming the columns of a normalized Hadamard matrix $Q$, so the measured vector is $\mathcal D_{Q^*}(M)$. We keep the spin constraint $M=\Pi M\Pi$, where $e=\mathbf1/\sqrt N$ and $\Pi=I-ee^t$. Denote by $\mathcal V_{\mathbb C}$ the real space of such self-adjoint matrices and by $\mathcal V_{\mathbb R}$ its real symmetric part.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{definition}
For a probability distribution $\mu$ of flat settings and $\mathbb F=\mathbb R,\mathbb C$ put
$$g_{\mathbb F}(\mu)^2=\min_{M\in\mathcal V_{\mathbb F},\ \|M\|_F=1}E_\mu\|\mathcal D_{Q^*}(M)\|_2^2,\qquad G_{\mathbb F}=\max_\mu g_{\mathbb F}(\mu)^2$$
so $G_{\mathbb F}$ denotes the optimal squared gain. Both problems allow complex measuring vectors.
\end{definition}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

For a list of $L$ equally weighted settings this amounts to dividing the squared norm of the stacked readings by $L$. Rational probabilities are realized by repeating settings. The objective concerns sensitivity at fixed total weight, leaving the number of distinct settings free. The maximum exists and finite support suffices. Indeed the averaged normal operator belongs to the convex hull of a compact set of real symmetric operators on a space of dimension $d\le(N-1)^2$. In a finite convex combination with more than $1+d(d+1)/2$ terms, an affine dependence lets us decrease one weight to zero while keeping all weights $\ge0$ and the average fixed. The resulting bounded length makes the hull compact, and every probability average is a limit of finite ones. The least eigenvalue is continuous.

For unrestricted bases on $\mathbb C^N$, Roy and Scott \cite{RS} obtain optimal state measurements from weighted complex projective $2$-designs formed by unions of orthonormal bases.

With the above convention on the weights their second moment identity reads
$$E_\mu\|\mathcal D_{Q^*}(M)\|_2^2=\frac{\|M\|_F^2+(Tr\,M)^2}{N+1}$$
for every self-adjoint $M$. Thus all traceless unit directions give the same mean squared signal $1/(N+1)$. With flat bases a traceless diagonal gives no signal at all. Compressing such a diagonal to the spin space gives a matrix in $\mathcal K$. How much of it can we see?

To compute the gain, multiply each $q_j$ by a phase with $e^*q_j=\sqrt{r_j}\ge0$. If this overlap vanishes keep the original column. Write
$$q_j=\sqrt{r_j}e+a_j+i b_j,\qquad w_j=\|a_j\|^2,\qquad y_j=\|b_j\|^2$$
where $a_j,b_j$ are real and orthogonal to $e$. Thus $\sum_j r_j=1$ and $r_j+w_j+y_j=1$. Define the averages
$$A=E_\mu\sum_j r_j w_j,\qquad C=E_\mu\sum_j w_j y_j,\qquad T=E_\mu\sum_j(1-r_j)^2$$
using any fixed phase choices as above. The real and imaginary parts affect the 2 measurement problems differently.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}[Traces of the averaged reconstruction]\label{regtrace}
Decompose $\mathcal V_{\mathbb C}$ orthogonally into $\mathbb R\Pi$, $\mathcal K$, the zero-diagonal part of $\mathcal V_{\mathbb R}$ and the imaginary skew-symmetric part. For $N\ge4$ the averaged normal operator has total trace $T$. Its compressed traces on $\mathbb R\Pi$, $\mathcal K$ and the imaginary part are respectively
$$\frac{T}{N-1},\qquad \frac{4A}{N-2},\qquad 2E_\mu\sum_j\left(w_j y_j-(a_j^t b_j)^2\right)$$
and the trace on the remaining part follows by subtraction. Uniformly permuting the sites in each setting preserves these traces and makes the operator scalar on each of the $4$ spaces.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
A reading is the scalar product with $X_j=\Pi q_j q_j^*\Pi$. Its contribution to the trace on a subspace is the squared norm of the projection of $X_j$ there. We have $\|X_j\|_F^2=(1-r_j)^2$ and $Tr\,X_j=1-r_j$. The imaginary part is $i(b_ja_j^t-a_jb_j^t)$, giving the last formula. For $v$ real of sum zero, use $M_v=\Pi\operatorname{Diag}(v)\Pi$. Flatness of $q_j$ gives
$$q_j^*M_v q_j=-2\sqrt{r_j/N}\,a_j^t v,\qquad \|M_v\|_F^2=(1-2/N)\|v\|^2$$
by expanding the projections. Summing over an orthonormal basis of $e^\perp$ in $\mathbb R^N$ and accounting for this norm gives the middle formula.

Here is a direct argument for the permutation assertion, as in the quotient calculation of \cite{HM1}. Conjugating by a permutation preserves each summand. The averaged operator commutes with every permutation, and takes $\Pi$ to a multiple of $\Pi$ since all diagonal entries and all off-diagonal entries of its image must be constant. On $M_v$ the output at $i,j$ with $i\ne j$ depends linearly on $v_i,v_j$, by averaging over permutations fixing $i,j$ and using $\sum v_i=0$. Self-adjointness of the output gives the form
$$\alpha(v_i+v_j)+i\beta(v_i-v_j)$$
with real coefficients independent of $i,j$. Its imaginary row sums force $\beta=0$. The diagonal is determined by the row sums, so the action on $\mathcal K$ is scalar.

The averaged operator is self-adjoint for the real Hilbert-Schmidt product. It preserves the remaining orthogonal complement, consisting of the spin matrices with zero diagonal. For these inputs the output at $i,j$ depends only on $M_{ij},M_{ji}$. Indeed after averaging over permutations fixing $i,j$ all sums involving one of the 2 indices are determined by these entries, and the sum over the other indices is determined by the total sum. Interchanging $i,j$ now shows that the real and imaginary parts are multiplied separately by constants, as claimed.
\end{proof}

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|}\hline
\textcolor{glowblue}{Components} & \textcolor{glowblue}{Scalar} & \textcolor{glowblue}{Invisible to quotients} & \textcolor{glowblue}{Real pairs} & \textcolor{glowblue}{Imaginary pairs}\\
\hline
$4$ & $1$ & $3$ & $2$ & $3$\\
\hline
$5$ & $1$ & $4$ & $5$ & $6$\\
\hline
$6$ & $1$ & $5$ & $9$ & $10$\\
\hline
$8$ & $1$ & $7$ & $20$ & $21$\\
\hline
$16$ & $1$ & $15$ & $104$ & $105$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 8.}} Dimensions of the $4$ orthogonal parts. The last $2$ columns use zero diagonal and zero row sums.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

Averaging over all site permutations cannot lower the least gain, since every permuted design has the same least gain. The 4 dimensions are $1,N-1,N(N-3)/2,(N-1)(N-2)/2$ respectively. Dividing the middle and last traces of Lemma~\ref{regtrace} by the corresponding dimensions yields
$$g_{\mathbb R}(\mu)^2\le\frac{4A}{(N-1)(N-2)},\qquad g_{\mathbb C}(\mu)^2\le\frac{4\min(A,C)}{(N-1)(N-2)}$$
before or after permutation averaging. Since $A\le E_\mu\sum_j r_j(1-r_j)\le1-1/N$, the directions in $\mathcal K$ alone force a bound of order $N^{-2}$. The first estimate singles out a familiar class of real Hadamard matrices.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Bistochastic Hadamard matrices]\label{regreal}
Let $N\ge5$ and put $B_N=4/[N(N-2)]$. Then $G_{\mathbb R}\le B_N$, with equality if and only if a real Hadamard matrix of order $N$ exists with all row and column sums equal to $\sqrt N$. In this case the uniform site permutations of its normalized basis attain equality. In any optimal design attaining $B_N$ almost every basis is real and bistochastic after changing column phases.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
Since $w_j=1-r_j-y_j$ we have the exact identity
$$1-\frac1N-A=E_\mu\sum_j\left[(r_j-1/N)^2+r_j y_j\right]$$
which proves the upper bound. Equality forces $r_j=1/N$ and $y_j=0$ for all columns almost surely. With the chosen phases the matrix $Q$ is real and $Q^te=e$, hence also $Qe=e$. This gives both sum conditions for $\sqrt N Q$.

Conversely, for a bistochastic real table the trace computation gives $T=(N-1)^2/N$ and $A=1-1/N$. After permutation averaging the eigenvalues on $\mathbb R\Pi$ and $\mathcal K$ are $(N-1)/N$ and $B_N$. The former is at least $B_N$. To see the same lower bound on the real zero-diagonal part it suffices to check
$$T\frac{N-2}{N-1}\ge B_N\left(\frac{N(N-1)}2-1\right)$$
since the left side is the total trace away from the scalar direction and there is no imaginary contribution. This reduces to $(N-2)(N-1)\ge2(N+1)$, true for $N\ge5$.
\end{proof}

The lower restriction on $N$ in the converse matters. At $N=4$ the bistochastic table above has maximal trace on $\mathcal K$, leaving zero trace on the real zero-diagonal part. This persists after permutations. In higher order we can quantify what near equality forces on the entries.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[Stability of the real bound]
Suppose $N\ge5$ and $g_{\mathbb R}(\mu)^2\ge(1-\varepsilon)B_N$, with $0\le\varepsilon\le1$. With column phases chosen as above, put $H=\sqrt N Q$. Then
$$E_\mu\min_{S\in\{-1,1\}^{N\times N}}\frac{\|H-S\|_F^2}{N^2} \le 8(N-1)\varepsilon$$
and the distance from $\sqrt N$ to the set $\{-N,-N+2,\ldots,N\}$ is at most $N\sqrt\varepsilon+4N(N-1)\varepsilon$.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
The deficit in the identity of Theorem~\ref{regreal} is at most $(1-1/N)\varepsilon$. For $r_j\ge1/(2N)$ we have $y_j\le2Nr_j y_j$, and otherwise $y_j\le1\le4N^2(r_j-1/N)^2$. Thus $E_\mu\sum_j y_j\le4N(N-1)\varepsilon$. Choose the sign of each real part, either sign at zero. For an entry $z$ of modulus one the squared distance to this sign is $2(1-|\operatorname{Re}z|)\le2|\operatorname{Im}z|^2$, proving the first assertion.

In column $j$ the sum of the signs differs from $N\sqrt{r_j}$ by at most $Ny_j$, by the same entry estimate on real parts. Also
$$|N\sqrt{r_j}-\sqrt N|\le N\sqrt N|r_j-1/N|$$
by rationalizing. Average the 2 errors over columns and designs and apply Cauchy-Schwarz to the second one. Every sign sum belongs to the stated set, giving the bound.
\end{proof}

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!24] (0,0.32) to (0,2.08);
\filldraw[glowgold] (0,0.582) circle (0.12);
\filldraw[glowgold] (0,1.582) circle (0.12);
\draw[glowblue,thick] (-0.4,1.2) to (0.4,1.2);
\node[] at (0,-0.1) {$5$};
\draw[black!24] (2.35,0.32) to (2.35,2.08);
\filldraw[glowgold] (2.35,0.9753) circle (0.12);
\filldraw[glowgold] (2.35,1.9753) circle (0.12);
\draw[glowblue,thick] (1.95,1.2) to (2.75,1.2);
\node[] at (2.35,-0.1) {$6$};
\draw[black!24] (4.7,0.32) to (4.7,2.08);
\filldraw[glowgold] (4.7,0.7858) circle (0.12);
\filldraw[glowgold] (4.7,1.7858) circle (0.12);
\draw[glowblue,thick] (4.3,1.2) to (5.1,1.2);
\node[] at (4.7,-0.1) {$8$};
\draw[black!24] (7.05,0.32) to (7.05,2.08);
\filldraw[glowgold] (7.05,1.2) circle (0.12);
\draw[glowblue,thick] (6.65,1.2) to (7.45,1.2);
\node[] at (7.05,-0.1) {$9$};
\draw[black!24] (9.4,0.32) to (9.4,2.08);
\filldraw[glowgold] (9.4,0.4679) circle (0.12);
\filldraw[glowgold] (9.4,1.4679) circle (0.12);
\draw[glowblue,thick] (9,1.2) to (9.8,1.2);
\node[] at (9.4,-0.1) {$12$};
\draw[black!24] (11.75,0.32) to (11.75,2.08);
\filldraw[glowgold] (11.75,1.2) circle (0.12);
\draw[glowblue,thick] (11.35,1.2) to (12.15,1.2);
\node[] at (11.75,-0.1) {$16$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 20.}} Permitted row sums (gold) within $1.7$ of $\sqrt N$ (blue), with $N$ given below. A square order removes this particular obstruction but does not ensure the existence of a real table.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

For complex spin covariances a real bistochastic table misses the entire imaginary part. Moving away from the real table restores this part at a cost on $\mathcal K$. We estimate the cost by allocating the squared overlaps $r_j$ among the columns of one basis.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}\label{regbound}
Let $N\ge9$ and $\lambda=4/[(N-4)(N-3)]$. For $r_j,w_j,y_j\ge0$ with $r_j+w_j+y_j=1$ and $\sum_j r_j=1$ we have
$$\sum_j w_j(r_j+\lambda y_j)\le 1-\frac1{N-4}+\lambda$$
with equality precisely when the positive $r_j$ are all $1/k$ for $k=N-4$ or $k=N-3$, with $y_j=0$ at these indices and $y_j=1/2$ at the remaining indices.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
At fixed $r$ maximize $(1-r-y)(r+\lambda y)$ over $0\le y\le1-r$. The maximum is
$$f(r)=r(1-r)+\frac{[\lambda-(1+\lambda)r]_+^2}{4\lambda}$$
where $[x]_+=\max(x,0)$. The maximizing $y$ is $[\lambda-(1+\lambda)r]_+/(2\lambda)$. The function is continuously differentiable. Its second derivative equals $(1-\lambda)^2/(2\lambda)>2$ on $0<r<\lambda/(1+\lambda)$ and $-2$ above that interval, since $0<\lambda\le2/15$.

At a maximum of $\sum_j f(r_j)$ no coordinate lies in the first open interval. Indeed if one did, transfer a small signed amount between this coordinate and another positive coordinate. The resulting sum is strictly convex near zero, since the first curvature exceeds $2$ and the second is at least $-2$ on both sides of the possible junction. This contradicts maximality. On the remaining positive interval strict concavity gives equal positive coordinates $1/k$. Their contribution together with the $N-k$ zero coordinates is
$$1-\frac1k+\lambda\frac{N-k}{4}$$
and the increment at $k$ is $1/[k(k+1)]-\lambda/4$. Hence precisely the 2 indicated integers maximize the expression. Both are feasible since $1/(N-3)\ge\lambda/(1+\lambda)$. The formula for $y$ proves the equality statement.
\end{proof}

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Cost of the imaginary directions]\label{reggap}
For $N\ge9$ the relative deficit satisfies
$$1-\frac{G_{\mathbb C}}{B_N}> \frac{4(N-4)}{(N-1)[(N-4)(N-3)+4]}$$
and for $N=4^m$ with $m\ge2$ we have
$$1-\frac{G_{\mathbb C}}{B_N}\le\frac{16}{N^2+16}$$
by mixing permutation orbits of $2$ explicit Hadamard matrices. Thus the loss relative to the real optimum has order $N^{-2}$ along these powers of $4$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
Average Lemma~\ref{regbound} and use
$$\min(A,C)\le\frac{A+\lambda C}{1+\lambda} \le 1-\frac{1}{(N-4)(1+\lambda)}$$
in the bound on $g_{\mathbb C}(\mu)^2$. Dividing by $B_N$ and subtracting from one gives the first estimate with a weak inequality. Equality would require $A=C$ and equality in the lemma almost surely. For $k=N-4$ the one-setting values of $A,C$ are $1-1/k,1$ and for $k=N-3$ they are $1-1/k,3/4$. Thus both types would have positive probability. Each positive-overlap column in the lemma would be real after a phase change, with sign sum $N/\sqrt k$ in the unnormalized matrix. Its integrality forces $k$ to be a perfect square, impossible for $2$ consecutive positive integers. Since the optimum is attained, the inequality is strict.

Now use $2m$ binary coordinates, grouped in pairs. Multiply the rows of the normalized Walsh table by
$$d(x)=(-1)^{x_1x_2+\ldots+x_{2m-1}x_{2m}}$$
where the exponent sums the products within the pairs. The sum of $(-1)^{uv+au+bv}$ over $u,v\in\mathbb F_2$ equals $2(-1)^{ab}$. Multiplying over pairs gives column sums $\pm1$, so column signs make this a normalized bistochastic real matrix. Its values are $A_0=1-1/N$ and $C_0=0$.

For the other matrix omit the final pair from the exponent of $d$. The last $2$ binary sums vanish unless both final character indices are zero. Hence $N/4$ columns have $r_j=4/N$ and the others have $r_j=0$. Keep the former and group the latter into disjoint pairs. Replace each pair of real columns $u,v$ by
$$\frac{u+i v}{\sqrt2},\qquad \frac{u-i v}{\sqrt2}$$
which are flat and orthonormal, still perpendicular to $e$. Each contributes $1/4$ to $C$ and zero to $A$. Thus $A_1=1-4/N$ and $C_1=3N/16$. The imaginary trace is exactly $2C_1$ by orthogonality of the paired columns.

Average the site permutations of each table. Give the second orbit weight $A_0/(C_1+A_0-A_1)$ and the first the remaining weight. This gives
$$A=C=\frac{A_0}{1+16/N^2},\qquad \rho=\frac{4A}{(N-1)(N-2)}=\frac{B_N}{1+16/N^2}$$
where $\rho$ is the eigenvalue on both $\mathcal K$ and the imaginary part. Since $T\ge(N-1)^2/N$, the scalar eigenvalue exceeds $\rho$. For the remaining real space use
$$T\frac{N-2}{N-1}\ge\frac{(N-1)(N-2)}N\ge4 \ge \rho[(N-1)^2-1]$$
where the last inequality uses $\rho\le B_N$. Thus the trace off the scalar direction suffices for the remaining eigenvalue to be at least $\rho$. This proves the claimed bound.
\end{proof}

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|}\hline
\textcolor{glowblue}{$N$} & \textcolor{glowblue}{Lower estimate} & \textcolor{glowblue}{Upper estimate}\\
\hline
$16$ & $5.1200$ & $15.0588$\\
\hline
$64$ & $4.2587$ & $15.9377$\\
\hline
$256$ & $4.0630$ & $15.9961$\\
\hline
$1024$ & $4.0157$ & $15.9998$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 9.}} Bounds for $N^2(1-G_{\mathbb C}/B_N)$, rounded to $4$ decimals. The factor $N^2$ makes the residual cost of phase information visible.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

The preceding designs allow arbitrary choices of the flat table. Suppose instead that every setting is accompanied by all independent changes of sign at the sites with equal weights. One can implement these signs by acting on the incoming amplitudes. We can solve this constrained problem exactly when a real Hadamard matrix is available.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Averaging the site signs]\label{regsign}
For $N\ge4$, among probability laws invariant under site sign changes we have
$$g_{\mathbb C}(\mu)^2\le\frac4{N(N+2)}$$
with equality attainable if a real Hadamard matrix of order $N$ exists. After also averaging site permutations, the exact gain is
$$g_{\mathbb C}(\mu)^2=\min\left(\frac{2(1+c)}{N^2},\frac{1-c}N\right),\qquad c=\frac{N E_\mu R(H)-1}{N-1}$$
where $H=\sqrt N Q$ and $R(H)=N^{-3}\sum_j|\sum_x H_{xj}^2|^2$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
Write $M=S+iD$ with $S$ real symmetric and $D$ real skew-symmetric, and let $S_0$ be $S$ with the diagonal erased. With independent uniform site signs $\varepsilon_x$ the reading at column $j$ is
$$\frac{Tr\,M}{N}+\frac2N\sum_{x<y}\varepsilon_x\varepsilon_y \operatorname{Re}(\bar H_{xj}H_{yj}M_{xy})$$
so distinct unordered pairs contribute orthogonally. In the square use $2(\operatorname{Re}z)^2=|z|^2+\operatorname{Re}(z^2)$. Under permutations the mean of $\bar H_{xj}^2H_{yj}^2$ for $x\ne y$ is $(|\sum_u H_{uj}^2|^2-N)/[N(N-1)]$. Summing over columns gives
$$E_\mu\|\mathcal D_{Q^*}(M)\|_2^2= \frac{(Tr\,M)^2+(1+c)\|S_0\|_F^2+(1-c)\|D\|_F^2}{N}$$
after the 2 averages. On $\mathcal K$ the off-diagonal fraction of the squared norm is $2/N$ by the diagonal and norm formulas for $M_v$. It is one on the real zero-diagonal space, and the scalar direction already contributes $(N-1)/N$ from the trace term. These spaces remain orthogonal for the displayed form since the diagonals of $M_v$ have sum zero. This proves the gain formula.

The 2 entries in the minimum balance at $c_*=(N-2)/(N+2)$, giving the bound even before averaging permutations. For a real table $R(H)=1$. Multiplying the rows independently by uniform fourth roots of unity gives $E R(H)=1/N$ since the squares of the phases have mean zero. Mix these choices with weights $c_*$ and $1-c_*$, respectively, including the independent signs and site permutations. This attains the bound.
\end{proof}

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (8.4,0);
\node[anchor=east] at (-0.025,0) {$0$};
\draw[black!17] (0,0.5125) to (8.4,0.5125);
\node[anchor=east] at (-0.025,0.5125) {$2$};
\draw[black!17] (0,1.025) to (8.4,1.025);
\node[anchor=east] at (-0.025,1.025) {$4$};
\draw[black!17] (0,1.5375) to (8.4,1.5375);
\node[anchor=east] at (-0.025,1.5375) {$6$};
\draw[black!17] (0,2.05) to (8.4,2.05);
\node[anchor=east] at (-0.025,2.05) {$8$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$0$};
\draw[black!55] (5.04,0) to (5.04,-0.065);
\node[anchor=north] at (5.04,-0.07) {$3/5$};
\draw[black!55] (8.4,0) to (8.4,-0.065);
\node[anchor=north] at (8.4,-0.07) {$1$};
\draw[black!55] (0,0) to (8.4,0);
\draw[black!55] (0,0) to (0,2.05);
\node[anchor=west] at (8.42,0) {$c$};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,0.5125) (8.4,1.025)};
\draw[glowgold,line width=1.1pt] plot coordinates {(0,2.05) (8.4,0)};
\draw[glowblue,line width=1.1pt] (9.45,1.68) to (10.01,1.68);
\node[anchor=west] at (10.09,1.68) {$2(1+c)$};
\draw[glowgold,line width=1.1pt] (9.45,1.14) to (10.01,1.14);
\node[anchor=west] at (10.09,1.14) {$8(1-c)$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 21.}} Site sign averaging at $N=8$. The lower of the $2$ lines gives the squared gain multiplied by $64$. Its peak is at $c=3/5$.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[Using one Hadamard matrix]
Keep the site sign invariance and allow arbitrary site phases and permutations of the rows of one prescribed Hadamard matrix $H$. Put
$$R_*=\max_{u\in\mathbb T^N}\frac1{N^3}\sum_j\left|\sum_x u_x H_{xj}^2\right|^2$$
so $R_*$ uses only the entrywise square of the table. The optimum is given by Theorem~\ref{regsign} at $c=\min(c_*,(NR_*-1)/(N-1))$. For $H=F_G$ one has $R_*=\#G[2]/N$, where $G[2]=\{x\in G:2x=0\}$.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
All $u$ occur by taking square roots as site phases. Thus the largest possible $c$ is $(NR_*-1)/(N-1)$. The uniform fourth roots give $c=0$ for every table. Mixtures realize every intermediate value and the optimum follows. In $F_G$ the squared columns are the characters indexed by $2j$, with constant multiplicity $\#G[2]$ by the cyclic decomposition of $G$. Parseval bounds the sum by $N^2\#G[2]$ and the choice $u_x=1$ gives equality.
\end{proof}

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{Character table} & \textcolor{glowblue}{$\#G[2]$} & \textcolor{glowblue}{$R_*$} & \textcolor{glowblue}{Chosen $c$}\\
\hline
$\mathbb Z_8$ & $2$ & $1/4$ & $1/7$\\
\hline
$\mathbb Z_4\times\mathbb Z_2$ & $4$ & $1/2$ & $3/7$\\
\hline
$\mathbb Z_2^3$ & $8$ & $1$ & $3/5$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 10.}} Three tables of order $8$. Only the last can attain the crossing of the $2$ sensitivity bounds using site signs, permutations and phases.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

For the Tao matrix the squared columns form a Hadamard matrix, giving $R_*=1/N$ as in odd Fourier order. At the opposite extreme $R_*=1$ means that after multiplying rows by phases each column has constant square, which is precisely equivalence to a real Hadamard matrix. This parameter also measures proximity to sign matrices. Write
$$\delta^2=\min_{r,s\in\mathbb T^N}\frac1{N^2} \sum_{xj}\operatorname{dist}(r_x H_{xj}s_j,\{1,-1\})^2$$
without requiring the nearest signs to form a Hadamard matrix. Then
$$\frac{1-R_*}{4}\le\delta^2\le1-R_*$$
by the following calculation. For fixed $u$ write $m_j=N^{-1}\sum_x u_x H_{xj}^2$. Approximating this squared column by a constant phase costs $2(1-|m_j|)$ in mean square, between $1-|m_j|^2$ and $2(1-|m_j|^2)$. Average over columns and minimize over $u$. The bounds now follow since $|z^2-1|^2$ is $2(1+|\operatorname{Re}z|)$ times the squared distance to the signs on the circle. In particular reaching $c_*$ requires $\delta^2\le 4(N-1)/[N(N+2)]$.

For Walsh matrices the optimal averaged form of Theorem~\ref{regsign} can be achieved by a short weighted list. The individual frequencies of this list need not be invariant under all site signs.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[A finite Walsh design]\label{regwalsh}
Let $N=2^m\ge4$. At most $2N-1$ flat settings, with fourth roots of unity as site phases on a common Walsh table, realize the quadratic form of Theorem~\ref{regsign} at $c=c_*$. Thus their least squared gain per setting with the indicated weights is $4/[N(N+2)]$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
Index sites by $x\in\mathbb F_N$ and use the Walsh characters $\chi_j(x)=(-1)^{tr(jx)}$, with the field trace to $\mathbb F_2$. For columns $q_j(x)=f(x)\chi_j(x)/\sqrt N$, Parseval gives
$$\sum_j|q_j^*M q_j|^2=\frac1N\sum_s\left|\sum_x\bar f(x)f(x+s) M_{x,x+s}\right|^2$$
with the trace term at $s=0$. First take $f(x)=(-1)^{tr(a x^3)}$ for uniform $a\in\mathbb F_N$. At any $s\ne0$ the values $(x+s)^3+x^3$ agree at $x,y$ exactly when $s(x+y)(x+y+s)=0$. Thus averaging over $a$ adds the entries in each unordered pair before taking the squared modulus. The contribution away from $s=0$ is $2\|S_0\|_F^2/N$ in the notation of Theorem~\ref{regsign}.

For the other family take a binary basis $e_1,\ldots,e_m$ of the field and the symmetric binary matrix $B_{kl}=tr(b e_k e_l)$ for uniform $b\in\mathbb F_N$. In binary coordinates put
$$p_b(x)=\sum_k B_{kk}x_k+2\sum_{k<l} B_{kl}x_k x_l,\qquad f(x)=i^{p_b(x)}$$
where the exponent is read modulo $4$. Expanding binary addition gives $\bar f(x)f(x+s)=i^{p_b(s)}(-1)^{tr(bsx)}$. Indeed a changed diagonal bit contributes the correction $-2B_{kk}x_ks_k$ and the cross terms only need binary arithmetic inside the factor $2$. As $b$ varies and $s\ne0$ stays fixed, all characters occur. This gives $(\|S_0\|_F^2+\|D\|_F^2)/N$ away from $s=0$. Give the first family total weight $c_*$ and the second $1-c_*$. They share the unmodified Walsh basis, proving the count.
\end{proof}

At $N=16$ this list gives squared gain $1/72$. The 2 permutation orbits of Theorem~\ref{reggap} give $2/119$, closer to the real optimum $1/56$. The program \texttt{regular.py} checks the permutation traces and the Walsh designs by evaluating the normal operators on small matrices.

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|c|}\hline
\textcolor{glowblue}{Order} & \textcolor{glowblue}{$4$} & \textcolor{glowblue}{$8$} & \textcolor{glowblue}{$16$} & \textcolor{glowblue}{$32$} & \textcolor{glowblue}{$64$}\\
\hline
Upper count $2N-1$ & $7$ & $15$ & $31$ & $63$ & $127$\\
\hline
Weight on binary phases & $1/3$ & $3/5$ & $7/9$ & $15/17$ & $31/33$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 11.}} The $2$ Walsh families share the unmodified setting. The first uses only signs. The second permits the $4$ fourth roots of unity.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

\section{The spectrum on a Fourier support}

Imagine exciting only a specified set of plane waves. The reference measures the separate powers in these waves. Two occupied waves of frequencies $j$ and $j+s$ also produce a beat at $s$ in the intensity on the sites. If several pairs have the same separation, their beat amplitudes add before we can recover any of them. The phases of the mixer are our means of changing the coefficients of this sum.

Fix a nonempty support $D\subset\widehat G$ of size $d$. With $I_D$ the coordinate projection and $\Pi_D=FI_DF^*$, put
$$\mathcal E_D=\{M=M^*:M=\Pi_D M\Pi_D\},\qquad \mathcal T_D(M)=\Pi_D\mathcal T(M)\Pi_D\quad(M\in\mathcal E_D)$$
Equivalently, $S=F^*MF$ vanishes outside $D\times D$. We use the reference $F^*$ and $L$ mixers with masks $z_r$, so $K=L+1$. The entries of $S$ on the shifted diagonal $s$ are indexed by
$$J_s=D\cap(D-s),\qquad W_s(r,j)=z_r(j)\overline{z_r(j+s)},\quad j\in J_s$$
We assign rank zero to an empty block. Write $\mathbf1_d$ for the column of $d$ ones.

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\filldraw[fill=white,draw=black!25] (0,0) circle (0.98);
\filldraw[glowblue] (0,0.98) circle (0.125);
\filldraw[glowblue] (0.693,0.693) circle (0.125);
\filldraw[black!15] (0.98,0) circle (0.125);
\filldraw[glowblue] (0.693,-0.693) circle (0.125);
\filldraw[glowblue] (0,-0.98) circle (0.125);
\filldraw[black!15] (-0.693,-0.693) circle (0.125);
\filldraw[black!15] (-0.98,-0) circle (0.125);
\filldraw[black!15] (-0.693,0.693) circle (0.125);
\node[] at (0,-1.38) {$s=0$};
\filldraw[fill=white,draw=black!25] (3.55,0) circle (0.98);
\filldraw[glowblue] (3.55,0.98) circle (0.125);
\filldraw[glowgold] (4.243,0.693) circle (0.125);
\filldraw[black!15] (4.53,0) circle (0.125);
\filldraw[glowblue] (4.243,-0.693) circle (0.125);
\filldraw[glowgold] (3.55,-0.98) circle (0.125);
\filldraw[black!15] (2.857,-0.693) circle (0.125);
\filldraw[black!15] (2.57,-0) circle (0.125);
\filldraw[black!15] (2.857,0.693) circle (0.125);
\node[] at (3.55,-1.38) {$s=1$};
\filldraw[fill=white,draw=black!25] (7.1,0) circle (0.98);
\filldraw[glowgold] (7.1,0.98) circle (0.125);
\filldraw[glowblue] (7.793,0.693) circle (0.125);
\filldraw[black!15] (8.08,0) circle (0.125);
\filldraw[glowgold] (7.793,-0.693) circle (0.125);
\filldraw[glowgold] (7.1,-0.98) circle (0.125);
\filldraw[black!15] (6.407,-0.693) circle (0.125);
\filldraw[black!15] (6.12,-0) circle (0.125);
\filldraw[black!15] (6.407,0.693) circle (0.125);
\node[] at (7.1,-1.38) {$s=2$};
\filldraw[fill=white,draw=black!25] (10.65,0) circle (0.98);
\filldraw[glowblue] (10.65,0.98) circle (0.125);
\filldraw[glowblue] (11.343,0.693) circle (0.125);
\filldraw[black!15] (11.63,0) circle (0.125);
\filldraw[glowgold] (11.343,-0.693) circle (0.125);
\filldraw[glowgold] (10.65,-0.98) circle (0.125);
\filldraw[black!15] (9.957,-0.693) circle (0.125);
\filldraw[black!15] (9.67,-0) circle (0.125);
\filldraw[black!15] (9.957,0.693) circle (0.125);
\node[] at (10.65,-1.38) {$s=3$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 22.}} Four occupied frequencies in $\mathbb Z_8$, numbered clockwise from the top. Blue marks the possible starting frequencies of a beat at $s$, gold the remaining occupied frequencies.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Fourier blocks]\label{blockspectrum}
On complexifying $\mathcal E_D$ the normal operator has the orthogonal decomposition
$$K\mathcal T_D\simeq\left(I_d+\frac LN\mathbf1_d\mathbf1_d^*\right)\ \oplus\ \bigoplus_{s\ne0}\frac1N W_s^*W_s$$
Every multiplicity is also the real multiplicity on self-adjoint matrices. If $L\ge1$, the largest eigenvalue of $\mathcal T_D$ is simple and equals
$$\frac{1+Ld/N}{L+1}$$
with eigenvector $\Pi_D$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
The reference supplies $\operatorname{diag}S$. On the other readings $y_r=\mathcal D_{U_{z_r}}(M)$ we use the unitary transform with entries $\chi_s(x)/\sqrt N$. By character orthogonality
$$\begin{aligned}
\frac1{\sqrt N}\sum_{x\in G}\chi_s(x)y_r(x)
&=\frac{1}{N\sqrt N}\sum_{j,k\in D}z_r(j)\overline{z_r(k)}S_{jk}\sum_{x\in G}\chi_{s+j-k}(x)\\
&=\frac1{\sqrt N}\sum_{j\in J_s} W_s(r,j)S_{j,j+s}
\end{aligned}$$
For $s=0$ each mixer gives $Tr\,S/\sqrt N$. Together with the reference the squared norm on the diagonal is
$$\|\operatorname{diag}S\|_2^2+\frac LN|Tr\,S|^2$$
All other shifts involve disjoint matrix units. Theorem~\ref{transfer} now gives the decomposition.

Every complex matrix on $D$ splits uniquely as $H+iB$ with $H,B$ self-adjoint. The normal operator preserves the self-adjoint part and has real eigenvalues. Each complex eigenspace therefore splits in the same way, proving the multiplicity assertion even when $2s=0$. Each nonzero shift contributes eigenvalues of $K\mathcal T_D$ bounded by the block trace $L|J_s|/N\le Ld/N$. The first block has eigenvalue $1+Ld/N$ on $\mathbf1_d$ and acts as the identity on the orthogonal complement. In physical coordinates the first eigenvector gives $\Pi_D$.
\end{proof}

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|}\hline
\textcolor{glowblue}{Input sector} & \textcolor{glowblue}{Dimension} & \textcolor{glowblue}{Eigenvalues of $K\mathcal T_D$}\\
\hline
Total power & $1$ & $1+Ld/N$\\
\hline
Power differences & $d-1$ & $1$\\
\hline
Beat at $s$ & $|J_s|$ & $\sigma_j(W_s)^2/N$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 12.}} Contributions from the reference and the $L$ mixers. The singular value list on each nonzero shift is padded to the column count by zeros.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}\label{lem:rank}
With the reference, the real dimension of the self-adjoint kernel on $\mathcal E_D$ is
$$\sum_{s\ne0}\big(|J_s|-\operatorname{rank}_{\mathbb C}W_s\big)$$
Recovery on positive semidefinite matrices holds if and only if this sum vanishes.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
The diagonal block is invertible, so the nullities in Theorem~\ref{blockspectrum} give the sum. A nonzero self-adjoint kernel matrix $H$ gives $2$ positive covariances $\Pi_D\pm tH$ for $0<t<1/\|H\|_{\mathrm{op}}$. The converse follows by taking differences.
\end{proof}

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Optimal number of settings]\label{A}
For $D=\widehat G-\{0\}$ the minimum number of $N$-output unitary intensity settings for arbitrary spin covariances is $K_{\min}=N-1$. A reference and $N-2$ powers of one Fourier-diagonal unitary attain it. More generally, for a nonempty Fourier support $D$ the minimum number of Fourier-diagonal settings in addition to the reference is
$$L(D)=\max_{s\ne0}|D\cap(D-s)|$$
No flatness is imposed in this statement.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
Lemma~\ref{lem:rank} forces $L\ge L(D)$. For sufficiency we use the powers of $2$ as in the cyclic measurements of Gonz\'alez Avella, Czartowski, Goyeneche and \.Zyczkowski \cite{GA}. The point is to make the ordered differences of distinct exponents all different. Label $\widehat G$ bijectively by $\ell(j)\in\{0,\ldots,N-1\}$ and take
$$u_j=\exp(2\pi i\,2^{\ell(j)}/2^{N+1}),\qquad z_{r,j}=u_j^r,\quad 1\le r\le L(D)$$
For $s\ne0$ the nodes $u_j/u_{j+s}$ are pairwise distinct. An ordered difference $2^a-2^b$ with $a\ne b$ determines the order by its sign, the smaller exponent by its binary valuation, and the gap by the odd part $2^{|a-b|}-1$. Such differences have magnitude below $2^{N-1}$, precluding collisions modulo $2^{N+1}$. Taking the first $|J_s|$ rows gives a Vandermonde matrix times an invertible diagonal, proving sufficiency. The relevant minors are nonzero trigonometric polynomials, so generic independent phases also work.

For $D=\widehat G-\{0\}$ every $|J_s|=N-2$. The reference and these $N-2$ powers meet the lower bound of Lemma~\ref{dimlower}.
\end{proof}

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|c|c|c|c|}\hline
\textcolor{glowblue}{Occupied frequencies} & \textcolor{glowblue}{$s=1$} & \textcolor{glowblue}{$s=2$} & \textcolor{glowblue}{$s=3$} & \textcolor{glowblue}{$s=4$} & \textcolor{glowblue}{$s=5$} & \textcolor{glowblue}{$s=6$} & \textcolor{glowblue}{$s=7$} & \textcolor{glowblue}{$L(D)$}\\
\hline
$0,1,2,3$ & $3$ & $2$ & $1$ & $0$ & $1$ & $2$ & $3$ & $3$\\
\hline
$0,1,3,4$ & $2$ & $1$ & $2$ & $2$ & $2$ & $1$ & $2$ & $2$\\
\hline
$0,1,2,4$ & $2$ & $2$ & $1$ & $2$ & $1$ & $2$ & $2$ & $2$\\
\hline
$0,2,4,6$ & $0$ & $4$ & $0$ & $4$ & $0$ & $4$ & $0$ & $4$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 13.}} Four bands of equal size in $\mathbb Z_8$. The columns count ordered pairs, so each row before the maximum sums to $12$.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

On the full cyclic support, the construction with powers of a diagonal unitary and the Vandermonde argument are due to Xiao et al.\ \cite{tom}. Indeed in the coordinates $S=F^*MF$ the reference reads $\operatorname{diag}S$ and the other bases are the columns of $\operatorname{Diag}(\bar u)^r F^*$. Distinct phase differences at each nonzero shift give $N$ independent equations on that shift. For a prescribed support in any finite abelian group the number of unknowns at shift $s$ drops to $|J_s|$. The longest such diagonal determines the optimum. In particular removing one mode lowers the total from $N+1$ to $N-1$.

For $|D|\ge2$ the reference cannot simply be dropped. All Fourier-diagonal mixers report the same uniform output for diagonal $S$ of fixed trace. For a singleton the trace alone suffices.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[Exact noise gain]\label{prop:gain}
Suppose $L\ge1$, $|D|\ge2$, and every nonempty block has full column rank. With Euclidean norm on all raw readings and Frobenius norm on $M$, the least singular value of the measurement operator is
$$\min\left(1,\ \min_{s:\,J_s\ne\emptyset,\ s\ne0} \frac{\sigma_{\min}(W_s)}{\sqrt N}\right)$$
where the inner minimum runs over the nonempty shifted diagonals.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
By Theorem~\ref{blockspectrum} the smallest eigenvalue of the first block is one, attained on a traceless diagonal. The remaining eigenvalues are the squared singular values of $W_s$ divided by $N$. Theorem~\ref{transfer} gives the formula.
\end{proof}

For the spin support and $N\ge4$, repeat a single mixer $N-2$ times. Each nonzero shift has rank one, so reconstruction fails. The powers in Theorem~\ref{A} succeed with exactly the same largest eigenvalue and the same fixed space. The script \texttt{spread\_checks.py} checks the entire spectrum for a support of size $6$ in $\mathbb Z_8$. The program \texttt{tomography.py} compares the block spectra with direct measurements on $15$ further supports and tests the nodes for $3\le N\le14$.

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (0,0) rectangle (0.39,1.56);
\fill[black!9] (0.45,0) rectangle (0.84,1.56);
\fill[black!9] (0.9,0) rectangle (1.29,1.56);
\fill[black!9] (1.35,0) rectangle (1.74,1.56);
\node[] at (0.87,-0.35) {$s=1$};
\fill[glowblue] (2.69,0) rectangle (3.08,1.56);
\fill[black!9] (3.14,0) rectangle (3.53,1.56);
\fill[black!9] (3.59,0) rectangle (3.98,1.56);
\fill[black!9] (4.04,0) rectangle (4.43,1.56);
\node[] at (3.56,-0.35) {$s=2$};
\fill[glowblue] (5.38,0) rectangle (5.77,1.56);
\fill[black!9] (5.83,0) rectangle (6.22,1.56);
\fill[black!9] (6.28,0) rectangle (6.67,1.56);
\fill[black!9] (6.73,0) rectangle (7.12,1.56);
\node[] at (6.25,-0.35) {$s=3$};
\fill[glowblue] (8.07,0) rectangle (8.46,1.56);
\fill[black!9] (8.52,0) rectangle (8.91,1.56);
\fill[black!9] (8.97,0) rectangle (9.36,1.56);
\fill[black!9] (9.42,0) rectangle (9.81,1.56);
\node[] at (8.94,-0.35) {$s=4$};
\fill[glowblue] (10.76,0) rectangle (11.15,1.56);
\fill[black!9] (11.21,0) rectangle (11.6,1.56);
\fill[black!9] (11.66,0) rectangle (12.05,1.56);
\fill[black!9] (12.11,0) rectangle (12.5,1.56);
\node[] at (11.63,-0.35) {$s=5$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 23.}} Repeating the same mixer $4$ times at order $6$. The blue directions are observed. In each of the $5$ shift blocks, $3$ linear combinations remain invisible.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[A bound for flat measurements]\label{flatbound}
For the spin support, take the Fourier reference and any $L$ flat unitary settings, without a commutation assumption. The least gain $g$ satisfies
$$g^2\le\frac{4L}{N(N-2)}$$
in the norms of Proposition~\ref{prop:gain}.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
Use the invisible directions $M_v$ of Theorem~\ref{quotker} with $v$ a real unit vector perpendicular to $e$. Expanding both projections gives
$$M_v=\operatorname{Diag}(v)-\frac{(ev^t+ve^t)}{\sqrt N},\qquad \|M_v\|_F^2=1-\frac2N$$
The reference reads zero since the diagonal of $F^*\operatorname{Diag}(v)F$ vanishes and $F^*\Pi F$ is diagonal. For any flat $U$ the first term again contributes zero. The reading at $x$ is
$$\mathcal D_U(M_v)_x=-\frac2{\sqrt N}\operatorname{Re}\big((Uv)_x\overline{(Ue)_x}\big)$$
Sum the squared data norms over a real orthonormal basis $\mathcal B$ of $e^\perp$ in $\mathbb R^N$. Writing $a_x=|(Ue)_x|^2$, orthogonality gives
$$\sum_{v\in\mathcal B}\|\mathcal D_U(M_v)\|_2^2\le\frac4N\sum_x a_x(1-a_x)\le\frac{4(N-1)}{N^2}$$
Here $\sum_x a_x=1$. Sum over the $L$ settings and divide by $(N-1)(1-2/N)$ to obtain the bound.
\end{proof}

We now consider the commuting families of \cite{CommEight}. Call a family of $N-1$ flat Fourier-diagonal mixers complete if every $2$ are unbiased. Adjoining the identity and the Fourier reference gives $N+1$ mutually unbiased bases. For each nonzero shift the masks themselves produce a new Hadamard matrix.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}\label{derivative}
Let $\mathcal Z$ consist of the masks of a complete family together with the constant mask $1$. For every $s\ne0$ the square matrix
$$B_s=\big(z(j)\overline{z(j+s)}\big)_{z\in\mathcal Z,\ j\in\widehat G}$$
with rows indexed by these $N$ masks is Hadamard.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
Every entry has modulus one. The scalar product of rows $z,w$ is the periodic autocorrelation of $z\bar w$ at $s$. For distinct rows this vanishes by Proposition~\ref{flatmask}, including when one mask is constant.
\end{proof}

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\node[] at (-1,1) {$s=1$};
\filldraw[fill=white,draw=black!27] (0,1) circle (0.42);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0,1) to (0.2566,0.6782);
\filldraw[fill=white,draw=black!27] (1.52,1) circle (0.42);
\draw[glowblue,line width=1.1pt,->,>=stealth] (1.52,1) to (1.1492,0.8214);
\filldraw[fill=white,draw=black!27] (3.04,1) circle (0.42);
\draw[glowblue,line width=1.1pt,->,>=stealth] (3.04,1) to (2.9484,1.4013);
\filldraw[fill=white,draw=black!27] (4.56,1) circle (0.42);
\draw[glowblue,line width=1.1pt,->,>=stealth] (4.56,1) to (4.9716,1);
\filldraw[fill=white,draw=black!27] (6.08,1) circle (0.42);
\draw[glowblue,line width=1.1pt,->,>=stealth] (6.08,1) to (5.9884,0.5987);
\filldraw[fill=white,draw=black!27] (7.6,1) circle (0.42);
\draw[glowblue,line width=1.1pt,->,>=stealth] (7.6,1) to (7.2292,1.1786);
\filldraw[fill=white,draw=black!27] (9.12,1) circle (0.42);
\draw[glowblue,line width=1.1pt,->,>=stealth] (9.12,1) to (9.3766,1.3218);
\node[] at (-1,0) {$s=2$};
\filldraw[fill=white,draw=black!27] (0,0) circle (0.42);
\draw[sea,line width=1.1pt,->,>=stealth] (0,0) to (-0.3708,0.1786);
\node[] at (0,-0.72) {$0$};
\filldraw[fill=white,draw=black!27] (1.52,0) circle (0.42);
\draw[sea,line width=1.1pt,->,>=stealth] (1.52,0) to (1.7766,-0.3218);
\node[] at (1.52,-0.72) {$1$};
\filldraw[fill=white,draw=black!27] (3.04,0) circle (0.42);
\draw[sea,line width=1.1pt,->,>=stealth] (3.04,0) to (2.9484,0.4013);
\node[] at (3.04,-0.72) {$2$};
\filldraw[fill=white,draw=black!27] (4.56,0) circle (0.42);
\draw[sea,line width=1.1pt,->,>=stealth] (4.56,0) to (4.4684,-0.4013);
\node[] at (4.56,-0.72) {$3$};
\filldraw[fill=white,draw=black!27] (6.08,0) circle (0.42);
\draw[sea,line width=1.1pt,->,>=stealth] (6.08,0) to (6.3366,0.3218);
\node[] at (6.08,-0.72) {$4$};
\filldraw[fill=white,draw=black!27] (7.6,0) circle (0.42);
\draw[sea,line width=1.1pt,->,>=stealth] (7.6,0) to (7.2292,-0.1786);
\node[] at (7.6,-0.72) {$5$};
\filldraw[fill=white,draw=black!27] (9.12,0) circle (0.42);
\draw[sea,line width=1.1pt,->,>=stealth] (9.12,0) to (9.5316,0);
\node[] at (9.12,-0.72) {$6$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 24.}} Phase ratios for $z(j)=\exp(2\pi i j^2/7)$ in order of increasing $j$. Both rows visit all $7$ roots and have zero sum.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Deletion from a complete family]\label{delete}
Use the spin support $D=\widehat G-\{0\}$, the reference and a complete family of mixers. The least gain is $\sqrt{2/N}$. On deleting the mixer $U_z$, put
$$h_s=|1+z(s)z(-s)\overline{z(0)}^{\,2}|\qquad(s\ne0)$$
For $N\ge4$ the eigenvalues of the shift block $W_s^*W_s/N$ are
$$\frac{2-h_s}{N},\qquad \frac{2+h_s}{N},\qquad 1\quad\text{with $N-4$ copies of the last entry}$$
For $N=3$ only the first entry occurs. The new least gain $g$ and real kernel dimension $k$ satisfy
$$g^2=\frac{2-\max_{s\ne0}h_s}{N},\qquad k=\#\{s\ne0:z(s)z(-s)=z(0)^2\}$$
In particular the test depends only on the omitted mask.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
For each $s\ne0$, keeping the columns $J_s$ of $B_s$ removes exactly $0,-s$. The reference treats the diagonal separately. To obtain $W_s$ for the complete family we remove the row of the constant mask. Hence $W_s^*W_s=NI_{N-2}-\mathbf1_{N-2}\mathbf1_{N-2}^*$, with eigenvalue $2$ once and $N$ repeated $N-3$ times. The diagonal block has minimum one after the normalization of Theorem~\ref{blockspectrum}. This proves the first assertion.

On removing also the row of $z$, let $T$ be the $2$ deleted rows on retained columns and $R$ their restriction to the $2$ deleted columns. Orthogonality in Lemma~\ref{derivative} gives
$$W_s^*W_s=NI_{N-2}-T^*T,\qquad TT^*=NI_2-RR^*,\qquad R=\begin{pmatrix}1&1\\
z(0)\overline{z(s)}&z(-s)\overline{z(0)}\end{pmatrix}$$
The diagonal of $RR^*$ is constant equal to $2$ and the off-diagonal entries have modulus $h_s$. For $N\ge4$, $T^*T$ has the eigenvalues of $TT^*$ together with $N-4$ zeros. For $N=3$, $T$ has one column of squared norm $2$, so $RR^*$ has eigenvalues $1,3$ and $W_s^*W_s$ has the sole eigenvalue $1$.

The smallest shift eigenvalue is at most $2/N$, below the minimum on the diagonal. It vanishes precisely when $h_s=2$, and the loss in that block is then one. Lemma~\ref{lem:rank} gives the dimension, counting each shift once even in the presence of elements of order $2$.
\end{proof}

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (8.5,0);
\node[anchor=east] at (-0.025,0) {$0$};
\draw[black!17] (0,1.1) to (8.5,1.1);
\node[anchor=east] at (-0.025,1.1) {$2$};
\draw[black!17] (0,2.2) to (8.5,2.2);
\node[anchor=east] at (-0.025,2.2) {$4$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$0$};
\draw[black!55] (2.125,0) to (2.125,-0.065);
\node[anchor=north] at (2.125,-0.07) {$1/4$};
\draw[black!55] (4.25,0) to (4.25,-0.065);
\node[anchor=north] at (4.25,-0.07) {$1/2$};
\draw[black!55] (6.375,0) to (6.375,-0.065);
\node[anchor=north] at (6.375,-0.07) {$3/4$};
\draw[black!55] (8.5,0) to (8.5,-0.065);
\node[anchor=north] at (8.5,-0.07) {$1$};
\draw[black!55] (0,0) to (8.5,0);
\draw[black!55] (0,0) to (0,2.2);
\node[anchor=west] at (8.52,0) {$u$};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,2.2) (0.085,2.1995) (0.17,2.1978) (0.255,2.1951) (0.34,2.1913) (0.425,2.1865) (0.51,2.1805) (0.595,2.1735) (0.68,2.1654) (0.765,2.1563) (0.85,2.1462) (0.935,2.135) (1.02,2.1228) (1.105,2.1095) (1.19,2.0953) (1.275,2.0801) (1.36,2.0639) (1.445,2.0468) (1.53,2.0288) (1.615,2.0098) (1.7,1.9899) (1.785,1.9692) (1.87,1.9476) (1.955,1.9251) (2.04,1.9019) (2.125,1.8778) (2.21,1.853) (2.295,1.8274) (2.38,1.8012) (2.465,1.7742) (2.55,1.7466) (2.635,1.7183) (2.72,1.6894) (2.805,1.6599) (2.89,1.6299) (2.975,1.5994) (3.06,1.5684) (3.145,1.5369) (3.23,1.5049) (3.315,1.4726) (3.4,1.4399) (3.485,1.4069) (3.57,1.3736) (3.655,1.34) (3.74,1.3061) (3.825,1.2721) (3.91,1.2379) (3.995,1.2035) (4.08,1.1691) (4.165,1.1346) (4.25,1.1) (4.335,1.1346) (4.42,1.1691) (4.505,1.2035) (4.59,1.2379) (4.675,1.2721) (4.76,1.3061) (4.845,1.34) (4.93,1.3736) (5.015,1.4069) (5.1,1.4399) (5.185,1.4726) (5.27,1.5049) (5.355,1.5369) (5.44,1.5684) (5.525,1.5994) (5.61,1.6299) (5.695,1.6599) (5.78,1.6894) (5.865,1.7183) (5.95,1.7466) (6.035,1.7742) (6.12,1.8012) (6.205,1.8274) (6.29,1.853) (6.375,1.8778) (6.46,1.9019) (6.545,1.9251) (6.63,1.9476) (6.715,1.9692) (6.8,1.9899) (6.885,2.0098) (6.97,2.0288) (7.055,2.0468) (7.14,2.0639) (7.225,2.0801) (7.31,2.0953) (7.395,2.1095) (7.48,2.1228) (7.565,2.135) (7.65,2.1462) (7.735,2.1563) (7.82,2.1654) (7.905,2.1735) (7.99,2.1805) (8.075,2.1865) (8.16,2.1913) (8.245,2.1951) (8.33,2.1978) (8.415,2.1995) (8.5,2.2)};
\draw[glowgold,line width=1.1pt] plot coordinates {(0,0) (0.085,0.0005) (0.17,0.0022) (0.255,0.0049) (0.34,0.0087) (0.425,0.0135) (0.51,0.0195) (0.595,0.0265) (0.68,0.0346) (0.765,0.0437) (0.85,0.0538) (0.935,0.065) (1.02,0.0772) (1.105,0.0905) (1.19,0.1047) (1.275,0.1199) (1.36,0.1361) (1.445,0.1532) (1.53,0.1712) (1.615,0.1902) (1.7,0.2101) (1.785,0.2308) (1.87,0.2524) (1.955,0.2749) (2.04,0.2981) (2.125,0.3222) (2.21,0.347) (2.295,0.3726) (2.38,0.3988) (2.465,0.4258) (2.55,0.4534) (2.635,0.4817) (2.72,0.5106) (2.805,0.5401) (2.89,0.5701) (2.975,0.6006) (3.06,0.6316) (3.145,0.6631) (3.23,0.6951) (3.315,0.7274) (3.4,0.7601) (3.485,0.7931) (3.57,0.8264) (3.655,0.86) (3.74,0.8939) (3.825,0.9279) (3.91,0.9621) (3.995,0.9965) (4.08,1.0309) (4.165,1.0654) (4.25,1.1) (4.335,1.0654) (4.42,1.0309) (4.505,0.9965) (4.59,0.9621) (4.675,0.9279) (4.76,0.8939) (4.845,0.86) (4.93,0.8264) (5.015,0.7931) (5.1,0.7601) (5.185,0.7274) (5.27,0.6951) (5.355,0.6631) (5.44,0.6316) (5.525,0.6006) (5.61,0.5701) (5.695,0.5401) (5.78,0.5106) (5.865,0.4817) (5.95,0.4534) (6.035,0.4258) (6.12,0.3988) (6.205,0.3726) (6.29,0.347) (6.375,0.3222) (6.46,0.2981) (6.545,0.2749) (6.63,0.2524) (6.715,0.2308) (6.8,0.2101) (6.885,0.1902) (6.97,0.1712) (7.055,0.1532) (7.14,0.1361) (7.225,0.1199) (7.31,0.1047) (7.395,0.0905) (7.48,0.0772) (7.565,0.065) (7.65,0.0538) (7.735,0.0437) (7.82,0.0346) (7.905,0.0265) (7.99,0.0195) (8.075,0.0135) (8.16,0.0087) (8.245,0.0049) (8.33,0.0022) (8.415,0.0005) (8.5,0)};
\draw[glowblue,line width=1.1pt] (9.47,1.64) to (10.03,1.64);
\node[anchor=west] at (10.11,1.64) {$2+h_s$};
\draw[glowgold,line width=1.1pt] (9.47,1.1) to (10.03,1.1);
\node[anchor=west] at (10.11,1.1) {$2-h_s$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 25.}} Shift response as a function of the omitted phase product $e^{2\pi i u}$. At $u=1/2$ the $2$ exceptional eigenvalues agree, while at $u=0$ one disappears.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

For a complete family the squared gain $2/N$ can be compared with the upper bound $4(N-1)/(N(N-2))$ of Proposition~\ref{flatbound}. Thus even if arbitrary flat settings are allowed, the gain at this number of settings can improve by a factor of at most $\sqrt{2(N-1)/(N-2)}$ with the reference fixed.

\section{Omissions from mutually unbiased bases}

The advantage of unbiased bases has a direct experimental interpretation. Prepare one of the vectors of a basis. Its intensity is concentrated at one detector in that basis and is exactly uniform in every other basis. Thus an omitted setting could cost a whole family of intensity differences. The missing density mode limits this cost because it imposes a condition on every candidate covariance.

The $2$ rows removed from the mask matrix above correspond to the identity and the omitted mixer. What if we lose more settings, or if the bases are mutually unbiased but do not arise from commuting mixers? To see what replaces the entries of the masks, take a unitary $U$ for which every row has overlap of modulus $1/\sqrt N$ with $e=\mathbf1/\sqrt N$. Multiply the rows by phases so that $Ue=e$. This changes none of the readings. For a real vector $v$ with sum zero, we have
$$U^*\operatorname{Diag}(v)Ue=\frac1{\sqrt N}U^*v$$
Thus the action on the missing mode of a traceless matrix diagonal in this basis is described by a real subspace of $e^\perp$.

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (1.5472,0) rectangle (1.9353,2.15);
\draw[black!53] (0,0) to (3.98,0);
\node[] at (1.99,2.47) {Preparation basis};
\fill[sea] (4.7947,0) rectangle (5.1828,0.2687);
\fill[sea] (5.2922,0) rectangle (5.6803,0.2687);
\fill[sea] (5.7897,0) rectangle (6.1778,0.2687);
\fill[sea] (6.2872,0) rectangle (6.6753,0.2687);
\fill[sea] (6.7847,0) rectangle (7.1728,0.2687);
\fill[sea] (7.2822,0) rectangle (7.6703,0.2687);
\fill[sea] (7.7797,0) rectangle (8.1678,0.2687);
\fill[sea] (8.2772,0) rectangle (8.6653,0.2687);
\draw[black!53] (4.74,0) to (8.72,0);
\node[] at (6.73,2.47) {Unbiased basis};
\fill[glowblue] (10.0322,1.075) rectangle (10.4203,2.15);
\fill[glowgold] (11.0272,1.075) rectangle (11.4153,0);
\draw[black!53] (9.48,1.075) to (13.46,1.075);
\node[] at (11.47,2.47) {Difference of preparations};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 26.}} At order $8$ a difference of two pure states in one basis gives signed intensities there and zero in every unbiased basis. Compression to spin space can break this cancellation.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{definition}
Consider $N+1$ mutually unbiased settings, keeping as reference a basis containing $e$. Normalize the other settings $U_1,\ldots,U_N$ by $U_j e=e$. Write $H=e^\perp\subset\mathbb C^N$, $H_{\mathbb R}=H\cap\mathbb R^N$ and
$$L_j=U_j^* H_{\mathbb R},\qquad V_j=U_j^t U_j|_H,\qquad d=N-1$$
We regard $H$ as a Euclidean space of dimension $2d$ with the real part of its scalar product. Denote by $P_j$ the real orthogonal projection onto $L_j$. For a nonempty set $E$ of omitted indices put
$$L_E=\bigcap_{j\in E}L_j,\qquad c(E)=\dim_{\mathbb R}L_E,\qquad V_E=\sum_{j\in E} V_j$$
where the $V_j$ act complex linearly on $H$.
\end{definition}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

The transpose in $V_j$ uses the real coordinates on the sites. Both $U_j$ and $U_j^t$ fix $e$ and leave $H$ invariant. In a real orthonormal basis of $H_{\mathbb R}$ each $V_j$ is symmetric and unitary. By taking the coordinates of one of the nonreference bases we may arrange that $U_1=I$. This replaces each $U_j$ by $U_j U_1^*$, rotates the spaces $L_j$ together, and acts on $V_E$ by unitary congruence. In these coordinates the remaining $N-1$ nonreference settings are normalized Hadamard matrices.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}\label{mureal}
Writing $C$ for coordinate conjugation on $H$, we have
$$P_j=\frac12(I+\bar V_j C),\qquad \sum_{j=1}^N V_j=0,\qquad \sum_{j=1}^N P_j=\frac N2 I$$
In particular the sum of the projections for $j\in E$ has real eigenvalues $(t\pm s_l)/2$ for $1\le l\le d$, where $t=\#E$ and $s_l$ are the singular values of $V_E$.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
The real projection onto $H_{\mathbb R}$ is $(I+C)/2$. Conjugating by $U_j^*$ gives the first identity. For the second, the spaces of traceless matrices diagonal in the $N+1$ bases are orthogonal for the Hilbert-Schmidt scalar product, since the squared overlaps are $1/N$. Their complex dimensions sum to $(N+1)(N-1)=N^2-1$. The diagonal reconstructions therefore sum on all matrices to
$$\sum_U P_U(M)=M+(Tr\,M)I$$
where the sum includes the reference. On the left $P_U$ denotes the reconstruction on matrices. In entries, writing $u$ for the measurement columns of all the $U^*$, this identity gives
$$\sum_u u_a\bar u_b\bar u_c u_f=\delta_{ac}\delta_{bf}+\delta_{ab}\delta_{cf}$$
by taking $M$ to be the matrix unit at $(c,f)$. Contract the indices $a,f$ with $e$. On the right we get $2e_b e_c$. The reference accounts for $e_b e_c$, while the other bases give the $(b,c)$ entry of $\sum_j U_j^t U_j/N$. Restriction to $H$ proves the claimed vanishing and hence the sum of the projections.

Finally $\bar V_E C$ is real self-adjoint by the projection formula. It anticommutes with multiplication by $i$ and its square is $V_E^* V_E$ by symmetry. A strictly positive eigenvalue of the square of complex multiplicity $a$ has real multiplicity $2a$, split equally between the 2 square roots. The kernel also has twice its complex dimension. Adding $tI$ and dividing by $2$ gives the list.
\end{proof}

We use the normal operator of the raw measurements, without dividing by the number of settings. The trace direction in the spin space is $\Pi=I-ee^*$. Its orthogonal complement there is the real space
$$\mathcal H_0=\{M=M^*:Me=0,\ Tr\,M=0\},\qquad D_0=\dim_{\mathbb R}\mathcal H_0=d^2-1$$
and the 2 parts are orthogonal also after measurement. Indeed the reference reads a zero and $d$ ones on $\Pi$, and all other settings read the constant $d/N$. The sum of the readings of a traceless matrix vanishes in every setting, and the reading at $e$ is zero. Thus the eigenvalue on $\Pi$ after $t$ omissions is $1+(N-t)d/N$.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Several omissions]\label{muomit}
Keep the reference and omit $t$ of the other $N$ settings. On $\mathcal H_0$ the full normal operator is the identity. For $t=1$ the spectrum consists of $2/N$ with multiplicity $d$ and $1$ with multiplicity $D_0-d$. For $2\le t\le N$ start with the list
$$\frac{t-s_l}{N},\quad\frac{t+s_l}{N}\quad(1\le l\le d),\qquad 0\quad\text{with multiplicity }(t-2)d$$
where $s_l$ are the singular values of $V_E$. Complete the list to length $D_0$ by adding copies of $1$ if too short and removing copies of $1$ if too long. For every $t\ge1$ the real kernel dimension on the spin space is
$$k(E)=(t-2)d+c(E)$$
and the term $c(E)$ is the multiplicity of the singular value $t$ of $V_E$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
For $v=(v_j)_{j\in E}$ in the real direct sum of $t$ copies of $H_{\mathbb R}$ put
$$B(v)=\sum_{j\in E}U_j^*\operatorname{Diag}(v_j)U_j,\qquad T(v)=\sum_{j\in E}U_j^*v_j$$
By unbiasedness $B$ is isometric. We have $B(v)e=T(v)/\sqrt N$ and $e^*B(v)e=0$. Thus $\Pi B(v)\Pi$ still has trace zero. In the splitting $\mathbb C e\oplus H$ the compression removes the first row and column with zero at their intersection. It follows that
$$\|\Pi B(v)\Pi\|_F^2=\|v\|^2-\frac2N\|T(v)\|^2$$
The compressed matrix is $A^*v$, where $A$ stacks exactly the omitted readings on $\mathcal H_0$ with codomain the direct sum above. The full normal is the identity there by the sum of reconstructions in Lemma~\ref{mureal}. The remaining normal is $I-A^*A$ and
$$I-AA^*=\frac2N T^*T,\qquad TT^*=\sum_{j\in E}P_j$$
with adjoints over the reals. The second equality holds because each summand in $T$ is an isometry onto $L_j$.

For one omission $T^*T=I$. For $t\ge2$ its spectrum is that of $TT^*$ together with $(t-2)d$ zeros. Lemma~\ref{mureal} gives the displayed list. Passing from $I-AA^*$ to $I-A^*A$ changes only the multiplicity of $1$, by $D_0-td$, proving also that the required cancellations are possible.

For the kernel, a traceless matrix missed by all retained settings is exactly a sum $B(v)$ by the orthogonal decomposition. It annihilates $e$ precisely for $Tv=0$. The real orthogonal complement of the range of $T$ equals
$$\bigcap_{j\in E}L_j^\perp=\bigcap_{j\in E}i L_j=iL_E$$
so rank and nullity give $k(E)$. The eigenspace at $t$ of $\sum_{j\in E}P_j$ is exactly $L_E$, by summing squared distances to the spaces. Its dimension equals the multiplicity asserted for $V_E$ by Lemma~\ref{mureal}.
\end{proof}

For example, at $t=N-1$ we have $V_E=-V_j$ for the sole remaining index $j$. The list reduces to $1$ with multiplicity $d-1$, $1-2/N$ with multiplicity $d$ and $(N-3)d$ zeros. At $t=N$ only the reference remains and the eigenvalue $1$ has multiplicity $d-1$, the remaining $(N-2)d$ eigenvalues being zero. At the opposite end, the first omission which can destroy injectivity is a pair.

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|c|c|c|c|}\hline
\textcolor{glowblue}{Omitted settings} & \textcolor{glowblue}{$1$} & \textcolor{glowblue}{$2$} & \textcolor{glowblue}{$3$} & \textcolor{glowblue}{$4$} & \textcolor{glowblue}{$5$} & \textcolor{glowblue}{$6$} & \textcolor{glowblue}{$7$} & \textcolor{glowblue}{$8$}\\
\hline
Dimension lost & $0$ & $c(E)$ & $7+c(E)$ & $14+c(E)$ & $21$ & $28$ & $35$ & $42$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 14.}} Kernel at $N=8$. For more than $4$ omissions the singular values cannot reach $t$ since $\sum_j V_j=0$ and $\|V_E\|\le8-t$.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}[Omitting a pair]
For $E=\{j,k\}$ set $W=U_kU_j^*$ and restrict $R=\operatorname{Re}W$ and $B=\operatorname{Im}W$ to $H_{\mathbb R}$, taking real and imaginary parts entrywise. Then the squared least gain and real kernel dimension satisfy
$$g^2=\frac2N(1-\|R\|)=\frac2N\left(1-\sqrt{1-\sigma_{\min}(B)^2}\right),\qquad k(E)=\dim\ker B$$
where the norm is the operator norm. Thus injectivity can be decided on one real matrix of order $N-1$.
\end{corollary}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
Work in the coordinates of $U_j$. We have $W^*R=(I+W^*\bar W)/2$, so the singular values of $I+W^t W$ on $H$ are twice those of $R$. The smallest entry in Theorem~\ref{muomit} is therefore $2(1-\|R\|)/N$. This entry is below $1$ even at $N=3$. As $R^tR+B^tB=I$, the stated gain and nullity follow.
\end{proof}

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (8.4,0);
\node[anchor=east] at (-0.025,0) {$0$};
\draw[black!17] (0,1.1) to (8.4,1.1);
\node[anchor=east] at (-0.025,1.1) {$0.5$};
\draw[black!17] (0,2.2) to (8.4,2.2);
\node[anchor=east] at (-0.025,2.2) {$1$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$0$};
\draw[black!55] (2.1,0) to (2.1,-0.065);
\node[anchor=north] at (2.1,-0.07) {$0.25$};
\draw[black!55] (4.2,0) to (4.2,-0.065);
\node[anchor=north] at (4.2,-0.07) {$0.5$};
\draw[black!55] (6.3,0) to (6.3,-0.065);
\node[anchor=north] at (6.3,-0.07) {$0.75$};
\draw[black!55] (8.4,0) to (8.4,-0.065);
\node[anchor=north] at (8.4,-0.07) {$1$};
\draw[black!55] (0,0) to (8.4,0);
\draw[black!55] (0,0) to (0,2.2);
\node[anchor=west] at (8.42,0) {$x$};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,0) (0.167,0.0004) (0.334,0.0017) (0.5008,0.0039) (0.6674,0.007) (0.8337,0.0109) (0.9998,0.0156) (1.1654,0.0213) (1.3305,0.0278) (1.4952,0.0351) (1.6592,0.0433) (1.8226,0.0524) (1.9853,0.0623) (2.1472,0.0731) (2.3082,0.0847) (2.4683,0.0971) (2.6275,0.1104) (2.7856,0.1245) (2.9426,0.1394) (3.0985,0.1551) (3.2531,0.1717) (3.4064,0.189) (3.5584,0.2072) (3.709,0.2261) (3.8581,0.2458) (4.0057,0.2663) (4.1517,0.2875) (4.2961,0.3095) (4.4387,0.3322) (4.5796,0.3557) (4.7187,0.3799) (4.856,0.4049) (4.9913,0.4305) (5.1246,0.4568) (5.2559,0.4839) (5.3852,0.5116) (5.5123,0.54) (5.6372,0.569) (5.7599,0.5987) (5.8804,0.629) (5.9985,0.6599) (6.1142,0.6914) (6.2275,0.7236) (6.3383,0.7563) (6.4467,0.7896) (6.5525,0.8234) (6.6557,0.8578) (6.7563,0.8928) (6.8542,0.9282) (6.9494,0.9641) (7.0418,1.0006) (7.1315,1.0375) (7.2183,1.0748) (7.3023,1.1127) (7.3834,1.1509) (7.4616,1.1895) (7.5368,1.2286) (7.6091,1.268) (7.6783,1.3078) (7.7445,1.348) (7.8077,1.3885) (7.8677,1.4293) (7.9247,1.4704) (7.9785,1.5118) (8.0292,1.5535) (8.0766,1.5955) (8.1209,1.6376) (8.162,1.68) (8.1999,1.7226) (8.2345,1.7654) (8.2659,1.8084) (8.294,1.8515) (8.3188,1.8948) (8.3403,1.9382) (8.3585,1.9816) (8.3734,2.0252) (8.3851,2.0688) (8.3934,2.1125) (8.3983,2.1563) (8.4,2.2)};
\draw[glowgold,dashed,line width=1.1pt] plot coordinates {(0,0) (0.167,0.0004) (0.334,0.0017) (0.5008,0.0039) (0.6674,0.0069) (0.8337,0.0108) (0.9998,0.0156) (1.1654,0.0212) (1.3305,0.0276) (1.4952,0.0349) (1.6592,0.0429) (1.8226,0.0518) (1.9853,0.0614) (2.1472,0.0719) (2.3082,0.0831) (2.4683,0.095) (2.6275,0.1076) (2.7856,0.121) (2.9426,0.135) (3.0985,0.1497) (3.2531,0.165) (3.4064,0.1809) (3.5584,0.1974) (3.709,0.2145) (3.8581,0.232) (4.0057,0.2501) (4.1517,0.2687) (4.2961,0.2877) (4.4387,0.3071) (4.5796,0.327) (4.7187,0.3471) (4.856,0.3676) (4.9913,0.3884) (5.1246,0.4094) (5.2559,0.4307) (5.3852,0.4521) (5.5123,0.4737) (5.6372,0.4954) (5.7599,0.5172) (5.8804,0.5391) (5.9985,0.5609) (6.1142,0.5828) (6.2275,0.6046) (6.3383,0.6263) (6.4467,0.6479) (6.5525,0.6693) (6.6557,0.6906) (6.7563,0.7116) (6.8542,0.7324) (6.9494,0.7529) (7.0418,0.773) (7.1315,0.7929) (7.2183,0.8123) (7.3023,0.8313) (7.3834,0.8499) (7.4616,0.868) (7.5368,0.8855) (7.6091,0.9026) (7.6783,0.9191) (7.7445,0.935) (7.8077,0.9503) (7.8677,0.965) (7.9247,0.979) (7.9785,0.9924) (8.0292,1.005) (8.0766,1.0169) (8.1209,1.0281) (8.162,1.0386) (8.1999,1.0482) (8.2345,1.0571) (8.2659,1.0651) (8.294,1.0724) (8.3188,1.0788) (8.3403,1.0844) (8.3585,1.0892) (8.3734,1.0931) (8.3851,1.0961) (8.3934,1.0983) (8.3983,1.0996) (8.4,1.1)};
\draw[glowblue,line width=1.1pt] (9.56,1.61) to (10.12,1.61);
\node[anchor=west] at (10.2,1.61) {$Ng^2/2$};
\draw[glowgold,dashed,line width=1.1pt] (9.56,1.07) to (10.12,1.07);
\node[anchor=west] at (10.2,1.07) {$x^2/2$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 27.}} Two omissions. For a small least singular value $x$ of the imaginary part on real spin space, the squared gain is close to $x^2/N$.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

For a Fourier-diagonal mixer $U_z$ normalized by $z(0)=1$, the eigenvalues of $U_z^t U_z$ in the Fourier basis are $z(-s)z(s)$. Taking $U_j=I$ gives exactly the moduli $h_s$ of Theorem~\ref{delete}. The real subspaces also give a bound for the average over larger sets of lost settings.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Average loss]\label{muavg}
For any nonempty $E$ of size $t$ one has
$$\sum_{j\notin E}c(E\cup\{j\})\le (N/2-t)c(E)$$
In particular $c(E)=0$ if $t>N/2$. For $1\le t\le N/2$ the mean excess over the term $(t-2)d$ of the kernel dimension satisfies
$$\frac1{\binom Nt}\sum_{\#E=t}c(E)\le d\prod_{a=1}^{t-1}\frac{N/2-a}{N-a}$$
with the empty product equal to $1$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
Let $P_E$ project onto $L_E$. In a real orthonormal basis of $L_E$ starting with a basis of $L_E\cap L_j$, the trace of $P_E P_j$ is a sum of squared projection lengths starting with $c(E\cup\{j\})$ ones. Summing over $j\notin E$ and using Lemma~\ref{mureal} proves the inequality. A negative coefficient forces $c(E)=0$. Summing over all $E$ of size $t$ counts each set of size $t+1$ exactly $t+1$ times. Division by the respective binomial coefficients gives the product by induction from $c(\{j\})=d$.
\end{proof}

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|c|}\hline
\textcolor{glowblue}{$N$} & \textcolor{glowblue}{$t=1$} & \textcolor{glowblue}{$t=2$} & \textcolor{glowblue}{$t=3$} & \textcolor{glowblue}{$t=4$} & \textcolor{glowblue}{$t=5$}\\
\hline
$8$ & $7$ & $3$ & $1$ & $1/5$ & $0$\\
\hline
$16$ & $15$ & $7$ & $3$ & $15/13$ & $5/13$\\
\hline
$32$ & $31$ & $15$ & $7$ & $91/29$ & $39/29$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 15.}} Upper bounds on the mean excess dimension $c(E)$ of the kernel. A small average still permits exceptional omissions.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

Equality in the first step has a consequence for all the other steps. We describe it directly in terms of the normalized bases.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[Equality in the pair average]\label{murigid}
For $N\ge4$, equality at $t=2$ in Theorem~\ref{muavg} holds precisely when the projections $P_j$ commute pairwise. In coordinates with $U_1=I$ this is equivalent to the $V_j$ being commuting real symmetric involutions. In this case $N$ is even and the average bound is attained for every $1\le t\le N/2$.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
Equality at $t=2$ forces equality for every pair in the trace argument starting with a singleton. The complement of $L_j\cap L_k$ in $L_j$ is then orthogonal to $L_k$. Hence $P_k$ preserves $L_j$ and commutes with $P_j$. Conversely, for commuting projections $P_E=\prod_{j\in E}P_j$ and every trace inequality is an equality.

Commutation with $P_1=(I+C)/2$ gives $V_j=\bar V_j$ by Lemma~\ref{mureal}. The real symmetric unitaries are involutions, and commutation of the remaining projections now means commutation of these matrices. In a simultaneous real orthonormal eigenbasis their diagonal signs sum to zero at each coordinate, since $\sum_j V_j=0$. The numbers of the 2 signs must therefore both be $N/2$.
\end{proof}

In the equality case the additional kernel dimension has a direct interpretation. Each of the $d$ coordinates contributes one real dimension precisely when the omitted indices all have the same sign at that coordinate. The real and the imaginary axes in that coordinate are the 2 possible fixed lines of $\bar V_j C$. The program \texttt{omissions.py} compares the spectral formula with the normal operator formed directly from the surviving readings.

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue!97] (0.01,2.41) rectangle (0.39,2.79);
\fill[glowgold!97] (0.41,2.41) rectangle (0.79,2.79);
\fill[glowblue!97] (0.81,2.41) rectangle (1.19,2.79);
\fill[glowgold!97] (1.21,2.41) rectangle (1.59,2.79);
\fill[glowblue!97] (0.01,2.01) rectangle (0.39,2.39);
\fill[glowblue!97] (0.41,2.01) rectangle (0.79,2.39);
\fill[glowgold!97] (0.81,2.01) rectangle (1.19,2.39);
\fill[glowgold!97] (1.21,2.01) rectangle (1.59,2.39);
\fill[glowblue!97] (0.01,1.61) rectangle (0.39,1.99);
\fill[glowgold!97] (0.41,1.61) rectangle (0.79,1.99);
\fill[glowgold!97] (0.81,1.61) rectangle (1.19,1.99);
\fill[glowblue!97] (1.21,1.61) rectangle (1.59,1.99);
\fill[glowblue!97] (0.01,1.21) rectangle (0.39,1.59);
\fill[glowblue!97] (0.41,1.21) rectangle (0.79,1.59);
\fill[glowblue!97] (0.81,1.21) rectangle (1.19,1.59);
\fill[glowblue!97] (1.21,1.21) rectangle (1.59,1.59);
\fill[glowblue!97] (0.01,0.81) rectangle (0.39,1.19);
\fill[glowgold!97] (0.41,0.81) rectangle (0.79,1.19);
\fill[glowblue!97] (0.81,0.81) rectangle (1.19,1.19);
\fill[glowgold!97] (1.21,0.81) rectangle (1.59,1.19);
\fill[glowblue!97] (0.01,0.41) rectangle (0.39,0.79);
\fill[glowblue!97] (0.41,0.41) rectangle (0.79,0.79);
\fill[glowgold!97] (0.81,0.41) rectangle (1.19,0.79);
\fill[glowgold!97] (1.21,0.41) rectangle (1.59,0.79);
\fill[glowblue!97] (0.01,0.01) rectangle (0.39,0.39);
\fill[glowgold!97] (0.41,0.01) rectangle (0.79,0.39);
\fill[glowgold!97] (0.81,0.01) rectangle (1.19,0.39);
\fill[glowblue!97] (1.21,0.01) rectangle (1.59,0.39);
\node[] at (0.8,-0.34) {$E=0,1,2,3$};
\draw[black!53] (2.1,2.47) to (4.9,2.47);
\draw[black!53] (2.1,2.07) to (4.9,2.07);
\draw[black!53] (2.1,1.67) to (4.9,1.67);
\fill[sea] (2.408,1.27) rectangle (4.592,1.53);
\draw[black!53] (2.1,1.27) to (4.9,1.27);
\draw[black!53] (2.1,0.87) to (4.9,0.87);
\draw[black!53] (2.1,0.47) to (4.9,0.47);
\draw[black!53] (2.1,0.07) to (4.9,0.07);
\fill[glowblue!97] (6.97,2.41) rectangle (7.35,2.79);
\fill[glowgold!97] (7.37,2.41) rectangle (7.75,2.79);
\fill[glowblue!97] (7.77,2.41) rectangle (8.15,2.79);
\fill[glowblue!97] (8.17,2.41) rectangle (8.55,2.79);
\fill[glowblue!97] (6.97,2.01) rectangle (7.35,2.39);
\fill[glowblue!97] (7.37,2.01) rectangle (7.75,2.39);
\fill[glowgold!97] (7.77,2.01) rectangle (8.15,2.39);
\fill[glowblue!97] (8.17,2.01) rectangle (8.55,2.39);
\fill[glowblue!97] (6.97,1.61) rectangle (7.35,1.99);
\fill[glowgold!97] (7.37,1.61) rectangle (7.75,1.99);
\fill[glowgold!97] (7.77,1.61) rectangle (8.15,1.99);
\fill[glowblue!97] (8.17,1.61) rectangle (8.55,1.99);
\fill[glowblue!97] (6.97,1.21) rectangle (7.35,1.59);
\fill[glowblue!97] (7.37,1.21) rectangle (7.75,1.59);
\fill[glowblue!97] (7.77,1.21) rectangle (8.15,1.59);
\fill[glowgold!97] (8.17,1.21) rectangle (8.55,1.59);
\fill[glowblue!97] (6.97,0.81) rectangle (7.35,1.19);
\fill[glowgold!97] (7.37,0.81) rectangle (7.75,1.19);
\fill[glowblue!97] (7.77,0.81) rectangle (8.15,1.19);
\fill[glowgold!97] (8.17,0.81) rectangle (8.55,1.19);
\fill[glowblue!97] (6.97,0.41) rectangle (7.35,0.79);
\fill[glowblue!97] (7.37,0.41) rectangle (7.75,0.79);
\fill[glowgold!97] (7.77,0.41) rectangle (8.15,0.79);
\fill[glowgold!97] (8.17,0.41) rectangle (8.55,0.79);
\fill[glowblue!97] (6.97,0.01) rectangle (7.35,0.39);
\fill[glowgold!97] (7.37,0.01) rectangle (7.75,0.39);
\fill[glowgold!97] (7.77,0.01) rectangle (8.15,0.39);
\fill[glowgold!97] (8.17,0.01) rectangle (8.55,0.39);
\node[] at (7.76,-0.34) {$E=0,1,2,4$};
\fill[sea] (9.368,2.47) rectangle (11.552,2.6);
\draw[black!53] (9.06,2.47) to (11.86,2.47);
\fill[sea] (9.368,2.07) rectangle (11.552,2.2);
\draw[black!53] (9.06,2.07) to (11.86,2.07);
\draw[black!53] (9.06,1.67) to (11.86,1.67);
\fill[sea] (9.368,1.27) rectangle (11.552,1.4);
\draw[black!53] (9.06,1.27) to (11.86,1.27);
\draw[black!53] (9.06,0.87) to (11.86,0.87);
\draw[black!53] (9.06,0.47) to (11.86,0.47);
\fill[sea] (9.368,0.07) rectangle (11.552,0.2);
\draw[black!53] (9.06,0.07) to (11.86,0.07);
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 28.}} Columns of Walsh signs on the $7$ nonconstant characters, with the absolute row sums in green. Only a sum of $4$ contributes to $c(E)$. There is one on the left and none on the right.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

\Needspace{6\baselineskip}
\section{Quadratic phases and erasures}

For the quadratic phases of \cite{CommEight} the product $z(s)z(-s)$ can be read directly from a quadratic form. We use symmetric spreads, as in the construction of unbiased bases by Abdukhalikov \cite{Abd}. Counting pairs consisting of a matrix and an isotropic vector gives the entire distribution of kernel dimensions after deletion, without assuming that the spread comes from a field.

For a fixed shift the responses of these masks behave like a set of Fourier modes. This gives a way to count the unobserved components without diagonalizing a matrix of order $(q-1)^2$. What matters for a single deletion is whether the phases at opposite frequencies cancel relative to the phase at zero.

A symmetric spread set on $V=\mathbb{F}_p^m$ of order $q=p^m$ is a set $\mathcal A$ of $q$ symmetric $m$ by $m$ matrices over $\mathbb{F}_p$, containing $0$, with every nonzero difference invertible. Take $G=V$ with the dot-product character pairing. For $A\in\mathcal A$ let
$$z_A(j)=
\begin{cases}
\exp(2\pi i [2^{-1}j^tAj]_p/p), &p\text{ odd},\\
i^{\widetilde j^t\widetilde A\widetilde j}, &p=2
\end{cases}$$
where tildes denote binary lifts. Here $[\,\cdot\,]_p$ is the standard integer representative.

Write $e_p(t)=\exp(2\pi i[t]_p/p)$. For each nonzero $s$ the ratio of $2$ entries of a mask is
$$z_A(j)\overline{z_A(j+s)}=\overline{z_A(s)}\,e_p(-j^tAs)$$
where $A$ belongs to the spread.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}\label{flatquadratic}
For $A\ne0$, the mixer $U_{z_A}$ is flat. The same holds for the mixer of the ratio of any $2$ distinct masks.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
The ratio formula follows in odd characteristic by expanding the quadratic form. For $p=2$ a change of lift by an even vector preserves the quadratic value modulo $4$ because the integer matrix is symmetric. The cross term gives the sign in the quadratic ratio formula.

A nonzero $A$ is invertible, so $As\ne0$ and the sum over $j$ vanishes for $s\ne0$. Taking the ratio for distinct $A,B$ replaces $As$ by $(A-B)s$ in the character, again nonzero. Proposition~\ref{flatmask} gives both assertions.
\end{proof}

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\node[] at (-1.35,1.9) {$A=1$};
\filldraw[fill=white,draw=black!27] (0,1.9) circle (0.38);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0,1.9) to (0.3724,1.9);
\filldraw[fill=white,draw=black!27] (2.05,1.9) circle (0.38);
\draw[glowblue,line width=1.1pt,->,>=stealth] (2.05,1.9) to (1.7487,1.6811);
\filldraw[fill=white,draw=black!27] (4.1,1.9) circle (0.38);
\draw[glowblue,line width=1.1pt,->,>=stealth] (4.1,1.9) to (3.7987,2.1189);
\filldraw[fill=white,draw=black!27] (6.15,1.9) circle (0.38);
\draw[glowblue,line width=1.1pt,->,>=stealth] (6.15,1.9) to (5.8487,2.1189);
\filldraw[fill=white,draw=black!27] (8.2,1.9) circle (0.38);
\draw[glowblue,line width=1.1pt,->,>=stealth] (8.2,1.9) to (7.8987,1.6811);
\node[] at (-1.35,0.95) {$A=2$};
\filldraw[fill=white,draw=black!27] (0,0.95) circle (0.38);
\draw[glowgold,line width=1.1pt,->,>=stealth] (0,0.95) to (0.3724,0.95);
\filldraw[fill=white,draw=black!27] (2.05,0.95) circle (0.38);
\draw[glowgold,line width=1.1pt,->,>=stealth] (2.05,0.95) to (2.1651,1.3042);
\filldraw[fill=white,draw=black!27] (4.1,0.95) circle (0.38);
\draw[glowgold,line width=1.1pt,->,>=stealth] (4.1,0.95) to (4.2151,0.5958);
\filldraw[fill=white,draw=black!27] (6.15,0.95) circle (0.38);
\draw[glowgold,line width=1.1pt,->,>=stealth] (6.15,0.95) to (6.2651,0.5958);
\filldraw[fill=white,draw=black!27] (8.2,0.95) circle (0.38);
\draw[glowgold,line width=1.1pt,->,>=stealth] (8.2,0.95) to (8.3151,1.3042);
\node[] at (-1.35,0) {$A=3$};
\filldraw[fill=white,draw=black!27] (0,0) circle (0.38);
\draw[sea,line width=1.1pt,->,>=stealth] (0,0) to (0.3724,0);
\filldraw[fill=white,draw=black!27] (2.05,0) circle (0.38);
\draw[sea,line width=1.1pt,->,>=stealth] (2.05,0) to (2.1651,-0.3542);
\filldraw[fill=white,draw=black!27] (4.1,0) circle (0.38);
\draw[sea,line width=1.1pt,->,>=stealth] (4.1,0) to (4.2151,0.3542);
\filldraw[fill=white,draw=black!27] (6.15,0) circle (0.38);
\draw[sea,line width=1.1pt,->,>=stealth] (6.15,0) to (6.2651,0.3542);
\filldraw[fill=white,draw=black!27] (8.2,0) circle (0.38);
\draw[sea,line width=1.1pt,->,>=stealth] (8.2,0) to (8.3151,-0.3542);
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 29.}} Quadratic masks at $p=5$ and $m=1$, starting at frequency zero. The opposite frequencies $1,4$ and $2,3$ have equal phases.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

For the field example in \cite{CommEight}, fix a basis of $\mathbb{F}_q$ over $\mathbb{F}_p$ and let $A_a$ represent the form $(x,y)\mapsto Tr_{\mathbb F_q/\mathbb F_p}(axy)$. We have $A_a-A_b=A_{a-b}$. Each nonzero $a$ gives a perfect pairing since multiplication by $ax$ is bijective for $x\ne0$, and trace is a nonzero functional. Indeed the trace polynomial has degree $q/p<q$ and a nonzero linear coefficient. In odd characteristic the mask of $A_{2a}$ is $z_{A_{2a}}(j)=e_p(Tr(aj^2))$.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Deletion from an arbitrary symmetric spread]\label{B}
Let $q=p^m\ge3$. The reference and all $q-1$ mixers $U_{z_A}$ with $A\ne0$ recover every covariance annihilating $\mathbf1$. After deleting $U_{z_B}$ with $B\ne0$, the real dimension $k(B)$ of the kernel on self-adjoint matrices annihilating $\mathbf1$ is
$$k(B)=\#\{s\in V-\{0\}:s^tBs=0\}=\begin{cases}
q/2-1 & p=2,\\
q/p-1 & p\text{ odd},\ m\text{ odd},\\
q/p-1\pm(p-1)p^{m/2-1} & p\text{ odd},\ m\text{ even}
\end{cases}$$
In the last case each sign occurs for exactly $(q-1)/2$ choices of $B$. Thus for odd $p$ every deletion succeeds at $m=1$ and half succeed at $m=2$. For $p=2$ or $m\ge3$ no deletion succeeds.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
Lemma~\ref{flatquadratic} gives a complete family. In odd characteristic the $2$ half phases multiply to give
$$z_B(s)z_B(-s)\overline{z_B(0)}^{\,2}=e_p(s^tBs)$$
This holds also in characteristic $2$, since $-s=s$ and squaring the phase gives the sign $(-1)^{s^tBs}$. Theorem~\ref{delete} gives the kernel dimension and the assertion for the full family. We count the pairs $(B,s)$ with $B\ne0$, $s\ne0$ and $s^tBs=0$. Fix $s\ne0$. The map $A\mapsto As$ from $\mathcal A$ to $V$ is injective by invertibility of differences, hence bijective. Exactly $q/p$ images lie in $s^\perp$, including the image of $0$. Summing these counts over $s$ gives
$$\frac1{q-1}\sum_{B\ne0}k(B)=q/p-1$$
In characteristic $2$ the function $s\mapsto s^tBs$ is linear since the mixed terms cancel. Thus $k(B)$ is $q-1$ or $q/2-1$. The average equals the smaller value, so every matrix gives this value.

Suppose $p$ is odd. By polarization a nonsingular form in positive dimension takes some nonzero value. Splitting off the corresponding line and repeating on its orthogonal complement gives a diagonal form with coefficients $a_1,\ldots,a_m\ne0$. Write $\eta$ for the quadratic character, extended by zero, and set
$$g=\sum_x e_p(x^2)=\sum_y\eta(y)e_p(y)$$
Indeed $y$ has $1+\eta(y)$ square roots. Thus $\sum_x e_p(ux^2)=\eta(u)g$ for $u\ne0$, and $\bar g=\eta(-1)g$. Substituting $(x-y,x+y)$ in the double sum for $|g|^2$ gives $\sum_{u,v}e_p(uv)=p$, so $g^2=\eta(-1)p$.

Counting also the zero vector, character orthogonality gives
$$k(B)+1=\frac1p\sum_{t\in\mathbb F_p}\prod_{j=1}^m\sum_x e_p(ta_jx^2) =\frac qp+\frac{g^m}p\eta(\det B)\sum_{t\ne0}\eta(t)^m$$
Here a change of basis multiplies the determinant by a square. The last sum vanishes for odd $m$. For even $m$ it equals $p-1$, giving the sign $\eta((-1)^{m/2}\det B)$. The $2$ values of $k(B)$ are symmetric about the average, so they occur equally often.

For $m=2a$ the smaller dimension is $(p^a+1)(p^{a-1}-1)$, which vanishes exactly for $a=1$. The other cases follow directly from the formulas. Whenever $k(B)=0$ the remaining $q-1$ settings attain the bound of Theorem~\ref{A}.
\end{proof}

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|}\hline
\textcolor{glowblue}{Order} & \textcolor{glowblue}{Characteristic} & \textcolor{glowblue}{Dimension} & \textcolor{glowblue}{Kernel sizes} & \textcolor{glowblue}{Successful deletions}\\
\hline
$8$ & $2$ & $3$ & $3$ & $0$\\
\hline
$9$ & $3$ & $2$ & $0,4$ & $4$\\
\hline
$25$ & $5$ & $2$ & $0,8$ & $12$\\
\hline
$27$ & $3$ & $3$ & $8$ & $0$\\
\hline
$81$ & $3$ & $4$ & $20,32$ & $0$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 16.}} One deletion in a complete spread of mixers. The characteristic and dimension suffice to compute the loss, even without an additive law for the masks.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

If any $2$ rows $A,B$ are omitted from the entire spread, divide every mask by $z_A$. This multiplies the columns of each shift matrix by phases, leaving the singular values unchanged. The test now uses $B-A$. In particular, at odd prime square order the graph of admissible pairs is regular of degree $(q-1)/2$, by applying the count to $\mathcal A-A$. Additivity of $\mathcal A$ was never used.

When $m=2$, Ball, Govaerts and Storme \cite{Bal} show that all symplectic spreads of the $3$-dimensional projective space over $\mathbb F_p$ are regular, hence equivalent to the field construction. In larger dimensions the same count applies to other constructions. For example take $L=\mathbb F_{p^2}$ with $p$ odd, a nonsquare $c\in L$ and the matrices
$$\begin{pmatrix}x&y\\
y&-cx^p\end{pmatrix},\qquad x,y\in L$$
They form an additive family. A zero determinant would give $y^2=-cx^{p+1}$, impossible for $x\ne0$ since $-1$ is a square in $L$. Composing the corresponding bilinear forms with the field trace gives a symmetric spread set on $\mathbb F_p^4$, by nondegeneracy of the trace pairing. At $p=3$ there are $40$ deletions with kernel dimension $20$ and $40$ with dimension $32$. The program \texttt{deletions.py} checks these Kantor examples at $p=3,5$ and the field examples at $15$ orders.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}[Choice of a deletion]
For odd $p$ and a deleted nonzero $B$, let $d_B$ be the least distance of an integer representative of $s^tBs$ to $p\mathbb Z$ as $s$ ranges over the nonzero vectors. The least gain after deletion is
$$g_B=\frac2{\sqrt q}\sin\left(\frac{\pi d_B}{2p}\right)$$
For $m=2$ every successful deletion has $d_B=1$. For $m=1$ all deletions tie when $p=3\ (4)$. When $p=1\ (4)$ the maximizing deletions are precisely $B=[b]$ with $b$ a nonsquare.
\end{corollary}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
For a residue at distance $d$ the modulus $|1+e_p(s^tBs)|$ is $2\cos(\pi d/p)$. Theorem~\ref{delete} and the half-angle identity give the formula. In dimension $2$ a nonsingular form represents $1$ since the sets of values of $ax^2$ and $1-by^2$ intersect after diagonalization. A successful deletion excludes zero, giving $d_B=1$.

In dimension one the represented nonzero values are $b$ times the squares. For $p=3\ (4)$ one of $1,-1$ is represented for every $b$. For $p=1\ (4)$ both signs are squares. Square $b$ gives $d_B=1$, while nonsquare $b$ gives the least positive quadratic nonresidue. The sine is strictly increasing on the range in question.
\end{proof}

For instance at $p=5$ all $4$ deletions work, but deleting $2$ or $3$ improves the least gain over deleting $1$ or $4$ by the factor $2\cos(\pi/10)$. The program \texttt{spread\_checks.py} tests the counts and the spectra of the full and deleted designs.

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (0,0) rectangle (1.6,0.9784);
\node[] at (0.8,-0.35) {$B=1$};
\node[] at (0.8,1.2584) {$0.276$};
\fill[glowgold] (2.7,0) rectangle (4.3,1.8611);
\node[] at (3.5,-0.35) {$B=2$};
\node[] at (3.5,2.1411) {$0.526$};
\fill[glowgold] (5.4,0) rectangle (7,1.8611);
\node[] at (6.2,-0.35) {$B=3$};
\node[] at (6.2,2.1411) {$0.526$};
\fill[glowblue] (8.1,0) rectangle (9.7,0.9784);
\node[] at (8.9,-0.35) {$B=4$};
\node[] at (8.9,1.2584) {$0.276$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 30.}} Least gains at order $5$. The nonsquares (gold) push the nearest surviving phase farther from resonance.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

We can now count the losses for arbitrary sets of omitted settings from a spread. Keep the reference. Include $U_{z_0}=I$ among the $q$ other settings and write $E\subset\mathcal A$ for the indices omitted from these $q$ settings. Thus a loss of $t-1$ mixers from the family of Theorem~\ref{B} corresponds to $\#E=t$ with $0\in E$. We use $V_E$ and $c(E)$ from the computation with mutually unbiased bases, taking $N=q$.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Several omissions from a spread]\label{spreadmulti}
For any nonempty $E$, the singular values of $V_E$, with multiplicities, are
$$b_s(E)=\left|\sum_{A\in E}e_p(s^tAs)\right|,\qquad s\in V-\{0\}$$
For $A_0\in E$ the excess in Theorem~\ref{muomit} is therefore
$$c(E)=\#\{s\ne0:s^t(A-A_0)s=0\text{ for every }A\in E\}$$
In particular the real kernel dimension is $(t-2)(q-1)+c(E)$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
The normalization of $U_{z_A}$ already fixes $e$. Transposition replaces the symbol $z_A(s)$ by $z_A(-s)$, as is seen by replacing the difference of the site indices by its opposite in the Fourier formula. Hence $V_A$ has symbol $z_A(s)z_A(-s)=e_p(s^tAs)$ off zero by the computation in Theorem~\ref{B}. The sum is diagonal in the same Fourier basis, proving the singular value formula. Its modulus at $s$ is $t$ precisely when all terms agree. Theorem~\ref{muomit} gives the claim.
\end{proof}

For example, when $p=2$ the $V_A$ are simultaneously diagonal in the real Walsh basis with signs on the diagonal. Thus every binary spread attains the upper bound in Theorem~\ref{muavg}, by Proposition~\ref{murigid}. In arbitrary characteristic there is an exact average for the whole spectrum.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[Mean spectrum]
Put $h=q/p$. For $1\le t\le q$ and any function $f$ on $[0,t]$ we have
$$\frac1{\binom qt}\sum_{\#E=t}\sum_{s\ne0} f(b_s(E)) =\frac{q-1}{\binom qt}\sum_{n_0+\ldots+n_{p-1}=t} \left(\prod_{a=0}^{p-1}\binom h{n_a}\right) f\left(\left|\sum_{a=0}^{p-1}n_a e_p(a)\right|\right)$$
where $0\le n_a\le h$. In particular
$$\frac1{\binom qt}\sum_{\#E=t} c(E)=(q-1)p\frac{\binom ht}{\binom qt}$$
with $\binom ht=0$ if $t>h$. Both averages have the same values when restricted to sets containing one prescribed index.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
Fix $s\ne0$. Since $A\mapsto As$ is bijective, each value of $s^tAs$ occurs $h$ times. Counting subsets by their numbers in the $p$ classes gives the first formula. Taking $f$ to be the indicator of $t$ gives the second. To condition on one prescribed index, the answer for this $s$ is the same whichever index is chosen. Indeed permute within classes and translate the class labels in $\mathbb F_p$, which multiplies the complex sum by a common phase. Averaging over the prescribed index consequently gives the unrestricted answer.
\end{proof}

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|c|}\hline
\textcolor{glowblue}{Order} & \textcolor{glowblue}{Characteristic} & \textcolor{glowblue}{$t=2$} & \textcolor{glowblue}{$t=3$} & \textcolor{glowblue}{$t=4$} & \textcolor{glowblue}{$t=5$}\\
\hline
$8$ & $2$ & $3$ & $1$ & $1/5$ & $0$\\
\hline
$9$ & $3$ & $2$ & $2/7$ & $0$ & $0$\\
\hline
$16$ & $2$ & $7$ & $3$ & $15/13$ & $5/13$\\
\hline
$25$ & $5$ & $4$ & $12/23$ & $12/253$ & $4/1771$\\
\hline
$27$ & $3$ & $8$ & $56/25$ & $14/25$ & $14/115$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 17.}} Exact mean excess in a spread. The characteristic controls how many copies of the same phase can occur in a fixed direction.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

Thus the mean loss depends only on the order and characteristic. Applying the formula to indicator functions and using Theorem~\ref{muomit} gives the mean multiplicity of each normal eigenvalue. The least positive eigenvalue is a different statistic. It measures the noise amplification in recovering the part orthogonal to the kernel, even when full recovery is impossible.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Sharp gain on the observable space]\label{spreadgain}
Let $2\le t\le q$. Write $t=uh+r$ with $0\le r<h$ and put $w=e_p(1)$. Define
$$B_t=\begin{cases}
\sqrt{t^2-4(t-1)\sin^2(\pi/p)} & t\le h,\\
|h(1+w+\ldots+w^{u-1})+rw^u| & t>h
\end{cases}$$
The minimum, over the sets $E$ of size $t$, of the least strictly positive eigenvalue of the normal operator on spin covariances is $(t-B_t)/q$. The minimum is unchanged if one prescribed index must be omitted.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
For each nonzero $s$ we can choose any $t$ terms among $h$ copies of each $p$th root. We seek the largest modulus strictly below $t$. When $t\le h$ the terms must involve at least 2 distinct roots. At least $t-1$ unordered pairs then have different values, since a class of size $a$ with $0<a<t$ gives $a(t-a)\ge t-1$. For unit numbers $v_1,\ldots,v_t$,
$$\left|\sum_j v_j\right|^2=t^2-\sum_{j<k}|v_j-v_k|^2$$
and each differing pair contributes at least $4\sin^2(\pi/p)$ to the subtracted sum. Take $t-1$ copies of one root and one of a neighboring root for equality.

When $t>h$ all sums have modulus below $t$. If $t=q$ they vanish. Otherwise a nonzero sum exists, since one can choose 2 subsets differing by an exchange of distinct roots. For a maximizing sum project onto its direction. The chosen roots must maximize this projection as well. In decreasing order of projection one takes the roots in order of increasing angular distance from the direction, taking all $h$ copies before moving to the next root. Ties may be decided either way, since the modulus is at least the projection and cannot exceed its maximum. The full classes are consecutive on the circle and the partial class, if present, is adjacent. Rotation and reflection give the stated modulus.

In both cases the classes can be rotated to include any prescribed index, choosing the representatives freely within classes. The positive entries of the list in Theorem~\ref{muomit} are bounded below by $(t-B_t)/q$. A magnitude $t$ contributes zero and $2t/q$, so it causes no smaller positive entry. The bound is attained by choosing the subset for a single fixed $s$ as above. For $t<q$ the indicated eigenvalue is below $1$ and cannot be canceled. For $t=q$ the reference alone has positive eigenvalue $1$. This proves sharpness.
\end{proof}

For a binary spread the minimum is $2/q$ through $t=h+1$ and $2(t-h)/q$ thereafter. Even while the kernel grows, the smallest gain on its orthogonal complement stays at least as large as for the original family with the identity omitted.

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (0.0916,0) rectangle (0.7412,0.5125);
\node[] at (0.4164,-0.27) {$2$};
\fill[glowblue] (0.9245,0) rectangle (1.5741,0.5125);
\node[] at (1.2493,-0.27) {$3$};
\fill[glowblue] (1.7573,0) rectangle (2.407,0.5125);
\node[] at (2.0821,-0.27) {$4$};
\fill[glowblue] (2.5902,0) rectangle (3.2398,0.5125);
\node[] at (2.915,-0.27) {$5$};
\fill[glowblue] (3.423,0) rectangle (4.0727,1.025);
\node[] at (3.7479,-0.27) {$6$};
\fill[glowblue] (4.2559,0) rectangle (4.9055,1.5375);
\node[] at (4.5807,-0.27) {$7$};
\fill[glowblue] (5.0888,0) rectangle (5.7384,2.05);
\node[] at (5.4136,-0.27) {$8$};
\draw[black!53] (0,0) to (5.83,0);
\node[] at (2.915,2.37) {$q=8$};
\fill[sea] (6.9928,0) rectangle (7.2959,0.2562);
\node[] at (7.1443,-0.27) {$2$};
\fill[sea] (7.3814,0) rectangle (7.6846,0.2562);
\node[] at (7.533,-0.27) {$3$};
\fill[sea] (7.7701,0) rectangle (8.0732,0.2562);
\node[] at (7.9217,-0.27) {$4$};
\fill[sea] (8.1588,0) rectangle (8.4619,0.2562);
\node[] at (8.3103,-0.27) {$5$};
\fill[sea] (8.5474,0) rectangle (8.8506,0.2562);
\node[] at (8.699,-0.27) {$6$};
\fill[sea] (8.9361,0) rectangle (9.2392,0.2562);
\node[] at (9.0877,-0.27) {$7$};
\fill[sea] (9.3248,0) rectangle (9.6279,0.2562);
\node[] at (9.4763,-0.27) {$8$};
\fill[sea] (9.7134,0) rectangle (10.0166,0.2562);
\node[] at (9.865,-0.27) {$9$};
\fill[sea] (10.1021,0) rectangle (10.4052,0.5125);
\node[] at (10.2537,-0.27) {$10$};
\fill[sea] (10.4908,0) rectangle (10.7939,0.7687);
\node[] at (10.6423,-0.27) {$11$};
\fill[sea] (10.8794,0) rectangle (11.1826,1.025);
\node[] at (11.031,-0.27) {$12$};
\fill[sea] (11.2681,0) rectangle (11.5712,1.2812);
\node[] at (11.4197,-0.27) {$13$};
\fill[sea] (11.6568,0) rectangle (11.9599,1.5375);
\node[] at (11.8083,-0.27) {$14$};
\fill[sea] (12.0454,0) rectangle (12.3486,1.7937);
\node[] at (12.197,-0.27) {$15$};
\fill[sea] (12.4341,0) rectangle (12.7372,2.05);
\node[] at (12.5857,-0.27) {$16$};
\draw[black!53] (6.95,0) to (12.78,0);
\node[] at (9.865,2.37) {$q=16$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 31.}} Sharp lower envelope of the smallest positive eigenvalue by number of omissions, on the same vertical scale from $0$ to $1$. The last bar represents the reference alone.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

We next compute the distribution of $c(E)$ itself. It is important here that the same set $E$ is used for every $s$. For a nonempty finite set in a vector space over $\mathbb F_p$ call the dimension of the span of its differences its affine dimension.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[Binary spreads]\label{spreadbinary}
For $p=2$ the map $A\mapsto\operatorname{diag} A$ is a bijection from $\mathcal A$ to $\mathbb F_2^m$. If the diagonal vectors of the omitted matrices have affine dimension $r$, then
$$c(E)=2^{m-r}-1$$
without any additivity assumption on the spread.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
For distinct $A,B$ apply Theorem~\ref{B} to the translated spread $\mathcal A-A$. The form $s^t(B-A)s$ vanishes on exactly half the vectors, including zero. Since it is the linear form with coefficient vector $\operatorname{diag}(B-A)$, the diagonal vectors are distinct. Their number gives bijectivity. The simultaneous equations in Theorem~\ref{spreadmulti} cut out the orthogonal complement of the difference span. Removing zero gives the formula.
\end{proof}

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!32] (0,0) to (2.13,0);
\draw[black!32] (0,0) to (0,1.68);
\draw[black!32] (0,0) to (0.9,0.72);
\draw[black!32] (2.13,0) to (2.13,1.68);
\draw[black!32] (2.13,0) to (3.03,0.72);
\draw[black!32] (0,1.68) to (2.13,1.68);
\draw[black!32] (0,1.68) to (0.9,2.4);
\draw[black!32] (2.13,1.68) to (3.03,2.4);
\draw[black!32] (0.9,0.72) to (3.03,0.72);
\draw[black!32] (0.9,0.72) to (0.9,2.4);
\draw[black!32] (3.03,0.72) to (3.03,2.4);
\draw[black!32] (0.9,2.4) to (3.03,2.4);
\filldraw[glowblue] (0,0) circle (0.14);
\filldraw[glowblue] (2.13,0) circle (0.14);
\filldraw[glowblue] (0,1.68) circle (0.14);
\filldraw[glowblue] (2.13,1.68) circle (0.14);
\filldraw[fill=white,draw=black!48] (0.9,0.72) circle (0.14);
\filldraw[fill=white,draw=black!48] (3.03,0.72) circle (0.14);
\filldraw[fill=white,draw=black!48] (0.9,2.4) circle (0.14);
\filldraw[fill=white,draw=black!48] (3.03,2.4) circle (0.14);
\node[] at (1.5,-0.4) {$r=2,\ c(E)=1$};
\draw[black!32] (7.05,0) to (9.18,0);
\draw[black!32] (7.05,0) to (7.05,1.68);
\draw[black!32] (7.05,0) to (7.95,0.72);
\draw[black!32] (9.18,0) to (9.18,1.68);
\draw[black!32] (9.18,0) to (10.08,0.72);
\draw[black!32] (7.05,1.68) to (9.18,1.68);
\draw[black!32] (7.05,1.68) to (7.95,2.4);
\draw[black!32] (9.18,1.68) to (10.08,2.4);
\draw[black!32] (7.95,0.72) to (10.08,0.72);
\draw[black!32] (7.95,0.72) to (7.95,2.4);
\draw[black!32] (10.08,0.72) to (10.08,2.4);
\draw[black!32] (7.95,2.4) to (10.08,2.4);
\filldraw[glowblue] (7.05,0) circle (0.14);
\filldraw[glowblue] (9.18,0) circle (0.14);
\filldraw[glowblue] (7.05,1.68) circle (0.14);
\filldraw[fill=white,draw=black!48] (9.18,1.68) circle (0.14);
\filldraw[glowblue] (7.95,0.72) circle (0.14);
\filldraw[fill=white,draw=black!48] (10.08,0.72) circle (0.14);
\filldraw[fill=white,draw=black!48] (7.95,2.4) circle (0.14);
\filldraw[fill=white,draw=black!48] (10.08,2.4) circle (0.14);
\node[] at (8.55,-0.4) {$r=3,\ c(E)=0$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 32.}} Four omitted binary settings marked by their diagonal vectors. On the left the marked vertices lie in a plane. On the right their differences span the whole cube over $\mathbb F_2$.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

For odd $p$ the corresponding argument uses a sum over a space of forms. Suppose the spread is additive, hence a vector space of dimension $m$ over $\mathbb F_p$. Fix $A_0\in E$ and put $X=\operatorname{span}_{\mathbb F_p}\{A-A_0:A\in E\}$. Write $\mathbb P(X)$ for its lines, represented by any nonzero matrices on them.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Additive spreads in odd characteristic]\label{spreadodd}
Let $r=\dim X$. For odd $m$ we have $c(E)=p^{m-r}-1$. For even $m$ we have
$$c(E)=p^{m-r}-1+(p-1)p^{m/2-r} \sum_{[B]\in\mathbb P(X)}\eta\big((-1)^{m/2}\det B\big)$$
where $\eta$ is the quadratic character of $\mathbb F_p$. The sign on each line is independent of its representative.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
The equations in Theorem~\ref{spreadmulti} say that the linear functional $B\mapsto s^tBs$ vanishes on $X$. Summing its character gives
$$c(E)+1=p^{-r}\sum_{B\in X}\sum_{s\in V}e_p(s^tBs)$$
with the added term coming from $s=0$. The zero matrix contributes $p^{m-r}$. Every other $B$ is an invertible spread matrix. By diagonalization as in Theorem~\ref{B}, the inner sum at $aB$ for $a\in\mathbb F_p^\times$ is $g^m\eta(\det B)\eta(a)^m$ with $g^2=\eta(-1)p$. Summing over $a$ gives zero for odd $m$ and $(p-1)p^{m/2}\eta((-1)^{m/2}\det B)$ for even $m$. In the latter case scaling the representative multiplies the determinant by a square, as required.
\end{proof}

At $q=9$ the $12$ affine lines give $12$ possible omitted triples of affine dimension $1$. By Theorem~\ref{B}, half of the $4$ directions have $c(E)=4$ and half have $c(E)=0$. Thus $6$ triples have excess $4$. The other $78$ have excess zero, since the difference span of a noncollinear triple is the whole spread. This last assertion also follows by fixing $s\ne0$ and using the bijection $A\mapsto As$.

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{Triple} & \textcolor{glowblue}{Count} & \textcolor{glowblue}{Excess} & \textcolor{glowblue}{Kernel size}\\
\hline
Line, first sign & $6$ & $4$ & $12$\\
\hline
Line, second sign & $6$ & $0$ & $8$\\
\hline
Noncollinear & $72$ & $0$ & $8$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 18.}} Omitted triples at order $9$ in the additive case. The $84$ choices account for a total excess of $24$, hence a mean of $2/7$.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

To count sets of given affine dimension, let
$$\binom{m}{r}_p=\prod_{j=0}^{r-1}\frac{p^m-p^j}{p^r-p^j}$$
denote the number of linear subspaces of dimension $r$ in $\mathbb F_p^m$. Indeed we count ordered independent lists of length $r$ and divide by the number of bases of one subspace.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}[Distribution of the kernel dimension]\label{spreadlaw}
Take any binary spread, or an additive spread with $p,m$ odd. Define the integers $a_r(t)$ recursively for $0\le r\le m$ by
$$a_r(t)=\binom{p^r}t-\sum_{j=0}^{r-1}p^{r-j}\binom{r}{j}_p a_j(t)$$
For $1\le t\le q$ the number of omitted sets of size $t$ with kernel dimension $(t-2)(q-1)+p^{m-r}-1$ is
$$p^{m-r}\binom{m}{r}_p a_r(t)$$
If one prescribed setting must be among the omissions, multiply the count by $t/q$.
\end{corollary}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
Use the diagonal labels of Proposition~\ref{spreadbinary} or the vector space of Theorem~\ref{spreadodd}. Each subset has a unique affine span. The number of affine $j$-spaces in an affine $r$-space is the number of directions times the number of cosets, giving $p^{r-j}\binom{r}{j}_p$. Subtracting the subsets with smaller span leaves $a_r(t)$ subsets spanning the given space. Choosing its location gives the formula. Finally translations of the labels preserve affine dimension and act transitively on the points. Counting incidences with the $t$ chosen points gives the last factor.
\end{proof}

At $q=8$ the $70$ sets of $4$ omitted indices consist of $14$ affine planes and $56$ sets of full affine dimension. The respective kernel dimensions are $15$ and $14$. At $q=27$ for the field spread there are $117$ collinear triples with kernel dimension $34$ and $2808$ other triples with kernel dimension $28$. The program \texttt{omissions.py} checks the distributions and the sharp gain on finite examples.

\section{Six spin components}

Return to the gas with $6$ equally populated components. An excitation at fixed wave number has one density amplitude and $5$ complex spin amplitudes. Preparing a state with no density fluctuation leaves $5$ powers and $10$ complex cross correlations to determine. Degeneracy of the spin velocities provides no additional spectral separation. The controlled measurements here are a model of the readout, with known phases and a reproducible covariance.

At order $6$ we use the Bj\"orck sequence \cite{Bjorck} and its conjugate. A cyclic shift $R$ acts by $(Rz)_j=z_{j-1}$ with indices modulo $6$. The choice of $4$ masks and the rank computation concern the compressed covariance problem.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[$6$ channels]
Take $G=\mathbb Z_6$, the positive Fourier convention, and
$$d=\frac{1-\sqrt3}{2}+i\sqrt{\frac{\sqrt3}{2}}, \qquad b=(1,id,-d,-i,-d^{-1},id^{-1})$$
The $4$ masks
$$b,\quad\bar b,\quad R\bar b,\quad R^2\bar b$$
give flat commuting mixers. With the reference, they identify all covariances annihilating $\mathbf1$ in the optimal $5$ settings.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
First $|d|^2=(1-\sqrt3)^2/4+\sqrt3/2=1$. Since $d+d^{-1}=1-\sqrt3$, it satisfies $f(d)=0$ for
$$f(X)=X^4-2X^3-2X+1$$
The polynomial is minimal because $\mathbb Q(\sqrt3)$ is real whereas $d$ is nonreal and quadratic over that field. The other real embedding of $\mathbb Q(\sqrt3)$ yields a real root of $X+1/X=1+\sqrt3$, so $\mathbb Q(d)$ has a real embedding and cannot contain $i$. Thus adjoining $i$ doubles the degree.

To check flatness, consider $b(X,Y)=(1,YX,-X,-Y,-1/X,Y/X)$ and put $Y^2=-1$. The sums of ratios $\sum_j b_j/b_{j+s}$ for $s=1,2,3$ are respectively
$$0,\qquad X^2+X^{-2}-2X-2X^{-1},\qquad 0$$
The middle expression is $f(X)/X^2$. The other $2$ nonzero shifts are complex conjugates of those at $1$ and $2$ for unit entries. Hence the autocorrelations vanish and conjugation and cyclic shift preserve vanishing. Proposition~\ref{flatmask} proves flatness.

There is a ring homomorphism from $\mathbb{Z}[d,d^{-1},i]$ to $\mathbb{F}_{37}$ given by $d\mapsto7$ and $i\mapsto6$. Indeed $f(7)=0$ and $6^2=-1$ in this field. The degree computations show that reduction modulo the $2$ monic equations accounts for all relations, since the $8$ monomials $d^a i^b$ for $0\le a<4,\ 0\le b<2$ are independent over $\mathbb Q$. Also $d^{-1}$ is integral by the constant term of $f$.

Conjugation of the mask before reduction means replacing $d,i$ by $d^{-1},-i$. For each shift, form the $4$ columns by scanning $j=1,\ldots,5$ and omitting $6-s$. Substituting the $4$ reduced rows $z_r$ in the finite formula gives
$$\sum_{\pi\in\mathfrak S_4}\operatorname{sgn}(\pi)
\prod_{r=1}^4\frac{z_{r,j_{\pi(r)}}}{z_{r,j_{\pi(r)}+s}}
=
\begin{cases}
10,&s=1,5,\\
3,&s=2,4,\\
33,&s=3
\end{cases}\ (37)$$
where subscripts are read modulo $6$. None of the determinants can vanish in characteristic zero. Lemma~\ref{lem:rank} and Theorem~\ref{A} give the claim.
\end{proof}

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\filldraw[fill=white,draw=black!27] (0,1.19) circle (0.49);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0,1.19) to (0.4802,1.19);
\filldraw[fill=white,draw=black!27] (1.71,1.19) circle (0.49);
\draw[glowblue,line width=1.1pt,->,>=stealth] (1.71,1.19) to (1.2631,1.0142);
\filldraw[fill=white,draw=black!27] (3.42,1.19) circle (0.49);
\draw[glowblue,line width=1.1pt,->,>=stealth] (3.42,1.19) to (3.5958,0.7431);
\filldraw[fill=white,draw=black!27] (5.13,1.19) circle (0.49);
\draw[glowblue,line width=1.1pt,->,>=stealth] (5.13,1.19) to (5.13,0.7098);
\filldraw[fill=white,draw=black!27] (6.84,1.19) circle (0.49);
\draw[glowblue,line width=1.1pt,->,>=stealth] (6.84,1.19) to (7.0158,1.6369);
\filldraw[fill=white,draw=black!27] (8.55,1.19) circle (0.49);
\draw[glowblue,line width=1.1pt,->,>=stealth] (8.55,1.19) to (8.9969,1.0142);
\node[] at (-1.48,1.19) {$b$};
\filldraw[fill=white,draw=black!27] (0,0) circle (0.49);
\draw[glowgold,line width=1.1pt,->,>=stealth] (0,0) to (0.3396,-0.3396);
\filldraw[fill=white,draw=black!27] (1.71,0) circle (0.49);
\draw[glowgold,line width=1.1pt,->,>=stealth] (1.71,0) to (2.1503,-0.1917);
\filldraw[fill=white,draw=black!27] (3.42,0) circle (0.49);
\draw[glowgold,line width=1.1pt,->,>=stealth] (3.42,0) to (3.2283,-0.4403);
\filldraw[fill=white,draw=black!27] (5.13,0) circle (0.49);
\draw[glowgold,line width=1.1pt,->,>=stealth] (5.13,0) to (5.4696,0.3396);
\filldraw[fill=white,draw=black!27] (6.84,0) circle (0.49);
\draw[glowgold,line width=1.1pt,->,>=stealth] (6.84,0) to (7.2803,0.1917);
\filldraw[fill=white,draw=black!27] (8.55,0) circle (0.49);
\draw[glowgold,line width=1.1pt,->,>=stealth] (8.55,0) to (8.3583,0.4403);
\node[] at (-1.48,0) {$Fb$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 33.}} The input phases and their normalized Fourier transform both have modulus one. Thus a single input component gives equal intensity at all $6$ outputs of the mixer.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

The program \texttt{check\_yb.py} performs the modular check. Using the real space of self-adjoint matrices on the $5$ spin modes, \texttt{tomography.py} finds rank $25$ and least gain $0.2099079436$ for the full measurement map.

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (0.0578,0) rectangle (0.4673,2.0143);
\fill[glowblue] (0.5827,0) rectangle (0.9923,1.1073);
\fill[glowblue] (1.1078,0) rectangle (1.5173,0.9395);
\fill[glowblue] (1.6328,0) rectangle (2.0423,0.3219);
\draw[black!53] (0,0) to (2.1,0);
\node[] at (1.05,-0.36) {$s=1$};
\fill[glowblue] (2.7578,0) rectangle (3.1673,1.6971);
\fill[glowblue] (3.2828,0) rectangle (3.6923,1.5146);
\fill[glowblue] (3.8077,0) rectangle (4.2172,0.8118);
\fill[glowblue] (4.3328,0) rectangle (4.7423,0.6605);
\draw[black!53] (2.7,0) to (4.8,0);
\node[] at (3.75,-0.36) {$s=2$};
\fill[glowgold] (5.4578,0) rectangle (5.8673,1.7456);
\fill[glowgold] (5.9828,0) rectangle (6.3923,1.3232);
\fill[glowgold] (6.5078,0) rectangle (6.9173,1.0595);
\fill[glowgold] (7.0328,0) rectangle (7.4423,0.5907);
\draw[black!53] (5.4,0) to (7.5,0);
\node[] at (6.45,-0.36) {$s=3$};
\fill[sea] (8.1578,0) rectangle (8.5673,1.6971);
\fill[sea] (8.6828,0) rectangle (9.0923,1.5146);
\fill[sea] (9.2078,0) rectangle (9.6173,0.8118);
\fill[sea] (9.7328,0) rectangle (10.1423,0.6605);
\draw[black!53] (8.1,0) to (10.2,0);
\node[] at (9.15,-0.36) {$s=4$};
\fill[sea] (10.8578,0) rectangle (11.2673,2.0143);
\fill[sea] (11.3828,0) rectangle (11.7923,1.1073);
\fill[sea] (11.9078,0) rectangle (12.3173,0.9395);
\fill[sea] (12.4328,0) rectangle (12.8422,0.3219);
\draw[black!53] (10.8,0) to (12.9,0);
\node[] at (11.85,-0.36) {$s=5$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 34.}} The $4$ singular values of $W_s/\sqrt6$ at each nonzero shift, in decreasing order and on a common scale. Opposite shifts have identical singular values.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

The preceding experiment uses commuting mixers and a separate reference. If arbitrary site phases are available, what happens when all $5$ settings are built from the same Hadamard matrix? For instance, multiply column $j$ by $w=e^{2\pi i/3}$ at setting $j$, with $1\le j\le5$. The phase is the same at each step. We compare the cyclic table and the table of Tao. The answer depends both on the table and on which detectors survive.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[A resonance at the cyclic table]\label{sixcyclic}
With $H=F_{\mathbb Z_6}/\sqrt6$ and $U_j=HD_j(w)$ for $1\le j\le5$ the full measurements have real rank $23$ on self-adjoint spin covariances. Thus even with all detectors working there is a kernel of dimension $2$.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
Use $\mathcal X_{\mathbf1}$ of Definition~\ref{missingmode}, so entries in opposite directions are independent before imposing row and column sums. For $s\ne0$ put $x_j=X_{j,j+s}$ and $b_s=\sum_j x_j$. Indices in this calculation are taken modulo $6$. The Fourier coefficients of a zero reading vector at step $j$ give
$$b_s+(w-1)x_j+(\bar w-1)x_{j-s}=0,\qquad 1\le j\le5$$
and the constant coefficient requires zero trace. In particular $h_j=x_j-b_s/3$ satisfies $h_j=\bar w h_{j-s}$ except at $j=0$.

For $s=1,2,4,5$ each cycle of addition by $s$ has length divisible by $3$. The omitted equation on the cycle through zero follows from the others. Therefore the sum of $h$ on each cycle vanishes. Since $\sum h_j=-b_s$, we have $b_s=0$. The diagonal is determined by the row sums, so its trace is $-\sum_{s\ne0} b_s$. This gives $b_3=0$ as well. At $s=3$ the $2$ cycles avoiding zero have length $2$, forcing $h$ to vanish on them. On the last cycle we have $h_3=\bar w h_0$, and its sum must be zero. Thus this shift contributes nothing.

Write $x^{(s)}$ for the vector at shift $s$. On the other $4$ shifts the allowed characters $j\mapsto e^{2\pi i kj/6}$ have $ks=4\ (6)$. Their frequency sets in order of increasing $s$ are
$$\{4\},\qquad \{2,5\},\qquad\{1,4\},\qquad\{2\}$$
giving $6$ free coefficients. The remaining column equations read
$$\sum_{s\ne0}\left(x^{(s)}_j-x^{(s)}_{j-s}\right)=0$$
and give one relation at each of the $4$ different frequencies since the factor $1-w$ never vanishes. Hence the complex kernel dimension is $6-4=2$, as required.
\end{proof}

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{Base table} & \textcolor{glowblue}{Complex phases at changed site} & \textcolor{glowblue}{Rank} & \textcolor{glowblue}{Real loss}\\
\hline
Fourier & $e^{2\pi i/3}$ & $23$ & $2$\\
\hline
Target rank &  & $25$ & $0$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 19.}} One altered site per setting at order $6$. The Fourier experiment fails before any output is erased.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

We give a way to check all individual detector patterns using one inverse. It applies to other orders as well. For $N-1$ settings write $y_{jh}$ for the readings, using detector labels $0,\ldots,N-1$. Define the difference map
$$M\longmapsto (y_{jh}-y_{j,N-1})_{j,\ 0\le h<N-1}$$
between spaces of dimension $d=(N-1)^2$. Every difference is unaffected by adding a constant within one output vector.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}[The weights of the trace]\label{traceweights}
Suppose this difference map is invertible on the spin space. There is a unique array $W$ with zero row sums such that
$$Tr\,M=\sum_{jh}W_{jh}y_{jh}$$
for every spin input. The following tests for $d$ surviving readings are exact.
\begin{enumerate}[itemsep=1pt,parsep=0pt]
\item If one detector $l_j$ is lost at each setting, recovery holds precisely when $\sum_j W_{j,l_j}\ne1$.
\item With one full setting, a loss of $2$ detectors $u,v$ at another setting $j$ and one loss everywhere else, recovery holds precisely when $W_{ju}\ne W_{jv}$.
\end{enumerate}
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
Compose the inverse difference map with the trace to get the coefficients on the first $N-1$ detectors of each setting. Give the last detector weight minus their sum. Conversely any such identity gives those same coefficients, proving uniqueness.

The range of the full map consists of the arrays with identical row sums $s$ and $\sum W_{jh}y_{jh}=s$. Indeed for any such array reconstruct from its differences. The resulting readings have the given differences and the given trace, which determine each row uniquely. This also proves the range description on the complexification.

For vanishing retained readings in the first case the missing entries must all be $s$. Their weighted sum gives $s\sum_j W_{j,l_j}=s$. Thus a nonzero array exists exactly in the exceptional case. In the second case the full setting forces $s=0$. Only the $2$ entries in the specified row can survive, and they must be opposite. A nonzero choice is possible precisely for equal weights.
\end{proof}

For the first pattern the same calculation recovers an unknown trace from the partial readings. If $s_j$ is the sum of the survivors in row $j$, fill the gap there with $s-s_j$. The equation for $s$ becomes
$$\left(1-\sum_jW_{j,l_j}\right)s =\sum_j\sum_{h\ne l_j}(W_{jh}-W_{j,l_j})y_{jh}$$
so the size of the denominator matters in addition to its nonvanishing.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Tao at the third roots]\label{taoscan}
Let $H$ be Tao's normalized matrix with first row and column constant and core $(w^{\eta(x-y)}/\sqrt6)_{x,y\in\mathbb F_5}$ for the quadratic character $\eta$, with $\eta(0)=0$. Number the constant row and column by $0$ and the remaining ones by $1,\ldots,5$ in field order. Use the settings $HD_j(w)$ for $1\le j\le5$. Every one of the $6^5=7776$ choices of one missing detector per setting allows recovery. With one full setting and $25$ survivors, exactly $51840$ out of the $64800$ admissible choices allow recovery.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
Use the coordinate matrix $B=(e_1-e_0,\ldots,e_5-e_0)$ and $X=BZB^t$. We take the $25$ entries of $Z$ in row order. For an unnormalized row $v$ of a setting form
$$E(v)_{kl}=(v_k-v_0)(\bar v_l-\bar v_0),\qquad 1\le k,l\le5$$
as a row of $25$ coefficients. Its product with the column of entries is $6$ times the corresponding reading. Write $E_{jh}$ for this row at detector $h$ in setting $j$. Let $F_0$ have rows $E_{jh}-E_{j5}$, ordered first by $j$ and then by $h=0,\ldots,4$. The trace times $6$ has coefficient row $b_{kl}=6(1+\delta_{kl})$.

Here is the arithmetic certificate for this matrix. Use the ring $\mathbb Z[w]$ with $w^2=-1-w$, and reduce modulo $13$ with $w=3$ after interpreting conjugation as inversion on roots. The determinant of $F_0$ reduces to $6$. Over $\mathbb Z[w]$ itself the identity $\sum W_{jh}E_{jh}=b$ holds with
$$W=2\begin{pmatrix}
-1&-1&1&0&0&1\\
-1&1&-1&1&0&0\\
-1&0&1&-1&1&0\\
-1&0&0&1&-1&1\\
-1&1&0&0&1&-1
\end{pmatrix}$$
where the $5$ core labels occur in the order $0,1,2,3,4$ after the border. To verify the entries, write $a_{hk}=\eta(h-k)$ off the border with $a_{h0}=a_{0k}=0$ in site labels. Put $u_k=a_{hk}+[k=j]$. In each row use
$$E_{jh,kl}=w^{u_k-u_l}-w^{u_k}-w^{-u_l}+1$$
and replace the $3$ possible powers by the coefficient pairs $(1,0),(0,1),(-1,-1)$. For the determinant, replace these powers by $1,3,9$ and eliminate in column order. The program \texttt{tao6.py} performs both checks.

Since $F_0$ is invertible, Lemma~\ref{traceweights} applies. A sum of $5$ entries selected from the indicated rows is an even integer, so can never be one. In each row precisely $3$ of the $15$ pairs have equal weights. There are $5$ choices for the full setting and $4$ for the double loss, leaving $3$ single losses. Thus $5\cdot4\cdot12\cdot6^3=51840$ patterns succeed in the second case.
\end{proof}

The parity argument gives a lower bound of one on the absolute denominator in the trace formula. It also shows why the second kind of loss poses a different problem. We can remove the coincidences within the rows by allowing more than one site phase to change.

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowgold!97] (0.0115,1.8515) rectangle (0.4485,2.2885);
\node[white] at (0.23,2.07) {$-1$};
\fill[glowgold!97] (0.4715,1.8515) rectangle (0.9085,2.2885);
\node[white] at (0.69,2.07) {$-1$};
\fill[glowblue!97] (0.9315,1.8515) rectangle (1.3685,2.2885);
\node[white] at (1.15,2.07) {$1$};
\fill[black!5] (1.3915,1.8515) rectangle (1.8285,2.2885);
\fill[black!5] (1.8515,1.8515) rectangle (2.2885,2.2885);
\fill[glowblue!97] (2.3115,1.8515) rectangle (2.7485,2.2885);
\node[white] at (2.53,2.07) {$1$};
\fill[glowgold!97] (0.0115,1.3915) rectangle (0.4485,1.8285);
\node[white] at (0.23,1.61) {$-1$};
\fill[glowblue!97] (0.4715,1.3915) rectangle (0.9085,1.8285);
\node[white] at (0.69,1.61) {$1$};
\fill[glowgold!97] (0.9315,1.3915) rectangle (1.3685,1.8285);
\node[white] at (1.15,1.61) {$-1$};
\fill[glowblue!97] (1.3915,1.3915) rectangle (1.8285,1.8285);
\node[white] at (1.61,1.61) {$1$};
\fill[black!5] (1.8515,1.3915) rectangle (2.2885,1.8285);
\fill[black!5] (2.3115,1.3915) rectangle (2.7485,1.8285);
\fill[glowgold!97] (0.0115,0.9315) rectangle (0.4485,1.3685);
\node[white] at (0.23,1.15) {$-1$};
\fill[black!5] (0.4715,0.9315) rectangle (0.9085,1.3685);
\fill[glowblue!97] (0.9315,0.9315) rectangle (1.3685,1.3685);
\node[white] at (1.15,1.15) {$1$};
\fill[glowgold!97] (1.3915,0.9315) rectangle (1.8285,1.3685);
\node[white] at (1.61,1.15) {$-1$};
\fill[glowblue!97] (1.8515,0.9315) rectangle (2.2885,1.3685);
\node[white] at (2.07,1.15) {$1$};
\fill[black!5] (2.3115,0.9315) rectangle (2.7485,1.3685);
\fill[glowgold!97] (0.0115,0.4715) rectangle (0.4485,0.9085);
\node[white] at (0.23,0.69) {$-1$};
\fill[black!5] (0.4715,0.4715) rectangle (0.9085,0.9085);
\fill[black!5] (0.9315,0.4715) rectangle (1.3685,0.9085);
\fill[glowblue!97] (1.3915,0.4715) rectangle (1.8285,0.9085);
\node[white] at (1.61,0.69) {$1$};
\fill[glowgold!97] (1.8515,0.4715) rectangle (2.2885,0.9085);
\node[white] at (2.07,0.69) {$-1$};
\fill[glowblue!97] (2.3115,0.4715) rectangle (2.7485,0.9085);
\node[white] at (2.53,0.69) {$1$};
\fill[glowgold!97] (0.0115,0.0115) rectangle (0.4485,0.4485);
\node[white] at (0.23,0.23) {$-1$};
\fill[glowblue!97] (0.4715,0.0115) rectangle (0.9085,0.4485);
\node[white] at (0.69,0.23) {$1$};
\fill[black!5] (0.9315,0.0115) rectangle (1.3685,0.4485);
\fill[black!5] (1.3915,0.0115) rectangle (1.8285,0.4485);
\fill[glowblue!97] (1.8515,0.0115) rectangle (2.2885,0.4485);
\node[white] at (2.07,0.23) {$1$};
\fill[glowgold!97] (2.3115,0.0115) rectangle (2.7485,0.4485);
\node[white] at (2.53,0.23) {$-1$};
\node[] at (1.38,-0.34) {$W/2$};
\draw[glowgold] (5,1.97) to (6,1.97);
\filldraw[glowgold] (5,1.97) circle (0.084);
\filldraw[glowgold] (6,1.97) circle (0.084);
\draw[black!35] (8,2.07) to (9,2.07);
\filldraw[black!35] (8,2.07) circle (0.084);
\filldraw[black!35] (9,2.07) circle (0.084);
\draw[glowblue] (7,2.17) to (10,2.17);
\filldraw[glowblue] (7,2.17) circle (0.084);
\filldraw[glowblue] (10,2.17) circle (0.084);
\draw[glowgold] (5,1.51) to (7,1.51);
\filldraw[glowgold] (5,1.51) circle (0.084);
\filldraw[glowgold] (7,1.51) circle (0.084);
\draw[black!35] (9,1.61) to (10,1.61);
\filldraw[black!35] (9,1.61) circle (0.084);
\filldraw[black!35] (10,1.61) circle (0.084);
\draw[glowblue] (6,1.71) to (8,1.71);
\filldraw[glowblue] (6,1.71) circle (0.084);
\filldraw[glowblue] (8,1.71) circle (0.084);
\draw[glowgold] (5,1.05) to (8,1.05);
\filldraw[glowgold] (5,1.05) circle (0.084);
\filldraw[glowgold] (8,1.05) circle (0.084);
\draw[black!35] (6,1.15) to (10,1.15);
\filldraw[black!35] (6,1.15) circle (0.084);
\filldraw[black!35] (10,1.15) circle (0.084);
\draw[glowblue] (7,1.25) to (9,1.25);
\filldraw[glowblue] (7,1.25) circle (0.084);
\filldraw[glowblue] (9,1.25) circle (0.084);
\draw[glowgold] (5,0.59) to (9,0.59);
\filldraw[glowgold] (5,0.59) circle (0.084);
\filldraw[glowgold] (9,0.59) circle (0.084);
\draw[black!35] (6,0.69) to (7,0.69);
\filldraw[black!35] (6,0.69) circle (0.084);
\filldraw[black!35] (7,0.69) circle (0.084);
\draw[glowblue] (8,0.79) to (10,0.79);
\filldraw[glowblue] (8,0.79) circle (0.084);
\filldraw[glowblue] (10,0.79) circle (0.084);
\draw[glowgold] (5,0.13) to (10,0.13);
\filldraw[glowgold] (5,0.13) circle (0.084);
\filldraw[glowgold] (10,0.13) circle (0.084);
\draw[black!35] (7,0.23) to (8,0.23);
\filldraw[black!35] (7,0.23) circle (0.084);
\filldraw[black!35] (8,0.23) circle (0.084);
\draw[glowblue] (6,0.33) to (9,0.33);
\filldraw[glowblue] (6,0.33) circle (0.084);
\filldraw[glowblue] (9,0.33) circle (0.084);
\node[] at (7.5,-0.34) {Equal weights};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 35.}} In each row of the Tao experiment the $6$ outputs form $3$ pairs of equal weights. Losing one such pair in the setting with a double loss defeats reconstruction.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[All admissible losses at order $6$]\label{taofour}
With the same $H$ let the $5$ settings be $H\operatorname{Diag}(i^{b_{jk}})_k$ with exponent matrix
$$(b_{jk})=\begin{pmatrix}
0&3&2&1&1&3\\
0&2&0&0&2&3\\
0&3&2&3&2&0\\
0&1&2&1&0&3\\
0&2&1&3&2&1
\end{pmatrix}$$
Then every admissible pattern allows recovery. In particular exactly $72576$ of the $\binom{30}5$ patterns with $25$ survivors allow recovery.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
We give one finite certificate, with details of its reproduction. Use $F_0$ as above, with row entries $v_k=w^{a_{hk}}i^{b_{jk}}$. Work modulo the prime $p=65557$ with
$$w=30766,\qquad i=25850$$
after replacing conjugates of roots by inverses. Trial division up to $256$ checks primality. The substitutions satisfy $w^2+w+1=i^2+1=0$. They define a homomorphism on $\mathbb Z[w,i]$ since $\mathbb Q(w)=\mathbb Q(\sqrt{-3})$ does not contain $i$ and the $2$ monic equations therefore give a free basis $1,w,i,wi$. In this field elimination gives $\det F_0=62259$. To specify a short verification of the inverse, split $b F_0^{-1}$ into $5$ successive rows of length $5$ and append minus the row sum to each. In order $j=1,\ldots,5$ the resulting weights are
$$\begin{pmatrix}
65192&20655&57258&41769&15892&61462\\
52082&20657&24907&42891&25921&30213\\
62619&19239&24253&62895&62377&30845\\
65406&54247&42676&35682&57552&6665\\
49963&61894&7965&62199&54733&25474
\end{pmatrix}$$
in the field with $p$ elements. Multiplication by the coefficient rows checks the trace identity directly. Each row has distinct entries. For the other test start with $S_0=\{0\}$ and form
$$S_j=\{s+W_{jh}:s\in S_{j-1},\ 0\le h\le5\}$$
with addition modulo $p$. The last set has $7345$ elements and does not contain $1$. These finite operations are also implemented in \texttt{tao6.py}.

The determinant is a unit after reduction, so the reduction extends to the ring with that determinant inverted. Any equality between the complex trace weights in Lemma~\ref{traceweights}, or a sum equal to one, would persist in the finite field. Both types of equality have been excluded. The $7776$ patterns of the first type and $64800$ of the second account for all admissible minimal patterns by Definition~\ref{admissible}. Those with more survivors contain a minimal one. All other minimal patterns fail by the trace count.
\end{proof}

This calculation separates the effects of the table and the phases. At the third roots the cyclic table loses $2$ independent real parameters even without erasures. Tao's table at the same phases tolerates every single loss in each setting. The fourth-root masks on Tao's table additionally tolerate all double losses allowed by the trace count. The comparison concerns identifiability of the $5$ spin amplitudes through their covariance. None of the rank certificates implies that the controls have been implemented in a gas.

How small can the signal be when one detector fails at each setting? For each of the $7776$ choices, take the least singular value of the map from the spin covariance with its Frobenius norm to the $25$ retained readings with their Euclidean norm. We use the normalized bases and take the minimum over the choices. The gain drops from about $0.00415$ at the third roots to $5.83\cdot10^{-6}$ for the fourth roots of Theorem~\ref{taofour}.

The numerical gain improves by a factor of nearly $8$ with a second array allowing all admissible losses. A random search gives the array of exponents
$$(b_{jk})=\begin{pmatrix}
0&2&0&0&3&3\\
0&0&1&2&2&0\\
0&2&2&1&3&2\\
0&1&2&2&0&0\\
0&1&3&0&2&2
\end{pmatrix}$$
for the masks. With the same reduction modulo $65557$ we get $\det F_0=19769$. Each row of weights has distinct entries and $S_5$ has $7155$ elements, none equal to $1$.

Thus the proof of Theorem~\ref{taofour} applies unchanged. The program \texttt{tao6.py} checks the certificate exactly and computes the gains numerically.

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|}\hline
\textcolor{glowblue}{Five losses} & \textcolor{glowblue}{Admissible} & \textcolor{glowblue}{Third roots} & \textcolor{glowblue}{Fourth roots I} & \textcolor{glowblue}{Fourth roots II}\\
\hline
One per setting & $7776$ & $7776$ & $7776$ & $7776$\\
\hline
One full setting & $64800$ & $51840$ & $64800$ & $64800$\\
\hline
Total & $72576$ & $59616$ & $72576$ & $72576$\\
\hline
Least gain, one per setting & & $4.15\cdot10^{-3}$ & $5.83\cdot10^{-6}$ & $4.65\cdot10^{-5}$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 20.}} The $3$ choices of masks on Tao's table, in order of appearance. Both fourth-root arrays recover every admissible pattern. The third roots give the largest gain when each setting loses one detector.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

\section{Powers and translates of a mixer}\label{blocks}

Merkel, Riofr\'io, Flammia and Deutsch \cite{Mer} study the orbit of one observable under powers of a random unitary. In dimension $n$ its diagonal in an eigenbasis of the unitary stays fixed. On traceless matrices this leaves at least $n-2$ undetected directions, so the orbit is incomplete for $n>2$. Kech \cite{Ke} repeats a whole measurement under a fixed unitary evolution. For suitable dynamics, $n+1$ times suffice with a generic $n$-outcome measurement. Gonz\'alez Avella, Czartowski, Goyeneche and \.Zyczkowski \cite{GA} use powers of a single unitary to generate bases forming a projective $2$-design.

Here each power supplies an entire basis of measurements, the reference is available and the density mode is absent. We prescribe a flat mixer and ask exactly which choices of its parameters give recovery.

Repeated passage of a coherent excitation through a fixed optical element would be particularly convenient. The relevant power is a power of its unitary matrix, taken before the intensities are read. Once intensities have been formed, iterating the corresponding stochastic mixing would discard the interference terms that contain the correlations.

Let the field have odd order $q=p^m\ge5$. We fix the additive character
$$\psi(x)=\exp(2\pi i[Tr_{\mathbb{F}_q/\mathbb{F}_p}(x)]_p/p)$$
and take $F_{jt}=\psi(jt)/\sqrt q$ and the relative affine permutation $r(j)=uj+v$, with $u\ne0$. The mixers of interest here are bistochastic in the sense of \cite{finite}. All row and column sums have the same value. We ask how much can be learned by applying a single such mixer repeatedly.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Powers of a single affine quadratic mixer]\label{D}
Let $a\in\mathbb{F}_q^\times$, $P_r e_j=e_{r(j)}$ and $U=CP_r$ where $C_{ij}=q^{-1/2}\psi(a(i-j)^2)$. The reference and all positive powers of $U$ are informationally complete on the covariance model exactly when
$$m=1,\qquad u\in\{1,-1\}$$
In that case the first $p-2$ powers suffice.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
Let $F_t$ denote the Fourier column indexed by $t$. The character pairing gives
$$P_rF_t=\psi(-vt/u)F_{t/u},\quad CF_t=\gamma\psi(ht^2)F_t,\quad h=-1/(4a),\quad \gamma=q^{-1/2}\sum_x\psi(ax^2)$$
For the second identity set $x=i-j$ in the matrix product and complete the square in $ax^2-tx$. Expanding the squared modulus of the sum by shifts as in the quadratic ratio formula gives $|\gamma|=1$.

Conjugating $C$ by $P_r^j$ replaces $t$ by $t/u^j$ in its eigenvalue. The translation phases cancel. Multiplying the resulting diagonal operators gives
$$U^k=\gamma^kP_r^k F\operatorname{Diag}\big(\psi(h_k t^2)\big)_{t\in\mathbb{F}_q} F^*, \qquad h_k=h\sum_{j=1}^{k}u^{-2j}$$
The scalar and the known output permutation do not change the information. If $u^2\ne1$, the geometric sum returns to zero after $\operatorname{ord}(u^2)\le(q-1)/2$ steps. This is less than $q-2$, the necessary number of different masks by Lemma~\ref{lem:rank}.

If $u^2=1$, then $h_k=kh$ takes only $p$ values. For $m\ge2$, $p<q-2$ still rules out recovery. For $m=1$, the first $p-2$ values are nonzero and distinct. Theorem~\ref{B} proves sufficiency in this case.
\end{proof}

Theorem~\ref{D} distinguishes repetition from independent mask selection. At $q=p^2$ with $p$ odd exactly half of the deletions succeed by Theorem~\ref{B}, although no scalar-affine mixer in Theorem~\ref{D} realizes the task by iteration.

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (0.0885,0) rectangle (0.7158,0.3467);
\node[] at (0.4021,-0.27) {$1$};
\fill[glowblue] (0.8928,0) rectangle (1.5201,0.6933);
\node[] at (1.2064,-0.27) {$2$};
\fill[glowblue] (1.697,0) rectangle (2.3244,1.04);
\node[] at (2.0107,-0.27) {$3$};
\fill[glowblue] (2.5013,0) rectangle (3.1287,1.3867);
\node[] at (2.815,-0.27) {$4$};
\fill[glowblue] (3.3056,0) rectangle (3.933,1.7333);
\node[] at (3.6193,-0.27) {$5$};
\fill[glowblue] (4.1099,0) rectangle (4.7372,2.08);
\node[] at (4.4236,-0.27) {$6$};
\node[] at (5.2279,-0.27) {$7$};
\draw[black!53] (0,0) to (5.63,0);
\node[] at (2.815,2.4) {$u=1$};
\fill[glowgold] (6.9485,0) rectangle (7.5758,0.6933);
\node[] at (7.2621,-0.27) {$1$};
\fill[glowgold] (7.7528,0) rectangle (8.3801,2.08);
\node[] at (8.0664,-0.27) {$2$};
\node[] at (8.8707,-0.27) {$3$};
\fill[glowgold] (9.3613,0) rectangle (9.9887,0.6933);
\node[] at (9.675,-0.27) {$4$};
\fill[glowgold] (10.1656,0) rectangle (10.793,2.08);
\node[] at (10.4793,-0.27) {$5$};
\node[] at (11.2836,-0.27) {$6$};
\fill[glowgold] (11.7742,0) rectangle (12.4015,0.6933);
\node[] at (12.0879,-0.27) {$7$};
\draw[black!53] (6.86,0) to (12.49,0);
\node[] at (9.675,2.4) {$u=2$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 36.}} The coefficient $h_k/h$ reduced to $0,\ldots,6$ as a function of the number of passes. At $u=2$ the device returns to the same phase pattern every $3$ passes.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

For primes $5\le p\le19$ we use the following description of bistochastic Butson Fourier matrices \cite{finite}. Start with the Fourier matrix of order $p$, permute rows and columns and multiply them by $p$th roots of unity, retaining the matrices with a common row and column sum. After unitary normalization their entries have the form
$$U_{ij}=\frac1{\sqrt p}\psi\big(c+a(x_i-y_j)^2\big)$$
where $c,a\in\mathbb F_p$, $a\ne0$, and $x,y$ are permutations of $\mathbb F_p$. The parameters are unique when $x_0=0$ and $x_1=1$. We assume that $U$ has finite order exactly when $r=y\circ x^{-1}$ is affine.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}[Counting periodic prime mixers]\label{cor:count}
Assume the classification in \cite{finite}. For $5\le p\le19$ prime, the number of finite-order matrices in the above class admitting tomography by powers and the reference is
$$2p\,p!\qquad\text{out of}\qquad p!\,p(p-1)$$
Here the reference uses the same coordinate relabeling as the mixer.
\end{corollary}

\begin{proof}
Relabeling both indices by $x$ changes the entry at $(i,j)$ to $p^{-1/2}\psi(c+a(i-r(j))^2)$. The factor $\psi(c)$ disappears from every intensity. Write $r(j)=uj+v$. For each multiplier we count $(p-2)!$ choices of $x$, $p(p-1)$ choices of $c,a$, and $p$ translations. Exactly $2$ multipliers work by Theorem~\ref{D}.
\end{proof}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

For larger primes the same fraction holds among affine mixers, with no exhaustiveness claim. For $5$ populated components the count is $1200$ of $2400$. This application differs from the $5$ spin amplitudes of the $6$-component gas. The program \texttt{controllers.py} checks the powers and minors for small primes. At $q=9$ the program \texttt{tomography.py} finds a maximum rank of $40$ out of $64$ for the reference and the first $24$ powers as $a,u$ vary with $v=0$. The examples in \texttt{other\_checks.py} also test the controller count.

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|c|c|}\hline
\textcolor{glowblue}{Prime} & \textcolor{glowblue}{$5$} & \textcolor{glowblue}{$7$} & \textcolor{glowblue}{$11$} & \textcolor{glowblue}{$13$} & \textcolor{glowblue}{$17$} & \textcolor{glowblue}{$19$}\\
\hline
Fraction permitting iteration & $1/2$ & $1/3$ & $1/5$ & $1/6$ & $1/8$ & $1/9$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 21.}} Proportion of successful mixers in the stated normalized Butson family. A small fraction can still provide many choices of a fixed device.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

\smallskip
\noindent\textit{Translates of one mask.}

We now allow either a missing mode or an unrestricted covariance. We denote the dimension by $n$ and use a single mask $z$ on $\widehat G$. Translating $z$ preserves every periodic autocorrelation, hence also the flatness test of Proposition~\ref{flatmask}. All translated mixers commute. Unlike a complete family, they need not give pairwise unbiased bases.

For an odd prime $p$ write $\omega=\exp(2\pi\mathrm{i}/p)$ and $\varepsilon$ for the quadratic character of $\mathbb{F}_p$ extended by zero. Take the classical Bj\"orck sequence \cite{BBW}
$$z(j)=
\begin{cases}
\exp(\mathrm{i}\varepsilon(j)\arccos((1+\sqrt p)^{-1}))&p=1\ (4),\\
(1-p+2\mathrm{i}\sqrt p)/(1+p)&p=3\ (4),\ \varepsilon(j)=-1,\\
1&p=3\ (4),\ \varepsilon(j)\ne-1
\end{cases}$$
Put $U_k=U_{z(\cdot-k)}$. A missing mode $a$ means $MF e_a=0$ for a self-adjoint $M$.

Set $X=F^*MF$. The reference measures $\operatorname{diag} X$. For $s\ne0$ the shift calculation of Theorem~\ref{blockspectrum} gives
$$\sum_x\chi_s(x)\mathcal D_{U_z}(M)_x =\sum_j z(j)\overline{z(j+s)}X_{j,j+s}$$
For translated masks the shift matrix is circulant before rows and columns are removed. By Lemma~\ref{lem:rank} we can work with its complex kernel.

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\node[] at (-1.33,2) {$k=0$};
\filldraw[fill=white,draw=black!27] (0,2) circle (0.4);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0,2) to (0.392,2);
\filldraw[fill=white,draw=black!27] (1.49,2) circle (0.4);
\draw[glowblue,line width=1.1pt,->,>=stealth] (1.49,2) to (1.882,2);
\filldraw[fill=white,draw=black!27] (2.98,2) circle (0.4);
\draw[glowblue,line width=1.1pt,->,>=stealth] (2.98,2) to (3.372,2);
\filldraw[fill=white,draw=black!27] (4.47,2) circle (0.4);
\draw[glowgold,line width=1.1pt,->,>=stealth] (4.47,2) to (4.176,2.2593);
\filldraw[fill=white,draw=black!27] (5.96,2) circle (0.4);
\draw[glowblue,line width=1.1pt,->,>=stealth] (5.96,2) to (6.352,2);
\filldraw[fill=white,draw=black!27] (7.45,2) circle (0.4);
\draw[glowgold,line width=1.1pt,->,>=stealth] (7.45,2) to (7.156,2.2593);
\filldraw[fill=white,draw=black!27] (8.94,2) circle (0.4);
\draw[glowgold,line width=1.1pt,->,>=stealth] (8.94,2) to (8.646,2.2593);
\node[] at (-1.33,1) {$k=1$};
\filldraw[fill=white,draw=black!27] (0,1) circle (0.4);
\draw[glowgold,line width=1.1pt,->,>=stealth] (0,1) to (-0.294,1.2593);
\filldraw[fill=white,draw=black!27] (1.49,1) circle (0.4);
\draw[glowblue,line width=1.1pt,->,>=stealth] (1.49,1) to (1.882,1);
\filldraw[fill=white,draw=black!27] (2.98,1) circle (0.4);
\draw[glowblue,line width=1.1pt,->,>=stealth] (2.98,1) to (3.372,1);
\filldraw[fill=white,draw=black!27] (4.47,1) circle (0.4);
\draw[glowblue,line width=1.1pt,->,>=stealth] (4.47,1) to (4.862,1);
\filldraw[fill=white,draw=black!27] (5.96,1) circle (0.4);
\draw[glowgold,line width=1.1pt,->,>=stealth] (5.96,1) to (5.666,1.2593);
\filldraw[fill=white,draw=black!27] (7.45,1) circle (0.4);
\draw[glowblue,line width=1.1pt,->,>=stealth] (7.45,1) to (7.842,1);
\filldraw[fill=white,draw=black!27] (8.94,1) circle (0.4);
\draw[glowgold,line width=1.1pt,->,>=stealth] (8.94,1) to (8.646,1.2593);
\node[] at (-1.33,0) {$k=2$};
\filldraw[fill=white,draw=black!27] (0,0) circle (0.4);
\draw[glowgold,line width=1.1pt,->,>=stealth] (0,0) to (-0.294,0.2593);
\filldraw[fill=white,draw=black!27] (1.49,0) circle (0.4);
\draw[glowgold,line width=1.1pt,->,>=stealth] (1.49,0) to (1.196,0.2593);
\filldraw[fill=white,draw=black!27] (2.98,0) circle (0.4);
\draw[glowblue,line width=1.1pt,->,>=stealth] (2.98,0) to (3.372,0);
\filldraw[fill=white,draw=black!27] (4.47,0) circle (0.4);
\draw[glowblue,line width=1.1pt,->,>=stealth] (4.47,0) to (4.862,0);
\filldraw[fill=white,draw=black!27] (5.96,0) circle (0.4);
\draw[glowblue,line width=1.1pt,->,>=stealth] (5.96,0) to (6.352,0);
\filldraw[fill=white,draw=black!27] (7.45,0) circle (0.4);
\draw[glowgold,line width=1.1pt,->,>=stealth] (7.45,0) to (7.156,0.2593);
\filldraw[fill=white,draw=black!27] (8.94,0) circle (0.4);
\draw[glowblue,line width=1.1pt,->,>=stealth] (8.94,0) to (9.332,0);
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 37.}} Translations of the Bj\"orck mask on $7$ sites. Only $2$ values occur, yet a translation moves the nontrivial phase on several sites at once.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

For an odd prime set $w(j)=z(j)\overline{z(j+s)}$ for a fixed $s\ne0$, and write
$$W(t)=\sum_j w(j)\omega^{tj},\qquad (Lx)_k=\sum_j w(j-k)x_j$$
with $x_j=X_{j,j+s}$ for the unknown shifted diagonal.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}\label{inversedifference}
Suppose $W(0)=0$ and $W(t)\ne0$ for every $t\ne0$ at each nonzero shift. Then $p-1$ translates and the reference recover any matrix up to a traceless diagonal. With missing input mode zero and $2$ omitted translations $a,b$, recovery holds exactly when the sum
$$\sum_{t\ne0}\frac{(1-\omega^{-st})(\omega^{-at}-\omega^{-bt})}{W(t)}$$
is nonzero for every $s\ne0$. Other missing modes are handled by translation.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
The vector with entries $\omega^{tj}$ has eigenvalue $W(t)$ under $L$. By the hypotheses $L$ has kernel the constants and range the vectors of sum zero. The missing output in any one deletion is determined. A constant on the $s$th shifted diagonal contributes to $M$ a diagonal matrix with entries proportional to $\chi_{-s}(x)$ by direct Fourier summation. As $s\ne0$ varies these span the traceless diagonals. This proves unrestricted recovery with a single deletion.

For $2$ missing outputs $a,b$ all possible null vectors have $Lx$ proportional to $e_a-e_b$. For the missing input mode zero we need $x_0=x_{-s}=0$. A solution of $Lx=e_a-e_b$ has
$$p(x_0-x_{-s})=\sum_{t\ne0} \frac{(1-\omega^{-st})(\omega^{-at}-\omega^{-bt})}{W(t)}$$
Indeed, expand $e_a-e_b$ in the eigenvectors. Constants cancel in the difference. A nonzero value in the inverse difference excludes any admissible solution, and the remaining homogeneous constant must vanish as well. Conversely, if the inverse difference vanishes one can subtract the common value at the $2$ coordinates. Translating input and output indices by the missing mode handles every other known mode.
\end{proof}

The real dimension with one missing mode is $(p-1)^2$. Each of $K$ unitary measurements gives $p$ real numbers and the totals coincide, so the data have dimension at most $1+K(p-1)$. This gives $K\ge p-1$. For unrestricted self-adjoint matrices modulo traceless diagonals the dimension is $1+p(p-1)$, forcing $K\ge p$ for flat settings. These bounds persist on the positive cone by interior perturbation.

\smallskip
\noindent\textit{The inverse difference.}

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[$2$ arbitrary missing settings]\label{bjA}
For every prime $p\ge7$ the $U_k$ are flat. For any known missing mode $a$, any $p-2$ of the $p$ settings $U_k$, together with the reference, recover $M$. The total count $p-1$ is minimal even among arbitrary unitaries.

For unrestricted self-adjoint $M$, any $p-1$ settings $U_k$ together with the reference determine all off-diagonal entries and the trace. This total count $p$ is minimal among flat settings.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
We work in the number field generated by the roots and amplitudes in the Bj\"orck mask. Choose any valuation above $p$, normalized by $v(\pi)=1$ for $\pi=\omega-1$. In the residue field $\omega$ reduces to $1$, and $(\omega^t-1)/\pi$ reduces to $t$ for $1\le t<p$. From $p=\prod_{t=1}^{p-1}(1-\omega^t)$ we get $v(p)=p-1$. Congruences modulo positive valuation refer to this residue field.

Set $G=\sum_j\varepsilon(j)\omega^j$. Then $G=\sum_j\omega^{j^2}$ by counting square roots and $\overline G=\varepsilon(-1)G$. In the squared modulus of the latter quadratic sum the bijection $(x,y)\mapsto(x-y,x+y)$ gives $|G|^2=p$. For the fixed shift $s\ne0$ set
$$C_s(t)=\sum_j\varepsilon(j)\varepsilon(j+s)\omega^{tj},\qquad r_t=\omega^{-st}$$
Then $C_s(0)=-1$. Indeed $j/(j+s)$ runs through the field except $1$ as $j\ne-s$ varies, and its quadratic character equals that of $j(j+s)$.

First suppose $p=3\ (4)$. Here $g=\mathrm{i}\sqrt p$, $G=\pm g$ and $h=v(g)=(p-1)/2$. Write $d_j=(1-\varepsilon(j)-[j=0])/2$ and $T_j=(d_j-d_{j+s})^2$. Then
$$(p+1)w(j)=p+1-2pT_j+2g(d_j-d_{j+s})$$
The number of transitions is $\sum T_j=(p+1)/2$. Indeed, expanding and using $C_s(0)$ gives
$$4\sum d_jd_{j+s}=p-1-2+\varepsilon(s)+\varepsilon(-s)=p-3$$
This proves $W(0)=0$. For $t\ne0$, put $\widehat T(t)=\sum_j T_j\omega^{tj}$. Since $\sum_j d_j\omega^{tj}=-(1+G\varepsilon(t))/2$, we obtain
$$(p+1)W(t)=-g(1-r_t)(1+g Q_t),\qquad Q_t=(G/g)\varepsilon(t)-\frac{2\widehat T(t)}{1-r_t}$$
Here $v(Q_t)=-1$ since $2\widehat T(t)$ reduces to $1$. Thus $W(t)\ne0$ when $p\ge7$.

Put $D_t=\omega^{-at}-\omega^{-bt}$. After discarding a nonzero common factor, the inverse difference equals
$$\sum_{t\ne0}\frac{D_t}{1+gQ_t} =\sum_{t\ne0}D_t-g\sum_{t\ne0}D_tQ_t+ \sum_{t\ne0}\frac{D_t(gQ_t)^2}{1+gQ_t}$$
The first sum is zero or $\pm p$ and the last has valuation at least $2h-1$. Each $D_tQ_t$ reduces to $-(b-a)/s$, because $D_t/\pi$ reduces to $(b-a)t$ and $(1-r_t)/\pi$ to $st$. The sum of these $p-1$ equal nonzero residues is nonzero. Thus the middle term has valuation exactly $h$, strictly smaller than both other valuations. Cancellation is impossible.

Now suppose $p=1\ (4)$. Let $a_0=\sqrt p$, $c=1/(1+a_0)$ and $b_0=\sqrt{1-c^2}$. Thus $v(a_0)=(p-1)/2$, $v(b_0)=(p-1)/4$ and $G=\pm a_0$. We have $z(j)=c+ca_0[j=0]+\mathrm{i} b_0\varepsilon(j)$. Expanding the correlation gives
$$W(0)=pc^2+2c^2a_0-b_0^2=0$$
where the imaginary terms cancel by $\varepsilon(-s)=\varepsilon(s)$. For $t\ne0$, expansion gives
$$\frac{W(t)}{a_0c^2} =1+r_t+(2+a_0)C_s(t) +\mathrm{i}\frac{b_0}{c}(1-r_t)\big((G/a_0)\varepsilon(t)-\varepsilon(s)\big)$$
For $p\ge13$, the last term has valuation at least $1+(p-1)/4>2$. The term $a_0C_s(t)$ also has valuation greater than $2$.

To evaluate $1+r_t+2C_s(t)$ put $u=\omega^t-1$. The constant term vanishes. Reflection $j\mapsto-s-j$ gives $\sum j\varepsilon(j)\varepsilon(j+s)= s/2\ (p)$. Also, writing $m=(p-1)/2$, Euler's criterion gives
$$\sum_j j^2\varepsilon(j)\varepsilon(j+s) =\sum_j j^{m+2}(j+s)^m =-\binom m2s^2=-\frac{3s^2}{8}\ (p)$$
Indeed only the exponent $p-1$ in this expansion contributes, by summing powers over the multiplicative group. Expand $(1+u)^{-s}$ and $(1+u)^j$ to degree $2$ using integer representatives. The linear coefficient is divisible by $p$, and the quadratic coefficient reduces to
$$\frac{s(s+1)}2-\frac{3s^2}8-\frac s2=\frac{s^2}8$$
Consequently $W(t)/(a_0c^2\pi^2)$ reduces to $s^2t^2/8\ne0$. Each summand of the inverse difference multiplied by $a_0c^2$ reduces to $8(b-a)/s$. Summing over $p-1$ terms again gives a nonzero residue.

Thus every required Fourier coefficient and inverse difference is nonzero in both cases. Lemma~\ref{inversedifference} gives recovery, and the dimension bounds just proved give optimality.
\end{proof}

At $p=3$ the mask equals $\omega^{2j(j-1)}$ and at $p=5$ it equals $\omega^{j^2}$ since $\cos(2\pi/5)=1/(1+\sqrt5)$. The derivative at a nonzero shift of either chirp is a single character times a constant. Hence its Fourier sum vanishes at all but one frequency. This statement about ambiguity zeros does not exclude successful low-dimensional measurements on a restricted support.

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[sea!100] (0.0294,1.2044) rectangle (1.1456,2.3206);
\fill[black!5] (1.2044,1.2044) rectangle (2.3206,2.3206);
\fill[black!5] (0.0294,0.0294) rectangle (1.1456,1.1456);
\fill[sea!100] (1.2044,0.0294) rectangle (2.3206,1.1456);
\node[] at (1.175,-0.34) {$p=3$};
\fill[black!5] (3.4847,1.7772) rectangle (4.0428,2.3353);
\fill[sea!100] (4.0722,1.7772) rectangle (4.6303,2.3353);
\fill[black!5] (4.6597,1.7772) rectangle (5.2178,2.3353);
\fill[black!5] (5.2472,1.7772) rectangle (5.8053,2.3353);
\fill[black!5] (3.4847,1.1897) rectangle (4.0428,1.7478);
\fill[black!5] (4.0722,1.1897) rectangle (4.6303,1.7478);
\fill[black!5] (4.6597,1.1897) rectangle (5.2178,1.7478);
\fill[sea!100] (5.2472,1.1897) rectangle (5.8053,1.7478);
\fill[sea!100] (3.4847,0.6022) rectangle (4.0428,1.1603);
\fill[black!5] (4.0722,0.6022) rectangle (4.6303,1.1603);
\fill[black!5] (4.6597,0.6022) rectangle (5.2178,1.1603);
\fill[black!5] (5.2472,0.6022) rectangle (5.8053,1.1603);
\fill[black!5] (3.4847,0.0147) rectangle (4.0428,0.5728);
\fill[black!5] (4.0722,0.0147) rectangle (4.6303,0.5728);
\fill[sea!100] (4.6597,0.0147) rectangle (5.2178,0.5728);
\fill[black!5] (5.2472,0.0147) rectangle (5.8053,0.5728);
\node[] at (4.645,-0.34) {$p=5$};
\fill[sea!73] (6.9498,1.9681) rectangle (7.3219,2.3402);
\fill[sea!75] (7.3415,1.9681) rectangle (7.7135,2.3402);
\fill[sea!27] (7.7331,1.9681) rectangle (8.1052,2.3402);
\fill[sea!100] (8.1248,1.9681) rectangle (8.4969,2.3402);
\fill[sea!62] (8.5165,1.9681) rectangle (8.8885,2.3402);
\fill[sea!49] (8.9081,1.9681) rectangle (9.2802,2.3402);
\fill[sea!75] (6.9498,1.5765) rectangle (7.3219,1.9485);
\fill[sea!100] (7.3415,1.5765) rectangle (7.7135,1.9485);
\fill[sea!49] (7.7331,1.5765) rectangle (8.1052,1.9485);
\fill[sea!73] (8.1248,1.5765) rectangle (8.4969,1.9485);
\fill[sea!27] (8.5165,1.5765) rectangle (8.8885,1.9485);
\fill[sea!62] (8.9081,1.5765) rectangle (9.2802,1.9485);
\fill[sea!27] (6.9498,1.1848) rectangle (7.3219,1.5569);
\fill[sea!49] (7.3415,1.1848) rectangle (7.7135,1.5569);
\fill[sea!75] (7.7331,1.1848) rectangle (8.1052,1.5569);
\fill[sea!62] (8.1248,1.1848) rectangle (8.4969,1.5569);
\fill[sea!73] (8.5165,1.1848) rectangle (8.8885,1.5569);
\fill[sea!100] (8.9081,1.1848) rectangle (9.2802,1.5569);
\fill[sea!100] (6.9498,0.7931) rectangle (7.3219,1.1652);
\fill[sea!73] (7.3415,0.7931) rectangle (7.7135,1.1652);
\fill[sea!62] (7.7331,0.7931) rectangle (8.1052,1.1652);
\fill[sea!75] (8.1248,0.7931) rectangle (8.4969,1.1652);
\fill[sea!49] (8.5165,0.7931) rectangle (8.8885,1.1652);
\fill[sea!27] (8.9081,0.7931) rectangle (9.2802,1.1652);
\fill[sea!62] (6.9498,0.4015) rectangle (7.3219,0.7735);
\fill[sea!27] (7.3415,0.4015) rectangle (7.7135,0.7735);
\fill[sea!73] (7.7331,0.4015) rectangle (8.1052,0.7735);
\fill[sea!49] (8.1248,0.4015) rectangle (8.4969,0.7735);
\fill[sea!100] (8.5165,0.4015) rectangle (8.8885,0.7735);
\fill[sea!75] (8.9081,0.4015) rectangle (9.2802,0.7735);
\fill[sea!49] (6.9498,0.0098) rectangle (7.3219,0.3819);
\fill[sea!62] (7.3415,0.0098) rectangle (7.7135,0.3819);
\fill[sea!100] (7.7331,0.0098) rectangle (8.1052,0.3819);
\fill[sea!27] (8.1248,0.0098) rectangle (8.4969,0.3819);
\fill[sea!75] (8.5165,0.0098) rectangle (8.8885,0.3819);
\fill[sea!73] (8.9081,0.0098) rectangle (9.2802,0.3819);
\node[] at (8.115,-0.34) {$p=7$};
\fill[sea!46] (10.4159,2.1209) rectangle (10.6391,2.3441);
\fill[sea!15] (10.6509,2.1209) rectangle (10.8741,2.3441);
\fill[sea!100] (10.8859,2.1209) rectangle (11.1091,2.3441);
\fill[sea!59] (11.1209,2.1209) rectangle (11.3441,2.3441);
\fill[sea!61] (11.3559,2.1209) rectangle (11.5791,2.3441);
\fill[sea!2] (11.5909,2.1209) rectangle (11.8141,2.3441);
\fill[sea!42] (11.8259,2.1209) rectangle (12.0491,2.3441);
\fill[sea!77] (12.0609,2.1209) rectangle (12.2841,2.3441);
\fill[sea!32] (12.2959,2.1209) rectangle (12.5191,2.3441);
\fill[sea!48] (12.5309,2.1209) rectangle (12.7541,2.3441);
\fill[sea!15] (10.4159,1.8859) rectangle (10.6391,2.1091);
\fill[sea!59] (10.6509,1.8859) rectangle (10.8741,2.1091);
\fill[sea!2] (10.8859,1.8859) rectangle (11.1091,2.1091);
\fill[sea!77] (11.1209,1.8859) rectangle (11.3441,2.1091);
\fill[sea!48] (11.3559,1.8859) rectangle (11.5791,2.1091);
\fill[sea!46] (11.5909,1.8859) rectangle (11.8141,2.1091);
\fill[sea!100] (11.8259,1.8859) rectangle (12.0491,2.1091);
\fill[sea!61] (12.0609,1.8859) rectangle (12.2841,2.1091);
\fill[sea!42] (12.2959,1.8859) rectangle (12.5191,2.1091);
\fill[sea!32] (12.5309,1.8859) rectangle (12.7541,2.1091);
\fill[sea!100] (10.4159,1.6509) rectangle (10.6391,1.8741);
\fill[sea!2] (10.6509,1.6509) rectangle (10.8741,1.8741);
\fill[sea!32] (10.8859,1.6509) rectangle (11.1091,1.8741);
\fill[sea!46] (11.1209,1.6509) rectangle (11.3441,1.8741);
\fill[sea!59] (11.3559,1.6509) rectangle (11.5791,1.8741);
\fill[sea!42] (11.5909,1.6509) rectangle (11.8141,1.8741);
\fill[sea!48] (11.8259,1.6509) rectangle (12.0491,1.8741);
\fill[sea!15] (12.0609,1.6509) rectangle (12.2841,1.8741);
\fill[sea!61] (12.2959,1.6509) rectangle (12.5191,1.8741);
\fill[sea!77] (12.5309,1.6509) rectangle (12.7541,1.8741);
\fill[sea!59] (10.4159,1.4159) rectangle (10.6391,1.6391);
\fill[sea!77] (10.6509,1.4159) rectangle (10.8741,1.6391);
\fill[sea!46] (10.8859,1.4159) rectangle (11.1091,1.6391);
\fill[sea!61] (11.1209,1.4159) rectangle (11.3441,1.6391);
\fill[sea!32] (11.3559,1.4159) rectangle (11.5791,1.6391);
\fill[sea!15] (11.5909,1.4159) rectangle (11.8141,1.6391);
\fill[sea!2] (11.8259,1.4159) rectangle (12.0491,1.6391);
\fill[sea!48] (12.0609,1.4159) rectangle (12.2841,1.6391);
\fill[sea!100] (12.2959,1.4159) rectangle (12.5191,1.6391);
\fill[sea!42] (12.5309,1.4159) rectangle (12.7541,1.6391);
\fill[sea!61] (10.4159,1.1809) rectangle (10.6391,1.4041);
\fill[sea!48] (10.6509,1.1809) rectangle (10.8741,1.4041);
\fill[sea!59] (10.8859,1.1809) rectangle (11.1091,1.4041);
\fill[sea!32] (11.1209,1.1809) rectangle (11.3441,1.4041);
\fill[sea!100] (11.3559,1.1809) rectangle (11.5791,1.4041);
\fill[sea!77] (11.5909,1.1809) rectangle (11.8141,1.4041);
\fill[sea!15] (11.8259,1.1809) rectangle (12.0491,1.4041);
\fill[sea!42] (12.0609,1.1809) rectangle (12.2841,1.4041);
\fill[sea!46] (12.2959,1.1809) rectangle (12.5191,1.4041);
\fill[sea!2] (12.5309,1.1809) rectangle (12.7541,1.4041);
\fill[sea!2] (10.4159,0.9459) rectangle (10.6391,1.1691);
\fill[sea!46] (10.6509,0.9459) rectangle (10.8741,1.1691);
\fill[sea!42] (10.8859,0.9459) rectangle (11.1091,1.1691);
\fill[sea!15] (11.1209,0.9459) rectangle (11.3441,1.1691);
\fill[sea!77] (11.3559,0.9459) rectangle (11.5791,1.1691);
\fill[sea!100] (11.5909,0.9459) rectangle (11.8141,1.1691);
\fill[sea!32] (11.8259,0.9459) rectangle (12.0491,1.1691);
\fill[sea!59] (12.0609,0.9459) rectangle (12.2841,1.1691);
\fill[sea!48] (12.2959,0.9459) rectangle (12.5191,1.1691);
\fill[sea!61] (12.5309,0.9459) rectangle (12.7541,1.1691);
\fill[sea!42] (10.4159,0.7109) rectangle (10.6391,0.9341);
\fill[sea!100] (10.6509,0.7109) rectangle (10.8741,0.9341);
\fill[sea!48] (10.8859,0.7109) rectangle (11.1091,0.9341);
\fill[sea!2] (11.1209,0.7109) rectangle (11.3441,0.9341);
\fill[sea!15] (11.3559,0.7109) rectangle (11.5791,0.9341);
\fill[sea!32] (11.5909,0.7109) rectangle (11.8141,0.9341);
\fill[sea!61] (11.8259,0.7109) rectangle (12.0491,0.9341);
\fill[sea!46] (12.0609,0.7109) rectangle (12.2841,0.9341);
\fill[sea!77] (12.2959,0.7109) rectangle (12.5191,0.9341);
\fill[sea!59] (12.5309,0.7109) rectangle (12.7541,0.9341);
\fill[sea!77] (10.4159,0.4759) rectangle (10.6391,0.6991);
\fill[sea!61] (10.6509,0.4759) rectangle (10.8741,0.6991);
\fill[sea!15] (10.8859,0.4759) rectangle (11.1091,0.6991);
\fill[sea!48] (11.1209,0.4759) rectangle (11.3441,0.6991);
\fill[sea!42] (11.3559,0.4759) rectangle (11.5791,0.6991);
\fill[sea!59] (11.5909,0.4759) rectangle (11.8141,0.6991);
\fill[sea!46] (11.8259,0.4759) rectangle (12.0491,0.6991);
\fill[sea!32] (12.0609,0.4759) rectangle (12.2841,0.6991);
\fill[sea!2] (12.2959,0.4759) rectangle (12.5191,0.6991);
\fill[sea!100] (12.5309,0.4759) rectangle (12.7541,0.6991);
\fill[sea!32] (10.4159,0.2409) rectangle (10.6391,0.4641);
\fill[sea!42] (10.6509,0.2409) rectangle (10.8741,0.4641);
\fill[sea!61] (10.8859,0.2409) rectangle (11.1091,0.4641);
\fill[sea!100] (11.1209,0.2409) rectangle (11.3441,0.4641);
\fill[sea!46] (11.3559,0.2409) rectangle (11.5791,0.4641);
\fill[sea!48] (11.5909,0.2409) rectangle (11.8141,0.4641);
\fill[sea!77] (11.8259,0.2409) rectangle (12.0491,0.4641);
\fill[sea!2] (12.0609,0.2409) rectangle (12.2841,0.4641);
\fill[sea!59] (12.2959,0.2409) rectangle (12.5191,0.4641);
\fill[sea!15] (12.5309,0.2409) rectangle (12.7541,0.4641);
\fill[sea!48] (10.4159,0.0059) rectangle (10.6391,0.2291);
\fill[sea!32] (10.6509,0.0059) rectangle (10.8741,0.2291);
\fill[sea!77] (10.8859,0.0059) rectangle (11.1091,0.2291);
\fill[sea!42] (11.1209,0.0059) rectangle (11.3441,0.2291);
\fill[sea!2] (11.3559,0.0059) rectangle (11.5791,0.2291);
\fill[sea!61] (11.5909,0.0059) rectangle (11.8141,0.2291);
\fill[sea!59] (11.8259,0.0059) rectangle (12.0491,0.2291);
\fill[sea!100] (12.0609,0.0059) rectangle (12.2841,0.2291);
\fill[sea!15] (12.2959,0.0059) rectangle (12.5191,0.2291);
\fill[sea!46] (12.5309,0.0059) rectangle (12.7541,0.2291);
\node[] at (11.585,-0.34) {$p=11$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 38.}} Moduli $|W(t)|$ away from the axes, displayed by shift (row) and frequency (column). Each square uses its own maximum. Gray zeros mark the two exceptional small primes.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

Magsino discusses ambiguity functions in \cite{Magsino} and states in his thesis \cite{Mag} that the Bj\"orck ambiguity function does not vanish off the axes for $p\ge7$. In our notation this means $W(t)\ne0$ for $s,t\ne0$. The proof of Theorem~\ref{bjA} establishes this assertion. The upper bound of Benedetto, Benedetto and Woodworth \cite{BBW} on the modulus allows zeros. Nonvanishing suffices for one deletion, while $2$ deletions require the additional inverse difference. The program \texttt{bjorck.py} tests both calculations numerically at odd primes through $47$.

\section{Real correlations in arbitrary order}

A static measurement of Ising spins leads to a different count. For each pair we seek the probability of agreement minus the probability of disagreement. There is no independent phase lag. In a cyclic array the cosine and sine components of a single intensity pattern can therefore serve two different groups of bonds.

Let us take real symmetric matrices of order $n\ge2$, without a missing mode. A flat setting reads the trace by summation and gives the same response $(Tr\,M)/n$ to the diagonal part of $M$ at every detector. Subtract this response. Our input space is now
$$\mathcal R=\{M\in M_n(\mathbb R):M^t=M,\ \operatorname{diag}M=0\}$$
with the Frobenius norm. Each unknown pair carries one real number. This has different consequences for a shift of order $2$ and for a shift of higher order.

For example, the shift $1$ on $\mathbb Z_6$ visits the $6$ pairs of the cycle. One complex Fourier coefficient of the readings can give $2$ equations on these pairs. The shift $3$ visits only the $3$ opposite pairs, each twice, and gives one real equation. Thus $3$ settings have just enough room for both shifts. The choice of phases must make both systems invertible at once.

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[glowblue,line width=1.1pt] (0,1.08) to (0.9353,0.54);
\draw[glowblue,line width=1.1pt] (0.9353,0.54) to (0.9353,-0.54);
\draw[glowblue,line width=1.1pt] (0.9353,-0.54) to (0,-1.08);
\draw[glowblue,line width=1.1pt] (0,-1.08) to (-0.9353,-0.54);
\draw[glowblue,line width=1.1pt] (-0.9353,-0.54) to (-0.9353,0.54);
\draw[glowblue,line width=1.1pt] (-0.9353,0.54) to (0,1.08);
\filldraw[black!72] (0,1.08) circle (0.1);
\filldraw[black!72] (0.9353,0.54) circle (0.1);
\filldraw[black!72] (0.9353,-0.54) circle (0.1);
\filldraw[black!72] (0,-1.08) circle (0.1);
\filldraw[black!72] (-0.9353,-0.54) circle (0.1);
\filldraw[black!72] (-0.9353,0.54) circle (0.1);
\node[] at (0,-1.56) {$s=1$};
\draw[glowgold,line width=1.1pt] (4.41,1.08) to (5.3453,-0.54);
\draw[glowgold,line width=1.1pt] (5.3453,0.54) to (4.41,-1.08);
\draw[glowgold,line width=1.1pt] (5.3453,-0.54) to (3.4747,-0.54);
\draw[glowgold,line width=1.1pt] (4.41,-1.08) to (3.4747,0.54);
\draw[glowgold,line width=1.1pt] (3.4747,-0.54) to (4.41,1.08);
\draw[glowgold,line width=1.1pt] (3.4747,0.54) to (5.3453,0.54);
\filldraw[black!72] (4.41,1.08) circle (0.1);
\filldraw[black!72] (5.3453,0.54) circle (0.1);
\filldraw[black!72] (5.3453,-0.54) circle (0.1);
\filldraw[black!72] (4.41,-1.08) circle (0.1);
\filldraw[black!72] (3.4747,-0.54) circle (0.1);
\filldraw[black!72] (3.4747,0.54) circle (0.1);
\node[] at (4.41,-1.56) {$s=2$};
\draw[sea,line width=1.1pt] (8.82,1.08) to (8.82,-1.08);
\draw[sea,line width=1.1pt] (9.7553,0.54) to (7.8847,-0.54);
\draw[sea,line width=1.1pt] (9.7553,-0.54) to (7.8847,0.54);
\filldraw[black!72] (8.82,1.08) circle (0.1);
\filldraw[black!72] (9.7553,0.54) circle (0.1);
\filldraw[black!72] (9.7553,-0.54) circle (0.1);
\filldraw[black!72] (8.82,-1.08) circle (0.1);
\filldraw[black!72] (7.8847,-0.54) circle (0.1);
\filldraw[black!72] (7.8847,0.54) circle (0.1);
\node[] at (8.82,-1.56) {$s=3$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 39.}} Unordered bonds of a cyclic $6$-site array. There are $6$ nearest neighbors, $6$ second neighbors and $3$ opposite pairs.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

We first allow the phase mask to act on the sites. For any abelian group $G$ of order $n$ use the normalized Fourier matrix $F$ and set $V_z=F^*\operatorname{Diag}(z)$ for $z:G\to\mathbb T$. These settings are flat for every mask. They need not commute. With $y_z=\mathcal D_{V_z}(M)$ put
$$Y_z(s)=\sum_{r\in\widehat G}\overline{\chi_r(s)}y_z(r)=\sum_{x\in G}z(x)\overline{z(x+s)}M_{x,x+s}$$
by character orthogonality. We have $Y_z(-s)=\overline{Y_z(s)}$, and Parseval gives $\|y_z\|_2^2=n^{-1}\sum_s|Y_z(s)|^2$.

For $M=xx^*$ the readings are the squared moduli of the Fourier coefficients of the masked signal $zx$. These are the coded diffraction patterns of phase retrieval. Cand\`es, Li and Soltanolkotabi \cite{CLS} recover a rank-one matrix using random modulations. Here we change only the phases and allow the real correlations on the prescribed bonds to vary independently.

Let $S$ contain one representative of each pair $\{s,-s\}$ with $s\ne-s$, and put $D=\{s\ne0:2s=0\}$. Allow an arbitrary prescribed set of unknown unordered pairs. For $s\in S\cup D$ let $m_s$ count the unknown pairs of difference $\pm s$, each counted once. As usual $a_+=\max(a,0)$.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Real recovery in every order]\label{realall}
Fix an integer $L\ge1$. There is one mask $z$ of prime order $q=O(n^2+L)$ such that any $k$ of the settings $V_{z^t}$, $1\le t\le L$, have real nullity
$$\sum_{s\in S}(m_s-2k)_++\sum_{s\in D}(m_s-k)_+$$
simultaneously for all prescribed sets of pairs. These nullities are minimal among site masks with this Fourier matrix. For all pairs unknown, the minimum number of flat settings for the trace and the off-diagonal entries is $\lceil n/2\rceil$, even when arbitrary flat bases are allowed.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
We use the construction of Erd\H{o}s and Tur\'an \cite{ET} for integers with distinct differences. Number the sites arbitrarily from $0$ to $n-1$. Take an odd prime $p$ with $n\le p<2n$ and put
$$b_j=2pj+[j^2]_p,\qquad 0\le j<n$$
where the bracket gives the residue in $\{0,\ldots,p-1\}$. Equality $b_i-b_j=b_u-b_v$ forces $i-j=u-v$, since the error in comparing the residue differences is strictly less than $2p$. If this displacement is nonzero, reducing modulo $p$ and canceling it gives $i+j=u+v$ modulo $p$. This recovers both indices. Choose a prime $q>2\max(b_{n-1},L)$, so all ordered differences with distinct indices remain distinct modulo $q$. Bertrand's postulate gives both prime choices with the asserted size bound. Write $w=e^{2\pi i/q}$ and take $z(j)=w^{b_j}$.

Let $T$ be the retained times. For $s\in S$ the relevant columns are indexed by the $m_s$ directed edges $(x,x+s)$ representing the unknown pairs. The row at time $t$ consists of the entries $w^{t(b_x-b_{x+s})}$. Since the variables are real the conjugate equations are available too. More precisely, complexifying the real and imaginary parts and adding and subtracting $i$ times the latter gives the rows at the $2k$ distinct times $T\cup(-T)$. Thus the real rank is the complex rank of this submatrix of the prime Fourier matrix of order $q$. It equals $\min(2k,m_s)$ by the prime Fourier minor theorem, see Tao \cite{Tao}.

For $s\in D$ choose either orientation of each pair. A column with difference of labels $d$ now has entries $w^{td}+w^{-td}$. We use the passage from Fourier minors to cosine minors of Emmrich and Kunis \cite{EK}. Choose $l=\min(k,m_s)$ times and $l$ such differences. In the prime Fourier matrix retain both signs of each of these times and differences. The resulting square matrix is invertible by the same theorem. Applying it to vectors with equal coefficients at opposite differences gives equal values at opposite times. Hence the selected $l$ by $l$ matrix of sums is invertible as well. This gives rank $l$ over $\mathbb R$.

Different classes of shifts involve disjoint variables and disjoint Fourier coordinates. The ranks just obtained exhaust the available real equations in each class, up to its number of variables. This proves the formula and its optimality. For the full set of pairs we have $m_s=n$ on $S$ and $m_s=n/2$ on $D$. Taking $L\ge\lceil n/2\rceil$ gives recovery from any $\lceil n/2\rceil$ settings. Conversely, each complete setting gives at most $n-1$ real equations on the $n(n-1)/2$ off-diagonal variables, since their readings sum to zero. This proves the minimum.
\end{proof}

For the full set of pairs and $L\ge\lceil n/2\rceil$, the minimum number of settings where the data of $2$ different inputs in $\mathcal R$ disagree is exactly $L-\lceil n/2\rceil+1$. Indeed agreement at $\lceil n/2\rceil$ settings is impossible and agreement at one fewer is possible by dimension. In particular any $e$ whole settings with arbitrary errors can be corrected if $2e\le L-\lceil n/2\rceil$. This threshold is sharp, since one can split the differing settings of a closest pair between the $2$ inputs.

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{Shift class} & \textcolor{glowblue}{Bonds} & \textcolor{glowblue}{Real readings per setting} & \textcolor{glowblue}{Settings needed}\\
\hline
$1,5$ & $6$ & $2$ & $3$\\
\hline
$2,4$ & $6$ & $2$ & $3$\\
\hline
$3$ & $3$ & $1$ & $3$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 22.}} Shift by shift at $n=6$. The minimum of $3$ generic settings is the same in all classes, although the opposite pairs supply only real Fourier coefficients.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

The minor argument gives little control on the noise. On $\mathbb Z_n$ label the sites by $0,\ldots,n-1$ in cyclic order. Take $L=n/2$ for $n$ even and the smallest allowed primes $p,q$ in the proof of Theorem~\ref{realall}. How small can the signal from a matrix of Frobenius norm one in $\mathcal R$ be?

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|}\hline
\textcolor{glowblue}{Order $n$} & \textcolor{glowblue}{Prime $p$} & \textcolor{glowblue}{Phase order $q$} & \textcolor{glowblue}{Times} & \textcolor{glowblue}{Least gain}\\
\hline
$4$ & $5$ & $71$ & $1,2$ & $6.454\cdot10^{-3}$\\
\hline
$6$ & $7$ & $149$ & $1,2,3$ & $2.532\cdot10^{-6}$\\
\hline
$8$ & $11$ & $331$ & $1,2,3,4$ & $1.472\cdot10^{-10}$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 23.}} Least singular value of the stacked readings for consecutive powers of one mask. We use the Frobenius norm at the input and keep all detector readings.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

In each of these examples we obtain the same numerical minimum by varying only the correlations between nearest neighbors, as checked by \texttt{realgains.py}. Thus at $n=8$ even a change confined to the $8$ bonds of the cycle can be almost invisible. By changing the phases we can make the gain the same in every real direction. The construction uses a linear phase in addition to the quadratic phase. Its role is to separate the $2$ ways an ordinary integer difference can give the same cyclic difference.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[A tight family in every order]\label{realtight}
On $\mathbb Z_n$ choose any odd prime $p\ge n$. For $t\in\mathbb Z_p$ put
$$z_t(j)=\exp\left(\frac{\pi i j}{2n}+\frac{2\pi i t j^2}p\right),\qquad 0\le j<n$$
using these integer representatives. Then
$$\sum_{t\in\mathbb Z_p}\|\mathcal D_{V_{z_t}}(M)\|_2^2=\frac pn\|M\|_F^2$$
for every $M\in\mathcal R$. In particular fewer than $2n$ settings suffice for a lower gain of at least one.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
For $1\le s<n$ and $w=e^{2\pi i/p}$ write
$$\begin{aligned}
 A_t&=\sum_{0\le j<n-s}w^{t(j^2-(j+s)^2)}M_{j,j+s},\\
 B_t&=\sum_{n-s\le j<n}w^{t(j^2-(j+s-n)^2)}M_{j,j+s-n}
\end{aligned}$$
so that $Y_{z_t}(s)=e^{-\pi i s/(2n)}(A_t+iB_t)$. The frequencies in the $2$ sums have respective slopes $-2s$ and $2(n-s)$, both nonzero modulo $p$. Thus the frequencies are distinct within each sum. Between the sums a collision is possible. However $\sum_t A_t\overline{B_t}$ is real, since by orthogonality it is $p$ times a sum of products of real entries. It follows that
$$\sum_t|Y_{z_t}(s)|^2=\sum_t(|A_t|^2+|B_t|^2)=p\sum_{j\in\mathbb Z_n}|M_{j,j+s}|^2$$
with the second index now read cyclically. Summing over shifts and using Parseval proves the identity. Take $p<2n$ for the last assertion.
\end{proof}

In particular the inverse on the range is $n/p$ times the adjoint, using the real input space $\mathcal R$. The same holds for any restriction to a prescribed set of pairs, by projecting this inverse onto the chosen coordinates. For the full space one can also compute the losses when opposite times are kept together.

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\node[] at (-1.25,2) {$t=0$};
\filldraw[fill=white,draw=black!27] (0,2) circle (0.4);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0,2) to (0.392,2);
\filldraw[fill=white,draw=black!27] (1.84,2) circle (0.4);
\draw[glowblue,line width=1.1pt,->,>=stealth] (1.84,2) to (2.2186,2.1015);
\filldraw[fill=white,draw=black!27] (3.68,2) circle (0.4);
\draw[glowblue,line width=1.1pt,->,>=stealth] (3.68,2) to (4.0195,2.196);
\filldraw[fill=white,draw=black!27] (5.52,2) circle (0.4);
\draw[glowblue,line width=1.1pt,->,>=stealth] (5.52,2) to (5.7972,2.2772);
\filldraw[fill=white,draw=black!27] (7.36,2) circle (0.4);
\draw[glowblue,line width=1.1pt,->,>=stealth] (7.36,2) to (7.556,2.3395);
\filldraw[fill=white,draw=black!27] (9.2,2) circle (0.4);
\draw[glowblue,line width=1.1pt,->,>=stealth] (9.2,2) to (9.3015,2.3786);
\node[] at (-1.25,1) {$t=1$};
\filldraw[fill=white,draw=black!27] (0,1) circle (0.4);
\draw[glowgold,line width=1.1pt,->,>=stealth] (0,1) to (0.392,1);
\filldraw[fill=white,draw=black!27] (1.84,1) circle (0.4);
\draw[glowgold,line width=1.1pt,->,>=stealth] (1.84,1) to (1.9968,1.3593);
\filldraw[fill=white,draw=black!27] (3.68,1) circle (0.4);
\draw[glowgold,line width=1.1pt,->,>=stealth] (3.68,1) to (3.4592,0.6761);
\filldraw[fill=white,draw=black!27] (5.52,1) circle (0.4);
\draw[glowgold,line width=1.1pt,->,>=stealth] (5.52,1) to (5.1881,1.2086);
\filldraw[fill=white,draw=black!27] (7.36,1) circle (0.4);
\draw[glowgold,line width=1.1pt,->,>=stealth] (7.36,1) to (6.9854,1.1155);
\filldraw[fill=white,draw=black!27] (9.2,1) circle (0.4);
\draw[glowgold,line width=1.1pt,->,>=stealth] (9.2,1) to (9.2729,0.6148);
\node[] at (-1.25,0) {$t=2$};
\filldraw[fill=white,draw=black!27] (0,0) circle (0.4);
\draw[sea,line width=1.1pt,->,>=stealth] (0,0) to (0.392,0);
\filldraw[fill=white,draw=black!27] (1.84,0) circle (0.4);
\draw[sea,line width=1.1pt,->,>=stealth] (1.84,0) to (1.6568,0.3466);
\filldraw[fill=white,draw=black!27] (3.68,0) circle (0.4);
\draw[sea,line width=1.1pt,->,>=stealth] (3.68,0) to (3.7384,0.3876);
\filldraw[fill=white,draw=black!27] (5.52,0) circle (0.4);
\draw[sea,line width=1.1pt,->,>=stealth] (5.52,0) to (5.3905,-0.37);
\filldraw[fill=white,draw=black!27] (7.36,0) circle (0.4);
\draw[sea,line width=1.1pt,->,>=stealth] (7.36,0) to (7.3307,-0.3909);
\filldraw[fill=white,draw=black!27] (9.2,0) circle (0.4);
\draw[sea,line width=1.1pt,->,>=stealth] (9.2,0) to (8.9672,0.3154);
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 40.}} Three masks from the tight family for $n=6$ and $p=7$. The first is a phase ramp. The other masks include a quadratic phase in addition to this ramp.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}[Opposite times]\label{realopposite}
In Theorem~\ref{realtight} keep a set $T=-T$ of $k$ times. The real rank on $\mathcal R$ is
$$\sum_{1\le s<n/2}\big(\min(k,n-s)+\min(k,s)\big)+
\begin{cases}
\min(k,n/2)& n\text{ even},\\
0& n\text{ odd}
\end{cases}$$
so recovery in this class of retained sets holds exactly when $k\ge n-1$.
\end{corollary}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
After undoing the scalar phase we have both $A_t+iB_t$ and $A_t-iB_t$, the latter by conjugating the reading at $-t$. Thus both sums are known separately. Each system of frequencies is a submatrix of the prime Fourier matrix. Its real rank on the real variables equals its complex rank since the rows already occur with their conjugates. For $s<n/2$ the $2$ systems use disjoint entries, giving the displayed sum by the minor theorem. For $s=n/2$ the second sum is the conjugate of the first, so only the first counts. The longest system has $n-1$ variables at $s=1$.
\end{proof}

At $n=6$ with $p=7$ the complete family has squared gain $7/6$. The $4$ times $\{\pm1,\pm2\}$ miss exactly one real direction, coming from the $5$ ordinary neighbors $(j,j+1)$ with $0\le j<5$. Adding time zero restores this direction. The program \texttt{realdesign.py} checks both the finite phase ranks and the tight family directly on real symmetric matrix units.

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\filldraw[fill=white,draw=black!25] (0,0) circle (1);
\filldraw[black!15] (0,1) circle (0.125);
\filldraw[glowblue] (0.7818,0.6235) circle (0.125);
\filldraw[glowblue] (0.9749,-0.2225) circle (0.125);
\filldraw[black!15] (0.4339,-0.901) circle (0.125);
\filldraw[black!15] (-0.4339,-0.901) circle (0.125);
\filldraw[glowblue] (-0.9749,-0.2225) circle (0.125);
\filldraw[glowblue] (-0.7818,0.6235) circle (0.125);
\node[] at (0,-1.4) {Rank $14$};
\filldraw[fill=white,draw=black!25] (4.49,0) circle (1);
\filldraw[glowblue] (4.49,1) circle (0.125);
\filldraw[glowblue] (5.2718,0.6235) circle (0.125);
\filldraw[glowblue] (5.4649,-0.2225) circle (0.125);
\filldraw[black!15] (4.9239,-0.901) circle (0.125);
\filldraw[black!15] (4.0561,-0.901) circle (0.125);
\filldraw[glowblue] (3.5151,-0.2225) circle (0.125);
\filldraw[glowblue] (3.7082,0.6235) circle (0.125);
\node[] at (4.49,-1.4) {Rank $15$};
\filldraw[fill=white,draw=black!25] (8.98,0) circle (1);
\filldraw[glowblue] (8.98,1) circle (0.125);
\filldraw[glowblue] (9.7618,0.6235) circle (0.125);
\filldraw[glowblue] (9.9549,-0.2225) circle (0.125);
\filldraw[glowblue] (9.4139,-0.901) circle (0.125);
\filldraw[glowblue] (8.5461,-0.901) circle (0.125);
\filldraw[glowblue] (8.0051,-0.2225) circle (0.125);
\filldraw[glowblue] (8.1982,0.6235) circle (0.125);
\node[] at (8.98,-1.4) {Tight, rank $15$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 41.}} Retained times at $p=7$, in blue clockwise from zero at the top. Restoring time zero is enough to observe the last linear combination of nearest neighbors.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

We now impose commutation on the mixers used with a reference. This gives a second way of attaining the minimum in some orders, with particularly simple gain formulas.

\smallskip
\noindent\textit{Commuting designs at the minimum count.}

In odd prime power order the nonconstant quadratic Fourier masks of \cite{CommEight} with coefficients $a$ and $-a$ give the same data on real inputs. In order $4^r$ we use the Kerdock construction of real unbiased bases \cite{Kerdock}. Its masks are signs determined by quadratic forms whose pairwise differences have nonsingular polar forms.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Real correlations]\label{bjB}
On real symmetric matrices the minimum number of flat settings needed to recover the trace and all off-diagonal entries is
$$K=\lceil n/2\rceil$$
when $n$ is an odd prime power or $n=4^r$, $r\ge1$. One may take a Fourier reference and commuting flat unitaries. On zero-diagonal real symmetric matrices the least singular value is $1/\sqrt2$ in our odd designs and $1$ in our even designs, using Euclidean output and Frobenius input norms.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
For $n\ge2$ the real off-diagonal dimension is $n(n-1)/2$, and each flat readout gives at most $n-1$ independent traceless outputs. Thus $K\ge\lceil n/2\rceil$. We exhibit equality by mutually unbiased bases, meaning that every relative transition matrix is flat.

By Theorem~\ref{transfer} each $P_U$ projects onto a diagonal algebra and $\|P_U M\|_F=\|\mathcal D_U(M)\|_2$. On traceless self-adjoint matrices the projected dimension is $n-1$, also on traceless real symmetric matrices for real bases. Unbiased bases give orthogonal traceless subspaces because the pairwise Hilbert-Schmidt products of their rank-one projectors equal $1/n$.

Take an odd finite field of order $n$ with nontrivial additive character $\psi$ and pairing $\chi_j(x)=\psi(jx)$. For every $a\ne0$ take $z_a(j)=\psi(aj^2)$. Together with $F^*$ and the identity, the $U_{z_a}$ give $n+1$ unbiased bases. In fact $U_{z_a}U_{z_b}^*=U_{z_{a-b}}$ and
$$(U_{z_c})_{xy}=n^{-1}\psi(-(x-y)^2/(4c))\sum_j\psi(cj^2) \qquad(c\ne0)$$
The squared modulus of the sum is $n$ by the same difference and sum change of variables as above. Expanding the phase shows equivalence to $F$ by row and column phases and a permutation. The relative matrix with the reference is $F\operatorname{Diag}(z_a)$.

By dimension these traceless subspaces span the space of traceless self-adjoint matrices. Since $\overline{U_{z_a}}=U_{z_{-a}}$, real inputs give identical paired readings. Keeping just one from each pair and the reference, for real zero-diagonal $M$ we obtain
$$\sum_{\text{kept }U}\|\mathcal D_U(M)\|_2^2 =\frac12\|M\|_F^2+\frac12\|\mathcal D_{F^*}(M)\|_2^2$$
The reference has fewer than $n(n-1)/2$ independent traceless readings, so equality in the lower bound occurs for a nonzero $M$.

For $n=4^r$ take $V=\mathbb{F}_2\times L$ with $L=\mathbb{F}_{2^{2r-1}}$, and use Walsh coordinates in a fixed binary basis. Denote the absolute field trace by $\tau$. We give the alternating-form construction explicitly. For $a\in L$ set
$$B_a((e,x),(f,y))=\tau(a^2xy)+\tau(ax)\tau(ay)+e\tau(ay)+f\tau(ax)$$
It is alternating since $\tau(z^2)=\tau(z)$. For $a\ne b$ set $d=a+b$. A vector in the radical of $B_a+B_b$ satisfies $\tau(dx)=0$ by varying $f$. Hence $\tau(ax)=\tau(bx)=l$. Varying $y$ gives $d^2x+(l+e)d=0$, since the trace pairing is nondegenerate by $\tau(1)=1$. Now $\tau(dx)=l+e=0$ forces $x=0$ and then $e=0$.

Choose a quadratic refinement $Q_a$ by summing the strictly upper triangular matrix entries of $B_a$ times the corresponding coordinate products. Its polar form is $B_a$, and $Q_0=0$. The $n/2$ masks $(-1)^{Q_a}$ include the identity mixer for $a=0$. For any difference $Q$ of $2$ refinements the polar form $B$ is nonsingular.

In the Walsh sum at frequency $x$, translate the summation variable by the unique $v$ with $B(v,\cdot)=x\cdot(\cdot)$. This yields the zero-frequency sum times $(-1)^{Q(v)}$. Parseval gives common modulus $\sqrt n$.

For the relative transition at $x-y$ expand $Q(v_x+v_y)$ by polarization. The remaining cross term $B(v_x,v_y)$ is a nondegenerate bilinear pairing, giving Fourier equivalence. The reference transition is again flat and Fourier equivalent.

With the reference there are $1+n/2$ real unbiased bases, including the identity, whose traceless dimensions sum to $n(n+1)/2-1$. Dropping the identity therefore leaves an isometry on real symmetric zero-diagonal matrices. For either parity recover the trace by summation and remove its constant background before applying these identities.
\end{proof}

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}[Spectrum for real correlations]
On the space $\mathcal R$ of zero-diagonal real symmetric matrices, the normal operator $K\mathcal T_{\mathcal R}$ of the designs in Theorem~\ref{bjB} is the identity for $n=4^r$. In odd order its spectrum consists of
$$1\quad\text{with multiplicity }\frac{n-1}{2},\qquad \frac12\quad\text{with multiplicity }\frac{(n-1)^2}{2}$$
The first eigenspace consists of the matrices in $\mathcal R$ invariant under simultaneous translations of both indices.
\end{corollary}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
The even case follows by isometry. In odd order $P_{F^*}$ averages $M$ over simultaneous translations, since conjugating by translations and averaging kills precisely the off-diagonal Fourier entries. It preserves $\mathcal R$. Polarizing the norm identity in the proof of Theorem~\ref{bjB} gives
$$K\mathcal T_{\mathcal R}=\frac12\left(I+P_{F^*}|_{\mathcal R}\right)$$
A translation invariant matrix has entries $f(x-y)$ and belongs to $\mathcal R$ precisely when $f$ is real, $f(0)=0$ and $f(t)=f(-t)$. There are $(n-1)/2$ free values. Subtracting from $\dim\mathcal R=n(n-1)/2$ gives the other multiplicity.
\end{proof}

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[black!5] (0.0103,2.4703) rectangle (0.3997,2.8598);
\fill[glowblue!97] (0.4203,2.4703) rectangle (0.8097,2.8598);
\fill[black!5] (0.8302,2.4703) rectangle (1.2197,2.8598);
\fill[black!5] (1.2402,2.4703) rectangle (1.6297,2.8598);
\fill[black!5] (1.6502,2.4703) rectangle (2.0397,2.8598);
\fill[black!5] (2.0602,2.4703) rectangle (2.4497,2.8598);
\fill[glowblue!97] (2.4703,2.4703) rectangle (2.8598,2.8598);
\fill[glowblue!97] (0.0103,2.0602) rectangle (0.3997,2.4497);
\fill[black!5] (0.4203,2.0602) rectangle (0.8097,2.4497);
\fill[glowblue!97] (0.8302,2.0602) rectangle (1.2197,2.4497);
\fill[black!5] (1.2402,2.0602) rectangle (1.6297,2.4497);
\fill[black!5] (1.6502,2.0602) rectangle (2.0397,2.4497);
\fill[black!5] (2.0602,2.0602) rectangle (2.4497,2.4497);
\fill[black!5] (2.4703,2.0602) rectangle (2.8598,2.4497);
\fill[black!5] (0.0103,1.6502) rectangle (0.3997,2.0397);
\fill[glowblue!97] (0.4203,1.6502) rectangle (0.8097,2.0397);
\fill[black!5] (0.8302,1.6502) rectangle (1.2197,2.0397);
\fill[glowblue!97] (1.2402,1.6502) rectangle (1.6297,2.0397);
\fill[black!5] (1.6502,1.6502) rectangle (2.0397,2.0397);
\fill[black!5] (2.0602,1.6502) rectangle (2.4497,2.0397);
\fill[black!5] (2.4703,1.6502) rectangle (2.8598,2.0397);
\fill[black!5] (0.0103,1.2402) rectangle (0.3997,1.6297);
\fill[black!5] (0.4203,1.2402) rectangle (0.8097,1.6297);
\fill[glowblue!97] (0.8302,1.2402) rectangle (1.2197,1.6297);
\fill[black!5] (1.2402,1.2402) rectangle (1.6297,1.6297);
\fill[glowblue!97] (1.6502,1.2402) rectangle (2.0397,1.6297);
\fill[black!5] (2.0602,1.2402) rectangle (2.4497,1.6297);
\fill[black!5] (2.4703,1.2402) rectangle (2.8598,1.6297);
\fill[black!5] (0.0103,0.8302) rectangle (0.3997,1.2197);
\fill[black!5] (0.4203,0.8302) rectangle (0.8097,1.2197);
\fill[black!5] (0.8302,0.8302) rectangle (1.2197,1.2197);
\fill[glowblue!97] (1.2402,0.8302) rectangle (1.6297,1.2197);
\fill[black!5] (1.6502,0.8302) rectangle (2.0397,1.2197);
\fill[glowblue!97] (2.0602,0.8302) rectangle (2.4497,1.2197);
\fill[black!5] (2.4703,0.8302) rectangle (2.8598,1.2197);
\fill[black!5] (0.0103,0.4203) rectangle (0.3997,0.8097);
\fill[black!5] (0.4203,0.4203) rectangle (0.8097,0.8097);
\fill[black!5] (0.8302,0.4203) rectangle (1.2197,0.8097);
\fill[black!5] (1.2402,0.4203) rectangle (1.6297,0.8097);
\fill[glowblue!97] (1.6502,0.4203) rectangle (2.0397,0.8097);
\fill[black!5] (2.0602,0.4203) rectangle (2.4497,0.8097);
\fill[glowblue!97] (2.4703,0.4203) rectangle (2.8598,0.8097);
\fill[glowblue!97] (0.0103,0.0103) rectangle (0.3997,0.3997);
\fill[black!5] (0.4203,0.0103) rectangle (0.8097,0.3997);
\fill[black!5] (0.8302,0.0103) rectangle (1.2197,0.3997);
\fill[black!5] (1.2402,0.0103) rectangle (1.6297,0.3997);
\fill[black!5] (1.6502,0.0103) rectangle (2.0397,0.3997);
\fill[glowblue!97] (2.0602,0.0103) rectangle (2.4497,0.3997);
\fill[black!5] (2.4703,0.0103) rectangle (2.8598,0.3997);
\node[] at (1.435,-0.34) {$g^2=1$};
\fill[black!5] (6.7103,2.4703) rectangle (7.0998,2.8598);
\fill[glowblue!97] (7.1203,2.4703) rectangle (7.5098,2.8598);
\fill[black!5] (7.5302,2.4703) rectangle (7.9197,2.8598);
\fill[black!5] (7.9402,2.4703) rectangle (8.3298,2.8598);
\fill[black!5] (8.3502,2.4703) rectangle (8.7398,2.8598);
\fill[black!5] (8.7602,2.4703) rectangle (9.1498,2.8598);
\fill[black!5] (9.1702,2.4703) rectangle (9.5598,2.8598);
\fill[glowblue!97] (6.7103,2.0602) rectangle (7.0998,2.4497);
\fill[black!5] (7.1203,2.0602) rectangle (7.5098,2.4497);
\fill[glowgold!97] (7.5302,2.0602) rectangle (7.9197,2.4497);
\fill[black!5] (7.9402,2.0602) rectangle (8.3298,2.4497);
\fill[black!5] (8.3502,2.0602) rectangle (8.7398,2.4497);
\fill[black!5] (8.7602,2.0602) rectangle (9.1498,2.4497);
\fill[black!5] (9.1702,2.0602) rectangle (9.5598,2.4497);
\fill[black!5] (6.7103,1.6502) rectangle (7.0998,2.0397);
\fill[glowgold!97] (7.1203,1.6502) rectangle (7.5098,2.0397);
\fill[black!5] (7.5302,1.6502) rectangle (7.9197,2.0397);
\fill[black!5] (7.9402,1.6502) rectangle (8.3298,2.0397);
\fill[black!5] (8.3502,1.6502) rectangle (8.7398,2.0397);
\fill[black!5] (8.7602,1.6502) rectangle (9.1498,2.0397);
\fill[black!5] (9.1702,1.6502) rectangle (9.5598,2.0397);
\fill[black!5] (6.7103,1.2402) rectangle (7.0998,1.6297);
\fill[black!5] (7.1203,1.2402) rectangle (7.5098,1.6297);
\fill[black!5] (7.5302,1.2402) rectangle (7.9197,1.6297);
\fill[black!5] (7.9402,1.2402) rectangle (8.3298,1.6297);
\fill[black!5] (8.3502,1.2402) rectangle (8.7398,1.6297);
\fill[black!5] (8.7602,1.2402) rectangle (9.1498,1.6297);
\fill[black!5] (9.1702,1.2402) rectangle (9.5598,1.6297);
\fill[black!5] (6.7103,0.8302) rectangle (7.0998,1.2197);
\fill[black!5] (7.1203,0.8302) rectangle (7.5098,1.2197);
\fill[black!5] (7.5302,0.8302) rectangle (7.9197,1.2197);
\fill[black!5] (7.9402,0.8302) rectangle (8.3298,1.2197);
\fill[black!5] (8.3502,0.8302) rectangle (8.7398,1.2197);
\fill[black!5] (8.7602,0.8302) rectangle (9.1498,1.2197);
\fill[black!5] (9.1702,0.8302) rectangle (9.5598,1.2197);
\fill[black!5] (6.7103,0.4203) rectangle (7.0998,0.8097);
\fill[black!5] (7.1203,0.4203) rectangle (7.5098,0.8097);
\fill[black!5] (7.5302,0.4203) rectangle (7.9197,0.8097);
\fill[black!5] (7.9402,0.4203) rectangle (8.3298,0.8097);
\fill[black!5] (8.3502,0.4203) rectangle (8.7398,0.8097);
\fill[black!5] (8.7602,0.4203) rectangle (9.1498,0.8097);
\fill[black!5] (9.1702,0.4203) rectangle (9.5598,0.8097);
\fill[black!5] (6.7103,0.0103) rectangle (7.0998,0.3997);
\fill[black!5] (7.1203,0.0103) rectangle (7.5098,0.3997);
\fill[black!5] (7.5302,0.0103) rectangle (7.9197,0.3997);
\fill[black!5] (7.9402,0.0103) rectangle (8.3298,0.3997);
\fill[black!5] (8.3502,0.0103) rectangle (8.7398,0.3997);
\fill[black!5] (8.7602,0.0103) rectangle (9.1498,0.3997);
\fill[black!5] (9.1702,0.0103) rectangle (9.5598,0.3997);
\node[] at (8.135,-0.34) {$g^2=1/2$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 42.}} Two inputs at $n=7$. Uniform nearest-neighbor correlation on the ring is translation invariant. The signed difference of $2$ adjacent bonds is orthogonal to all translation-invariant inputs.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

The real compression here uses a zero diagonal in physical coordinates. In Theorem~\ref{delete} the missing coordinate is in the Fourier basis. The program \texttt{spread\_checks.py} tests both compressions. The independent check in \texttt{tomography.py} verifies the real spectra in odd orders $3,5,7,11,13$ and the even isometry at $4,16$.

\smallskip
\noindent\textit{Individual detector losses.}

Here the trace is known and the unknown is in $\mathcal R$. Count repeated readings as distinct detector positions. The following gives the entire normal spectrum for arbitrary deletions within the kept settings of Theorem~\ref{bjB}.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[Weighted detector classes]
Use blocks of $n$ singleton classes with weight one per class for every nonreference setting and for an even-order reference. For an odd-order reference, group the Fourier detector labels under $r\mapsto-r$, of weights $w_j=1$ or $2$. Let $s_j$ count the surviving labels of each class. In a block with $l$ classes put $u_j=\sqrt{w_j/n}$ and let $P=I-uu^t$. The normal spectrum on $\mathcal R$ is the multiset union of the spectra on $u^\perp$ of
$$c\,P\operatorname{diag}(s_j/w_j)P$$
where $c=1/2$ for odd nonreference blocks and $c=1$ otherwise. In particular the nullity is the sum over blocks of $(\#\{j:s_j=0\}-1)_+$. For a singleton block with one loss the smallest squared gain is $c/n$.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
The full outputs lie in the orthogonal sum of the zero-sum detector spaces, with equal entries on opposite reference labels in odd order by reality. Replace equal entries by their common value times the square root of their multiplicity. This identifies each output space isometrically with $u^\perp$. Their dimensions add to $n(n-1)/2$. In even order the full map is an onto isometry by Theorem~\ref{bjB}. In odd order the reference has squared gain one on the translation-invariant subspace and zero on its orthogonal complement. The identity in the proof of that theorem forces all the remaining outputs to vanish on this first subspace and to give an onto scaled isometry of gain $1/\sqrt2$ on the complement. Thus deleting readings weights each squared coordinate by the stated fraction, giving the compression. A kernel vector must be supported on the missing classes and satisfy the one weighted sum equation. For one singleton loss the subtracted rank-one operator on $u^\perp$ has eigenvalue $1-1/n$ before scaling.
\end{proof}

This characterizes every erasure pattern for these particular real designs. $2$ losses in one singleton block can destroy identifiability even when $2$ losses in different settings are harmless. With a free unknown trace, summation in an intact setting restores the same argument.

The script \texttt{check2.py} compares predicted and computed spectra for 320 detector erasure patterns.

Are the gains of these real designs optimal? Keep the number of settings at its minimum, and write $g$ for the least singular value on $\mathcal R$ and $g_1$ for the smallest such value after erasing any one detector. In particular we measure noise in the actual retained readings. Reconstructing the lost reading by summation can amplify this noise.

Here is a useful property of the zero-sum output spaces. For a square invertible analysis map we can prescribe an output concentrated as much as possible on one detector and compute the cost of realizing it at the input.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}[One missing coordinate]\label{realone}
Let $A$ map a real Euclidean space of dimension $d=l(n-1)$ to the orthogonal sum $Y$ of $l$ copies of $\mathbf 1^\perp\subset\mathbb R^n$, with $l\ge1$. Suppose $Tr(A^*A)\le d\beta$, where $\beta>0$. Write $h,h_1$ for its least gain and its worst least gain after one coordinate loss, respectively. Then
$$h^2\le\beta,\qquad nh_1^2\le\beta$$
with equality in either bound exactly when $A^*A=\beta I$. More precisely, for invertible $A$ with squared singular values $\lambda_i$ we have
$$nh_1^2\le\left(\frac1d\sum_i\frac1{\lambda_i}\right)^{-1}\le\frac1d\sum_i\lambda_i$$
so one poorly measured direction can affect the erasure bound through its reciprocal gain.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
The first estimate follows by averaging and both gains vanish for singular $A$. For invertible $A$ let $P$ project orthogonally from $\mathbb R^{ln}$ onto $Y$. The vectors $v_j=Pe_j/\sqrt{1-1/n}$ have norm one and satisfy
$$\frac1{ln}\sum_j v_jv_j^t=\frac1d I_Y$$
on $Y$. Thus the mean of $\|A^{-1}v_j\|^2$ is $d^{-1}\sum_i\lambda_i^{-1}$. Erasing coordinate $j$ leaves squared norm $1/n$ on $v_j$. Choose $j$ with inverse image at least as large in squared norm as the mean. This gives the harmonic mean bound, followed by Cauchy-Schwarz, with equality of the means only for equal $\lambda_i$. Conversely, if $A^*A=\beta I$, the largest fraction of the output energy at any specified coordinate is $\|Pe_j\|^2=1-1/n$, attained on $v_j$. This proves both equality statements.
\end{proof}

In even order the entire analysis map has the dimensions of the lemma. The trace bound comes from taking the real part of each detector projection.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Even order]\label{realeven}
Let $n$ be even and use $n/2$ arbitrary flat settings. Then
$$g^2\le1,\qquad g_1^2\le\frac1n$$
with equality in either bound exactly when row phases make every basis real and the bases are pairwise unbiased. In particular equality holds in both bounds for the even designs of Theorem~\ref{bjB}.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
For a detector row $u$ write $v=u^*$. Its reading on $\mathcal R$ is the real Hilbert-Schmidt product with
$$B_v=\operatorname{Re}(vv^*)-\frac1n I,\qquad \|B_v\|_F^2=\frac{1+|v^tv|^2}2-\frac1n$$
since the scalar product of the rank-one projections for $v$ and $\bar v$ is $|v^tv|^2$. By flatness the subtracted matrix is exactly the diagonal. Summing over the detectors gives
$$Tr(\mathcal M_{\mathcal R}^*\mathcal M_{\mathcal R}) =d-\frac12\sum_v(1-|v^tv|^2),\qquad d=\frac{n(n-1)}2$$
with one term for each occurrence of a detector. The map has values in $n/2$ copies of the zero-sum space. Lemma~\ref{realone} gives the bounds and requires an isometry for equality.

Equality of traces requires $|v^tv|=1$ for every detector. Equality in the triangle inequality for the squares of the entries is exactly reality up to one phase per row. With the rows made real, the Gram matrix of the detector functionals has entries $|v^*w|^2-1/n$. Within each setting this is the projection onto the zero-sum space. An isometry onto the full sum requires and suffices that all cross terms vanish, which means precisely that the bases are pairwise unbiased.
\end{proof}

One can see the cost of the missing detector on $4$ Ising spins. Usually choose the signs independently. With probability $s$ instead use a single fair sign on all $4$ sites. Writing $u=(1,1,1,1)^t/2$, the resulting change in the second moment matrix is
$$s(4uu^t-I)$$
The constant detector of the Walsh basis gains $3s$ while its other $3$ detectors lose $s$ each. Changing the sign of the fourth column gives a second basis unbiased to the first, so that all $4$ intensities in this basis are unchanged. Losing the constant detector leaves $3s^2$ of the original $12s^2$ squared signal. Thus a source made solely of classical signs realizes the extremal loss.

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (0,1.83) rectangle (0.5887,2.4186);
\node[] at (0.305,2.135) {{\color{white}$+$}};
\fill[glowblue] (0.61,1.83) rectangle (1.1986,2.4186);
\node[] at (0.915,2.135) {{\color{white}$+$}};
\fill[glowblue] (1.22,1.83) rectangle (1.8087,2.4186);
\node[] at (1.525,2.135) {{\color{white}$+$}};
\fill[glowblue] (1.83,1.83) rectangle (2.4186,2.4186);
\node[] at (2.135,2.135) {{\color{white}$+$}};
\fill[glowblue] (0,1.22) rectangle (0.5887,1.8087);
\node[] at (0.305,1.525) {{\color{white}$+$}};
\fill[glowgold] (0.61,1.22) rectangle (1.1986,1.8087);
\node[] at (0.915,1.525) {{\color{white}$-$}};
\fill[glowblue] (1.22,1.22) rectangle (1.8087,1.8087);
\node[] at (1.525,1.525) {{\color{white}$+$}};
\fill[glowgold] (1.83,1.22) rectangle (2.4186,1.8087);
\node[] at (2.135,1.525) {{\color{white}$-$}};
\fill[glowblue] (0,0.61) rectangle (0.5887,1.1986);
\node[] at (0.305,0.915) {{\color{white}$+$}};
\fill[glowblue] (0.61,0.61) rectangle (1.1986,1.1986);
\node[] at (0.915,0.915) {{\color{white}$+$}};
\fill[glowgold] (1.22,0.61) rectangle (1.8087,1.1986);
\node[] at (1.525,0.915) {{\color{white}$-$}};
\fill[glowgold] (1.83,0.61) rectangle (2.4186,1.1986);
\node[] at (2.135,0.915) {{\color{white}$-$}};
\fill[glowblue] (0,0) rectangle (0.5887,0.5887);
\node[] at (0.305,0.305) {{\color{white}$+$}};
\fill[glowgold] (0.61,0) rectangle (1.1986,0.5887);
\node[] at (0.915,0.305) {{\color{white}$-$}};
\fill[glowgold] (1.22,0) rectangle (1.8087,0.5887);
\node[] at (1.525,0.305) {{\color{white}$-$}};
\fill[glowblue] (1.83,0) rectangle (2.4186,0.5887);
\node[] at (2.135,0.305) {{\color{white}$+$}};
\draw[black!55] (2.86,0.56) to (5.52,0.56);
\fill[glowblue] (2.96,0.56) rectangle (3.45,2.3225);
\fill[glowgold] (3.6,0.56) rectangle (4.09,-0.0275);
\fill[glowgold] (4.24,0.56) rectangle (4.73,-0.0275);
\fill[glowgold] (4.88,0.56) rectangle (5.37,-0.0275);
\node[] at (1.23,-0.33) {First basis};
\node[] at (4.16,-0.33) {Intensity change};
\fill[glowblue] (6.66,1.83) rectangle (7.2487,2.4186);
\node[] at (6.965,2.135) {{\color{white}$+$}};
\fill[glowblue] (7.27,1.83) rectangle (7.8587,2.4186);
\node[] at (7.575,2.135) {{\color{white}$+$}};
\fill[glowblue] (7.88,1.83) rectangle (8.4687,2.4186);
\node[] at (8.185,2.135) {{\color{white}$+$}};
\fill[glowgold] (8.49,1.83) rectangle (9.0786,2.4186);
\node[] at (8.795,2.135) {{\color{white}$-$}};
\fill[glowblue] (6.66,1.22) rectangle (7.2487,1.8087);
\node[] at (6.965,1.525) {{\color{white}$+$}};
\fill[glowgold] (7.27,1.22) rectangle (7.8587,1.8087);
\node[] at (7.575,1.525) {{\color{white}$-$}};
\fill[glowblue] (7.88,1.22) rectangle (8.4687,1.8087);
\node[] at (8.185,1.525) {{\color{white}$+$}};
\fill[glowblue] (8.49,1.22) rectangle (9.0786,1.8087);
\node[] at (8.795,1.525) {{\color{white}$+$}};
\fill[glowblue] (6.66,0.61) rectangle (7.2487,1.1986);
\node[] at (6.965,0.915) {{\color{white}$+$}};
\fill[glowblue] (7.27,0.61) rectangle (7.8587,1.1986);
\node[] at (7.575,0.915) {{\color{white}$+$}};
\fill[glowgold] (7.88,0.61) rectangle (8.4687,1.1986);
\node[] at (8.185,0.915) {{\color{white}$-$}};
\fill[glowblue] (8.49,0.61) rectangle (9.0786,1.1986);
\node[] at (8.795,0.915) {{\color{white}$+$}};
\fill[glowblue] (6.66,0) rectangle (7.2487,0.5887);
\node[] at (6.965,0.305) {{\color{white}$+$}};
\fill[glowgold] (7.27,0) rectangle (7.8587,0.5887);
\node[] at (7.575,0.305) {{\color{white}$-$}};
\fill[glowgold] (7.88,0) rectangle (8.4687,0.5887);
\node[] at (8.185,0.305) {{\color{white}$-$}};
\fill[glowgold] (8.49,0) rectangle (9.0786,0.5887);
\node[] at (8.795,0.305) {{\color{white}$-$}};
\draw[black!55] (9.52,0.56) to (12.18,0.56);
\filldraw[black!45] (9.86,0.56) circle (0.048);
\filldraw[black!45] (10.5,0.56) circle (0.048);
\filldraw[black!45] (11.14,0.56) circle (0.048);
\filldraw[black!45] (11.78,0.56) circle (0.048);
\node[] at (7.89,-0.33) {Second basis};
\node[] at (10.82,-0.33) {Intensity change};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 43.}} Two measurements of the same ensemble at $s=1/4$. The signs in each row are divided by $2$. A single detector in the first basis accounts for three quarters of the squared change.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

In particular $n$ must be a square for equality at $n\ge4$, since a scalar product of $2$ vectors with entries $\pm1$ from distinct unnormalized bases must have modulus $\sqrt n$. In fact, adjoining the coordinate basis gives $n/2+1$ real mutually unbiased bases, by flatness. Boykin, Sitharam, Tarifi and Wocjan \cite{BSTW} give an upper bound of $3$ such bases for $n=4s^2$ with $s$ odd. To see the obstruction, take one sign vector from each of $3$ distinct flat bases. Change the coordinate signs to make the first vector constant and denote the others by $x,y$. Then
$$\#\{j:x_j=y_j=1\}=\frac14\left(n+\sum_j x_j+\sum_j y_j+\sum_j x_jy_j\right)$$
cannot be an integer, since the last $3$ sums are each $\pm2s$. Thus for $n>4$ equality in either bound requires $n=16r^2$ for some integer $r$.

We can quantify a different obstruction using only one basis at a time.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}[Orders congruent to $2$ modulo $4$]
Let $n\ge6$ with $n=2\ (4)$. Under the assumptions of Theorem~\ref{realeven} we have
$$\max(g^2,ng_1^2)\le1-\frac{(\sqrt2-1)^2}{2(n-1)}$$
for all choices of phases.
\end{corollary}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
Choose the phase of each row so that the sum of the squares of its entries is real and at least zero. Call the resulting unitary $U$ and let $R$ be obtained by rounding each entry to the nearer of $\pm1/\sqrt n$. For an entry $z$ the squared distance is $2|z|(|z|-|\operatorname{Re}z|)\le2|\operatorname{Im}z|^2$. Hence
$$x^2=\|R-U\|_F^2\le\sum_v(1-|v^tv|)\le\sum_v(1-|v^tv|^2)$$
with the sums restricted to this basis.

Group the rows of $R$ by the parity of the number of minus signs. Within each group the number of differing signs of $2$ rows is even. Their scalar product therefore has modulus at least $2/n$ since $n/2$ is odd. There are at least $n(n-2)/2$ ordered pairs of distinct rows in the same group, by minimizing the sum of the squares of the $2$ group sizes. Consequently
$$1\le\sqrt{2-4/n}\le\|RR^t-I\|_F\le2x+x^2$$
\looseness=1 where the last estimate follows by expanding about $UU^*=I$. This gives $x\ge\sqrt2-1$. Inserting this deficit for every setting in the trace calculation and using Lemma~\ref{realone} proves the assertion.
\end{proof}

In odd order, for the masked Fourier bases $V_z$, a reference without a mask already uses all the excess output coordinates. Its readings agree in pairs. We can again apply the square map argument after removing the part measured by the reference.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Odd order with a Fourier reference]\label{realodd}
Let $n=2m+1\ge3$ and use $F^*$ together with $m$ settings $V_{z_t}=F^*\operatorname{Diag}(z_t)$ on any abelian group of order $n$. Then
$$g^2\le\frac12,\qquad g_1^2\le\frac1{2n}$$
with equality in either bound exactly when the following condition holds. For every $s\ne0$ the $n$ rows
$$\mathbf1^t,\qquad a_t(s),\qquad\overline{a_t(s)},\qquad a_t(s)_x=z_t(x)\overline{z_t(x+s)},\qquad 1\le t\le m$$
form a complex Hadamard matrix. Equivalently, adjoining the conjugate masked settings and the coordinate basis gives $n+1$ mutually unbiased bases. The odd designs of Theorem~\ref{bjB} attain both bounds up to detector permutations and row phases.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
For $s\in S$ write $b_s=(M_{x,x+s})_x$. The different $b_s$ are free real vectors, and $\|M\|_F^2=2\sum_s\|b_s\|^2$. The reference measures their sums, so its kernel is given by $b_s\perp\mathbf1$ for each $s$. On this kernel keep just the $m$ other settings and call the resulting map $A$. It has input dimension $d=m(n-1)$ and values in $m$ copies of the zero-sum space. Its squared output norm is
$$\|AM\|^2=\frac2n\sum_{s\in S}\sum_{t=1}^m|a_t(s)b_s|^2$$
by the Fourier formula. For a complex row on real vectors the sum of the squared norms of its real and imaginary parts equals its squared complex norm. The trace contribution at $s$ is therefore
$$\frac1n\sum_{t=1}^m\left(n-\frac1n\left|\sum_x a_t(s)_x\right|^2\right)\le m$$
after removing the constant direction. Summing gives $Tr(A^*A)\le m^2=d/2$. The full gains are at most the corresponding restricted gains, using only losses outside the reference for the erasure bound. Lemma~\ref{realone} proves both estimates.

Equality in either requires $A^*A=I/2$ and every $a_t(s)$ to have sum zero. Let $H_s$ consist of the displayed rows of the theorem. On real $b\perp\mathbf1$ the isometry condition after rescaling gives
$$\|H_s b\|^2=2\sum_t|a_t(s)b|^2=n\|b\|^2$$
and the sum condition gives the same formula on constants, with orthogonal images of these spaces. Since $H_s^*H_s$ is real by conjugate pairing, this proves $H_s^*H_s=nI$. Conversely, the Hadamard condition gives both properties. The scalar products of distinct rows are the autocorrelations at $s$ of the quotients of the corresponding masks among $1,z_t,\bar z_t$. By Proposition~\ref{flatmask} and the formula $V_zV_w^*=F^*\operatorname{Diag}(z\bar w)F$ this is exactly mutual unbiasedness, since complex conjugation of the Fourier matrix just permutes the detector labels.

Under these conditions the constant vectors $b_s$ give zero in every masked setting. The reference acts isometrically on their sum of subspaces by Parseval. Its range there consists of all real zero-sum vectors constant on opposite labels, by inclusion and dimension. A loss at label zero removes at most $1-1/n$ of the energy, as for any zero-sum vector. At a nonzero label it removes at most half, since the opposite entry is equal. Thus the reference after any one loss has squared gain at least $1/n$ on this subspace. On the reference kernel the other settings give the scaled isometry of Lemma~\ref{realone} with $\beta=1/2$. The outputs of the $2$ subspaces remain disjoint after deletion, proving sufficiency.

Finally the expanded quadratic phase in the proof of Theorem~\ref{bjB} gives, after row rephasing and a permutation of the output labels, the site mask $z_a(y)=\psi(-y^2/(4a))$. The coefficients $-1/(4a)$ still give one from each opposite pair. Thus these designs lie in the stated class and attain the bounds.
\end{proof}

The program \texttt{realdesign.py} checks the extremal gains before and after each possible single loss on the quadratic examples in odd prime order and on a real family of order $4$. The odd bound uses the unmasked reference essentially in the dimension argument. Without that constraint the extra $(n-1)/2$ independent output coordinates allowed by the dimension count need not be lost at one setting.

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{$n$} & \textcolor{glowblue}{Setting count} & \textcolor{glowblue}{Optimal $g^2$} & \textcolor{glowblue}{Optimal $g_1^2$}\\
\hline
$4$ & $2$ & $1$ & $1/4$\\
\hline
$5$ & $3$ & $1/2$ & $1/10$\\
\hline
$7$ & $4$ & $1/2$ & $1/14$\\
\hline
$9$ & $5$ & $1/2$ & $1/18$\\
\hline
$16$ & $8$ & $1$ & $1/16$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 24.}} Extremal gains before and after the worst single detector loss. Odd orders use the specified masked Fourier class. Even orders allow arbitrary flat settings.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

\section{Real correlations from translates}

Let $p$ be an odd prime. Which sets of $m=(p-1)/2$ translates of the Bj\"orck mask suffice with the reference? The answer depends on the way a real symmetric matrix looks in Fourier coordinates.

The distinction between complex amplitudes and real spins is observable even when we keep exactly the same masks. For real spins a pair of conjugate Fourier modes carries only one independent amplitude. The same constraint on the covariance identifies some of the coefficients on each shifted diagonal. This permits fewer settings, provided we choose the translates carefully.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}[Reflection of a shifted diagonal]\label{reflect}
Let $X=F^*MF$ with $M$ real symmetric. For $s\ne0$ the entries $x_j=X_{j,j+s}$ satisfy
$$x_j=x_{-j-s}$$
Modulo changes of the physical traceless diagonal, one can set $x_{-s/2}=0$. The $m$ remaining pairs give independent complex coordinates for the shifts $s,-s$ together.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
Transposition gives $X_{jk}=X_{-k,-j}$ and reality gives $X_{-j,-k}=\overline{X_{jk}}$. Thus the entries agree under $j\mapsto-j-s$ and the opposite shift supplies exactly the conjugate information. Conversely any such complex block and its conjugate define a real symmetric contribution.

Adding a constant to the block and its conjugate to the opposite block changes $M$ by a real linear combination of the real and imaginary parts of the diagonal character $\chi_s$, by Fourier inversion. These characters for all pairs of shifts span the real traceless diagonals, which every flat setting misses. Subtracting the central value therefore leaves precisely one free complex variable per remaining pair.
\end{proof}

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\filldraw[sea] (0,0) circle (0.148);
\node[] at (0,-0.45) {$0$};
\draw[sea,line width=.95pt] (0,0.1) to[out=90,in=90,looseness=1.05] (4.92,0.1);
\filldraw[glowgold] (0.82,0) circle (0.148);
\node[] at (0.82,-0.45) {$1$};
\draw[glowgold,line width=.95pt] (0.82,0.1) to[out=90,in=90,looseness=1.05] (4.1,0.1);
\filldraw[glowblue] (1.64,0) circle (0.148);
\node[] at (1.64,-0.45) {$2$};
\draw[glowblue,line width=.95pt] (1.64,0.1) to[out=90,in=90,looseness=1.05] (3.28,0.1);
\filldraw[black!26] (2.46,0) circle (0.148);
\node[] at (2.46,-0.45) {$3$};
\filldraw[glowblue] (3.28,0) circle (0.148);
\node[] at (3.28,-0.45) {$4$};
\filldraw[glowgold] (4.1,0) circle (0.148);
\node[] at (4.1,-0.45) {$5$};
\filldraw[sea] (4.92,0) circle (0.148);
\node[] at (4.92,-0.45) {$6$};
\node[] at (2.46,-0.98) {$s=1$};
\filldraw[glowgold] (7.14,0) circle (0.148);
\node[] at (7.14,-0.45) {$0$};
\draw[glowgold,line width=.95pt] (7.14,0.1) to[out=90,in=90,looseness=1.05] (10.42,0.1);
\filldraw[glowblue] (7.96,0) circle (0.148);
\node[] at (7.96,-0.45) {$1$};
\draw[glowblue,line width=.95pt] (7.96,0.1) to[out=90,in=90,looseness=1.05] (9.6,0.1);
\filldraw[black!26] (8.78,0) circle (0.148);
\node[] at (8.78,-0.45) {$2$};
\filldraw[glowblue] (9.6,0) circle (0.148);
\node[] at (9.6,-0.45) {$3$};
\filldraw[glowgold] (10.42,0) circle (0.148);
\node[] at (10.42,-0.45) {$4$};
\filldraw[sea] (11.24,0) circle (0.148);
\node[] at (11.24,-0.45) {$5$};
\draw[sea,line width=.95pt] (11.24,0.1) to[out=90,in=90,looseness=1.05] (12.06,0.1);
\filldraw[sea] (12.06,0) circle (0.148);
\node[] at (12.06,-0.45) {$6$};
\node[] at (9.6,-0.98) {$s=3$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 44.}} Reflection of the frequency labels $j\mapsto-j-s$ at $p=7$. The gray fixed coordinate can be set to zero, leaving $3$ complex parameters.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[The orbit of a minor]\label{orbit}
Put $w(l)=z(l)\overline{z(l+1)}$ and form the $p$ by $m$ matrix
$$A_{kj}=c_p\big(w(m+j-k)+w(m-j-k)\big),\qquad 0\le k<p,\quad 1\le j\le m$$
where $c_p=p+1$ for $p=3\ (4)$ and $c_p=(1+\sqrt p)^2$ for $p=1\ (4)$. Let $\mathcal Z$ consist of the $m$-subsets $J$ of rows with $\det A_J=0$. The sets of $m$ translates failing to recover the real off-diagonal entries with the reference are exactly
$$\{sJ:J\in\mathcal Z,\ s\in H\},\qquad H=\begin{cases}
(\mathbb F_p^\times)^2 & p=3\ (4),\\
\mathbb F_p^\times & p=1\ (4)
\end{cases}$$
For $p\ge7$ the reference and any $p-2$ translates suffice without a missing mode.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
The reference handles $s=0$. At $s=1$ the central index is $m=-1/2$ in $\mathbb F_p$. By Lemma~\ref{reflect} the remaining pairs have indices $m+j,m-j$. Adding the $2$ coefficients in each row of the shift matrix gives $A$ up to the nonzero factor $c_p$. A singular submatrix provides a nonconstant invisible block and its conjugate, hence a nonzero real off-diagonal perturbation.

For a square $s\ne0$, multiply the input and translation indices by $s$. Since $z(sl)=z(l)$, the singular sets at shift $s$ are the sets $sJ$ with $J\in\mathcal Z$. For $p=3\ (4)$ each pair $\{s,-s\}$ contains a square, which suffices by reflection. For $p=1\ (4)$ a nonsquare dilation conjugates the mask. Conjugation preserves singularity, so all nonzero dilations occur.

Finally $x_0=x_{-s}$ for every real symmetric input. Subtracting this common value leaves a vector with both coordinates zero and the same readings, since $W(0)=0$. For $p\ge7$ the inverse difference in the proof of Theorem~\ref{bjA} is nonzero for every pair of omitted translations. Lemma~\ref{inversedifference} therefore leaves only constants in the original kernel at each nonzero shift.
\end{proof}

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|}\hline
\textcolor{glowblue}{Prime} & \textcolor{glowblue}{Rows of $A$} & \textcolor{glowblue}{Columns} & \textcolor{glowblue}{Subsets to test} & \textcolor{glowblue}{Multipliers in $H$}\\
\hline
$7$ & $7$ & $3$ & $35$ & $3$\\
\hline
$11$ & $11$ & $5$ & $462$ & $5$\\
\hline
$13$ & $13$ & $6$ & $1716$ & $12$\\
\hline
$17$ & $17$ & $8$ & $24310$ & $16$\\
\hline
$19$ & $19$ & $9$ & $92378$ & $9$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 25.}} The minor test before taking orbits. Testing only one shift reduces the number of determinants, with the multipliers accounting for the other shifts.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

\smallskip
\noindent\textit{Finite certificates.}

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[A finite orbit test]\label{bjC}
For $m=(p-1)/2$, combine $m$ translates of the Bj\"orck mask with the reference. The numbers of $m$-subsets failing to identify the real off-diagonal entries are \setlength{\extrarowheight}{2pt}
$$\begin{array}{|c|rrrrrrrrrrr|}\hline
p &3&5&7&11&13&17&19&23&29&31&37\\
 \hline
\text{failures}&0&10&3&10&0&0&0&0&0&0&0\\
\hline
\end{array}$$
These counts are computer-assisted. For all primes $p\ge7$ the reference and any $p-2$ translates suffice on real symmetric inputs without a missing mode.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
By Proposition~\ref{orbit} it suffices to find the singular row sets of $A$ and take their indicated multiples. We use reductions to finite fields. A nonzero image of a determinant certifies nonvanishing in characteristic zero. A zero image requires a further test.

Suppose $p=3\ (4)$. Let $g=\mathrm{i}\sqrt p$. A scaled entry $(p+1)w(l)$ equals $p+1$ if $l,l+1$ are both squares or both nonsquares, counting zero as a square, and $1-p\pm2g$ otherwise. The plus sign occurs when $l$ is nonsquare.

Map $\mathbb{Z}[g]$ to the prime field of order $Q$ by $g\mapsto R$, with $R^2=-p\ (Q)$. We check every zero image in this class in $\mathbb Z[g]$.
\begin{center}
\setlength{\extrarowheight}{2pt}
\begin{tabular}{|r|rr|r|r|r|}\hline
$p$&$Q$&$R$&Subsets tested&Zero images&Actual zeros\\
 \hline
7&999999893&420376950&35&1&1\\
11&999999929&365675060&462&2&2\\
19&999999929&95394834&92378&0&0\\
23&999999937&480105064&1352078&0&0\\
31&999999929&374705838&300540195&1&0\\
\hline
\end{tabular}
\end{center}

The exact zero sets are $\{0,2,5\}$ at $p=7$, and $\{0,1,3,8,10\}$ and $\{1,2,3,4,10\}$ at $p=11$. Their square multiples give respectively 3 and 10 distinct sets. At $p=31$ the only zero image has indices
$$3,5,7,8,12,13,14,16,19,21,23,27,28,29,30$$
Its determinant has real part $11653300284934275380289732608$. It is essential to test this case before classifying rank.

Suppose $p=1\ (4)$. To construct the entries of $A$ use
$$(1+\sqrt p)z(j)=1+\sqrt p\,[j=0]+b\varepsilon(j), \qquad b^2=1-(1+\sqrt p)^2$$
Conjugation changes $b$ to $-b$. The polynomial for $b$ is irreducible over $\mathbb Q(\sqrt p)$ since its right side is negative in the chosen real embedding. Consequently any prime reduction sending $\sqrt p$ to $r$ and $b$ to $u$ satisfying the $2$ quadratic relations is legitimate. For $p\le29$ we use $2$ reductions for each prime, with parameters $Q,r,u$ as follows.
\begin{center}
\setlength{\extrarowheight}{2pt}
\begin{tabular}{|r|r|rrr|r|}\hline
$p$ & subsets & $Q$ & $r$ & $u$ & zero images\\
 \hline
5&10&999999761&30732048&398539323&10\\
5&10&1000000021&102395333&335371372&10\\
13&1716&999999937&332611894&112687109&0\\
13&1716&1000000093&484185867&257467342&0\\
17&24310&999999929&26266156&347552926&0\\
17&24310&1000000009&276829232&177001519&0\\
29&77558760&999999757&295178234&315212451&1\\
29&77558760&1000000007&172662692&48214455&1\\
\hline
\end{tabular}
\end{center}

The $2$ flagged subsets for $p=29$ are respectively
$$\begin{aligned}
&\{0,4,5,6,8,9,11,16,19,20,21,23,27,28\},\\
&\{3,4,6,9,11,14,15,16,17,19,22,23,24,26\}
\end{aligned}$$
They differ, so no determinant vanishes in characteristic zero. At $p=5$ all translates are equivalent as measurement settings, since translating a quadratic chirp adds only a character and scalar. The reference and one effective setting are insufficient by the real dimension bound. At $p=3$ a single translated chirp together with the reference suffices by the odd construction, since the chirp coefficient is nonzero. This resolves all odd primes through $31$.

\Needspace{7\baselineskip}
At $p=37$ the program \texttt{real\_minors.py} tests all $\binom{37}{18}=17672631900$ row sets. The first reduction and the one used to retest the $7$ zero images are
$$\begin{aligned}
(Q,r,u)&=(2147483563,915795118,2101302717),\\
(Q',r',u')&=(2147479547,651791065,29627151)
\end{aligned}$$
For $J=\{i_1<\ldots<i_m\}$ we use the zero-based index
$$I(J)=\sum_{k=1}^m\binom{i_k}k$$
Indeed $\binom{i_m}m$ counts the sets with smaller final entry, and the same argument applies recursively to the preceding entries. To recover the set, take the largest possible $i_m$ and subtract its contribution before choosing $i_{m-1}$, and so on. With rows and columns in increasing order we obtain
\begin{center}
\setlength{\extrarowheight}{2pt}
\begin{tabular}{|r|r|r|}\hline
$I(J)$ & $\det A_J$ modulo $Q$ & $\det A_J$ modulo $Q'$\\
 \hline
2696642401&0&1069533299\\
3306552270&0&2019861129\\
3634786992&0&817794951\\
4984137747&0&916241212\\
7093238748&0&1802927984\\
7453505714&0&1584995204\\
10604251634&0&2039578330\\
\hline
\end{tabular}
\end{center}

Thus every determinant has a nonzero image in at least one of the $2$ fields. There is no singular set at $p=37$.

The enumeration uses elimination over a prime field. For a pivot row $u$ with $u_j\ne0$, replace each remaining row $v$ by $u_jv-v_ju$. On removing the pivot row and column the rank decreases by one. Products of signed residues and their differences fit in signed $64$-bit arithmetic since $2Q^2<2^{63}$ for every modulus used here. The CPU program treats each increasing prefix of selected rows once, projecting all possible subsequent rows by the same pivot operation. In dimension $2$ it tests all remaining pairs. A dependent prefix would force singularity for every completion. The program stops with an error in this case, which never occurs in the reported runs. The total number of tests is checked against $\binom pm$.

For $p\le31$ the script \texttt{real\_minors.py} repeats the tests with other reductions. For $p=3\ (4)$ the original enumeration uses \texttt{matrix.py}, \texttt{cuda\_rank.py}, \texttt{independent.cpp} and \texttt{check\_VII.py}. For $p=1\ (4)$ through $29$ it uses \texttt{cuda\_real.py}, \texttt{real\_blocks.cpp} and \texttt{check\_real.py}. The original CPU and GPU calculations agree on the candidates at a common reduction. Different reductions give the same failure counts after the additional determinant tests.
\end{proof}

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\filldraw[fill=white,draw=black!25] (0,0) circle (1.02);
\filldraw[glowgold] (0,1.02) circle (0.125);
\filldraw[black!15] (0.7975,0.636) circle (0.125);
\filldraw[glowgold] (0.9944,-0.227) circle (0.125);
\filldraw[black!15] (0.4426,-0.919) circle (0.125);
\filldraw[black!15] (-0.4426,-0.919) circle (0.125);
\filldraw[glowgold] (-0.9944,-0.227) circle (0.125);
\filldraw[black!15] (-0.7975,0.636) circle (0.125);
\node[] at (0,-1.42) {$\{0,2,5\}$};
\filldraw[fill=white,draw=black!25] (4.76,0) circle (1.02);
\filldraw[glowgold] (4.76,1.02) circle (0.125);
\filldraw[black!15] (5.5575,0.636) circle (0.125);
\filldraw[black!15] (5.7544,-0.227) circle (0.125);
\filldraw[glowgold] (5.2026,-0.919) circle (0.125);
\filldraw[glowgold] (4.3174,-0.919) circle (0.125);
\filldraw[black!15] (3.7656,-0.227) circle (0.125);
\filldraw[black!15] (3.9625,0.636) circle (0.125);
\node[] at (4.76,-1.42) {$\{0,3,4\}$};
\filldraw[fill=white,draw=black!25] (9.52,0) circle (1.02);
\filldraw[glowgold] (9.52,1.02) circle (0.125);
\filldraw[glowgold] (10.3175,0.636) circle (0.125);
\filldraw[black!15] (10.5144,-0.227) circle (0.125);
\filldraw[black!15] (9.9626,-0.919) circle (0.125);
\filldraw[black!15] (9.0774,-0.919) circle (0.125);
\filldraw[black!15] (8.5256,-0.227) circle (0.125);
\filldraw[glowgold] (8.7225,0.636) circle (0.125);
\node[] at (9.52,-1.42) {$\{0,1,6\}$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 45.}} All failing triples at $p=7$. Multiplication by a square changes the separation within the selected triple. Zero stays fixed at the top.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

The finite enumeration leaves open the classification of the larger primes.

\smallskip
\noindent\textit{Uniform results for translates.} There is a general explanation for the absence of failures at $13,17,29,37$. For the other residue class we can guarantee certain minimal subsets and obtain a better bound on arbitrary erasures.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Paired translates and arbitrary erasures]\label{bjpaired}
Let $p\ge7$ be a prime and take the reference $F^*$ with the mixers $U_k$ of Section~\ref{blocks} at a set $T$ of distinct translates. A pair means $\{k,-k\}$ with $k\ne0$. The following conditions suffice to recover the real off-diagonal entries and the trace without assuming a missing mode.
\begin{enumerate}[itemsep=1pt,parsep=0pt]
\item For $p=4a+1$, any $2a$ translates suffice.
\item For $p=4a+3$, suppose $T$ meets at least $a+1$ nonzero pairs and contains at least $a$ complete pairs, or at least $a-1$ complete pairs together with zero. In both alternatives the requirement of meeting $a+1$ pairs applies. In particular one can take $a$ pairs with any further nonzero translate, or zero and $a-1$ pairs with $2$ extra translates from distinct remaining pairs.
\end{enumerate}
The least possible number of settings including the reference is $(p+1)/2$ in both classes. In the second class every choice of at least $3a+1=(3p-5)/4$ translates suffices with the reference.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
Put $h=(p-1)/2$ and $\lambda=s/2$ for a fixed shift $s\ne0$. By Lemma~\ref{reflect} we must rule out a nonzero even vector $x(u)=X_{u-\lambda,u+\lambda}$ with $x(0)=0$ satisfying
$$Y(k)=\sum_u z(u-k-\lambda)\overline{z(u-k+\lambda)}x(u)=0,\qquad k\in T$$
For known trace each complete flat setting gives at most $p-1$ independent constraints on the $p(p-1)/2$ real off-diagonal coordinates, proving the lower bound on the number of settings.

\smallskip
\noindent\textit{The class $3$ modulo $4$.} Put $G=\mathrm{i}\sqrt p$ and $d(j)=(1-\varepsilon(j)-[j=0])/2$, using brackets for indicator functions. The mask is $z(j)=1+2(G-p)d(j)/(1+p)$. If the system has a nonzero complex solution, elimination gives a nonzero one over $\mathbb Q(G)$. Clear denominators into $\mathbb Z[G]$ and divide all entries by $G$ as long as possible. This process terminates because the absolute norm of a fixed nonzero coordinate decreases by a factor $p$ each time. Reduction modulo $G$ then leaves a nonzero vector over $\mathbb F_p$. We use $\varepsilon(v)=v^h$ in this field. Let $p=4a+3\ge7$ and $h=2a+1$. Suppose a nonzero kernel vector as normalized above exists. The numerator of each product in $Y(k)$ with denominator $1+p$ is
$$1+p-2p[d(v-\lambda)\ne d(v+\lambda)] +2G(d(v-\lambda)-d(v+\lambda)),\qquad v=u-k$$
Take a primitive kernel vector over ${\mathbb Z}[G]$. Subtract one fixed measured row from each other, divide by $G$ and reduce modulo $G$. Define
$$y(v)=x(v+\lambda)-x(v-\lambda),\qquad P(k)=\sum_v (v-k)^h y(v)$$
using the reduced vector. The contribution to the reduced difference from the row at $k$ is $2\sum_v d(v-k)y(v)$. Since $\sum_v y(v)=0$, the reduced difference equations say $P(k)+y(k)$ is constant on the measured set. Here $y$ is odd and $P$ is even of degree at most $h-1$. Crucially the fixed row itself, reduced modulo $G$ without subtraction, gives $\sum_u x(u)=0$. Consequently
$$\sum_v v y(v)=-2\lambda\sum_u x(u)=0$$
and the coefficient of $k^{h-1}$ vanishes. Thus $\deg P\le h-3=2a-2$ by evenness. Write $C$ for the common value of $P(k)+y(k)$. At each complete pair in $T$, parity gives $y(k)=0$ and $P(k)=C$ at both points. If zero is sampled, oddness also gives $P(0)=C$. These are at least $2a-1$ distinct roots of $P-C$, so $P$ is constant. Now $y$ vanishes on $T$, on $-T$ and at zero. Meeting $a+1$ nonzero pairs therefore leaves at most $p-(2a+3)=h-1$ possible support points. The coefficients of $k^h,\ldots,k$ in $P$ show that $\sum_v v^j y(v)=0$ for $0\le j<h$, since the binomial coefficients are units. Vandermonde inversion gives $y=0$. Hence $x$ has nonzero period $s$ and is constant, contrary to its nonzero reduction and $x(0)=0$.

Every set of $3a+1$ translates meets at least $a+1$ nonzero pairs since at least $3a$ points are nonzero. Without zero it contains at least $(3a+1)-(2a+1)=a$ complete pairs. With zero it contains at least $3a-(2a+1)=a-1$ complete pairs. This proves the assertion on arbitrary erasures.

\smallskip
\noindent\textit{The class one modulo $4$.} Put $A=\sqrt p$ and $B=\mathrm{i}\sqrt{p+2A}$. The mask is $z(j)=(1+A[j=0]+B\varepsilon(j))/(1+A)$. Let $p=4a+1\ge13$ and $h=2a$. Write $S=\sum_u x(u)$ and
$$\begin{aligned}
E(k)&=\sum_u x(u)\big([v=\lambda]+[v=-\lambda]+(2+A)\varepsilon(v-\lambda)\varepsilon(v+\lambda)\big),\\
 O(k)&=\sum_u x(u)\big(\varepsilon(v-\lambda)-\varepsilon(v+\lambda)
 +A\varepsilon(s)([v=-\lambda]-[v=\lambda])\big),
 \qquad v=u-k
\end{aligned}$$
Expansion of $Y(k)$ after multiplication by $(1+A)^2$ gives $S+A E(k)+B O(k)$. The $2$ functions $E,O$ are even and odd respectively. Assume a nonzero kernel exists for a set of $h$ distinct translates. We use the ring
$$\mathcal R={\mathbb Z}_{(p)}[A,B],\qquad B^2=-A(2+A),\qquad A^2=p$$
where ${\mathbb Z}_{(p)}$ permits denominators prime to $p$. The element $2+A$ is a unit by rationalizing, hence $A=-B^2/(2+A)$ and $p=B^4/(2+A)^2$. The ring is free of rank $4$ over ${\mathbb Z}_{(p)}$ with basis $1,A,B,AB$ by the displayed relations and the fact that $B$ is imaginary and $A$ real irrational. Thus $\mathcal R/(B)$ is ${\mathbb F}_p$ by setting $A=B=0$, and the quotients by $B^j$ for $1\le j\le 3$ have characteristic $p$. By elimination and clearing denominators choose a kernel vector in $\mathcal R$. Divide out common factors of $B$ until the reduction modulo $B$ is nonzero. This terminates since the fourth power of the ideal $(B)$ is $(p)$ and the basis is free. Write $D=A/B=-B/(2+A)$, an associate of $B$. On all sampled points subtraction of a fixed equation and division by $B$ gives
$$O(k)+D E(k)=C$$
for one constant $C$ in $\mathcal R$. At every precision in this computation, polynomial interpolation of degree $<h$ is valid on the sampled points since differences are units. Consequently if the left side has such a polynomial representation, its odd part vanishes and its even part is constant. This uses no symmetry of the sampling set.

\smallskip
\noindent\textit{First and second reductions.} Modulo $B$, the odd kernel as a function of $v$ becomes
$$(v-\lambda)^h-(v+\lambda)^h$$
of degree $h-1$ and leading coefficient $-2h\lambda$. Thus $O$ vanishes identically as a polynomial. For a polynomial $f$ of degree $e<p$ with leading coefficient $f_e$, the coefficient of $k^{e-j}$ in $\sum_u f(u-k)x(u)$ is
$$(-1)^{e-j}f_e\binom ej\sum_u u^j x(u) \quad\text{plus terms in lower moments}$$
This triangular identity gives zero moments through $h-1$. The even kernel modulo $B$ is
$$2-(v-\lambda)^{2h}-(v+\lambda)^{2h}+2(v^2-\lambda^2)^h$$
Its top powers cancel, leaving degree $p-3$ with coefficient $-\lambda^2$. Hence $E$ has degree at most $p-3-h=h-2$.

Now work modulo $B^2$. The odd kernel still has the same polynomial expression because $A=0$ at this precision. The term $D E$ only needs $E$ modulo $B$. Its degree is therefore at most $h-2$. Interpolation and parity show $O=0$ modulo $B^2$ and $E$ constant modulo $B$. Triangularity for $O$ gives zero moments through $h-1$ modulo $B^2$. Triangularity for $E$ modulo $B$ gives vanishing moments through $p-4$. On even vectors this leaves exactly the span of $1$ and $u^2$. Indeed the even moments of orders $0,2,\ldots,p-5$ are independent by Vandermonde on the $h+1$ distinct squares including zero, and both proposed vectors satisfy them by the prime-field power sums. Our normalization leaves $x(u)=cu^2$, $c\ne0$. The constant value of $E$ is $c\lambda^2$, since only the top power $u^{p-1}$ contributes, with sum $-1$.

\smallskip
\noindent\textit{Third reduction.} Work modulo $B^3$ with the same primitive vector. Now $D E$ needs $E$ modulo $B^2$, where its kernel is unchanged because $A=0$ at that precision. The moments just proved imply that $E$ still has degree at most $h-2$ modulo $B^2$. The character difference is still given by the degree $h-1$ polynomial above, with the full vector in the convolution. The correction term in $O$ becomes
$$A\varepsilon(s)c\big((k-\lambda)^2-(k+\lambda)^2\big) =-4A\varepsilon(s)c\lambda k$$
Since $h-1>1$, this does not change the coefficient of $k^{h-1}$. Interpolation and parity now show $O=0$ modulo $B^3$. Consequently its leading coefficient, a unit multiple of $S$, vanishes modulo $B^3$. Returning to $S+A E(k)+B O(k)=0$ forces $A E(k)=0$ modulo $B^3$, hence $E(k)=0$ modulo $B$ since $A$ is an associate of $B^2$. This contradicts $c\lambda^2\ne0$ and proves the arbitrary-set assertion. The strict degree inequality explains the exclusion of $5$.
\end{proof}

For $p=7,11$ we can determine exactly how many translates suffice when we have no control over their labels.

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}[The first exceptional orders]\label{bjsmall}
With the Fourier reference, the least number of arbitrary distinct Bj\"orck translates guaranteeing recovery of the trace and all real off-diagonal entries is $4$ at $p=7$ and $6$ at $p=11$. Of the possible single deletions, at most one prevents recovery.
\end{corollary}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
Put $m=(p-1)/2$. Theorem~\ref{bjC} gives exceptional sets of size $m$ in both orders. At $7$ the $3$ exceptional triples meet pairwise only at zero. At $11$ the exceptional sets are the square multiples of
$$A=\{0,1,3,8,10\},\qquad B=\{1,2,3,4,10\}$$
by the same calculation. Dividing both sets by the same square leaves the size of their intersection unchanged. For the $5$ possible ratios $r$ we find
$$\begin{array}{c|ccccc}
r&1&3&4&5&9\\ \hline
\#(A\cap rA)&5&3&3&1&1\\
\#(A\cap rB)&3&3&2&1&1\\
\#(B\cap rB)&5&2&2&2&2
\end{array}$$
so distinct exceptional sets meet in at most $3$ points. In either order, $2$ distinct $m$-subsets of an $(m+1)$-set meet in $m-1$ points, hence cannot both be exceptional. The program \texttt{realgains.py} also checks all these choices.
\end{proof}

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\filldraw[fill=white,draw=black!25] (0,0) circle (1.1);
\filldraw[black!15] (0,1.1) circle (0.125);
\filldraw[sea] (0.5947,0.9254) circle (0.125);
\filldraw[sea] (1.0006,0.457) circle (0.125);
\filldraw[sea] (1.0888,-0.1565) circle (0.125);
\filldraw[black!15] (0.8313,-0.7203) circle (0.125);
\filldraw[black!15] (0.3099,-1.0554) circle (0.125);
\filldraw[black!15] (-0.3099,-1.0554) circle (0.125);
\filldraw[black!15] (-0.8313,-0.7203) circle (0.125);
\filldraw[black!15] (-1.0888,-0.1565) circle (0.125);
\filldraw[sea] (-1.0006,0.457) circle (0.125);
\filldraw[sea] (-0.5947,0.9254) circle (0.125);
\node[] at (0,-1.5) {Two pairs and one};
\filldraw[fill=white,draw=black!25] (4.41,0) circle (1.1);
\filldraw[sea] (4.41,1.1) circle (0.125);
\filldraw[sea] (5.0047,0.9254) circle (0.125);
\filldraw[sea] (5.4106,0.457) circle (0.125);
\filldraw[sea] (5.4988,-0.1565) circle (0.125);
\filldraw[black!15] (5.2413,-0.7203) circle (0.125);
\filldraw[black!15] (4.7199,-1.0554) circle (0.125);
\filldraw[black!15] (4.1001,-1.0554) circle (0.125);
\filldraw[black!15] (3.5787,-0.7203) circle (0.125);
\filldraw[black!15] (3.3212,-0.1565) circle (0.125);
\filldraw[black!15] (3.4094,0.457) circle (0.125);
\filldraw[sea] (3.8153,0.9254) circle (0.125);
\node[] at (4.41,-1.5) {One pair, zero and two};
\filldraw[fill=white,draw=black!25] (8.82,0) circle (1.1);
\filldraw[black!15] (8.82,1.1) circle (0.125);
\filldraw[sea] (9.4147,0.9254) circle (0.125);
\filldraw[black!15] (9.8206,0.457) circle (0.125);
\filldraw[sea] (9.9088,-0.1565) circle (0.125);
\filldraw[sea] (9.6513,-0.7203) circle (0.125);
\filldraw[black!15] (9.1299,-1.0554) circle (0.125);
\filldraw[black!15] (8.5101,-1.0554) circle (0.125);
\filldraw[black!15] (7.9887,-0.7203) circle (0.125);
\filldraw[sea] (7.7312,-0.1565) circle (0.125);
\filldraw[sea] (7.8194,0.457) circle (0.125);
\filldraw[sea] (8.2253,0.9254) circle (0.125);
\node[] at (8.82,-1.5) {Six translates};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 46.}} Sufficient choices in order $11$. The first $2$ selections have minimum size. The last $6$ translates can be placed anywhere by Corollary~\ref{bjsmall}.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

The program \texttt{loss5.py} verifies small examples in the $2$ classes, including the second alternative with zero. These computations are independent of the proof. At $p=5$ all translates give the same basis up to output permutations as seen above, and a complete classification of minimal sets in the class $3$ modulo $4$ is still missing.

\section{A common optical table}

The first use measures a real spin correlation matrix. The second uses rows as coefficients of an amplitude map, so a whole intensity setting and an amplitude row are different units of information.

For an isolated Ising pair $S_i=\pm1$ at temperature $T>0$, take the energy $-J_{12}S_1S_2$. The $2$ signs of $S_1S_2$ have equal degeneracy, so that $M_{12}=\tanh(J_{12}/T)$. The normalized sum and difference channels of a real Hadamard matrix of order $2$ measure $1+M_{12}$ and $1-M_{12}$. At large $|J_{12}|/T$ it becomes difficult to estimate the magnitude of the exchange, although it is easy to tell its sign. The distinction between uniqueness and conditioning already appears in this experiment.

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (8.52,0);
\node[anchor=east] at (-0.025,0) {$0$};
\draw[black!17] (0,1.12) to (8.52,1.12);
\node[anchor=east] at (-0.025,1.12) {$1$};
\draw[black!17] (0,2.24) to (8.52,2.24);
\node[anchor=east] at (-0.025,2.24) {$2$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$-3$};
\draw[black!55] (1.42,0) to (1.42,-0.065);
\node[anchor=north] at (1.42,-0.07) {$-2$};
\draw[black!55] (2.84,0) to (2.84,-0.065);
\node[anchor=north] at (2.84,-0.07) {$-1$};
\draw[black!55] (4.26,0) to (4.26,-0.065);
\node[anchor=north] at (4.26,-0.07) {$0$};
\draw[black!55] (5.68,0) to (5.68,-0.065);
\node[anchor=north] at (5.68,-0.07) {$1$};
\draw[black!55] (7.1,0) to (7.1,-0.065);
\node[anchor=north] at (7.1,-0.07) {$2$};
\draw[black!55] (8.52,0) to (8.52,-0.065);
\node[anchor=north] at (8.52,-0.07) {$3$};
\draw[black!55] (0,0) to (8.52,0);
\draw[black!55] (0,0) to (0,2.24);
\node[anchor=west] at (8.54,0) {$J_{12}/T$};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,0.0055) (0.0775,0.0062) (0.1549,0.0069) (0.2324,0.0077) (0.3098,0.0086) (0.3873,0.0095) (0.4647,0.0106) (0.5422,0.0119) (0.6196,0.0132) (0.6971,0.0147) (0.7745,0.0164) (0.852,0.0183) (0.9295,0.0204) (1.0069,0.0227) (1.0844,0.0253) (1.1618,0.0282) (1.2393,0.0314) (1.3167,0.0349) (1.3942,0.0389) (1.4716,0.0433) (1.5491,0.0481) (1.6265,0.0536) (1.704,0.0596) (1.7815,0.0662) (1.8589,0.0736) (1.9364,0.0818) (2.0138,0.0908) (2.0913,0.1008) (2.1687,0.1119) (2.2462,0.1241) (2.3236,0.1375) (2.4011,0.1523) (2.4785,0.1685) (2.556,0.1863) (2.6335,0.2058) (2.7109,0.2271) (2.7884,0.2504) (2.8658,0.2757) (2.9433,0.3032) (3.0207,0.3329) (3.0982,0.365) (3.1756,0.3996) (3.2531,0.4367) (3.3305,0.4763) (3.408,0.5185) (3.4855,0.5632) (3.5629,0.6105) (3.6404,0.6601) (3.7178,0.712) (3.7953,0.766) (3.8727,0.8219) (3.9502,0.8794) (4.0276,0.9383) (4.1051,0.9983) (4.1825,1.059) (4.26,1.12) (4.3375,1.181) (4.4149,1.2417) (4.4924,1.3017) (4.5698,1.3606) (4.6473,1.4181) (4.7247,1.474) (4.8022,1.528) (4.8796,1.5799) (4.9571,1.6295) (5.0345,1.6768) (5.112,1.7215) (5.1895,1.7637) (5.2669,1.8033) (5.3444,1.8404) (5.4218,1.875) (5.4993,1.9071) (5.5767,1.9368) (5.6542,1.9643) (5.7316,1.9896) (5.8091,2.0129) (5.8865,2.0342) (5.964,2.0537) (6.0415,2.0715) (6.1189,2.0877) (6.1964,2.1025) (6.2738,2.1159) (6.3513,2.1281) (6.4287,2.1392) (6.5062,2.1492) (6.5836,2.1582) (6.6611,2.1664) (6.7385,2.1738) (6.816,2.1804) (6.8935,2.1864) (6.9709,2.1919) (7.0484,2.1967) (7.1258,2.2011) (7.2033,2.2051) (7.2807,2.2086) (7.3582,2.2118) (7.4356,2.2147) (7.5131,2.2173) (7.5905,2.2196) (7.668,2.2217) (7.7455,2.2236) (7.8229,2.2253) (7.9004,2.2268) (7.9778,2.2281) (8.0553,2.2294) (8.1327,2.2305) (8.2102,2.2314) (8.2876,2.2323) (8.3651,2.2331) (8.4425,2.2338) (8.52,2.2345)};
\draw[glowgold,line width=1.1pt] plot coordinates {(0,2.2345) (0.0775,2.2338) (0.1549,2.2331) (0.2324,2.2323) (0.3098,2.2314) (0.3873,2.2305) (0.4647,2.2294) (0.5422,2.2281) (0.6196,2.2268) (0.6971,2.2253) (0.7745,2.2236) (0.852,2.2217) (0.9295,2.2196) (1.0069,2.2173) (1.0844,2.2147) (1.1618,2.2118) (1.2393,2.2086) (1.3167,2.2051) (1.3942,2.2011) (1.4716,2.1967) (1.5491,2.1919) (1.6265,2.1864) (1.704,2.1804) (1.7815,2.1738) (1.8589,2.1664) (1.9364,2.1582) (2.0138,2.1492) (2.0913,2.1392) (2.1687,2.1281) (2.2462,2.1159) (2.3236,2.1025) (2.4011,2.0877) (2.4785,2.0715) (2.556,2.0537) (2.6335,2.0342) (2.7109,2.0129) (2.7884,1.9896) (2.8658,1.9643) (2.9433,1.9368) (3.0207,1.9071) (3.0982,1.875) (3.1756,1.8404) (3.2531,1.8033) (3.3305,1.7637) (3.408,1.7215) (3.4855,1.6768) (3.5629,1.6295) (3.6404,1.5799) (3.7178,1.528) (3.7953,1.474) (3.8727,1.4181) (3.9502,1.3606) (4.0276,1.3017) (4.1051,1.2417) (4.1825,1.181) (4.26,1.12) (4.3375,1.059) (4.4149,0.9983) (4.4924,0.9383) (4.5698,0.8794) (4.6473,0.8219) (4.7247,0.766) (4.8022,0.712) (4.8796,0.6601) (4.9571,0.6105) (5.0345,0.5632) (5.112,0.5185) (5.1895,0.4763) (5.2669,0.4367) (5.3444,0.3996) (5.4218,0.365) (5.4993,0.3329) (5.5767,0.3032) (5.6542,0.2757) (5.7316,0.2504) (5.8091,0.2271) (5.8865,0.2058) (5.964,0.1863) (6.0415,0.1685) (6.1189,0.1523) (6.1964,0.1375) (6.2738,0.1241) (6.3513,0.1119) (6.4287,0.1008) (6.5062,0.0908) (6.5836,0.0818) (6.6611,0.0736) (6.7385,0.0662) (6.816,0.0596) (6.8935,0.0536) (6.9709,0.0481) (7.0484,0.0433) (7.1258,0.0389) (7.2033,0.0349) (7.2807,0.0314) (7.3582,0.0282) (7.4356,0.0253) (7.5131,0.0227) (7.5905,0.0204) (7.668,0.0183) (7.7455,0.0164) (7.8229,0.0147) (7.9004,0.0132) (7.9778,0.0119) (8.0553,0.0106) (8.1327,0.0095) (8.2102,0.0086) (8.2876,0.0077) (8.3651,0.0069) (8.4425,0.0062) (8.52,0.0055)};
\draw[glowblue,line width=1.1pt] (10.47,1.65) to (11.03,1.65);
\node[anchor=west] at (11.11,1.65) {Sum};
\draw[glowgold,line width=1.1pt] (10.47,1.11) to (11.03,1.11);
\node[anchor=west] at (11.11,1.11) {Difference};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 47.}} Thermal powers of an isolated pair. At zero exchange they agree. Their sum is fixed by the on-site variance.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

\par\addvspace{9pt plus 8pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Exchange inversion and row losses]\label{bjD}
Let $S$ be a traceless self-adjoint one-site matrix with $S^2=I$, let $H_0$ be any known Hamiltonian on the finite tensor product, and let $T>0$ be known. Set
$$H(J)=H_0-\sum_{x<y}J_{xy}S_xS_y,\qquad M_{xy}=\frac{Tr\, S_xS_y\exp(-H(J)/T)}{Tr\,\exp(-H(J)/T)}$$
Any design recovering the real off-diagonal entries identifies all the couplings $J_{xy}$. For $n\ge2$ the exchange model requires at least $\lceil n/2\rceil$ settings even among arbitrary unitaries.

For the designs of Theorem~\ref{bjB}, or the reference paired with one translated mixer, take any $2$ distinct settings. Call an injective linear map $D_0:X\to\mathbb{C}^n\otimes Y$ saturated if its image meets $\mathbb{C}^n\otimes Y_0$ in dimension greater than $(n-1)\dim Y_0$ for some nonzero subspace $Y_0$ of $Y$. For such a map, the minimum cost to destroy injectivity by erasing individual rows of this pair at prices $u,v>0$ is
$$\min_{d\mid n}(ud+vn/d)$$
$2$ distinct Bj\"orck translates need not provide this row guarantee.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 8pt minus 3pt}

\begin{proof}
The operators on distinct sites commute, so $M$ is real symmetric, positive semidefinite and has diagonal one. The potential $P(J)=T\log Tr\,\exp(-H(J)/T)$ has gradient $(M_{xy})_{x<y}$. For a real direction $v$ write $A=\sum_{x<y}v_{xy}S_xS_y$ and $\rho$ for the normalized Gibbs density.

With $B=A-I Tr(\rho A)$,
$$P''(J)[v,v]=T^{-1}\int_0^1Tr(\rho^t B\rho^{1-t}B)\,dt$$
Indeed termwise differentiation of the exponential series gives the insertion formula
$$\partial e^L=\int_0^1 e^{tL}(\partial L)e^{(1-t)L}\,dt$$
by integrating the powers of $t,1-t$. Cyclicity gives the first derivative, and differentiating the normalization subtracts the square of the mean. The same link between thermal covariances and the Hessian of the log partition function is used by Anshu et al.\ \cite{AAKS} to learn interactions from samples.

In an eigenbasis of $\rho$ the integrand is at least $\lambda_{\min}(\rho)Tr\, B^2$. With total dimension $D$, tracelessness and $S^2=I$ give $Tr\, A=0$ and $Tr\, A^2=D\|v\|_2^2$ by factorizing traces on pairs. Therefore on a convex region with spectral diameter of $H(J)$ bounded by $L$ the Hessian is bounded below by $e^{-L/T}I/T$, since $\lambda_{\min}(\rho)\ge e^{-L/T}/D$. Integrating on a segment shows
$$\|J-J'\|_2\le T e^{L/T}\|\nabla P(J)-\nabla P(J')\|_2$$
The diameter bound exists on every finite segment. The inverse function theorem gives an open set of attainable off-diagonal vectors near each point. Any nonzero kernel direction of the measurement map on these vectors would therefore join $2$ different attainable points with identical data.

For $n\ge2$ we have $M_{xx}=1$, so every unitary $U$ gives $\sum_x(UMU^*)_{xx}=n$. Thus each setting supplies at most $n-1$ independent real numbers, regardless of flatness. The number $K$ of settings satisfies
$$K(n-1)\ge\frac{n(n-1)}2,\qquad K\ge\lceil n/2\rceil$$
This proves the bound for arbitrary unitary settings in the exchange model. Conditioning can deteriorate exponentially. No locality or commutation of $H_0$ with the spins was used.

We now turn to the excitation problem. Let $D_0:X\to\mathbb{C}^n\otimes Y$ be injective between finite dimensional spaces. Call it saturated here if its image contains a subspace of $\mathbb{C}^n\otimes Y_0$ of dimension greater than $(n-1)\dim Y_0$ for some nonzero $Y_0\subset Y$. The condition allows $D_0$ to be rectangular. For every nonzero $\xi\in\mathbb C^n$ the subspace intersects $\xi\otimes Y_0$ nontrivially by dimension. Let $B$ be the matrix of retained rows. Thus $(B\otimes I)D_0$ is injective exactly when the columns of $B$ are linearly independent. In fact the $2$ extreme ratios
$$\frac{\|(B\otimes I)D_0 x\|^2}{\|D_0 x\|^2}$$
equal the extreme eigenvalues of $B^*B$, by the same intersection with the corresponding eigenvectors.

For $2$ settings $U,V$, failure means the erased sets cover the supports of some nonzero $f=U\xi$ and $VU^*f$. The reference paired with any $U_z$ gives the transition $F\operatorname{Diag}(z)$, and all pairs in Theorem~\ref{bjB} have transitions Fourier up to permutations and phases.

Let $k=|\operatorname{supp} f|$. Choose consecutive divisors $d_1,d_2$ of $n$ with $d_1\le k\le d_2$. Meshulam's uncertainty inequality \cite{Mesh} gives
$$|\operatorname{supp}(VU^*f)|\ge\frac{n(d_1+d_2-k)}{d_1d_2}$$
At a divisor $k$ this gives $n/k$, also obtained by Cauchy-Schwarz on each Fourier coefficient. For prime $n$ the divisors are $1,n$ and the bound becomes $n+1-k$, the inequality of Tao \cite{Tao}.

Thus a positive linear cost is bounded below by its minimum at divisor endpoints. A subgroup indicator of size $d$ realizes $(d,n/d)$ by character orthogonality, since a finite abelian group has a subgroup of each divisor order by its cyclic decomposition. Undoing input permutations and phases gives the claimed optimum.

In contrast $U_kU_l^*$ has zero diagonal for $k\ne l$, by the zero autocorrelation of $z$. Take $f=e_i$ in the first setting. The second has at most $p-1$ nonzero outputs, so at most $p$ unit-cost erasures suffice for failure, whereas a Fourier-related pair needs $p+1$. This example illustrates the distinction between robustness of covariance reconstruction and robustness of individual excitation amplitudes. The program \texttt{row\_losses.py} checks the weighted minimum on $5$ finite abelian groups and the zero diagonal for translates at orders $7,11$.
\end{proof}

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|}\hline
\textcolor{glowblue}{Price $u$} & \textcolor{glowblue}{Price $v$} & \textcolor{glowblue}{Optimal $d$} & \textcolor{glowblue}{Rows in second basis} & \textcolor{glowblue}{Cost}\\
\hline
$1$ & $1$ & $3,4$ & $4,3$ & $7$\\
\hline
$1$ & $3$ & $6$ & $2$ & $12$\\
\hline
$3$ & $1$ & $2$ & $6$ & $12$\\
\hline
$1$ & $8$ & $12$ & $1$ & $20$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 26.}} Weighted erasures for a saturated map with $12$ channels and a Fourier-related pair of settings. The optimal number of lost rows can change discontinuously as the prices vary.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

The rank criterion takes the readout as given and applies to a calibrated signal covariance at a fixed wave number. If the prepared covariance is scalar on the spin space, a single trace suffices for that restricted model. For unrestricted covariance the $5$-setting certificate minimizes the number of settings. Optimizing the noise constant is a separate problem. For prescribed site tables Theorem~\ref{onestar} settles the minimum count. Requiring a Fourier reference and $N-2$ commuting flat Fourier-diagonal mixers is a stronger problem, open in general in composite order. Failure of a deletion from a spread does not preclude a different flat family.

Theorem~\ref{bjpaired} leaves open the classification of all minimal translate sets for primes congruent to $3$ modulo $4$. The bound $(3p-5)/4$ for arbitrary translates is sharp at $7$. At $11$ Corollary~\ref{bjsmall} gives $6$ instead of $7$, and at $19,23,31$ every set of $(p-1)/2$ translates already works by Theorem~\ref{bjC}. Are there any further primes in this class with exceptional minimal sets?

For Theorem~\ref{bjA} the residue calculation excludes exact cancellation but gives no useful uniform lower bound for noisy measurements. The complex covariance conclusion with $2$ losses requires a known missing Fourier coordinate. In the real exchange model the inputs for the inversion are the temperature and the coherent spin intensities of the ideal ensemble.

\section{Computational checks}

The programs are available on the authors' GitHub pages. Use Python $3.12$ with assertions enabled. From the directory containing the programs, install the packages with \texttt{python3 -m pip install -r requirements.txt} and run \texttt{python3 -B run.py}. The checks require a C++17 compiler. The script compares the outputs of $20$ Python programs and $2$ C++ programs with the corresponding logs, byte for byte. Run \texttt{python3 -B check2.py} separately for the detector losses. The CPU checks require no GPU.

The script \texttt{phases.py} computes Gram matrices on a real orthonormal parametrization of $\mathcal K$. It tests the eigenangle formula, the $2$-phase average and the one-phase grid bound in $43$ Fourier and deformed examples. These are floating-point comparisons.

For the permutation averages, \texttt{orbit.py} compares the full operators with the spectral formula of Corollary~\ref{permute} to Frobenius error below $10^{-11}$. It uses the cyclic Fourier matrices of orders $3$ to $7$, the Walsh matrix of order $4$, a deformation of it and the Tao matrix of order $6$. It checks the weights in Proposition~\ref{taomix} and computes the nullities in Theorem~\ref{onesite} directly on a basis of $\mathcal K$. At cyclic orders $4$ to $7$ it tests the gain in Corollary~\ref{quarter} at $5$ phases.

The program \texttt{sites.py} constructs the coefficients of the single-site experiment for $3\le N\le9$. It checks the leading volume with the constant mode removed and tests the leading systems for unequal missing modes with full support and with one zero. For the single losses it uses each common missing detector label in turn. For double losses it tests every pair of labels, assigning the deficient setting to the zero site in the one-zero case. It also checks the diagonal obstruction with $2$ zeros. The tests use rank tolerance $10^{-10}$ and seed $90731$.

The program \texttt{regular.py} averages the full normal operators of row-phased cyclic Fourier tables over all permutations at orders $4,5,6$ and compares their spectra with Lemma~\ref{regtrace}. At orders $16,64$ it computes the $4$ traces from projected rank-one matrices for the bistochastic and paired Walsh tables of Theorem~\ref{reggap}. The complex mixtures give squared gains $2/119,8/7967$, respectively. It also checks the entire averaged quadratic form in Theorem~\ref{regwalsh} on spin matrices at orders $4,8,16$. The matrix comparisons use absolute tolerance $10^{-10}$. The maximization over the integer $k$ in Lemma~\ref{regbound} is checked by rational arithmetic for $9\le N\le512$.

The program \texttt{controllers.py} checks powers and minors for prime orders from $5$ to $31$ at $a=v=1$. The script \texttt{spread\_checks.py} tests the incidence counts by exact arithmetic. It also constructs the intensity matrices directly from the rows of the physical unitaries. For $3\le N\le7$ the trace and the permuted first nonconstant Fourier column alone give nullity $N-1$. All permuted nonconstant columns annihilate the matrices $\Pi\operatorname{Diag}(e_i-e_0)\Pi$, $i\ne0$, for coordinate vectors $e_i$. For $q=3,4,5,7,9$ the program compares the squared singular values with the predicted spectra in all $28$ cases, including each single deletion. The absolute tolerance for eigenvalues is $10^{-11}$. At $q=9$ exactly $4$ of the $8$ deletions work. On $D=\{0,1,2,4,5,6\}\subset\mathbb Z_8$ the masks $z_r(j)=\exp(i\sin(r(j+1)))$, $1\le r\le3$, give nullity $9$ and largest normal eigenvalue $13/4$. The real spectra are checked at orders $3,4,5,7$.

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (1.7,0) rectangle (2.88,0.36);
\fill[glowblue] (1.7,0.4) rectangle (2.88,0.76);
\fill[glowblue] (1.7,0.8) rectangle (2.88,1.16);
\fill[glowgold] (1.7,1.2) rectangle (2.88,1.56);
\node[] at (2.29,-0.34) {$1$};
\fill[glowblue] (3.4,0) rectangle (4.58,0.36);
\fill[glowblue] (3.4,0.4) rectangle (4.58,0.76);
\fill[glowblue] (3.4,0.8) rectangle (4.58,1.16);
\fill[glowgold] (3.4,1.2) rectangle (4.58,1.56);
\node[] at (3.99,-0.34) {$2$};
\fill[glowblue] (5.1,0) rectangle (6.28,0.36);
\fill[glowblue] (5.1,0.4) rectangle (6.28,0.76);
\fill[glowblue] (5.1,0.8) rectangle (6.28,1.16);
\fill[glowgold] (5.1,1.2) rectangle (6.28,1.56);
\node[] at (5.69,-0.34) {$3$};
\fill[glowblue] (6.8,0) rectangle (7.98,0.36);
\fill[glowblue] (6.8,0.4) rectangle (7.98,0.76);
\fill[glowblue] (6.8,0.8) rectangle (7.98,1.16);
\fill[glowgold] (6.8,1.2) rectangle (7.98,1.56);
\fill[glowgold] (6.8,1.6) rectangle (7.98,1.96);
\fill[glowgold] (6.8,2) rectangle (7.98,2.36);
\node[] at (7.39,-0.34) {$4$};
\fill[glowblue] (8.5,0) rectangle (9.68,0.36);
\fill[glowblue] (8.5,0.4) rectangle (9.68,0.76);
\fill[glowblue] (8.5,0.8) rectangle (9.68,1.16);
\fill[glowgold] (8.5,1.2) rectangle (9.68,1.56);
\node[] at (9.09,-0.34) {$5$};
\fill[glowblue] (10.2,0) rectangle (11.38,0.36);
\fill[glowblue] (10.2,0.4) rectangle (11.38,0.76);
\fill[glowblue] (10.2,0.8) rectangle (11.38,1.16);
\fill[glowgold] (10.2,1.2) rectangle (11.38,1.56);
\node[] at (10.79,-0.34) {$6$};
\fill[glowblue] (11.9,0) rectangle (13.08,0.36);
\fill[glowblue] (11.9,0.4) rectangle (13.08,0.76);
\fill[glowblue] (11.9,0.8) rectangle (13.08,1.16);
\fill[glowgold] (11.9,1.2) rectangle (13.08,1.56);
\node[] at (12.49,-0.34) {$7$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 48.}} The $7$ shift blocks on the tested $6$-frequency support in $\mathbb Z_8$. Each contributes rank $3$ in blue. The gold parts add to the nullity $9$.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

The independent tests in \texttt{tomography.py} cover the quotient kernel, $15$ random supports, the nodes, the gains for quadratic deletions and the $6$-component measurement. They also test the affine powers and the real designs. For the binary construction the program checks the Walsh moduli of all pairwise products at $4,16,64$ and the isometry at $4,16$. The exact count in \texttt{deletions.py} runs through every nonzero matrix of $15$ field spreads and the Kantor spreads of orders $81,625$. For each nonzero vector $s$ it first verifies that the vectors $As$ are all distinct.

The program \texttt{omissions.py} uses field spreads at $q=3,4,5,8,9$ and a common unitary change of coordinates fixing $e$. For all $824$ subsets of the nonreference settings, counting the empty sets, it compares the direct normal spectrum on traceless spin matrices with Theorem~\ref{muomit}. The direct calculation uses diagonal contrasts and the real and imaginary parts of the off-diagonal matrix units in a real orthonormal basis of $e^\perp$. It checks the singular values in Theorem~\ref{spreadmulti} and the sharp minimum in Theorem~\ref{spreadgain}, with absolute tolerance $10^{-9}$ for the numerical comparisons. At $q=27$ it also counts common zeros for the $3303$ nonempty sets of at most $3$ omissions. The subset counts and comparisons with the affine dimension formula of Corollary~\ref{spreadlaw} in its range of validity use integer arithmetic.

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|c|c|}\hline
\textcolor{glowblue}{Order} & \textcolor{glowblue}{$3$} & \textcolor{glowblue}{$4$} & \textcolor{glowblue}{$5$} & \textcolor{glowblue}{$8$} & \textcolor{glowblue}{$9$} & \textcolor{glowblue}{Total}\\
\hline
Subsets & $8$ & $16$ & $32$ & $256$ & $512$ & $824$\\
\hline
Nonempty & $7$ & $15$ & $31$ & $255$ & $511$ & $819$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 27.}} Subsets of the nonreference settings in the direct omission tests. Each comparison includes multiplicities, even at zero.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

The program \texttt{check\_yb.py} reduces the autocorrelation polynomials, evaluates all determinants modulo $37$ by the displayed sum and tests synthetic reconstruction with seed $20261228$. The smallest block singular values, rounded to $4$ decimal places, are $0.5142$, $1.0552$, $0.9437$, $1.0552$ and $0.5142$.

The program \texttt{tao6.py} verifies the weights of Theorem~\ref{taoscan} over $\mathbb Z[w]$ by keeping the coefficients of $1,w$ separately. It checks the difference determinant modulo $13$ and uses the reduction modulo $65557$ for both fourth-root arrays. For each reduction the code verifies the inverse trace equation. It tests all $7776$ sums and counts unequal pairs in each row. This gives $59616$ successful minimal patterns at the third roots and $72576$ for each array of fourth roots. It also enumerates the frequencies in Proposition~\ref{sixcyclic}. These calculations use Python integers. For each of the $3$ arrays the program then uses an orthonormal basis of the Hermitian matrices on the $5$ spin modes. It computes the least singular value of each of the $7776$ maps with one loss per setting and checks the minimum to absolute tolerance $10^{-12}$. The finite-order classification in Corollary~\ref{cor:count} is~taken~from~\cite{finite}.

The program \texttt{realdesign.py} builds the real measurement matrices in the orthonormal basis $(E_{ij}+E_{ji})/\sqrt2$ for $i<j$. It makes $376$ rank comparisons for Theorem~\ref{realall} in cyclic orders $2$ to $8$ and on $\mathbb Z_2^2,\mathbb Z_2^3,\mathbb Z_2\times\mathbb Z_4$. At each order it tests every subset of $l=\lceil n/2\rceil+1$ times spaced by $[(q-1)/(2l)]$, on all pairs and on a restricted set of pairs. For Theorem~\ref{realtight} it checks the normal matrix in orders $2$ to $12$, using the least odd prime $p\ge n$, and tests all $440$ symmetric time sets of Corollary~\ref{realopposite} in these examples. For Theorems~\ref{realeven} and \ref{realodd} it computes the least squared gain before and after each single detector loss at $n=3,4,5,7,11$. The numerical tolerance for normal matrices and gains is $10^{-10}$. In the rank tests all singular values are below $10^{-11}$ or above $10^{-9}$.

The program \texttt{realgains.py} computes the least singular values for consecutive powers at $50$ decimal places, first on all pairs and then on nearest neighbors alone. For Corollary~\ref{bjsmall} it checks each maximal minor at shift $1$ in $\mathbb Z[\sqrt{-p}]$ and counts the successful subsets of size $m$ in each set of $m+1$ translates.

The script \texttt{check2.py} compares predicted and computed spectra for $320$ detector erasure patterns at orders $3,4,5,7$.

The script \texttt{loss5.py} checks Theorem~\ref{bjpaired} on the reflected matrices at the primes from $7$ to $29$. It evaluates the formulas in auxiliary prime fields with the indicated square roots, using inversion for conjugate phases. It tests shifts $1$ and one nonsquare, since scaling by a square preserves the mask and permutes the pairs. There are $21998$ tests with pairs, $65784$ tests of the additional family with zero and $52052$ tests of arbitrary half-size subsets at $13,17$, counting the shifts separately. A nonzero minor in the reduction suffices. A rank drop alone would be inconclusive. At $5$ the script observes rank one, in agreement with the chirp calculation. It also checks an auxiliary allocation count for equal detector totals through order $42$.

\par\addvspace{6.5pt plus 8pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|}\hline
\textcolor{glowblue}{Translate selection} & \textcolor{glowblue}{Rank tests}\\
\hline
Pairs and an extra translate & $21998$\\
\hline
Selection containing zero & $65784$\\
\hline
Half-size subsets in orders $13,17$ & $52052$\\
\hline
Total & $139834$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 28.}} Separate tests of reflected blocks. The count includes the shifts used in the calculation.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 8pt minus 1pt}

For Theorem~\ref{bjA} the program \texttt{bjorck.py} uses $60$ decimal digits for odd primes through $47$. It tests all nonzero shifts below $20$ and representatives of the squares and nonsquares above $20$, checking all pairs of omitted settings. At $3,5$ it tests the exceptional Fourier zeros. The program \texttt{row\_losses.py} tests the cost in Theorem~\ref{bjD} for $4$ price pairs on $\mathbb Z_4,\mathbb Z_2^2,\mathbb Z_5,\mathbb Z_6,\mathbb Z_2^3$ and the transition between translates at $7,11$. These numerical checks are independent of the analytic proofs.

For Theorem~\ref{bjC} the parallel CPU and GPU calculations cover the primes through $31$. For $p=3\ (4)$ the file \texttt{matrix.py} supplies the matrices to \texttt{cuda\_rank.py} and \texttt{check\_VII.py}. The CPU version is \texttt{independent.cpp}. For $p=1\ (4)$ the searches use \texttt{cuda\_real.py} and \texttt{real\_blocks.cpp}, with a separate verification in \texttt{check\_real.py}. The Windows runs used a GeForce RTX 3050 6GB Laptop GPU with CUDA 12.9. The C++ programs reproduce the counts on a CPU. The script \texttt{real\_minors.py} performs a separate enumeration through $37$, including the second reduction for the $7$ exceptional sets. The script \texttt{other\_checks.py} tests small cases of the controller count.

The file \texttt{requirements.txt} lists the versions of NumPy, SciPy, SymPy and mpmath used for the CPU checks. The outputs of the standalone C++ programs are compared with \texttt{cpu.log} and \texttt{real\_cpu.log}. Each Python program in the runner has a log with the same base name. Floating-point comparisons illustrate the formulas. The finite arithmetic certificates use exact operations.

\begingroup
\Needspace{8\baselineskip}

\endgroup

\medskip
\noindent\begin{minipage}{\linewidth}
\noindent TB: Researcher, Cergy. \href{https://github.com/teobanica}{github.com/teobanica}, \href{mailto:teo.banica@gmail.com}{teo.banica@gmail.com}\\
SPM: Researcher, Medellin. \href{https://github.com/sapinedamo}{github.com/sapinedamo}, \href{mailto:sapinedamoscience@gmail.com}{sapinedamoscience@gmail.com}
\end{minipage}
\end{document}